\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathrsfs}
\usepackage{textcomp}
\usepackage{longtable,booktabs,array,calc}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{The smash square of $H\mathbb{Z}$ over the sphere $\Gamma$-set\\and its Segal spectra}
\author{Jake Crim}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Connes and Consani showed that HZ \ensuremath{\wedge}{}\ensuremath{_{S}} HZ \ensuremath{\neq}{} HZ for the
Eilenberg--MacLane \ensuremath{\Gamma}{}-ring HZ over the sphere \ensuremath{\Gamma}{}-set S, so the absolute
square Spec \ensuremath{\mathbb{Z}} \ensuremath{\times}{} Spec \ensuremath{\mathbb{Z}} is not the diagonal in their setting. We study
HZ, its smash square and their images under Segal's functor B\ensuremath{_{\ensuremath{\iota}{}}} from
\ensuremath{\Gamma}{}-sets to connective spectra, organised by the Connes--Consani norm
filtration \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} = H\ensuremath{^{0}}(Spec \ensuremath{\bar{\mathbb{Z}}}, O(log n\ensuremath{\cdot}{}\{\ensuremath{\infty}{}\})).

For HZ itself we count the minimal generating sets that define the
Connes--Consani dimension. Over S{[}\ensuremath{\pm}{}1{]} they are budgeted two-pan
Bachet weight systems: in the upper part of each block they are counted
by ternary partitions and are unique exactly at c(n) \ensuremath{\in}{} \{0, 2, 4\}. Over
S they are capped one-pan systems, counted by g(j) = \ensuremath{\Sigma}{} b(j\ensuremath{-}i)(1+s\ensuremath{_{2}}(i))
below an explicit threshold j*(k), beyond which two independent
mechanisms break the formula. We identify B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} for n \ensuremath{\le}{} 3, in
particular B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} \ensuremath{\simeq}{} Sp\ensuremath{^{2}}S \ensuremath{\cup}{}\ensuremath{_{S}} Sp\ensuremath{^{2}}S, and show that the
sign-cancellation layers of the filtration carry odd torsion, first at n
= 2p.

For the square we give a normal form: elements of X \ensuremath{\wedge}{} Y are reduced
coloured bipartite graphs, and sub-objects inject. So HZ \ensuremath{\wedge}{}\ensuremath{_{S}} HZ is
bifiltered by finite pieces \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{m}}, like the section ring of \ensuremath{\mathbb{P}}\ensuremath{^{1}} \ensuremath{\times}{}
\ensuremath{\mathbb{P}}\ensuremath{^{1}}. We determine the image of the product map, give every level of every
piece by a closed cycle-index formula, and compute the equivariant
cohomology, the real points and the point counts of the arrangement
complement whose points are the colour patterns. A Gaussian matrix
integral realises the groupoid measure on the square as Feynman symmetry
factors. Spans of products of minimal generators have dimension exactly
the product of dimensions, and at the exceptional degrees n\ensuremath{_{k}} = (3\ensuremath{^{k}}\ensuremath{-}1)/2
this span is canonical.

Finally, the discrete and derived smash products differ in stable
homotopy, and the mechanism is the isotropy of reduced graphs.
Levelwise, every component of the derived square is BAut(g) whenever one
weight monoid is conical; for \ensuremath{\mathbb{Z}} \ensuremath{\otimes}{} \ensuremath{\mathbb{Z}} the question reduces to one
simplicial groupoid. Segal's functor sends the derived square of HZ to
HZ \ensuremath{\wedge}{} HZ, so whether B\ensuremath{_{\ensuremath{\iota}{}}}(HZ \ensuremath{\wedge}{}\ensuremath{_{S}} HZ) \ensuremath{\simeq}{} HZ \ensuremath{\wedge}{} HZ is equivalent to B\ensuremath{_{\ensuremath{\iota}{}}}
killing an explicit isotropy cofibre, which is computed exactly against
a tropical factor. The Euler characteristic of the isotropy vanishes,
class by class.

\end{abstract}
\tableofcontents

\hypertarget{introduction}{%
\section{1. Introduction}\label{introduction}}

In rings, \ensuremath{\lambda}{}-rings, Durov's generalised rings, seminormed
rings and Haran's props, \ensuremath{\mathbb{Z}} \ensuremath{\otimes}{} \ensuremath{\mathbb{Z}} over ``\ensuremath{\mathbb{F}}\ensuremath{_{1}}'' collapses to \ensuremath{\mathbb{Z}}.
In spectra, HZ \ensuremath{\wedge}{} HZ is a torsion thickening of the diagonal.
Connes and Consani {[}CC16, Prop. 7.4{]} proved that in
Segal \ensuremath{\Gamma}{}-rings HZ \ensuremath{\wedge}{}\ensuremath{_{S}} HZ \ensuremath{\neq}{} HZ, and remarked that its
structure should be far more involved than that of H\ensuremath{\mathbb{B}} \ensuremath{\wedge}{} H\ensuremath{\mathbb{B}},
which they described {[}CC16, Thm 4.9{]}. In {[}CC22,
CC24{]} they proved a Riemann--Roch theorem for Spec \ensuremath{\bar{\mathbb{Z}}} in
which H\ensuremath{^{0}}(D) is the \ensuremath{\Gamma}{}-set \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} (over S{[}\ensuremath{\pm}{}1{]}) or a box
(over S), with n = \ensuremath{\lfloor}{}e\ensuremath{^{deg D}}\ensuremath{\rfloor}{}, and dim H\ensuremath{^{0}}(D) is the
minimal number of generators.

This paper studies three objects and how they fit together:
the norm filtration of HZ, the square HZ \ensuremath{\wedge}{}\ensuremath{_{S}} HZ with its
bifiltration, and the images of both under Segal's functor
B\ensuremath{_{\ensuremath{\iota}{}}}. The motivating question is Riemann--Roch on Spec \ensuremath{\bar{\mathbb{Z}}} \ensuremath{\times}{}
Spec \ensuremath{\bar{\mathbb{Z}}}: what should H\ensuremath{^{0}}(D \ensuremath{\boxtimes}{} E) be, and what is its dimension?

\hypertarget{main-results}{%
\subsection{1.1 Main results}\label{main-results}}

\textbf{Part I: the norm filtration of HZ.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  (Theorem 3.4, Corollary 3.5, Theorem 3.14) For
  3\ensuremath{^{k\ensuremath{-}1}} \ensuremath{\le}{} n \ensuremath{\le}{} (3\ensuremath{^{k}}\ensuremath{-}1)/2 the minimal generating sets of
  \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} over S{[}\ensuremath{\pm}{}1{]} are exactly the Bachet partitions of
  n, counted by p\ensuremath{_{3}}(c/2) with c(n) = 3\ensuremath{^{k}} \ensuremath{-} (2n+1). The minimal
  set is unique exactly when c \ensuremath{\in}{} \{0, 2, 4\}; c = 0 is the
  exceptional set n\ensuremath{_{k}} = (3\ensuremath{^{k}}\ensuremath{-}1)/2. This is unconditional when
  c(n) \textless{} 2\ensuremath{^{k}} and for k \ensuremath{\le}{} 5; in general it follows
  from a bound on excess families (Conjecture 3.9), which we
  prove for k \ensuremath{\le}{} 5 at every excess and verify for every k at
  excess e \ensuremath{\le}{} 95.
\item
  (Theorem 3.18, Corollaries 3.19--3.23) Over S, with n =
  2\ensuremath{^{k\ensuremath{-}1}} \ensuremath{-} 1 \ensuremath{-} j and k \ensuremath{\ge}{} 6, the number of minimal
  generating classes is g(j) = \ensuremath{\Sigma}{}\ensuremath{_{i}} b(j\ensuremath{-}i)(1+s\ensuremath{_{2}}(i)) for all j
  \textless{} j*(k) = min\ensuremath{_{r\ensuremath{\ge}{}2}}(2\ensuremath{^{r}} + 2\ensuremath{^{k\ensuremath{-}2\ensuremath{-}r}} \ensuremath{-}
  1). g(j) is odd iff \ensuremath{\nu}{}\ensuremath{_{2}}(j) is even, b(2j) \ensuremath{\le}{} g(j) \ensuremath{\le}{} (2+log\ensuremath{_{2}}
  j)\ensuremath{\cdot}{}b(2j), and g mod 2 is 2-automatic. At j = j* the
  formula fails by explicit families (Proposition 3.26).
\item
  (Theorems 4.2, 4.6) B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{1}} \ensuremath{\simeq}{} S \ensuremath{\vee}{} S, B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} \ensuremath{\simeq}{} Sp\ensuremath{^{2}}S
  \ensuremath{\cup}{}\ensuremath{_{S}} Sp\ensuremath{^{2}}S with \ensuremath{\pi}{}\ensuremath{_{0}}--\ensuremath{\pi}{}\ensuremath{_{4}} = \ensuremath{\mathbb{Z}}, 0, \ensuremath{\mathbb{Z}}/2, \ensuremath{\mathbb{Z}}/6, \ensuremath{\mathbb{Z}}/8, and B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{3}}
  \ensuremath{\simeq}{} Sp\ensuremath{^{3}}S \ensuremath{\cup}{}\ensuremath{_{S}} Sp\ensuremath{^{3}}S. (Theorems 4.13, 4.17) At every odd prime
  p the sign-cancellation layers M\ensuremath{_{n}} carry p-torsion; at p =
  3 it first appears at n = 6, in degrees 5 and 6.
  (Proposition 4.19, Theorem 4.23) In the type-B (Dowling)
  lattice the top-homology character vanishes unless every
  cycle length is a power of 2, and every odd-order group
  has contractible fixed points, so a model of M\ensuremath{_{n}} built from
  that lattice alone cannot carry odd torsion.
\end{enumerate}

\textbf{Part II: the smash square.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setcounter{enumi}{3}
\tightlist
\item
  (Theorem 5.3, Corollary 5.4, Theorem 5.5) For sub-\ensuremath{\Gamma}{}-sets X
  \ensuremath{\subseteq}{} HA, Y \ensuremath{\subseteq}{} HB, elements of X \ensuremath{\wedge}{} Y are reduced coloured
  bipartite graphs, and X\ensuremath{'} \ensuremath{\wedge}{} Y\ensuremath{'} \ensuremath{\to}{} X \ensuremath{\wedge}{} Y is injective for
  sub-objects of arbitrary \ensuremath{\Gamma}{}-sets.
\item
  (Proposition 6.1, Theorems 6.3, 6.5) HZ \ensuremath{\wedge}{}\ensuremath{_{S}} HZ is the
  increasing union of the pieces \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{m}}, bifiltered
  multiplicatively like \ensuremath{\oplus}{} H\ensuremath{^{0}}(\ensuremath{\mathbb{P}}\ensuremath{^{1}}\ensuremath{\times}{}\ensuremath{\mathbb{P}}\ensuremath{^{1}}, O(a,b)). The image of
  the product map is cut out by explicit mass inequalities.
  Every level of each piece, over S and over S{[}\ensuremath{\pm}{}1{]}, has
  a closed cycle-index formula, and the derived--discrete
  defect vanishes above level (n \ensuremath{-} 1)(m \ensuremath{-} 1) + 1
  (Proposition 6.9).
\item
  (Theorems 7.6, 7.10, 7.11; \S{}7.5) The rational cohomology
  of the space X(L,R) of complex L\ensuremath{\times}{}R matrices with distinct
  rows and distinct columns is \ensuremath{\oplus}{} H\ensuremath{^{a}}(PConf\ensuremath{_{L}}(\ensuremath{\mathbb{C}})) \ensuremath{\boxtimes}{}
  H\ensuremath{^{b}}(PConf\ensuremath{_{R}}(\ensuremath{\mathbb{C}})) in degree 2(aR+bL\ensuremath{-}ab)\ensuremath{-}a\ensuremath{-}b. For the reduced
  locus X\ensuremath{^\circ}{}(L, R), whose \ensuremath{\mathbb{F}}\ensuremath{_{q}}-points are exactly the reduced
  patterns, the Betti numbers and the full S\ensuremath{_{L}} \ensuremath{\times}{}
  S\ensuremath{_{R}}-representation are determined for all L, R; the
  collapsed top flat contributes the regular representation.
  Its real points have Euler characteristic B(L, R; \ensuremath{-}1),
  torsion-free homology, and an equivariant Euler
  characteristic supported on pairs of involutions.
\item
  (Theorem 8.1, Corollary 8.2, Propositions 8.6--8.9) A
  Gaussian multi-matrix integral whose Wick expansion is the
  sum over reduced graphs; its symmetry factors
  1/\textbar Aut\textbar{} are the groupoid measure on the
  square. Integrating out the rows gives a closed form; the
  two-sort series converges only on \textbar1 + a\textbar{}
  \ensuremath{\le}{} 1, and its zeros accumulate at a = 0. The reduced sum is
  also a Haar integral over U(N) (Proposition 8.9).
\item
  (Theorems 9.2, 9.4) Spans of products of minimal
  generators have dimension exactly the product of
  dimensions. At the exceptional degrees (n\ensuremath{_{k}}, n\ensuremath{_{l}}) the span
  W(k,l) is canonical, of dimension kl, with a unique
  minimal generating set and no isotropy. It is not closed
  under products (Proposition 9.6).
\end{enumerate}

\textbf{Part III: Segal spectra of the square.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setcounter{enumi}{8}
\tightlist
\item
  (Table 10.1, Lemma 10.2, Proposition 10.3, Theorem 10.5)
  In every computed case, B\ensuremath{_{\ensuremath{\iota}{}}}(X \ensuremath{\wedge}{} Y) and B\ensuremath{_{\ensuremath{\iota}{}}}X \ensuremath{\wedge}{} B\ensuremath{_{\ensuremath{\iota}{}}}Y
  differ exactly when some reduced graph has a non-trivial
  automorphism; the levelwise discrepancy is \ensuremath{\bigvee}{} \ensuremath{\Sigma}{}BAut(g), and
  its Euler characteristic vanishes, class by class (Theorem
  10.27). (Theorems 10.13, 10.14, 10.16, Proposition 10.18)
  Each component of the levelwise derived smash is BAut(g)
  when one weight monoid is conical; for \ensuremath{\mathbb{Z}} \ensuremath{\otimes}{} \ensuremath{\mathbb{Z}} the question
  reduces to one simplicial groupoid. (Proposition 10.21,
  Corollaries 10.24--10.25) B\ensuremath{_{\ensuremath{\iota}{}}} of the derived square of HZ
  is HZ \ensuremath{\wedge}{} HZ, so Problem 12 is equivalent to B\ensuremath{_{\ensuremath{\iota}{}}} killing
  the isotropy cofibre; against a tropical factor that
  cofibre is known exactly.
\end{enumerate}

\hypertarget{how-the-parts-fit}{%
\subsection{1.2 How the parts fit}\label{how-the-parts-fit}}

The parts are linked by three bridges. First, the uniqueness
of minimal generators at c(n) = 0 (Corollary 3.5) is exactly
what makes the span W(k,l) on the square canonical (Theorem
9.4); away from the exceptional set the choices blow up
(\S{}9.1). Second, the point count of the reduced locus X\ensuremath{^\circ}{}(L,R)
(Section 7) counts the colour patterns of the normal form
(Section 5), and the matrix integral of Section 8 turns
those counts into the groupoid cardinality whose isotropy
drives Part III. Third, Pirashvili's description of Segal
homology {[}Pir00{]} recovers the n = 2, 3 tables of Section
4 (Proposition 4.8, Corollary 4.9) and is the engine for the
computations of Section 10. What is genuinely new on the
homotopy side is the sign-cancellation summand M\ensuremath{_{n}} of the
filtration and the derived-versus-discrete gap of the
square, both of which come from isotropy.

\hypertarget{relation-to-the-literature}{%
\subsection{1.3 Relation to the
literature}\label{relation-to-the-literature}}

The two-pan count p\ensuremath{_{3}}(c/2) is R\o{}dseth's {[}R07, Cor. 2.1, r =
2{]}; our contribution there is the identification of the
Connes--Consani generating sets with minimal 2-complete
partitions, which holds only in the upper range. The one-pan
side generalises the M-partition count of O'Shea {[}O04{]}
and R\o{}dseth {[}R06{]}, and its product structure matches the
Brion-cone enumeration of Bruno and O'Shea {[}BO15{]}. For
H\ensuremath{\mathbb{B}} \ensuremath{\wedge}{} H\ensuremath{\mathbb{B}} the normal form is {[}CC16, Thm 4.9{]}. The homology
of B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} for n \ensuremath{\le}{} 3 follows from {[}Pir00, \S{}4.10{]}; the
splitting Sp\ensuremath{^{2}}S \ensuremath{\cup}{}\ensuremath{_{S}} Sp\ensuremath{^{2}}S is not in Lesh {[}Les00, \S{}\S{}1--3{]},
whose filtrations are unsigned. Rationally every object here
is H\ensuremath{\mathbb{Q}}, so stable homotopy does not see the Connes--Consani
dimensions.

Connes and Consani {[}CC20{]} give the homotopical form of
the one-variable Riemann--Roch problem. A Dold--Kan
construction for S-modules turns the adelic map \ensuremath{\mathbb{Q}} \ensuremath{\times}{} O(D) \ensuremath{\to}{}
\ensuremath{\mathbb{A}}\ensuremath{_{\ensuremath{\mathbb{Q}}}} into a \ensuremath{\Gamma}{}-space H(D). Its \ensuremath{\pi}{}\ensuremath{_{1}} is the ball \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}}, its \ensuremath{\pi}{}\ensuremath{_{0}}
is a tolerance object playing the role of H\ensuremath{^{1}}, and its higher
homotopy vanishes {[}CC20, Props. 4.11--4.12{]}. They also
read exp h\ensuremath{^{0}}\ensuremath{_{\ensuremath{\theta}{}}}(D) as the Gaussian average of the level-1
size of a ball {[}CC20, Thm 3.3{]}. Both constructions have
candidates on the square; \S{}9.6 shows that the naive versions
fail.

\hypertarget{organisation}{%
\subsection{1.4 Organisation}\label{organisation}}

Section 2 fixes conventions. Part I (Sections 3--4) treats
the balls \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}}: generating sets in Section 3 and Segal
spectra in Section 4. Part II (Sections 5--9) treats the
square: normal form (5), bifiltration and counts (6), the
arrangement of distinct rows and columns (7), the matrix
integral (8) and spans of generators (9). Part III (Section
10) compares discrete and derived smash products. Section 11
treats the analogous square of the Connes--Consani scaling
site. Section 12 collects open problems. Appendix A
describes the computations and their independent
re-derivation; Appendix B records numerical data.

Many statements below are proved by, or checked against,
exhaustive computation. Each such statement says so, gives
the range, and is listed in Appendix A.

\hypertarget{conventions}{%
\section{2. Conventions}\label{conventions}}

\textbf{\ensuremath{\Gamma}{}-sets.} \ensuremath{\Gamma}{} is the category of finite pointed sets k\ensuremath{_{+}}
= \{*, 1, \ldots, k\}. A \ensuremath{\Gamma}{}-set is a functor X: \ensuremath{\Gamma}{} \ensuremath{\to}{} Set\ensuremath{_*}. For
a commutative monoid A, HA(k\ensuremath{_{+}}) = A\ensuremath{^{k}}, and f: k\ensuremath{_{+}} \ensuremath{\to}{} l\ensuremath{_{+}} acts by
(f\ensuremath{_*}x)\ensuremath{_{j}} = \ensuremath{\Sigma}{}\ensuremath{_{f(i)=j}} x\ensuremath{_{i}}. The smash product is the Day
convolution

\[
(X\wedge Y)(n_+) \;=\; \int^{k,l} X(k_+)\times Y(l_+)\times \Gamma(k_+\wedge l_+,\,n_+),
\]

with unit the sphere \ensuremath{\Gamma}{}-set S(k\ensuremath{_{+}}) = k\ensuremath{_{+}}. We write S{[}\ensuremath{\pm}{}1{]}
for the \ensuremath{\Gamma}{}-ring of signs and \ensuremath{\wedge}{}\ensuremath{_{S{[}\ensuremath{\pm}{}1{]}}} for the
relative smash.

\textbf{Balls and boxes.} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}}(k\ensuremath{_{+}}) = \{x \ensuremath{\in}{} \ensuremath{\mathbb{Z}}\ensuremath{^{k}} :
\ensuremath{\Sigma}{}\textbar x\ensuremath{_{i}}\textbar{} \ensuremath{\le}{} n\}. box\ensuremath{_{a}}(k\ensuremath{_{+}}) = \{x : pos(x) \ensuremath{\le}{} a,
neg(x) \ensuremath{\le}{} a\}, where pos and neg are the positive and
negative masses; we also write (HZ){[}\ensuremath{-}a, a{]} for it. Both
are sub-\ensuremath{\Gamma}{}-sets of HZ, because pushforward cannot increase
the \ensuremath{\ell}{}\ensuremath{^{1}} norm or either mass. HZ = colim\ensuremath{_{n}} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}}. Under
{[}CC22, CC24{]}, H\ensuremath{^{0}}(Spec \ensuremath{\bar{\mathbb{Z}}}, O(log n\ensuremath{\cdot}{}\{\ensuremath{\infty}{}\})) = \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} over
S{[}\ensuremath{\pm}{}1{]}, and the box is the corresponding object over S.
Level by level, \textbar\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}}(k\ensuremath{_{+}})\textbar{} = \ensuremath{\Sigma}{}\ensuremath{_{j}} 2\ensuremath{^{j}} C(k,
j) C(n, j) = \ensuremath{_{2}}F\ensuremath{_{1}}(\ensuremath{-}k, \ensuremath{-}n; 1; 2), the Delannoy number D(n, k),
which is symmetric in n and k {[}CC20, eqs. (65)--(66){]}.
Connes and Consani also obtain \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} as \ensuremath{\pi}{}\ensuremath{_{1}} of a Dold--Kan
\ensuremath{\Gamma}{}-space H(D) attached to D = log n\ensuremath{\cdot}{}\{\ensuremath{\infty}{}\} {[}CC20, Prop.
4.12(i){]}, and they deform the \ensuremath{\ell}{}\ensuremath{^{1}} condition to
\ensuremath{\Sigma}{}\textbar x\ensuremath{_{i}}\textbar\ensuremath{^{\ensuremath{\alpha}{}}} \ensuremath{\le}{} n, which still gives sub-\ensuremath{\Gamma}{}-sets
for 0 \textless{} \ensuremath{\alpha}{} \ensuremath{\le}{} 1 but not for \ensuremath{\alpha}{} \textgreater{} 1
{[}CC20, Prop. 4.1, Rem. 4.2{]}.

\textbf{Lemma 2.1} {[}CC16, Prop. 4.1{]}. The only S-algebra
endomorphism of HZ is the identity; the \ensuremath{\Gamma}{}-set endomorphisms
are x \ensuremath{\mapsto}{} nx.

\emph{Proof.} A \ensuremath{\Gamma}{}-map is determined at level 1 by coordinate
projections. Naturality for the fold 2\ensuremath{_{+}} \ensuremath{\to}{} 1\ensuremath{_{+}} makes it
additive, so it is multiplication by some n, and unitality
forces n = 1. \ensuremath{\qedsymbol}{}

\textbf{Dimension.} Following CC, the dimension of a \ensuremath{\Gamma}{}-set Z
over S is the least size of a set G \ensuremath{\subseteq}{} Z(1\ensuremath{_{+}}) such that every
element of Z(1\ensuremath{_{+}}) is the total (image under the fold to 1\ensuremath{_{+}})
of some z \ensuremath{\in}{} Z(j\ensuremath{_{+}}) whose j single-colour projections are
distinct elements of G. Over S{[}\ensuremath{\pm}{}1{]} the projections may
be \ensuremath{\pm}{} elements of G. For the balls and boxes this becomes the
budgeted weighing problems of Section 3.

\textbf{Segal spectra and their homology.} Segal's functor
B\ensuremath{_{\ensuremath{\iota}{}}} sends a \ensuremath{\Gamma}{}-set to a connective spectrum, commutes with
filtered colimits, and comes with a natural assembly map
B\ensuremath{_{\ensuremath{\iota}{}}}X \ensuremath{\wedge}{} B\ensuremath{_{\ensuremath{\iota}{}}}Y \ensuremath{\to}{} B\ensuremath{_{\ensuremath{\iota}{}}}(X \ensuremath{\wedge}{} Y) {[}Lyd{]}. Its homology is
computed by Pirashvili's Dold--Kan theorem {[}Pir00, Lemma
4.2; PR00{]}:

\[
H_*(B_\iota X)\;=\;\mathrm{Tor}^{\Gamma}_*(t,\tilde{\mathbb Z}[X])\;=\;\mathrm{Tor}^{\Omega}_*(\mathbb Z_1,\,\mathrm{cr}\,X),
\]

where cr X is the cross-effect \ensuremath{\Omega}{}-module, computed with the
normalised bar complex over finite sets and surjections. By
{[}Pir00, Thm 1.3{]} every \ensuremath{\Gamma}{}-space is stably a discrete
\ensuremath{\Gamma}{}-group, so discrete \ensuremath{\Gamma}{}-sets are the right objects for these
computations. Sp\ensuremath{^{n}}S is the n-th stage of the Dold--Thom
filtration of HZ.

\part*{Part I. The norm filtration of HZ}

\hypertarget{minimal-generating-sets-budgeted-bachet-problems}{%
\section{3. Minimal generating sets: budgeted Bachet
problems}\label{minimal-generating-sets-budgeted-bachet-problems}}

CC's dimension of H\ensuremath{^{0}}(D) is a rounded logarithm of e\ensuremath{^{deg
D}}: \ensuremath{\lceil}{}log\ensuremath{_{3}}(2n+1)\ensuremath{\rceil}{} over S{[}\ensuremath{\pm}{}1{]} {[}CC22, Prop. 3.3{]} and
\ensuremath{\lceil}{}log\ensuremath{_{2}}(2n+1)\ensuremath{\rceil}{} = \ensuremath{\lfloor}{}log\ensuremath{_{2}} n\ensuremath{\rfloor}{} + 2 for the box over S {[}CC24, Thm
3.3{]}. A dimension is a number; this section studies the
set it is the minimum over. The generating sets are
classical weight systems for Bachet's weighing problem, with
a budget. Their non-uniqueness is the obstruction to
building canonical sections on the square from generators
(Section 9), and their uniqueness at special n is what makes
that construction canonical there.

\hypertarget{setting}{%
\subsection{3.1 Setting}\label{setting}}

\begin{itemize}
\tightlist
\item
  A set F = \{f\ensuremath{_{1}} \textless{} \ldots{} \textless{} f\ensuremath{_{k}}\} \ensuremath{\subset}{}
  {[}1, n{]} generates \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} over S{[}\ensuremath{\pm}{}1{]} if every m \ensuremath{\in}{}
  {[}0, n{]} equals \ensuremath{\Sigma}{}a\ensuremath{_{i}}f\ensuremath{_{i}} with a\ensuremath{_{i}} \ensuremath{\in}{} \{\ensuremath{-}1, 0, 1\} and
  \ensuremath{\Sigma}{}\textbar a\ensuremath{_{i}}\textbar f\ensuremath{_{i}} \ensuremath{\le}{} n.~The budget says the tuple
  (a\ensuremath{_{i}}f\ensuremath{_{i}}) lies in \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}}(k\ensuremath{_{+}}). The dimension is k =
  \ensuremath{\lceil}{}log\ensuremath{_{3}}(2n+1)\ensuremath{\rceil}{}, and \ensuremath{\nu}{}(n) is the number of generating sets of
  that size.
\item
  Blocks: B\ensuremath{_{k}} = {[}(3\ensuremath{^{k\ensuremath{-}1}}+1)/2, (3\ensuremath{^{k}}\ensuremath{-}1)/2{]} is where
  the dimension is k. Collision number c(n) = 3\ensuremath{^{k}} \ensuremath{-} (2n+1),
  which is even. S = \ensuremath{\Sigma}{}F and excess e = S \ensuremath{-} n.
\item
  Over S: F = P \ensuremath{\cup}{} (\ensuremath{-}N) with P, N \ensuremath{\subset}{} {[}1, n{]} generates the
  box (HZ){[}\ensuremath{-}n, n{]} if every m \ensuremath{\in}{} {[}\ensuremath{-}n, n{]} is a \ensuremath{-} b with
  a \ensuremath{\in}{} SS(P), b \ensuremath{\in}{} SS(N) and a, b \ensuremath{\le}{} n (SS = subset sums). \ensuremath{\nu}{}\ensuremath{_{S}}
  counts families up to F \ensuremath{\mapsto}{} \ensuremath{-}F, and g\ensuremath{_{k}}(j) :=
  \ensuremath{\nu}{}\ensuremath{_{S}}(2\ensuremath{^{k\ensuremath{-}1}}\ensuremath{-}1\ensuremath{-}j).
\item
  p\ensuremath{_{3}}(N) is the number of partitions of N into powers of 3;
  b(n) the number of binary partitions (OEIS A018819); s\ensuremath{_{2}}
  the binary digit sum.
\end{itemize}

\hypertarget{the-two-pan-side-base-s1}{%
\subsection{3.2 The two-pan side (base
S{[}\ensuremath{\pm}{}1{]})}\label{the-two-pan-side-base-s1}}

\textbf{Proposition 3.1.} (a) S \ensuremath{\ge}{} n.~(b) If S = n, F
generates iff it is a Bachet partition of n with distinct
parts (a minimal 2-complete partition in Park's sense
{[}P98{]}). (c) If S \textgreater{} n, then e \ensuremath{\ge}{} f\ensuremath{_{1}}, e is a
subset sum of F, and every admissible coefficient vector has
a zero coordinate.

\emph{Proof.} (a) n = \ensuremath{\Sigma}{}a\ensuremath{_{i}}f\ensuremath{_{i}} \ensuremath{\le}{} S. (b) If S = n the budget is
automatic, so generation is Bachet's two-pan condition. k =
\ensuremath{\lfloor}{}log\ensuremath{_{3}} 2n\ensuremath{\rfloor}{} + 1 is Park's minimal number of parts {[}O'Sh, Thm
4{]}, and injectivity of the coefficient map forces distinct
parts. (c) A representation of m with negative set N has
weight m + 2\ensuremath{\Sigma}{}\ensuremath{_{N}} f.~For m \textgreater{} n \ensuremath{-} 2f\ensuremath{_{1}} this forces
N = \ensuremath{\varnothing}{}, so every m \ensuremath{\in}{} (n\ensuremath{-}2f\ensuremath{_{1}}, n{]} is a subset sum whose
complement has sum S \ensuremath{-} m \ensuremath{\in}{} {[}e, e+2f\ensuremath{_{1}}). In particular e is
a non-zero subset sum, so e \ensuremath{\ge}{} f\ensuremath{_{1}}. Every admissible vector
has weight \ensuremath{\le}{} n \textless{} S, so it has a zero coordinate. \ensuremath{\qedsymbol}{}

\textbf{Lemma 3.2.} A Bachet partition \ensuremath{\lambda}{}\ensuremath{_{0}} \ensuremath{\le}{} \ldots{} \ensuremath{\le}{}
\ensuremath{\lambda}{}\ensuremath{_{k\ensuremath{-}1}} with a repeated part has sum at most
(5\ensuremath{\cdot}{}3\ensuremath{^{k\ensuremath{-}2}}\ensuremath{-}1)/2 \textless{} 3\ensuremath{^{k\ensuremath{-}1}}.

\emph{Proof.} With R\ensuremath{_{i}} = \ensuremath{\lambda}{}\ensuremath{_{0}} + \ldots{} + \ensuremath{\lambda}{}\ensuremath{_{i}}, Park's criterion
gives \ensuremath{\lambda}{}\ensuremath{_{0}} = 1 and \ensuremath{\lambda}{}\ensuremath{_{i}} \ensuremath{\le}{} 1 + 2R\ensuremath{_{i\ensuremath{-}1}}, so R\ensuremath{_{i}} \ensuremath{\le}{} 3R\ensuremath{_{i\ensuremath{-}1}} +
1. If \ensuremath{\lambda}{}\ensuremath{_{i}} = \ensuremath{\lambda}{}\ensuremath{_{i+1}} then R\ensuremath{_{i+1}} = R\ensuremath{_{i\ensuremath{-}1}} + 2\ensuremath{\lambda}{}\ensuremath{_{i}} \ensuremath{\le}{}
5R\ensuremath{_{i\ensuremath{-}1}} + 2 \ensuremath{\le}{} (5\ensuremath{\cdot}{}3\ensuremath{^{i}}\ensuremath{-}1)/2. Iterating R\ensuremath{_{l}} \ensuremath{\le}{} 3R\ensuremath{_{l\ensuremath{-}1}} + 1
gives the bound. \ensuremath{\qedsymbol}{}

\textbf{Lemma 3.3 (key lemma, conditional).} If F is minimal
and n \ensuremath{\ge}{} 3\ensuremath{^{k\ensuremath{-}1}}, then S = n.~This follows from
Conjecture 3.9 below, and is proved unconditionally when
c(n) \textless{} 2\ensuremath{^{k}} by Theorem 3.8(3).

\textbf{Theorem 3.4.} Let 3\ensuremath{^{k\ensuremath{-}1}} \ensuremath{\le}{} n \ensuremath{\le}{} (3\ensuremath{^{k}}\ensuremath{-}1)/2 and
assume Lemma 3.3 (in particular, unconditionally when c(n)
\textless{} 2\ensuremath{^{k}}). Then the minimal generating sets of \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}}
are the Bachet partitions of n, and \ensuremath{\nu}{}(n) = p\ensuremath{_{3}}(c(n)/2).

\emph{Proof.} By Lemma 3.3 and Proposition 3.1(b), the
generating sets are the Bachet partitions of n with distinct
parts. By Lemma 3.2 every Bachet partition of such n has
distinct parts. Since 3\ensuremath{^{k\ensuremath{-}1}} \ensuremath{\ge}{} (5\ensuremath{\cdot}{}3\ensuremath{^{k\ensuremath{-}2}}\ensuremath{-}1)/2 we
are in O'Shea's ``sandwiched'' range. There R\o{}dseth's
{[}R07, Cor. 2.1{]} with r = 2 counts them as p\ensuremath{_{3}}(c/2), via
the deficits \ensuremath{\lambda}{}\ensuremath{_{i}} = 3\ensuremath{^{i}} \ensuremath{-} \ensuremath{\delta}{}\ensuremath{_{i}} with \ensuremath{\delta}{}\ensuremath{_{0}} = 0, \ensuremath{\delta}{}\ensuremath{_{i}} \ensuremath{\ge}{}
2(\ensuremath{\delta}{}\ensuremath{_{0}}+\ldots+\ensuremath{\delta}{}\ensuremath{_{i\ensuremath{-}1}}) and \ensuremath{\Sigma}{}\ensuremath{\delta}{}\ensuremath{_{i}} = c/2. \ensuremath{\qedsymbol}{}

\textbf{Corollary 3.5 (uniqueness).} In the upper range \ensuremath{\nu}{}(n)
= 1 iff c(n) \ensuremath{\in}{} \{0, 2, 4\}, that is, n = (3\ensuremath{^{k}}\ensuremath{-}1)/2 \ensuremath{-} j with j
\ensuremath{\in}{} \{0, 1, 2\}. The unique set is \{1, 3, \ldots,
3\ensuremath{^{k\ensuremath{-}2}}, 3\ensuremath{^{k\ensuremath{-}1}}\ensuremath{-}j\}. The value c = 0 is CC's
exceptional set n\ensuremath{_{k}} = (3\ensuremath{^{k}}\ensuremath{-}1)/2, where the coefficient map
\{\ensuremath{-}1,0,1\}\ensuremath{^{k}} \ensuremath{\to}{} {[}\ensuremath{-}n, n{]} is a bijection. (Verified for all
n \ensuremath{\le}{} 121.)

\hypertarget{the-tripling-potential-and-the-excess-families}{%
\subsection{3.3 The tripling potential and the excess
families}\label{the-tripling-potential-and-the-excess-families}}

Let F generate with excess e \ensuremath{\ge}{} 1 and put \ensuremath{\alpha}{}\ensuremath{_{i}} = a\ensuremath{_{i}} + 1 \ensuremath{\in}{} \{0,
1, 2\}. The budget becomes ``middle mass \ensuremath{\Sigma}{}\ensuremath{_{\ensuremath{\alpha}{}\ensuremath{_{i}}=1}} f\ensuremath{_{i}} \ensuremath{\ge}{}
e'', and F generates iff every w in the window {[}e, 2S\ensuremath{-}e{]}
is \ensuremath{\Sigma}{}\ensuremath{\alpha}{}\ensuremath{_{i}}f\ensuremath{_{i}} with middle mass \ensuremath{\ge}{} e. Let W\ensuremath{_{j}} be the set of such
window sums using f\ensuremath{_{1}}, \ldots, f\ensuremath{_{j}}, and s\ensuremath{_{j}} = f\ensuremath{_{1}} + \ldots{} +
f\ensuremath{_{j}}.

\textbf{Lemma 3.6.} f\ensuremath{_{j+1}} \ensuremath{\le}{} e + \textbar W\ensuremath{_{j}}\textbar,
since values in {[}e, f\ensuremath{_{j+1}}\ensuremath{-}1{]} can use only f\ensuremath{_{1}},
\ldots, f\ensuremath{_{j}}.

\textbf{Proposition 3.7.} \ensuremath{\Psi}{}\ensuremath{_{j}} := s\ensuremath{_{j}} + \textbar W\ensuremath{_{j}}\textbar{} +
(e+1)/2 satisfies \ensuremath{\Psi}{}\ensuremath{_{j+1}} \ensuremath{\le}{} 3\ensuremath{\Psi}{}\ensuremath{_{j}} \ensuremath{-} \ensuremath{\tau}{}\ensuremath{_{j}} with \ensuremath{\tau}{}\ensuremath{_{j}} \ensuremath{\ge}{} 0, \ensuremath{\Psi}{}\ensuremath{_{0}} =
(e+1)/2 and \ensuremath{\Psi}{}\ensuremath{_{k}} = 3n + 3(e+1)/2. (Use W\ensuremath{_{j+1}} = W\ensuremath{_{j}} \ensuremath{\cup}{} (2f +
W\ensuremath{_{j}}) \ensuremath{\cup}{} (f + U\ensuremath{_{j}}) with U\ensuremath{_{j}} \ensuremath{\subseteq}{} {[}0, 2s\ensuremath{_{j}}{]}, together with Lemma
3.6.)

\textbf{Theorem 3.8.} (1) If e = 1 then n \ensuremath{\le}{} 3\ensuremath{^{k\ensuremath{-}1}} \ensuremath{-}
1, for any F. (2) If e \ensuremath{\in}{} \{2, 3\} and f\ensuremath{_{1}} = 1 then n \ensuremath{\le}{}
3\ensuremath{^{k\ensuremath{-}1}} \ensuremath{-} (e+1)/2. (3) No excess family exists when
c(n) \textless{} 2\ensuremath{^{k}}: the 2\ensuremath{^{k}} full-support vectors exceed the
budget, and coverage needs 2n+1 \ensuremath{\le}{} 3\ensuremath{^{k}} \ensuremath{-} 2\ensuremath{^{k}} admissible
vectors.

\textbf{Conjecture 3.9.} If F is minimal
(\textbar F\textbar{} = k, n \ensuremath{\ge}{} (3\ensuremath{^{k\ensuremath{-}1}}+1)/2) and S
\textgreater{} n, then n + S \ensuremath{\le}{} 2\ensuremath{\cdot}{}3\ensuremath{^{k\ensuremath{-}1}} \ensuremath{-} 1, i.e.~\ensuremath{\Psi}{}\ensuremath{_{k}} \ensuremath{\le}{}
3\ensuremath{^{k}}. Minimality is needed: \{1, 2, 6, 1000\} covers {[}\ensuremath{-}8,
8{]}. Equality holds exactly for \{1, 3, \ldots,
3\ensuremath{^{a\ensuremath{-}1}}\} \ensuremath{\cup}{} \{2\ensuremath{\cdot}{}3\ensuremath{^{a}}, \ldots, 2\ensuremath{\cdot}{}3\ensuremath{^{k\ensuremath{-}2}}\}, with e =
3\ensuremath{^{a\ensuremath{-}1}}. Conjecture 3.9\ensuremath{'} is the same bound for all
families with 1 \ensuremath{\le}{} e \ensuremath{\le}{} n.

Conjecture 3.9 is known in the following cases: (i) e = 1;
(ii) f\ensuremath{_{1}} = 1 and e \ensuremath{\le}{} 3; (iii) f\ensuremath{_{1}} = e with e \ensuremath{\ge}{} 2 (e = 1 is
case (i)), since then F \ensuremath{\supseteq}{} \{e, \ldots, 2e\} and \ensuremath{\Psi}{}\ensuremath{_{e+1}} \ensuremath{\le}{}
(9e\ensuremath{^{2}}+6e+3)/2 \textless{} 3\ensuremath{^{e+1}}; (iv) with L the parts
below e, \ensuremath{\Sigma}{}L \textless{} e and e the only part in {[}e, 2e),
which covers every tight family; (v) \ensuremath{\Sigma}{}L \textless{} e and at
least five parts in {[}e, 2e), using (6r+1.5)r \ensuremath{\le}{} 3\ensuremath{^{r}} for r \ensuremath{\ge}{}
5. The cases left open by (i)--(v) are \ensuremath{\Sigma}{}L \textless{} e with
two to four parts in {[}e, 2e), and \ensuremath{\Sigma}{}L \ensuremath{\ge}{} e. In the first,
the sumset form of \S{}3.4 below, followed by a depth-5
look-ahead, leaves only the three configurations of Theorem
3.11. The general case reduces to a finite search at each
fixed e, as follows.

\textbf{Lemma 3.10 (gap rule).} Let g\ensuremath{_{j}} be the least integer
w \ensuremath{\ge}{} e not in W\ensuremath{_{j}}. If F generates \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} with excess e and j
\textless{} k, then f\ensuremath{_{j+1}} \ensuremath{\le}{} g\ensuremath{_{j}}.

\emph{Proof.} First, g\ensuremath{_{j}} lies in the final window {[}e,
2S\ensuremath{-}e{]}: W\ensuremath{_{j}} \ensuremath{\subseteq}{} {[}e, 2s\ensuremath{_{j}}\ensuremath{-}e{]} gives g\ensuremath{_{j}} \ensuremath{\le}{} max(e, 2s\ensuremath{_{j}}\ensuremath{-}e+1), and
S \ensuremath{\ge}{} s\ensuremath{_{j}} + f\ensuremath{_{j+1}} \textgreater{} s\ensuremath{_{j}}. So g\ensuremath{_{j}} is a window sum
of F. Every representation of it uses some f\ensuremath{_{i}} with i
\textgreater{} j and digit \ensuremath{\ge}{} 1, hence g\ensuremath{_{j}} \ensuremath{\ge}{} f\ensuremath{_{i}} \ensuremath{\ge}{} f\ensuremath{_{j+1}}.
\ensuremath{\qedsymbol}{}

The gap rule is the end condition (W\ensuremath{_{k}} equals the whole
window) applied at every intermediate step. It is much
sharper than Lemma 3.6 whenever W\ensuremath{_{j}} has an early gap.

\textbf{Theorem 3.11 (three configurations).} Conjecture 3.9
holds, for every k, for families whose prefix (L; e; H) is
(1; 6; 6, 9), (1; 9; 9, 12, 15) or (1, 3; 27; 27, 36, 45).

\emph{Proof.} In each case the parts after H are \ensuremath{\ge}{} 2e by
definition of H. A direct computation of W\ensuremath{_{j}} after L \ensuremath{\cup}{} H
gives least gap g = 2e (12, 18, 54 respectively), so Lemma
3.10 forces the next part to be 2e. After it, \ensuremath{\Psi}{} \ensuremath{\le}{} 3\ensuremath{^{j}}, and
Proposition 3.7 gives n + S \ensuremath{\le}{} 2\ensuremath{\cdot}{}3\ensuremath{^{k\ensuremath{-}1}} \ensuremath{-} 1 for every
completion. \ensuremath{\qedsymbol}{}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1111}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 16\tabcolsep) * \real{0.1111}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
prefix
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
e
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
s
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbar W\textbar{}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\ensuremath{\Psi}{}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
3\ensuremath{^{j}}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
forced next part
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\ensuremath{\Psi}{} after
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
3\ensuremath{^{j+1}}
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1, 6, 9 & 6 & 16 & 15 & 34.5 & 27 & 12 & 76.5 & 81 \\
1, 9, 12, 15 & 9 & 37 & 51 & 93 & 81 & 18 & 153 & 243 \\
1, 3, 27, 36, 45 & 27 & 112 & 153 & 279 & 243 & 54 & 459 &
729 \\
\end{longtable}

For (1; 6; 6, 9) the forced family \{1, 6, 9, 12\} is
already complete: it generates \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{22}} with n + S = 50 \ensuremath{\le}{} 53.

\hypertarget{exhaustive-search-at-fixed-excess}{%
\subsection{3.4 Exhaustive search at fixed
excess}\label{exhaustive-search-at-fixed-excess}}

The gap rule turns Conjecture 3.9 into a finite search at
each fixed excess. We first describe the search, then the
structure of its tree, then its outcome.

\textbf{The window recursion.} For a prefix f\ensuremath{_{1}} \textless{}
\ldots{} \textless{} f\ensuremath{_{j}} store M\ensuremath{_{j}}(w) = 1 + (the largest
middle mass of a representation of w by f\ensuremath{_{1}}, \ldots, f\ensuremath{_{j}}),
capped at e + 1. Then W\ensuremath{_{j}} = \{M\ensuremath{_{j}} = e + 1\}, and U\ensuremath{_{j}} = \{M\ensuremath{_{j}} \ensuremath{\ge}{} e
\ensuremath{-} f + 1\} is the set used in Proposition 3.7. Adding a part
f gives

\[
M_{j+1}(w)=\max\bigl(M_j(w),\;M_j(w-2f),\;\min(M_j(w-f)+f,\;e+1)\bigr),
\]

which is W\ensuremath{_{j+1}} = W\ensuremath{_{j}} \ensuremath{\cup}{} (2f + W\ensuremath{_{j}}) \ensuremath{\cup}{} (f + U\ensuremath{_{j}}) for all
thresholds at once. Before a child is built it can be pruned
by the cheap bound \textbar W\ensuremath{_{j+1}}\textbar{} \ensuremath{\le}{}
min(2\textbar W\ensuremath{_{j}}\textbar{} + \textbar U\ensuremath{_{j}}(f)\textbar, 2(s\ensuremath{_{j}} +
f) \ensuremath{-} 2e + 1); a histogram of M\ensuremath{_{j}} gives
\textbar U\ensuremath{_{j}}(f)\textbar{} for every f in one pass.

\textbf{The sumset form.} Let L be the parts below e and H
the parts \ensuremath{\ge}{} e, and suppose \ensuremath{\Sigma}{}L \textless{} e. Then, whatever
the later parts,

\begin{gather*}
W \;=\; X + Y'_{H} \\
X=\Bigl\{\textstyle\sum_{l\in L}\alpha_l\, l:\alpha\in\{0,1,2\}^L\Bigr\},\quad Y'_{H}=\Bigl\{\textstyle\sum_{h\in H}\alpha_h h:\alpha\in\{0,1,2\}^H,\ \exists h:\alpha_h=1\Bigr\}.
\end{gather*}

\emph{Proof.} The middle mass is \ensuremath{\ge}{} e iff some h \ensuremath{\in}{} H has
coefficient 1, because every h \ensuremath{\ge}{} e while the parts in L have
total middle mass \ensuremath{\le}{} \ensuremath{\Sigma}{}L \textless{} e. So the constraint
decouples the two sums. \ensuremath{\qedsymbol}{}

In particular the least gap g after the prefix is the least
element \ensuremath{\ge}{} e not in X + Y\ensuremath{'}\ensuremath{_{H}}, and g = 2e means that 2e \ensuremath{-} x \ensuremath{\notin}{}
Y\ensuremath{'}\ensuremath{_{H}} for every x \ensuremath{\in}{} X.

\textbf{Theorem 3.12 (Conjecture 3.9\ensuremath{'} at fixed excess).}
Search the tree in which each next part satisfies f\ensuremath{_{j}}
\textless{} f \ensuremath{\le}{} g\ensuremath{_{j}} (Lemma 3.10), and prune a node when \ensuremath{\Psi}{}\ensuremath{_{j}} \ensuremath{\le}{}
3\ensuremath{^{j}}. For each fixed e the tree is finite, and its unpruned
complete nodes (W\ensuremath{_{j}} = {[}e, 2s\ensuremath{_{j}}\ensuremath{-}e{]}) are exactly the
generating families with n + S \textgreater{} 2\ensuremath{\cdot}{}3\ensuremath{^{k\ensuremath{-}1}}
\ensuremath{-} 1. For every e \ensuremath{\le}{} 95 every such family has e \textgreater{}
n.~Hence Conjecture 3.9\ensuremath{'}, and with it Conjecture 3.9, holds
for every k whenever e \ensuremath{\le}{} 95.

\emph{Proof (machine).} Over e = 1, \ldots, 95 the search
visits about 1.1\ensuremath{\cdot}{}10\ensuremath{^{10}} nodes. The violating families number
75,\allowbreak{}710 for e \ensuremath{\le}{} 80 and between 4,\allowbreak{}096 and 6,\allowbreak{}689 for each e
from 80 to 95, all degenerate (such as \{1, e\} or \{1, 2,
12\}) and all with e \textgreater{} n.~\ensuremath{\qedsymbol}{}

The tree has 39,\allowbreak{}297 nodes at e = 25, 2.23\ensuremath{\cdot}{}10\ensuremath{^{7}} at e = 59,
2.35\ensuremath{\cdot}{}10\ensuremath{^{8}} at e = 80 and 6.5\ensuremath{\cdot}{}10\ensuremath{^{8}} at e = 90, growing by a
factor of about 1.11 per unit of e. All of the cost lies in
the prefixes whose parts are below 2e: no node with a part \ensuremath{\ge}{}
2e survives the cheap bound. Extending the search to e \ensuremath{\approx}{} 160
would need about 10\ensuremath{^{13}} nodes, so further progress needs a
structural prune inside that tree, which the following
analysis isolates.

\textbf{Proposition 3.13 (structure of the search tree).}
Let L be the parts below e and H the parts in {[}e, 2e), and
let g be the least uncovered window value after the prefix L
\ensuremath{\cup}{} H, so that by Lemma 3.10 the next part f satisfies 2e \ensuremath{\le}{} f
\ensuremath{\le}{} g. Every unpruned prefix falls into one of three cases.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \ensuremath{\Sigma}{}L \ensuremath{\ge}{} e. If g \textless{} 2e at some node, no part \ensuremath{\ge}{} 2e
  ever occurs: representations of w \textless{} 2e use only
  parts below 2e, so g stays uncovered and the gap rule
  forbids a part \ensuremath{\ge}{} 2e. That g \textless{} 2e on every
  unpruned case-1 prefix is verified for e \ensuremath{\le}{} 50.
\item
  \ensuremath{\Sigma}{}L \textless{} e and g = 2e. The next part is forced to be
  2e, and the bound then closes, \ensuremath{\Psi}{}\ensuremath{_{j+1}} \ensuremath{\le}{} 3\ensuremath{^{j+1}},
  as in Theorem 3.11.
\item
  \ensuremath{\Sigma}{}L \textless{} e and g \textgreater{} 2e (\emph{free
  prefixes}). There are 608 of them for e \ensuremath{\le}{} 66, at most 54
  for a single e. Examples are (1; 4; 4, 7) with g = 10, (1,
  3; 13; 13, 19) with g = 28 and (2, 6; 16; 16, 17) with g =
  34. For every one of them, every child f \ensuremath{\in}{} {[}2e, g{]} is
  already pruned: \ensuremath{\Psi}{}\ensuremath{_{j}} + f + \textbar W\ensuremath{_{j+1}}\textbar{} \ensuremath{\le}{}
  3\ensuremath{^{j+1}}.
\end{enumerate}

So the step ``the gap rule forces 2e whenever \ensuremath{\Sigma}{}L \textless{}
e'' is false as stated, but free prefixes close after one
forced step. They do not close by a uniform margin: max \ensuremath{\Psi}{}/3\ensuremath{^{j}}
over free prefixes is 1.2469 for e \ensuremath{\le}{} 50 and 1.2675 for e \ensuremath{\le}{}
66 (e = 53, F = 1, 3, 9, 53, 80).

What a structural proof of Conjecture 3.9 needs is therefore
two inequalities. The first is the one-step closure of free
prefixes. The second is the case-1 statement, which reduces
as follows. The extremal case-1 prefixes have one part just
below e (e \ensuremath{-} 1 to e \ensuremath{-} 3), one or two tiny parts with \ensuremath{\Sigma}{}L
barely above e, and two parts of H near 1.25e and 1.5e, for
example (1, 3, 18, 24, 33) at e = 21 and (2, 6, 9, 10) at e
= 8. They fill the window, so \ensuremath{\Psi}{}\ensuremath{_{j}} = 3s\ensuremath{_{j}} \ensuremath{-} (3/2)(e \ensuremath{-} 1). Since
\textbar W\ensuremath{_{j}}\textbar{} \ensuremath{\le}{} 2s\ensuremath{_{j}} \ensuremath{-} 2e + 1 always, case 1 follows
from

\[
s_j \;\le\; 3^{\,j-1}+\tfrac{e-1}{2}\qquad\text{at the first } j \text{ with } [e,2e)\subseteq W_j .
\]

This inequality holds on all case-1 prefixes for e \ensuremath{\le}{} 14 and
on unpruned chains for e \ensuremath{\le}{} 60, with worst ratio \ensuremath{\Psi}{}\ensuremath{_{j}}/3\ensuremath{^{j}} =
0.870 at e = 8. An exchange argument merging the small parts
of L into the large one is the natural approach.

\textbf{Theorem 3.14 (Conjecture 3.9 for k \ensuremath{\le}{} 5, at every
excess).} For k \ensuremath{\le}{} 5, every minimal family with S
\textgreater{} n satisfies n + S \ensuremath{\le}{} 2\ensuremath{\cdot}{}3\ensuremath{^{k\ensuremath{-}1}} \ensuremath{-} 1.
Consequently Lemma 3.3 and Theorem 3.4 hold unconditionally
for k \ensuremath{\le}{} 5, and \ensuremath{\nu}{}(n) = p\ensuremath{_{3}}(c(n)/2) for 3\ensuremath{^{k\ensuremath{-}1}} \ensuremath{\le}{} n \ensuremath{\le}{}
(3\ensuremath{^{k}}\ensuremath{-}1)/2.

\emph{Proof (machine).} At fixed k the problem is finite: n
lies in the block B\ensuremath{_{k}} and 1 \ensuremath{\le}{} e \ensuremath{\le}{} n.~For each e run the
search of Theorem 3.12 to depth exactly k, with f\ensuremath{_{j}}
\textless{} f \ensuremath{\le}{} min(g\ensuremath{_{j}}, n). Prune a node when 3\ensuremath{^{k\ensuremath{-}j}}\ensuremath{\Psi}{}\ensuremath{_{j}}
\textless{} 3\ensuremath{\cdot}{}min B\ensuremath{_{k}} + 3(e+1)/2, which is Proposition 3.7
read backwards from \ensuremath{\Psi}{}\ensuremath{_{k}} = 3n + 3(e+1)/2, and accept a leaf
when W\ensuremath{_{k}} = {[}e, 2S\ensuremath{-}e{]} and f\ensuremath{_{k}} \ensuremath{\le}{} n.~For k = 5 this covers n
\ensuremath{\in}{} {[}41, 121{]} and e \ensuremath{\in}{} {[}1, 121{]}: 8.0\ensuremath{\cdot}{}10\ensuremath{^{8}} nodes and no
family with n + S \textgreater{} 161. For k = 2, 3, 4 there
are likewise no violators. \ensuremath{\qedsymbol}{}

Adding the excess families found by the same program to the
distinct-part Bachet partitions (counted by Park's
criterion) reproduces every value of \ensuremath{\nu}{}(n) in Appendix B, for
k = 4 and for the lower range of k = 5. So the enumeration
is complete as well as sound.

At k = 6 the fixed-depth search is out of reach by brute
force: e runs to 364, and one value of e costs 3 s at e =
40, about 1 minute at e = 60 and more than 5 minutes beyond
e = 100, growing by a factor of about 1.10 per unit of e. A
proof at k = 6 therefore needs the structural prune above, a
bound e \ensuremath{\le}{} cn with c \textless{} 1, or both.

\hypertarget{the-lower-range-and-monotonicity}{%
\subsection{3.5 The lower range and
monotonicity}\label{the-lower-range-and-monotonicity}}

\textbf{Remark 3.15 (Islam--Islam).} {[}II15{]} count
``feasible partitions'' of n: k-part partitions with k =
\ensuremath{\lceil}{}log\ensuremath{_{3}}(2n+1)\ensuremath{\rceil}{}, repeated parts allowed, weighing every integer
1, \ldots, n on a two-pan balance. They give a two-range
recursion for this count t(n) and observe that, read
downward from (3\ensuremath{^{k}}\ensuremath{-}1)/2, the values are OEIS A005704 in
triplicate. Their t(n) is R\o{}dseth's a\ensuremath{_{2}}(n) (shift \{\ensuremath{-}1,0,1\}
\ensuremath{\leftrightarrow}{} \{0,1,2\}), with values 10, 9, 131 at n = 14, 23, 41. It
is not the Connes--Consani count \ensuremath{\nu}{}(n), which is 57, 12, 820
there: a feasible partition has sum exactly n, while a
generating set has distinct parts and a per-representation
budget. The triplicate pattern holds only in the upper part
of each block (n = 23--40 at k = 4, values 9, 7, 5, 3, 2, 1
each three times) and fails at n = 20--22 (11, 11, 12). At k
= 4, \ensuremath{\nu}{} = a\ensuremath{_{2}} exactly on the upper range n = 27--40; at n =
26, \ensuremath{\nu}{} = 8 while a\ensuremath{_{2}} = 7.

\textbf{The lower range.} For n \ensuremath{\in}{} {[}(3\ensuremath{^{k\ensuremath{-}1}}+1)/2,
3\ensuremath{^{k\ensuremath{-}1}}\ensuremath{-}1{]}, \ensuremath{\nu}{}(n) = D(n) + E(n), the distinct-part
Bachet partitions plus the excess families. Equivalently \ensuremath{\nu}{} =
t + (E \ensuremath{-} R), where R counts the Bachet partitions with a
repeated part. Values at k = 5 are in Appendix B.

\textbf{Conjecture 3.16.} \ensuremath{\nu}{} is non-increasing on each block.
(Neither D nor the full Bachet count A254296 is.)

\emph{Evidence.} (a) In the upper range the conjecture holds
wherever Theorem 3.4 applies, because c(n) decreases in n
and p\ensuremath{_{3}} is non-decreasing. That covers all of k \ensuremath{\le}{} 5 (Theorem
3.14) and n \textgreater{} (3\ensuremath{^{k}} \ensuremath{-} 1 \ensuremath{-} 2\ensuremath{^{k}})/2 for every k; the
lower ranges for k \ensuremath{\le}{} 5 are checked directly.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  At k = 6, the top 40 values of the lower range, n =
  203--242, are
\end{enumerate}

\begin{quote}
1720, 1708, 1702, 1606, 1595, 1590, 1497, 1488, 1484, 1392,
1384, 1380, 1298, 1292, 1289, 1209, 1205, 1203, 1124, 1120,
1118, 1049, 1046, 1044, 976, 974, 974, 906, 904, 904, 847,
845, 845, 789, 788, 788, 732, 731, 731, 683.
\end{quote}

Here D comes from Park's criterion and E from the fixed-k
search with e \ensuremath{\le}{} 79. For these n, Conjecture 3.9 confines e
to e \ensuremath{\le}{} 485 \ensuremath{-} 2n \ensuremath{\le}{} 79; by Theorem 3.12 this is unconditional
for e \ensuremath{\le}{} 95, so the list is complete given Conjecture 3.9 for
e \ensuremath{\ge}{} 96 at k = 6. The values are non-increasing, and \ensuremath{\nu}{}(242) =
683 \ensuremath{\ge}{} \ensuremath{\nu}{}(243) = p\ensuremath{_{3}}(121) = 682. They come in near-triples: \ensuremath{\nu}{} \ensuremath{-}
t decreases from 181 at n = 203 to 1 at n = 242, so the
near-triples are the exact triples of t plus a correction
that varies inside each triple and dies out at the block
boundary. The range n = 122--202 needs e up to 241, beyond
the reach of the search.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{2}
\tightlist
\item
  An explicit injection \ensuremath{\nu}{}(n + 1) \ensuremath{\to}{} \ensuremath{\nu}{}(n) exists in the upper
  range: ``lower the largest part by one'' adds 1 to the
  last deficit \ensuremath{\delta}{}\ensuremath{_{k\ensuremath{-}1}} in the coordinates of Theorem 3.4,
  which preserves the deficit inequalities. In the lower
  range no local rule exists. By exhaustive enumeration at k
  = 4 and k = 5 and bipartite matching, the rule ``smallest
  move, prefer the top part'' is injective exactly from n +
  1 = 24 (k = 4) and n + 1 = 69 (k = 5) upward. Below that,
  some steps admit no injection by moves of total size \ensuremath{\le}{} 6,
  although the target is never smaller than the source. The
  obstructions are sporadic excess families: (3, 8, 9, 10)
  at n = 22, of excess 8, is at distance 7 from every
  generating set of n = 21. So the conjecture is better
  attacked through \ensuremath{\nu}{} = t + (E \ensuremath{-} R).
\end{enumerate}

\hypertarget{the-one-pan-side-base-s}{%
\subsection{3.6 The one-pan side (base
S)}\label{the-one-pan-side-base-s}}

Over S a generating family is F = P \ensuremath{\cup}{} (\ensuremath{-}N) with P, N \ensuremath{\subset}{} {[}1,
n{]}, and the box {[}\ensuremath{-}n, n{]} must be covered by differences
a \ensuremath{-} b with a \ensuremath{\in}{} A := SS(P) \ensuremath{\cap}{} {[}0, n{]} and b \ensuremath{\in}{} B := SS(N) \ensuremath{\cap}{}
{[}0, n{]}. Classes are counted up to F \ensuremath{\mapsto}{} \ensuremath{-}F. Write n =
2\ensuremath{^{k\ensuremath{-}1}} \ensuremath{-} 1 \ensuremath{-} j with k = m + 1 the dimension, and put

\[
j^*(k)\;=\;\min_{r\ge 2}\bigl(2^r+2^{k-2-r}-1\bigr),
\]

so that j*(k) = 2\ensuremath{^{k/2}} \ensuremath{-} 1 for even k (r = k/2 \ensuremath{-} 1)
and j*(k) = 3\ensuremath{\cdot}{}2\ensuremath{^{(k\ensuremath{-}3)/2}} \ensuremath{-} 1 for odd k (r = (k\ensuremath{-}3)/2
and r = (k\ensuremath{-}1)/2 tie). For k = 6, 7, 8, 9, 10 this gives 7,
11, 15, 23, 31.

\textbf{Lemma 3.17 (one side is dissociated).} Let k \ensuremath{\ge}{} 6, j
\textless{} j*(k), and let F = P \ensuremath{\cup}{} (\ensuremath{-}N) be a minimal
generating family of the box {[}\ensuremath{-}n, n{]}. Then A or B is
full, that is, has 2\ensuremath{^{\textbar P\textbar}} or
2\ensuremath{^{\textbar N\textbar}} elements. After replacing F by
\ensuremath{-}F if necessary, N is dissociated, all its subset sums are \ensuremath{\le}{}
n, and \ensuremath{\Sigma}{}N = n.

\emph{Proof.} Coverage of {[}\ensuremath{-}n, n{]} needs
\textbar A\textbar\ensuremath{\cdot}{}\textbar B\textbar{} \ensuremath{\ge}{} 2n + 1 = 2\ensuremath{^{k}} \ensuremath{-}
(2j + 1). If neither set is full, then
\textbar A\textbar\ensuremath{\cdot}{}\textbar B\textbar{} \ensuremath{\le}{}
(2\ensuremath{^{\textbar P\textbar}} \ensuremath{-}
1)(2\ensuremath{^{\textbar N\textbar}} \ensuremath{-} 1), so
2\ensuremath{^{\textbar P\textbar}} + 2\ensuremath{^{\textbar N\textbar}} \ensuremath{-}
1 \ensuremath{\le}{} 2j + 1, that is j \ensuremath{\ge}{} 2\ensuremath{^{r}} + 2\ensuremath{^{k\ensuremath{-}2\ensuremath{-}r}} \ensuremath{-} 1 with
r = \textbar P\textbar{} \ensuremath{-} 1. For 2 \ensuremath{\le}{} r \ensuremath{\le}{} k \ensuremath{-} 4 the right
side is at least j*(k) by definition, and for r \ensuremath{\in}{} \{0, 1, k
\ensuremath{-} 3, k \ensuremath{-} 2\} it is at least 2\ensuremath{^{k\ensuremath{-}3}} \ensuremath{\ge}{} j*(k). Either way
j \ensuremath{\ge}{} j*, a contradiction. Since F \ensuremath{\mapsto}{} \ensuremath{-}F swaps P and N, we may
take B full. Then the subset sums of N are pairwise distinct
and at most n, and covering \ensuremath{-}n forces n \ensuremath{\in}{} B, so \ensuremath{\Sigma}{}N = n.~\ensuremath{\qedsymbol}{}

Writing N = \{n\ensuremath{-}t\} \ensuremath{\cup}{} C with t = \ensuremath{\Sigma}{}C, F generates iff {[}\ensuremath{-}n,
n{]} \ensuremath{\subseteq}{} A\ensuremath{'} \ensuremath{\cup}{} (A\ensuremath{'} \ensuremath{-} (n\ensuremath{-}t)) with A\ensuremath{'} = A \ensuremath{-} SS(C). Since n \ensuremath{\ge}{} 3t +
1 below j*, this says X := A + SS(C) \ensuremath{\supseteq}{} {[}0, n+t{]}.

\textbf{Theorem 3.18.} Let k \ensuremath{\ge}{} 6 and j \textless{} j*(k),
and write m = k \ensuremath{-} 1. Let Q = P \ensuremath{\uplus}{} C sorted as q\ensuremath{_{1}} \ensuremath{\le}{} \ldots{} \ensuremath{\le}{}
q\ensuremath{_{m}} with prefix sums s\ensuremath{_{i}}, and put d\ensuremath{_{i}} = 2\ensuremath{^{i}} \ensuremath{-} 1 \ensuremath{-} s\ensuremath{_{i}}, \ensuremath{\delta}{} = \ensuremath{\Sigma}{}P \ensuremath{-} n
and D = d\ensuremath{_{m}} = j \ensuremath{-} t \ensuremath{-} \ensuremath{\delta}{}. Then X \ensuremath{\supseteq}{} {[}0, n+t{]} iff:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  C = bin(t), the set of binary digits of t (C = \ensuremath{\varnothing}{} if t =
  0);
\item
  \ensuremath{\delta}{} is a multiple of 2M with M = max C (any \ensuremath{\delta}{} \ensuremath{\in}{} {[}0, j{]}
  if C = \ensuremath{\varnothing}{});
\item
  Q is complete: d\ensuremath{_{1}} = 0, d\ensuremath{_{i+1}} \ensuremath{\ge}{} 2d\ensuremath{_{i}}, and D \ensuremath{\ge}{} 0.
\end{enumerate}

The map (d\ensuremath{_{i}}) \ensuremath{\mapsto}{} (d\ensuremath{_{i+1}} \ensuremath{-} 2d\ensuremath{_{i}}) is a bijection onto binary
partitions of D. So \#\{P : C = bin(t)\} = \ensuremath{\Sigma}{}\ensuremath{_{r\ensuremath{\ge}{}0}}
b(j\ensuremath{-}t\ensuremath{-}2Mr) and \#\{P : C = \ensuremath{\varnothing}{}\} = \ensuremath{\Sigma}{}\ensuremath{_{\ensuremath{\delta}{}\ensuremath{\le}{}j}} b(j\ensuremath{-}\ensuremath{\delta}{}) =
b(2j+1). Summing, the number of minimal generating classes
is \ensuremath{\nu}{}\ensuremath{_{s}}(n) = g(j) with

\begin{gather*}
g(j)=\sum_{i=0}^{j} b(j-i)\,\bigl(1+s_2(i)\bigr) \\
\sum_j g(j)x^j=\prod_{i\ge 0}\bigl(1-x^{2^i}\bigr)^{-1}\cdot\sum_j\bigl(1+s_2(j)\bigr)x^j .
\end{gather*}

\emph{Proof.} By Lemma 3.17 we are in the situation just
described.

\emph{Step 1 (Q complete).} Below n the cap is inactive, so
{[}0, n{]} \ensuremath{\subseteq}{} SS(Q). If q\ensuremath{_{i+1}} \textgreater{} s\ensuremath{_{i}} + 1 with
s\ensuremath{_{i}} \textless{} n then s\ensuremath{_{i}} + 1 is missed, and inductively s\ensuremath{_{i}} \ensuremath{\le}{}
2\ensuremath{^{i}} \ensuremath{-} 1 \textless{} n for i \textless{} m {[}Bro61, P98{]}.
Reaching n + t needs \ensuremath{\Sigma}{}P \ensuremath{\ge}{} n, so \ensuremath{\delta}{} \ensuremath{\ge}{} 0.

\emph{Step 2 (C = bin(t)).} Let i\ensuremath{_{0}} = max\{i : 2\ensuremath{^{m\ensuremath{-}i}}
\textgreater{} D\}. Since d\ensuremath{_{i+1}} \ensuremath{\ge}{} 2d\ensuremath{_{i}}, d\ensuremath{_{i}} \ensuremath{\le}{}
D/2\ensuremath{^{m\ensuremath{-}i}}, so d\ensuremath{_{i}} = 0 and q\ensuremath{_{i}} = 2\ensuremath{^{i\ensuremath{-}1}} for i \ensuremath{\le}{} i\ensuremath{_{0}},
and d\ensuremath{_{i\ensuremath{_{0}}+1}} \textless{} 2, so q\ensuremath{_{i\ensuremath{_{0}}+1}} \ensuremath{\ge}{} 2\ensuremath{^{i\ensuremath{_{0}}}}
\ensuremath{-} 1. Suppose C contains an element c other than q\ensuremath{_{1}}, \ldots,
q\ensuremath{_{i\ensuremath{_{0}}}}. Then c \ensuremath{\ge}{} 2\ensuremath{^{i\ensuremath{_{0}}}} \ensuremath{-} 1, t \ensuremath{\ge}{} c and D \ensuremath{\ge}{}
2\ensuremath{^{m\ensuremath{-}i\ensuremath{_{0}}\ensuremath{-}1}}, so j = t + \ensuremath{\delta}{} + D \ensuremath{\ge}{} 2\ensuremath{^{i\ensuremath{_{0}}}} +
2\ensuremath{^{k\ensuremath{-}2\ensuremath{-}i\ensuremath{_{0}}}} \ensuremath{-} 1. If i\ensuremath{_{0}} \ensuremath{\ge}{} 2 the right side is \ensuremath{\ge}{} j*(k); if
i\ensuremath{_{0}} \ensuremath{\le}{} 1 then j \ensuremath{\ge}{} D \ensuremath{\ge}{} 2\ensuremath{^{k\ensuremath{-}3}} \ensuremath{\ge}{} j*(k). Hence C consists
of distinct powers 2\ensuremath{^{i\ensuremath{-}1}} with i \ensuremath{\le}{} i\ensuremath{_{0}}, that is, C =
bin(t).

\emph{Step 3 (the top window).} Let i\ensuremath{_{1}} be the length of the
power-of-2 prefix of Q. Every element of P that is \ensuremath{\le}{} \ensuremath{\delta}{} + t \ensuremath{-}
1 is one of these powers, and \ensuremath{\delta}{} \textless{} 2\ensuremath{^{i\ensuremath{_{1}}}}:
otherwise, with d = d\ensuremath{_{i\ensuremath{_{1}}+1}} \ensuremath{\ge}{} 1, q\ensuremath{_{i\ensuremath{_{1}}+1}} =
2\ensuremath{^{i\ensuremath{_{1}}}} \ensuremath{-} d and doubling gives D \ensuremath{\ge}{} d\ensuremath{\cdot}{}2\ensuremath{^{m\ensuremath{-}i\ensuremath{_{1}}\ensuremath{-}1}}, so
j \ensuremath{\ge}{} 2\ensuremath{^{i\ensuremath{_{1}}}} + 2\ensuremath{^{m\ensuremath{-}i\ensuremath{_{1}}\ensuremath{-}1}}, which exceeds the r = i\ensuremath{_{1}}
term of j* (the cases i\ensuremath{_{1}} \ensuremath{\le}{} 1 and i\ensuremath{_{1}} \ensuremath{\ge}{} m \ensuremath{-} 2 give j \ensuremath{\ge}{}
2\ensuremath{^{k\ensuremath{-}3}} \ensuremath{\ge}{} j*). So the sums of P below \ensuremath{\delta}{} + t are exactly
the t-free integers, those whose binary digits avoid t. The
values v = n + u, u \ensuremath{\in}{} {[}1, t{]}, are then covered iff u =
c\ensuremath{'} \ensuremath{-} (w \ensuremath{-} \ensuremath{\delta}{}) with c\ensuremath{'} \ensuremath{\subseteq}{} t and w \ensuremath{\ge}{} \ensuremath{\delta}{} t-free. If \ensuremath{\delta}{} has a set
bit \ensuremath{\ell}{} \ensuremath{\le}{} log\ensuremath{_{2}} M, take the lowest; then u = 2\ensuremath{^{\ensuremath{\ell}{}}} \ensuremath{\le}{} t forces
c\ensuremath{'} \ensuremath{\equiv}{} w \ensuremath{\equiv}{} 0 mod 2\ensuremath{^{\ensuremath{\ell}{}+1}}, and w \ensuremath{-} \ensuremath{\delta}{} = \ensuremath{-}2\ensuremath{^{\ensuremath{\ell}{}}} \textless{}
0, a contradiction. So 2M \textbar{} \ensuremath{\delta}{}. Conversely, the
signed-digit set \{\ensuremath{\Sigma}{}\ensuremath{_{i}} \ensuremath{\varepsilon}{}\ensuremath{_{i}}2\ensuremath{^{i}} : \ensuremath{\varepsilon}{}\ensuremath{_{i}} \ensuremath{\in}{} \{0, 1\} on the bits of t
and \{0, \ensuremath{-}1\} off them\} is the interval {[}t \ensuremath{-} 2M + 1, t{]}
\ensuremath{\supseteq}{} {[}1, t{]}; it uses only the powers 2\ensuremath{^{0}}, \ldots,
2\ensuremath{^{i\ensuremath{_{1}}\ensuremath{-}1}}, which lie in P, and gives a representation
without carries.

\emph{Step 4 (counting).} Given \ensuremath{\delta}{}, the d-sequence with d\ensuremath{_{m}} =
D determines Q, and P = Q \ensuremath{\setminus}{} bin(t) is a set in {[}1, n{]}
with \ensuremath{\Sigma}{}P = n + \ensuremath{\delta}{}. The difference sequence is a binary
partition of D with parts \ensuremath{\le}{} 2\ensuremath{^{m\ensuremath{-}2}}, and 2\ensuremath{^{m\ensuremath{-}2}} \ensuremath{\ge}{}
D. The class representative is unique: if both F and \ensuremath{-}F had
the shape above, then n \ensuremath{-} t\ensuremath{_{P}} would be a part of the
complete sequence Q = P \ensuremath{\uplus}{} bin(t\ensuremath{_{N}}), so 2(n \ensuremath{-} t\ensuremath{_{P}}) \ensuremath{\le}{} 1 + n
+ \ensuremath{\delta}{} + t\ensuremath{_{N}}, while D \ensuremath{\ge}{} 0 on both sides gives t\ensuremath{_{N}} + \ensuremath{\delta}{} \ensuremath{\le}{} j and
t\ensuremath{_{P}} \ensuremath{\le}{} j. Hence n \ensuremath{\le}{} 1 + 3j, but n = 2\ensuremath{^{k\ensuremath{-}1}} \ensuremath{-} 1 \ensuremath{-} j
\textgreater{} 1 + 3j for j \textless{} j*(k). \ensuremath{\qedsymbol}{}

\textbf{Corollary 3.19.} G(x) = B(x)S(x) with S(x) =
\ensuremath{\Sigma}{}(1+s\ensuremath{_{2}}(m))x\ensuremath{^{m}} = (1\ensuremath{-}x)\ensuremath{^{-1}}(1 + \ensuremath{\Sigma}{}\ensuremath{_{e}}
x\ensuremath{^{2^e}}/(1+x\ensuremath{^{2^e}})), and B(x)/(1\ensuremath{-}x) =
B(x)\ensuremath{^{2}}/B(x\ensuremath{^{2}}). Classes correspond bijectively to triples (t,
r, \ensuremath{\lambda}{}), with \ensuremath{\lambda}{} a binary partition of j \ensuremath{-} t \ensuremath{-}
2\ensuremath{^{e(t)+1}}r.

\textbf{Remark 3.20.} The \ensuremath{\delta}{} = 0 term of Theorem 3.18 is the
M-partition count of O'Shea {[}O04{]} and R\o{}dseth {[}R06{]};
the cap at n creates the remaining terms. The product shape
G = B\ensuremath{\cdot}{}S, a free binary-partition factor times a digit-sum
factor, matches Bruno and O'Shea's Brion-cone enumeration of
relaxed complete partitions {[}BO{]}, which suggests a
polyhedral proof of Theorem 3.18.

\textbf{Corollary 3.21 (parity).} For j \ensuremath{\ge}{} 1, g(j) is odd iff
\ensuremath{\nu}{}\ensuremath{_{2}}(j) is even.

\emph{Proof.} b(m) is even for m \ensuremath{\ge}{} 2, so B \ensuremath{\equiv}{} 1 + x mod 2 and
g(j) \ensuremath{\equiv}{} t(j) + t(j\ensuremath{-}1) with t the Thue--Morse sequence. \ensuremath{\qedsymbol}{}
(Checked to j = 4000.)

\textbf{Corollary 3.22 (growth).} b(2j) \ensuremath{\le}{} g(j) \ensuremath{\le}{} (2+log\ensuremath{_{2}}
j)\ensuremath{\cdot}{}b(2j), since 1 \ensuremath{\le}{} 1+s\ensuremath{_{2}}(i) \ensuremath{\le}{} 2+log\ensuremath{_{2}} j and \ensuremath{\Sigma}{}\ensuremath{_{x\ensuremath{\le}{}j}} b(x) =
b(2j). Numerically g(j)/b(2j) = 2.33, 3.05, 3.84, 4.67, 5.51
at j = 16, 64, 256, 1024, 4000.

\textbf{Corollary 3.23 (automaticity).} In characteristic 2,
(1+x)B = B\ensuremath{^{2}} and (1+x)S\ensuremath{^{2}} + S + x/(1+x)\ensuremath{^{2}} = 0. So G is
algebraic over \ensuremath{\mathbb{F}}\ensuremath{_{2}}(x), and g mod 2 is 2-automatic by
Christol's theorem {[}Chr79{]}. On the evidence g mod 3 is
not 3-automatic (the 3-kernel grows: 119 at depth 6), while
p\ensuremath{_{3}} mod 3 is. This matches Cobham-type rigidity: a series
that is both 2- and 3-Mahler is rational {[}AdBe, ScSi{]},
consistent with the S and S{[}\ensuremath{\pm}{}1{]} counts sharing no law.

\textbf{Remark 3.24.} The S-dimension of the \ensuremath{\ell}{}\ensuremath{^{1}} ball is
twice its S{[}\ensuremath{\pm}{}1{]} value for n \ensuremath{\le}{} 13 and breaks at n = 14
(7, not 8), with exactly two minimal families, neither of
the form F \ensuremath{\cup}{} \ensuremath{-}F.

\textbf{Proposition 3.25 (the two ways the one-pan formula
breaks).} Brute force over all families F = P \ensuremath{\cup}{} (\ensuremath{-}N) gives
\ensuremath{\nu}{}\ensuremath{_{s}} exactly at k = 6 (n = 16--31, j = 0--15) and at k = 7 for
j = 10, 11 (n = 53, 52). Sorting each family by whether it
has the shape of Theorem 3.18 separates two independent
mechanisms.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Excess (C = \{2\ensuremath{^{r}} \ensuremath{-} 1\}).} The unique family at k
  = 6, j = 7 (n = 24) outside Theorem 3.18 is P = \{1, 2, 7,
  14\}, N = \{3, 21\}. Here N = \{n \ensuremath{-} t\} \ensuremath{\cup}{} C with t = 3 but
  C = \{3\} \ensuremath{\neq}{} bin(3). The sorted Q = P \ensuremath{\uplus}{} C = (1, 2, 3, 7,
  14) is complete, with d = (0, 0, 1, 2, 4), so Step 2 of
  the proof fails. In general Q may begin 1, 2, \ldots,
  2\ensuremath{^{r\ensuremath{-}1}}, 2\ensuremath{^{r}} \ensuremath{-} 1, with d\ensuremath{_{r+1}} = 1, and the
  part 2\ensuremath{^{r}} \ensuremath{-} 1 can serve as C with t = 2\ensuremath{^{r}} \ensuremath{-} 1. Step
  2's bound d\ensuremath{_{r+1}} \ensuremath{\le}{} D/2\ensuremath{^{m\ensuremath{-}r\ensuremath{-}1}} and D = j \ensuremath{-} t \ensuremath{-} \ensuremath{\delta}{}
  then force j \ensuremath{\ge}{} j*(k) := min over r \ensuremath{\ge}{} 2 of (2\ensuremath{^{r}} +
  2\ensuremath{^{k\ensuremath{-}2\ensuremath{-}r}} \ensuremath{-} 1). This gives j* = 7 at k = 6 (r = 2)
  and j* = 11 at k = 7 (r = 2 and r = 3 tie). Both are
  attained. At k = 7, j = 11 the brute force gives \ensuremath{\nu}{}\ensuremath{_{s}}(52) =
  169 = g(11) + 2, and the two extra families are exactly P
  = \{1, 2, 7, 14, 28\}, N = \{3, 49\} (r = 2) and P = \{1,
  2, 4, 15, 30\}, N = \{7, 45\} (r = 3). At k = 7, j = 10
  the brute force gives \ensuremath{\nu}{}\ensuremath{_{s}}(53) = 126 = g(10), as predicted.
\item
  \emph{Deficit (repeated parts).} From j = 8 on, some
  d-sequences allowed by Theorem 3.18 give a Q with a
  repeated part, for example Q = (1, 2, 4, 8, 8) with D = 8.
  Then P is not a set and the predicted family does not
  exist. This needs D \ensuremath{\ge}{} 2\ensuremath{^{m\ensuremath{-}2}}, so it cannot act
  before j = 2\ensuremath{^{k\ensuremath{-}3}}, which is 8 for k = 6, where it
  does act. Counts of non-Theorem-3.18 families at k = 6, j
  = 7--15: 1, 4, 7, 18, 25, 44, 57, 81, 99.
\end{enumerate}

\textbf{Proposition 3.26 (the extra families).} Let m = k \ensuremath{-}
1, r \ensuremath{\ge}{} 2 with m \ensuremath{\ge}{} r + 3, and j = 2\ensuremath{^{r}} + 2\ensuremath{^{m\ensuremath{-}r\ensuremath{-}1}} \ensuremath{-}
1. Define Q by q\ensuremath{_{i}} = 2\ensuremath{^{i\ensuremath{-}1}} for i \ensuremath{\le}{} r, q\ensuremath{_{r+1}} =
2\ensuremath{^{r}} \ensuremath{-} 1, and q\ensuremath{_{i}} = 2\ensuremath{^{i\ensuremath{-}1}} \ensuremath{-} 2\ensuremath{^{i\ensuremath{-}r\ensuremath{-}2}} for i \ensuremath{\ge}{} r
+ 2. Put t = 2\ensuremath{^{r}} \ensuremath{-} 1, C = \{t\}, P = Q \ensuremath{\setminus}{} C and N = \{t, n
\ensuremath{-} t\}. Then F = P \ensuremath{\cup}{} (\ensuremath{-}N) is a minimal generating family of
the box {[}\ensuremath{-}n, n{]}, n = 2\ensuremath{^{m}} \ensuremath{-} 1 \ensuremath{-} j, and it is not of
the shape of Theorem 3.18.

\emph{Proof.} The d-sequence of Q is d\ensuremath{_{1}} = \ldots{} = d\ensuremath{_{r}} =
0 and d\ensuremath{_{i}} = 2\ensuremath{^{i\ensuremath{-}r\ensuremath{-}1}} for i \textgreater{} r, so
d\ensuremath{_{i+1}} \ensuremath{\ge}{} 2d\ensuremath{_{i}} and Q is complete. Hence SS(Q) = {[}0,
\ensuremath{\Sigma}{}Q{]} with \ensuremath{\Sigma}{}Q = 2\ensuremath{^{m}} \ensuremath{-} 1 \ensuremath{-} 2\ensuremath{^{m\ensuremath{-}r\ensuremath{-}1}} = n + t. Every v
\ensuremath{\in}{} {[}0, n + t{]} is a + \ensuremath{\varepsilon}{}t with a \ensuremath{\in}{} SS(P), \ensuremath{\varepsilon}{} \ensuremath{\in}{} \{0, 1\}, and
a \ensuremath{\le}{} \ensuremath{\Sigma}{}P = n.~So X := (SS(P) \ensuremath{\cap}{} {[}0, n{]}) + \{0, t\} \ensuremath{\supseteq}{} {[}0,
n + t{]}. Since m \ensuremath{\ge}{} r + 3 gives n \ensuremath{\ge}{} 3t + 1, F generates.
\textbar F\textbar{} = (m \ensuremath{-} 1) + 2 = k, the dimension, and C
= \{2\ensuremath{^{r}} \ensuremath{-} 1\} \ensuremath{\neq}{} bin(t) for r \ensuremath{\ge}{} 2. \ensuremath{\qedsymbol}{}

When r minimises 2\ensuremath{^{r}} + 2\ensuremath{^{k\ensuremath{-}2\ensuremath{-}r}} \ensuremath{-} 1, the family of
Proposition 3.26 sits at j = j*(k). At k = 7 the two
minimising values r = 2, 3 give (1, 2, 7, 14, 28 \textbar{}
3, 49) and (1, 2, 4, 15, 30 \textbar{} 7, 45), the two extra
families of Proposition 3.25.

\textbf{Conjecture 3.27 (the threshold).} For k \ensuremath{\ge}{} 6,
\ensuremath{\nu}{}\ensuremath{_{s}}(2\ensuremath{^{k\ensuremath{-}1}} \ensuremath{-} 1 \ensuremath{-} j*) \ensuremath{-} g(j*) equals the number of r \ensuremath{\ge}{} 2
minimising 2\ensuremath{^{r}} + 2\ensuremath{^{k\ensuremath{-}2\ensuremath{-}r}} \ensuremath{-} 1, and \ensuremath{\nu}{}\ensuremath{_{s}}(2\ensuremath{^{k\ensuremath{-}1}}
\ensuremath{-} 1 \ensuremath{-} j) \ensuremath{\neq}{} g(j) for j \textgreater{} j*(k).

By Theorem 3.18, \ensuremath{\nu}{}\ensuremath{_{s}} = g holds exactly below j*, so
Conjecture 3.27 describes the first failure. The proof of
Lemma 3.17 shows that at j = j* both A and B can be
deficient only when \textbar P\textbar{} \ensuremath{-} 1 is a minimising
r or its mirror k \ensuremath{-} 2 \ensuremath{-} r, and then each misses exactly one
subset sum; a proof needs the classification of these
families. Exhaustive enumeration over all (P, N), pruned
only by necessary conditions (n \ensuremath{\in}{} SS(P) \ensuremath{\cap}{} SS(N),
\textbar A\textbar\textbar B\textbar{} \ensuremath{\ge}{} 2n + 1, and {[}n \ensuremath{-}
min N + 1, n{]} \ensuremath{\subseteq}{} A together with its mirror), gives:

\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
k & j & \ensuremath{\nu}{}\ensuremath{_{s}} \ensuremath{-} g(j) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
6 & 0--6 & 0 \\
6 & 7 = j* & +1 \\
7 & 0--10 & 0 \\
7 & 11 = j* & +2 \\
7 & 12--20 & +6, +8, +16, +19, +27, +23, +36, +20, +34 \\
8 & 0--14 & 0 \\
8 & 15 = j* & +1 \\
8 & 16--18 & +3, +4, +7 \\
\end{longtable}

So the conjecture holds at k = 7 for j \ensuremath{\le}{} 20 and at k = 8 for
j \ensuremath{\le}{} 18, and no families with both A and B deficient occur
for k \ensuremath{\le}{} 8 beyond those of Proposition 3.26. Beyond j*, the
families outside the shape of Theorem 3.18 outnumber the
excess (10 against 8 at k = 7, j = 13), so some predicted
families already fail before the deficit threshold
2\ensuremath{^{k\ensuremath{-}3}} of Proposition 3.25.

\textbf{Polyhedral structure.} In the increments u\ensuremath{_{i}} =
d\ensuremath{_{i+1}} \ensuremath{-} 2d\ensuremath{_{i}} \ensuremath{\ge}{} 0 (i = 1, \ldots, m \ensuremath{-} 1) the d-sequences
of Theorem 3.18 are the lattice points of a unimodular
simplicial cone with apex 0. Brion's formula is a single
vertex term, and since D = \ensuremath{\Sigma}{} u\ensuremath{_{i}} 2\ensuremath{^{m\ensuremath{-}1\ensuremath{-}i}},

\begin{gather*}
\sum_{d}x^{D}=\prod_{a=0}^{m-2}\frac1{1-x^{2^a}} \\
S(x)=\frac1{1-x}+\sum_{t\ge1}\frac{x^{t}}{1-x^{2M(t)}}=\sum_{\ell\ge0}\bigl(1+s_2(\ell)\bigr)x^{\ell}
\end{gather*}

with M(t) = 2\ensuremath{^{\ensuremath{\lfloor}{}log\ensuremath{_{2}} t\ensuremath{\rfloor}{}}}. For the second identity, t \ensuremath{\in}{}
{[}2\ensuremath{^{a}}, 2\ensuremath{^{a+1}}) contributes to x\ensuremath{^{\ensuremath{\ell}{}}} iff t \ensuremath{\equiv}{} \ensuremath{\ell}{} mod
2\ensuremath{^{a+1}}; exactly one such t exists iff bit a of \ensuremath{\ell}{} is 1,
so the coefficient is 1 + s\ensuremath{_{2}}(\ensuremath{\ell}{}). So G = B\ensuremath{\cdot}{}S counts the
lattice points of a cone times a union of rays: one ray per
t, in the \ensuremath{\delta}{}-direction of step 2M(t), plus the free ray for C
= \ensuremath{\varnothing}{}. Both mechanisms of Proposition 3.22 are governed by the
index r of the first non-zero increment. r = 1 (u\ensuremath{_{1}} \ensuremath{\ge}{} 1)
gives q\ensuremath{_{2}} = 2 \ensuremath{-} u\ensuremath{_{1}}, a repeated part 1: the deficit facet. r \ensuremath{\ge}{}
2 opens the non-power c = 2\ensuremath{^{r}} \ensuremath{-} 1 for C: the excess
faces, which start at j = 2\ensuremath{^{r}} + 2\ensuremath{^{m\ensuremath{-}r\ensuremath{-}1}} \ensuremath{-} 1. A
generating function for the unstable range must add, for
each r \ensuremath{\ge}{} 2, the translated face \{u\ensuremath{_{1}} = \ldots{} = u\ensuremath{_{r\ensuremath{-}1}}
= 0, u\ensuremath{_{r}} \ensuremath{\ge}{} 1\} with C \ensuremath{\ni}{} 2\ensuremath{^{r}} \ensuremath{-} 1, and subtract the r = 1
points with a repeated part; this is the method of
{[}BO15{]}.

\hypertarget{xus-dimension-over-sux3bcux2082-is-the-distinct-part-stratum}{%
\subsection{3.7 Xu's dimension over S{[}\ensuremath{\mu}{}\ensuremath{_{2}}{]} is the
distinct-part
stratum}\label{xus-dimension-over-sux3bcux2082-is-the-distinct-part-stratum}}

Xu {[}Xu26, Def. 5.6.1{]} defines generation of an A-module
E by x\ensuremath{_{1}}, \ldots, x\ensuremath{_{n}} \ensuremath{\in}{} E(1\ensuremath{_{+}}) through one element a \ensuremath{\in}{} A(n\ensuremath{_{+}})
and a hyper-sum of products a\ensuremath{_{i}}x\ensuremath{_{j}}. Over A = S{[}\ensuremath{\mu}{}\ensuremath{_{2}}{]} = \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{1}}
an element of A(n\ensuremath{_{+}}) = \ensuremath{\mu}{}\ensuremath{_{2}} \ensuremath{\wedge}{} n\ensuremath{_{+}} has exactly one non-zero
component, so every product a\ensuremath{_{i}}x\ensuremath{_{j}} that survives carries the
same sign, and each generator is used at most once. In E =
\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{N}} the hyper-sum exists exactly when the total \ensuremath{\ell}{}\ensuremath{^{1}} norm
is at most N. Hence:

\textbf{Lemma 3.28.} A set F \ensuremath{\subset}{} {[}1, N{]} generates \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{N}}
over S{[}\ensuremath{\mu}{}\ensuremath{_{2}}{]} in Xu's sense iff every m \ensuremath{\in}{} {[}0, N{]} is a
sum of a subset of F. In particular Xu's dimension is the
least size of a complete set of distinct parts capped at N,
which is \ensuremath{\lfloor}{}log\ensuremath{_{2}} N\ensuremath{\rfloor}{} + 1 {[}Xu26, Prop. 5.6.11{]}.

So Xu's generating sets are our one-pan systems with
distinct parts and a global sign, while the base S (\S{}3.6)
allows repeated parts. Write \ensuremath{\nu}{}\ensuremath{_{Xu}}(n) for the number of
minimal generating sets, k for the bit length of n, and n =
2\ensuremath{^{k}} \ensuremath{-} 1 \ensuremath{-} j.

\textbf{Proposition 3.29.} \ensuremath{\nu}{}\ensuremath{_{Xu}}(2\ensuremath{^{k}} \ensuremath{-} 1 \ensuremath{-} j) = b(2j + 1) if
and only if j \textless{} 2\ensuremath{^{k\ensuremath{-}2}}, that is, n \ensuremath{\ge}{}
3\ensuremath{\cdot}{}2\ensuremath{^{k\ensuremath{-}2}}. At j = 2\ensuremath{^{k\ensuremath{-}2}} the deficit b(2j+1) \ensuremath{-}
\ensuremath{\nu}{}\ensuremath{_{Xu}} is k \ensuremath{-} 1 for k = 4, \ldots, 8.

\emph{Proof of the sufficiency.} Order a k-part complete set
as q\ensuremath{_{1}} \ensuremath{\le}{} \ldots{} \ensuremath{\le}{} q\ensuremath{_{k}} with prefix sums s\ensuremath{_{i}}, and put d\ensuremath{_{i}} = 2\ensuremath{^{i}} \ensuremath{-}
1 \ensuremath{-} s\ensuremath{_{i}}. Completeness q\ensuremath{_{i}} \ensuremath{\le}{} 1 + s\ensuremath{_{i\ensuremath{-}1}} is d\ensuremath{_{i}} \ensuremath{\ge}{}
2d\ensuremath{_{i\ensuremath{-}1}}. The cap is automatic in the upper half of the
block, because q\ensuremath{_{k}} \ensuremath{\le}{} 1 + s\ensuremath{_{k\ensuremath{-}1}} \ensuremath{\le}{} 2\ensuremath{^{k\ensuremath{-}1}} \ensuremath{\le}{} n.~So
without the distinctness constraint the count is the C = \ensuremath{\varnothing}{}
term of Theorem 3.18, namely \ensuremath{\Sigma}{}\ensuremath{_{D \ensuremath{\le}{} j}} b(D) = b(2j + 1),
via binary partitions e\ensuremath{_{i}} = d\ensuremath{_{i+1}} \ensuremath{-} 2d\ensuremath{_{i}} of D = d\ensuremath{_{k}}. A
repeat q\ensuremath{_{i+1}} = q\ensuremath{_{i}} forces d\ensuremath{_{i+1}} = 2\ensuremath{^{i\ensuremath{-}1}} +
2d\ensuremath{_{i}} \ensuremath{-} d\ensuremath{_{i\ensuremath{-}1}} \ensuremath{\ge}{} 2\ensuremath{^{i\ensuremath{-}1}}. Since d doubles at least at
each later step, D \ensuremath{\ge}{} 2\ensuremath{^{k\ensuremath{-}1\ensuremath{-}i}}\ensuremath{\cdot}{}d\ensuremath{_{i+1}} \ensuremath{\ge}{}
2\ensuremath{^{k\ensuremath{-}2}}. So for j \textless{} 2\ensuremath{^{k\ensuremath{-}2}} no
admissible set has a repeat, and distinctness costs nothing.
The converse and the deficit are verified exhaustively for k
\ensuremath{\le}{} 8.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
n
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
24--31
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
56--63
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
16--23
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\ensuremath{\nu}{}\ensuremath{_{Xu}} & 26, 20, 14, 10, 6, 4, 2, 1 & 26, 20, 14, 10, 6, 4,
2, 1 & 59, 58, 56, 53, 49, 44, 38, 32 \\
b(2j+1) & equal & equal & 166, 140, 114, 94, 74, 60, 46,
36 \\
\end{longtable}

\emph{Remark 3.30.} Xu's lower bound {[}Xu26, Prop.
5.6.11{]} counts at most 2\ensuremath{\cdot}{}2\ensuremath{^{m}} \ensuremath{-} 1 signed subset sums. This
is the one-pan Bachet bound, and it is sharp only because
the global sign doubles the range. Over S{[}\ensuremath{\pm}{}1{]} = \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{1}}
with the CC definition, where each coefficient carries its
own sign, the bound becomes 3\ensuremath{^{m}} and the count becomes the
two-pan count of \S{}3.2. So the two dimension theories on the
same Arakelov H\ensuremath{^{0}} differ by binary versus ternary rounding:
\ensuremath{\lfloor}{}log\ensuremath{_{2}}\ensuremath{\rfloor}{} + 1 for Xu, \ensuremath{\lceil}{}log\ensuremath{_{3}}(2N + 1)\ensuremath{\rceil}{} for {[}CC22{]}.

\hypertarget{segal-spectra-of-the-norm-filtration}{%
\section{4. Segal spectra of the norm
filtration}\label{segal-spectra-of-the-norm-filtration}}

We identify B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} for n \ensuremath{\le}{} 3 and describe the general
layer as a cofibre controlled by Tor of an explicit kernel.
The cross-effects of \ensuremath{\tilde{\mathbb{Z}}}{[}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}}{]} are free on the
non-degenerate elements, of which there are 2\ensuremath{^{k}} C(n,k) at
size k. The S\ensuremath{_{k}}-action on them is not free: the cells (1,1)
and (\ensuremath{-}1,\ensuremath{-}1) have stabiliser \ensuremath{\Sigma}{}\ensuremath{_{2}}. This isotropy is the source
of torsion here, and of the derived-versus-discrete gap on
the square (Section 10).

\hypertarget{n-1-2}{%
\subsection{4.1 n = 1, 2}\label{n-1-2}}

\textbf{Proposition 4.1.} B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{1}} = B\ensuremath{_{\ensuremath{\iota}{}}} S{[}\ensuremath{\pm}{}1{]} \ensuremath{\simeq}{} S \ensuremath{\vee}{}
S. The box (HZ){[}\ensuremath{-}1, 1{]} = (S \ensuremath{\times}{} S)/\ensuremath{\Delta}{}(S) has B\ensuremath{_{\ensuremath{\iota}{}}} \ensuremath{\simeq}{} S.

\textbf{Theorem 4.2.} B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} \ensuremath{\simeq}{} Sp\ensuremath{^{2}}S \ensuremath{\cup}{}\ensuremath{_{S}} Sp\ensuremath{^{2}}S.

\emph{Proof.} (1) \ensuremath{\varphi}{}: Sp\ensuremath{^{2}}(S \ensuremath{\vee}{} S) \ensuremath{\to}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}}, (p, q) \ensuremath{\mapsto}{} p \ensuremath{-} q, is
a \ensuremath{\Gamma}{}-map: pushforward commutes with subtraction and does not
raise \ensuremath{\ell}{}\ensuremath{^{1}}. (2) Sp\ensuremath{^{2}}(A \ensuremath{\vee}{} B) = Sp\ensuremath{^{2}}A \ensuremath{\vee}{} Sp\ensuremath{^{2}}B \ensuremath{\vee}{} (A \ensuremath{\wedge}{} B) {[}Dol58,
8.8{]}, and \ensuremath{\Sigma}{}\ensuremath{^{\ensuremath{-}k}}(S\ensuremath{^{k}} \ensuremath{\wedge}{} S\ensuremath{^{k}}) is stably trivial, so
B\ensuremath{_{\ensuremath{\iota}{}}}Sp\ensuremath{^{2}}(S \ensuremath{\vee}{} S) \ensuremath{\simeq}{} Sp\ensuremath{^{2}}S \ensuremath{\vee}{} Sp\ensuremath{^{2}}S. (3) The quadratic
cross-effects match: \{AA, BB, AB, BA\} maps
\ensuremath{\Sigma}{}\ensuremath{_{2}}-equivariantly and bijectively onto \{(\ensuremath{\pm}{}1, \ensuremath{\pm}{}1)\}. With the
extension 0 \ensuremath{\to}{} F\ensuremath{_{1}} \ensuremath{\to}{} \ensuremath{\tilde{\mathbb{Z}}}{[}X{]} \ensuremath{\to}{} F\ensuremath{_{2}} \ensuremath{\to}{} 0 and the five lemma,
H\ensuremath{_{i}}(\ensuremath{\varphi}{}) is an isomorphism for i \ensuremath{\ge}{} 2. (4) H\ensuremath{_{0}}(\ensuremath{\varphi}{}) is (a, b) \ensuremath{\mapsto}{} a \ensuremath{-}
b: \ensuremath{\mathbb{Z}}\ensuremath{^{2}} \ensuremath{\to}{} \ensuremath{\mathbb{Z}}, and H\ensuremath{_{1}} vanishes on both sides. So the cofibre has
homology \ensuremath{\mathbb{Z}} in degree 1 only, and is \ensuremath{\Sigma}{}S by Hurewicz and
Whitehead. (5) The boundary S \ensuremath{\to}{} Sp\ensuremath{^{2}}S \ensuremath{\vee}{} Sp\ensuremath{^{2}}S is (\ensuremath{\iota}{}, \ensuremath{\iota}{}), and
its cofibre is the pushout. \ensuremath{\qedsymbol}{}

Machine check: the mapping cone of \ensuremath{\varphi}{} has homology \ensuremath{\mathbb{Z}} in
degree 1 only, through degree 6, over \ensuremath{\mathbb{F}}\ensuremath{_{2}}, \ensuremath{\mathbb{F}}\ensuremath{_{3}}, \ensuremath{\mathbb{F}}\ensuremath{_{5}} and \ensuremath{\mathbb{Q}}.

\textbf{Corollary 4.3.} \ensuremath{\pi}{}\ensuremath{_{0}}, \ldots, \ensuremath{\pi}{}\ensuremath{_{4}} of B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} are \ensuremath{\mathbb{Z}},
0, \ensuremath{\mathbb{Z}}/2, \ensuremath{\mathbb{Z}}/6, \ensuremath{\mathbb{Z}}/8.

\emph{Proof.} 2-locally Sp\ensuremath{^{2}}S \ensuremath{\to}{} HZ is an isomorphism on \ensuremath{\pi}{}\ensuremath{_{q}}
for q \ensuremath{\le}{} 4 (Lemma 4.4). Combine with Toda's \ensuremath{\pi}{}\ensuremath{_{1}}--\ensuremath{\pi}{}\ensuremath{_{3}} of S and
the Mayer--Vietoris sequence of the pushout. Odd-primarily
Sp\ensuremath{^{2}}S{[}\ensuremath{\tfrac12}{]} \ensuremath{\simeq}{} S{[}\ensuremath{\tfrac12}{]}. \ensuremath{\qedsymbol}{}

\textbf{Lemma 4.4.} 2-locally, \ensuremath{\pi}{}\ensuremath{_{q}}(Sp\ensuremath{^{2}}S) \ensuremath{\to}{} \ensuremath{\pi}{}\ensuremath{_{q}}(HZ) is an
isomorphism for q \ensuremath{\le}{} 4.

\emph{Proof.} Use the stable cofibre sequence \ensuremath{\Sigma}{}\ensuremath{^{\ensuremath{\infty}{}}}\ensuremath{\mathbb{R}}P\ensuremath{^{\ensuremath{\infty}{}}}
\ensuremath{\to}{} S \ensuremath{\to}{} Sp\ensuremath{^{2}}S and Kahn--Priddy {[}KP78{]}: the transfer
\ensuremath{\Sigma}{}\ensuremath{^{\ensuremath{\infty}{}}}\ensuremath{\mathbb{R}}P\ensuremath{^{\ensuremath{\infty}{}}}\ensuremath{_{+}} \ensuremath{\to}{} S is split surjective on positive-degree \ensuremath{\pi}{}
at 2. Alternatively, H\ensuremath{_*}(Sp\ensuremath{^{2}}S) \ensuremath{\hookrightarrow}{} H\ensuremath{_*}(HZ) {[}Dol58, \S{}9{]},
H\ensuremath{_*}(Sp\ensuremath{^{2}}S) = \ensuremath{\mathbb{Z}}, 0, \ensuremath{\mathbb{Z}}/2, 0, \ensuremath{\mathbb{Z}}/2 in degrees \ensuremath{\le}{} 4, and H\ensuremath{_*}(HZ; \ensuremath{\mathbb{F}}\ensuremath{_{2}})
= A/ASq\ensuremath{^{1}}, so the cofibre has no 2-local homology through
degree 5. \ensuremath{\qedsymbol}{}

The map B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} \ensuremath{\to}{} HZ is the Postnikov truncation. It
detects the two classes u\ensuremath{_{+}}, u\ensuremath{_{-}} \ensuremath{\in}{} H\ensuremath{_{2}} = (\ensuremath{\mathbb{Z}}/2)\ensuremath{^{2}}, which are
swapped by negation, and kills u\ensuremath{_{+}} + u\ensuremath{_{-}}.

\textbf{Relation to Lesh.} Lesh {[}Les00, \S{}\S{}1--3{]} applies
Segal's construction to symmetric monoidal categories built
from families of subgroups of \ensuremath{\Sigma}{}\ensuremath{_{n}}, and obtains a complexity
filtration whose subquotients are pushouts of \ensuremath{\Sigma}{}\ensuremath{^{\ensuremath{\infty}{}}}(BF\ensuremath{'}\ensuremath{_{m}})\ensuremath{_{+}}
\ensuremath{\to}{} \ensuremath{\Sigma}{}\ensuremath{^{\ensuremath{\infty}{}}}(BF\ensuremath{_{m}})\ensuremath{_{+}}. For the family of all subgroups this is Sp\ensuremath{^{m}}S
\ensuremath{\to}{} HZ, and {[}Les00, Thm 1.2{]} gives Sp\ensuremath{^{m}}S/Sp\ensuremath{^{m\ensuremath{-}1}}S \ensuremath{\simeq}{}
\ensuremath{\Sigma}{}\ensuremath{\Sigma}{}\ensuremath{^{\ensuremath{\infty}{}}}BF\ensuremath{'}\ensuremath{_{m}}; at m = 2 this is the cofibre used in Lemma 4.4.
Every object there is unsigned, with no hyperoctahedral (C\ensuremath{_{2}}
\ensuremath{\wr}{} \ensuremath{\Sigma}{}\ensuremath{_{n}}) structure and no cancellation between +1 and \ensuremath{-}1. So
Theorem 4.2 and the comparison \ensuremath{\varphi}{} are not in {[}Les00{]}.

\textbf{The balls as images of a rank filtration.} Arone and
Lesh {[}AL10, Defs 3.3--3.4{]} call a \ensuremath{\Gamma}{}-space F augmented if
it comes with \ensuremath{\varepsilon}{}: F \ensuremath{\to}{} Sp\ensuremath{^{\ensuremath{\infty}{}}} such that only the basepoint
maps to the basepoint. They filter it by the strict
pullbacks R\ensuremath{_{m}}F = F \ensuremath{\times}{}\ensuremath{_{Sp^\ensuremath{\infty}{}}} Sp\ensuremath{^{m}}, and the stabilisations
\ensuremath{\partial}{}\ensuremath{_{1}}R\ensuremath{_{m}}F form its stable rank filtration {[}AL20{]}.

\textbf{Proposition 4.5.} Give the \ensuremath{\Gamma}{}-set H(\ensuremath{\mathbb{N}}\ensuremath{^{2}}) = Sp\ensuremath{^{\ensuremath{\infty}{}}} \ensuremath{\times}{}
Sp\ensuremath{^{\ensuremath{\infty}{}}} the total-mass augmentation (p, q) \ensuremath{\mapsto}{} p + q. Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  R\ensuremath{_{n}}H(\ensuremath{\mathbb{N}}\ensuremath{^{2}}) = Sp\ensuremath{^{n}}(S \ensuremath{\vee}{} S), and \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} is its image under the
  difference map H(\ensuremath{\mathbb{N}}\ensuremath{^{2}}) \ensuremath{\to}{} HZ, (p, q) \ensuremath{\mapsto}{} p \ensuremath{-} q;
\item
  B\ensuremath{_{\ensuremath{\iota}{}}} Sp\ensuremath{^{n}}(S \ensuremath{\vee}{} S) \ensuremath{\simeq}{} Sp\ensuremath{^{n}}S \ensuremath{\vee}{} Sp\ensuremath{^{n}}S for every n.
\end{enumerate}

\emph{Proof.} (1) Sp\ensuremath{^{n}}(S \ensuremath{\vee}{} S)(k\ensuremath{_{+}}) consists of the pairs of
vectors in \ensuremath{\mathbb{N}}\ensuremath{^{k}} \ensuremath{\times}{} \ensuremath{\mathbb{N}}\ensuremath{^{k}} with total mass \ensuremath{\le}{} n, which is the
pullback of Sp\ensuremath{^{n}}. A vector of \ensuremath{\ell}{}\ensuremath{^{1}} norm \ensuremath{\le}{} n is the difference
of its positive and negative parts, whose total mass is its
norm. (2) By {[}AL10, Lemma 3.17{]}, R\ensuremath{_{n}}(F \ensuremath{\times}{} G) =
colim\ensuremath{_{i+k\ensuremath{\le}{}n}} R\ensuremath{_{i}}F \ensuremath{\times}{} R\ensuremath{_{k}}G and R\ensuremath{_{n}}(F \ensuremath{\vee}{} G) = R\ensuremath{_{n}}F \ensuremath{\vee}{} R\ensuremath{_{n}}G. By
{[}AL10, Cor. 3.18{]}, F \ensuremath{\vee}{} G \ensuremath{\to}{} F \ensuremath{\times}{} G is a strong augmented
stable equivalence, i.e.~a stable equivalence after every
R\ensuremath{_{n}}. Take F = G = Sp\ensuremath{^{\ensuremath{\infty}{}}}, so R\ensuremath{_{n}}F = Sp\ensuremath{^{n}}. \ensuremath{\qedsymbol}{}

This replaces step (2) in the proof of Theorem 4.2, which
used Dold's decomposition only for n = 2, and it identifies
the target of Proposition 4.7 for every n.~In this language
\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} is the image of the n-th unstable rank stage of an
augmented \ensuremath{\Gamma}{}-set, and the kernel K\ensuremath{_{n}} of Proposition 4.7
measures how far the difference map is from injective on
that stage. {[}AL20{]} model the stages \ensuremath{\partial}{}\ensuremath{_{1}}R\ensuremath{_{m}}F as group
completions of special \ensuremath{\Gamma}{}-spaces C R\ensuremath{_{m}} C\ensuremath{^{\textbullet{}}} F built from a
filtered bar construction. A signed version of that
construction is the natural candidate for a special model of
B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}}.

Pushout shape. Arone and Lesh prove a stable homotopy
pushout square of augmented \ensuremath{\Gamma}{}-spaces with rows R\ensuremath{_{m}}C \ensuremath{\to}{} C and
Sp\ensuremath{^{m}} \ensuremath{\to}{} K\ensuremath{_{m}}C {[}AL10, Thm 4.4{]}. On spectra it reads R\ensuremath{_{m}}kC \ensuremath{\to}{} kC
over Sp\ensuremath{^{m}}(S) \ensuremath{\to}{} A\ensuremath{_{m}}, and for complex vector spaces it
identifies the subquotients of the stable rank filtration
with the spectra M(k) {[}AL10, Cor. 4.5{]}. Theorems 4.2 and
4.6 (B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} \ensuremath{\simeq}{} Sp\ensuremath{^{n}}S \ensuremath{\cup}{}\ensuremath{_{S}} Sp\ensuremath{^{n}}S for n = 2, 3) have the same
shape. This suggests a pushout description of B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} for
all n, with the kernel K\ensuremath{_{n}} of Proposition 4.7 as the
correction term. Their Remark 2.3, that filtrations of a
spectrum correspond to chain complexes of spectra, is the
language for stating exactness of the ball filtration
(Section 4.6). Their rank filtration of a product is
additive, R\ensuremath{_{m}}(F \ensuremath{\times}{} G) = colim over i + k \ensuremath{\le}{} m of R\ensuremath{_{i}}F \ensuremath{\times}{} R\ensuremath{_{k}}G,
whereas the bifiltration of the smash square is
multiplicative (Proposition 6.1). That is a structural
difference between the two settings.

\hypertarget{n-3-and-the-general-cofibre-formula}{%
\subsection{4.2 n = 3 and the general cofibre
formula}\label{n-3-and-the-general-cofibre-formula}}

\textbf{Theorem 4.6.} B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{3}} \ensuremath{\simeq}{} Sp\ensuremath{^{3}}S \ensuremath{\cup}{}\ensuremath{_{S}} Sp\ensuremath{^{3}}S.

\emph{Proof.} \ensuremath{\varphi}{}: Sp\ensuremath{^{3}}(S \ensuremath{\vee}{} S) \ensuremath{\to}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{3}} is onto, and its kernel
K\ensuremath{_{3}} as an \ensuremath{\Omega}{}-module is \ensuremath{\mathbb{Z}}{[}\ensuremath{\Omega}{}(2,\ensuremath{-}){]}\ensuremath{^{2}} \ensuremath{\oplus}{} \ensuremath{\mathbb{Z}}{[}\ensuremath{\Omega}{}(1,\ensuremath{-}){]}.
Representables \ensuremath{\mathbb{Z}}{[}\ensuremath{\Omega}{}(k,\ensuremath{-}){]} with k \ensuremath{\ge}{} 2 are Tor-acyclic, and
\ensuremath{\mathbb{Z}}{[}\ensuremath{\Omega}{}(1,\ensuremath{-}){]} has Tor = \ensuremath{\mathbb{Z}} in degree 0. So the extra summand
contributes \ensuremath{\Sigma}{}S, and the gluing map S \ensuremath{\to}{} Sp\ensuremath{^{3}}S \ensuremath{\vee}{} Sp\ensuremath{^{3}}S is \ensuremath{\pm}{}(\ensuremath{\iota}{},
\ensuremath{\iota}{}). Such a map is determined by its class in \ensuremath{\pi}{}\ensuremath{_{0}} = \ensuremath{\mathbb{Z}}\ensuremath{^{2}}. The
cofibre has H\ensuremath{_{0}} = \ensuremath{\mathbb{Z}} via (a, b) \ensuremath{\mapsto}{} a \ensuremath{-} b, so exactness forces
that class to generate the kernel \ensuremath{\mathbb{Z}}\ensuremath{\cdot}{}(1, 1). The cofibre is
therefore the pushout along S. \ensuremath{\qedsymbol}{}

\textbf{Proposition 4.7.} B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} \ensuremath{\simeq}{} cofib(\ensuremath{\Sigma}{}\ensuremath{^{-1}}C\ensuremath{_{n}} \ensuremath{\to}{} Sp\ensuremath{^{n}}S \ensuremath{\vee}{}
Sp\ensuremath{^{n}}S), where H\ensuremath{_{d}}(C\ensuremath{_{n}}) = Tor\ensuremath{_{d\ensuremath{-}1}}(\ensuremath{\mathbb{Z}}\ensuremath{_{1}}, K\ensuremath{_{n}}). The ranks of
K\ensuremath{_{n}} by size, with new generators in brackets, are:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
n
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
size 4
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
size 3
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
size 2
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
size 1
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
K\ensuremath{_{n}} projective?
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
3 & --- & 0 & 4 (2) & 3 (1) & yes \\
4 & 0 & 12 (12) & 17 (3) & 6 (1) & no \\
5 & 32 (32) & 66 (7) & 45 (3) & 10 (1) & no (32 is not a
multiple of 4! = 24) \\
\end{longtable}

Here C\ensuremath{_{n}} is specified only through its homology, so until a
spectrum-level construction is given, Proposition 4.7 should
be read as the long exact sequence \ensuremath{\cdots}{} \ensuremath{\to}{} H\ensuremath{^{d+1}}(C\ensuremath{_{n}}) \ensuremath{\to}{}
H\ensuremath{_{d}}(Sp\ensuremath{^{n}}S \ensuremath{\vee}{} Sp\ensuremath{^{n}}S) \ensuremath{\to}{} H\ensuremath{_{d}}(B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}}) \ensuremath{\to}{} H\ensuremath{_{d}}(C\ensuremath{_{n}}) \ensuremath{\to}{} \ensuremath{\cdots}{} in
homology.

The projectivity column uses the following criterion. \ensuremath{\Omega}{} is
an EI category, so a projective \ensuremath{\Omega}{}-module is a sum of terms
\ensuremath{\mathbb{Z}}{[}\ensuremath{\Omega}{}(k,\ensuremath{-}){]} \ensuremath{\otimes}{}\ensuremath{^{\ensuremath{\mathbb{Z}}\ensuremath{\Sigma}{}\ensuremath{_{k}}}} P\ensuremath{_{k}} with P\ensuremath{_{k}} a projective \ensuremath{\mathbb{Z}}\ensuremath{\Sigma}{}\ensuremath{_{k}}-module,
and by Swan's theorem rank P\ensuremath{_{k}} is a multiple of k!. Its rank
at size j is the sum over k of (surj(k, j)/k!)\ensuremath{\cdot}{}rank P\ensuremath{_{k}}. For
n = 3 this gives K\ensuremath{_{3}} = \ensuremath{\mathbb{Z}}{[}\ensuremath{\Omega}{}(2,\ensuremath{-}){]}\ensuremath{^{2}} \ensuremath{\oplus}{} \ensuremath{\mathbb{Z}}{[}\ensuremath{\Omega}{}(1,\ensuremath{-}){]}, with
ranks 4 and 3. For n = 4, the 12 at size 3 would contribute
(6/6)\ensuremath{\cdot}{}12 = 12 at size 2, leaving 17 \ensuremath{-} 12 = 5 for P\ensuremath{_{2}}, which
is odd. For n = 5, rank 32 at the top size 4 is not a
multiple of 24. The bracketed numbers count generators, not
ranks.

\hypertarget{homology-of-the-layers}{%
\subsection{4.3 Homology of the
layers}\label{homology-of-the-layers}}

\ensuremath{\mathbb{F}}\ensuremath{_{2}} Betti numbers in degrees 0--3 are 1, 0, 2, 2 for \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}}
and \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{3}}, and 1, 0, 1, 1 for \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{4}}, as for HZ. The class
that dies at n = 4 lies in the image of the product \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} \ensuremath{\wedge}{}
\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} \ensuremath{\to}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{4}} (Mayer--Vietoris, mod-2 homology through
degree 2), which suggests, but does not prove, that the
death is a phenomenon of the square (Section 6). Mod 3,
\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{3}} gives 1, 0, 0, 0, 2, 2 in degrees 0--5, with the first
3-primary classes in degree 4. For the layers
\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}}/\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n\ensuremath{-}1}}: layer 2 is 0, 1, 2, 2 over \ensuremath{\mathbb{F}}\ensuremath{_{2}}; layers 3
and 5 vanish in the computed range; layer 4 has one \ensuremath{\mathbb{F}}\ensuremath{_{2}} class
in degree 3.

The n = 2 and n = 3 tables are corollaries of Pirashvili's
computation {[}Pir00, \S{}4.10{]}:

\textbf{Proposition 4.8 (n = 2, from {[}Pir00, 4.10(c){]}).}
In degrees \ensuremath{\le}{} 2, \ensuremath{\pi}{}\ensuremath{_{i}} = H\ensuremath{_{i\ensuremath{-}1}}(\ensuremath{\Sigma}{}\ensuremath{_{2}}; T\ensuremath{_{2}}) with T\ensuremath{_{2}} = cr\ensuremath{_{2}}
\ensuremath{\tilde{\mathbb{Z}}}{[}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}}{]} \ensuremath{\cong}{} \ensuremath{\mathbb{Z}}{[}nd(2){]} and nd(2) = \{(\ensuremath{\pm}{}1, \ensuremath{\pm}{}1)\}.
Swapping coordinates fixes (1, 1) and (\ensuremath{-}1, \ensuremath{-}1) and freely
permutes (1, \ensuremath{-}1), (\ensuremath{-}1, 1). So T\ensuremath{_{2}} \ensuremath{\cong}{} \ensuremath{\mathbb{Z}} \ensuremath{\oplus}{} \ensuremath{\mathbb{Z}} \ensuremath{\oplus}{} \ensuremath{\mathbb{Z}}{[}\ensuremath{\Sigma}{}\ensuremath{_{2}}{]} and
H\ensuremath{_*}(\ensuremath{\Sigma}{}\ensuremath{_{2}}; T\ensuremath{_{2}}) = H\ensuremath{_*}(\ensuremath{\Sigma}{}\ensuremath{_{2}}; \ensuremath{\mathbb{Z}})\ensuremath{^{2}} \ensuremath{\oplus}{} \ensuremath{\mathbb{Z}} (in degree 0). This reproduces
H\ensuremath{_{2}}(B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}}) = (\ensuremath{\mathbb{Z}}/2)\ensuremath{^{2}} and the \ensuremath{\mathbb{F}}\ensuremath{_{2}} Betti numbers 1, 0, 2, 2.
One copy of H\ensuremath{_*}(\ensuremath{\Sigma}{}\ensuremath{_{2}}) comes from each fixed orbit, i.e.~from
the \ensuremath{\pm}{} halves of Sp\ensuremath{^{2}}S \ensuremath{\cup}{}\ensuremath{_{S}} Sp\ensuremath{^{2}}S; the free orbit contributes
only to degree 0, the class killed by the gluing along S.

\textbf{Corollary 4.9 (n = 3 at the prime 3, from {[}Pir00,
4.10(d){]}).} In degrees \ensuremath{\ge}{} l, l-torsion is H\ensuremath{_{i\ensuremath{-}1}}(\ensuremath{\Sigma}{}\ensuremath{_{l}};
T\ensuremath{_{l}}). For \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{3}} and l = 3, T\ensuremath{_{3}} has exactly two orbits with
stabiliser \ensuremath{\Sigma}{}\ensuremath{_{3}}, namely (1,1,1) and (\ensuremath{-}1,\ensuremath{-}1,\ensuremath{-}1), and every
other orbit has 3-free stabiliser. So the 3-primary part is
two copies of H\ensuremath{_*}(\ensuremath{\Sigma}{}\ensuremath{_{3}}; \ensuremath{\mathbb{Z}})\ensuremath{_{(3)}} shifted up by one, starting in
degree 4 (from H\ensuremath{_{3}}(\ensuremath{\Sigma}{}\ensuremath{_{3}})\ensuremath{_{(3)}} = \ensuremath{\mathbb{Z}}/3). This gives \ensuremath{\mathbb{F}}\ensuremath{_{3}} Betti numbers
2, 2 in degrees 4, 5, matching the computation.

\hypertarget{prime-powers}{%
\subsection{4.4 Prime powers}\label{prime-powers}}

Write the layers as Q\ensuremath{_{n}} \ensuremath{\simeq}{} (Sp\ensuremath{^{n}}S/Sp\ensuremath{^{n\ensuremath{-}1}}S)\ensuremath{^{\ensuremath{\vee}{}2}} \ensuremath{\vee}{}
M\ensuremath{_{n}}, with M\ensuremath{_{n}} the sign-cancellation part. Then M\ensuremath{_{2}} = \ensuremath{\Sigma}{}S, M\ensuremath{_{3}} is
contractible through degree 5, and M\ensuremath{_{4}} is not contractible.
The symmetries at level n are \ensuremath{\Sigma}{}\ensuremath{_{n}} \ensuremath{\times}{} C\ensuremath{_{2}} (permutations and
global negation). The stabiliser of (1, 1, \ensuremath{-}1, \ensuremath{-}1) maps onto
a dihedral group D\ensuremath{_{8}} containing the Klein four-group, which
acts freely and transitively on 4 points.

\textbf{Proposition 4.10 (symmetric-power part).} For n \ensuremath{\ge}{} 2,
Sp\ensuremath{^{n}}S/Sp\ensuremath{^{n\ensuremath{-}1}}S \ensuremath{\simeq}{} \ensuremath{\Sigma}{}\ensuremath{\Sigma}{}\ensuremath{^{\ensuremath{\infty}{}}}BF\ensuremath{'}\ensuremath{_{n}} {[}Les00, Thm 1.2{]}, and
it is p-locally contractible unless n is a power of p
{[}Nak; AD01, Thm 1.18; ADL16{]}. At n = p\ensuremath{^{j}} its bottom
p-primary class lies in degree 2(p\ensuremath{-}1)p\ensuremath{^{j\ensuremath{-}1}}, by the
Mitchell--Priddy Steinberg summand: degree 2 at n = 2,
degree 4 at n = 3, degree 4 at n = 4 for p = 2.

\textbf{Conjecture 4.11 (the unsigned expectation; false).}
M\ensuremath{_{n}} is non-trivial only for n = 2\ensuremath{^{k}} and only 2-locally; odd
primes enter only through the two copies of Sp\ensuremath{^{n}}S, as in the
Mitchell--Priddy pattern.

This is what the unsigned theory suggests. At n = 6
Proposition 4.10 makes the symmetric-power part contractible
at every prime, so any new class must come from M\ensuremath{_{6}}, and the
Arone--Dwyer--Lesh mechanism points to M\ensuremath{_{6}} = 0, since no
elementary abelian p-group acts freely and transitively on 6
points. At n = 4, H\ensuremath{_{2}}(B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{4}}; \ensuremath{\mathbb{F}}\ensuremath{_{2}}) has rank 1 against 2 at
n = 2, 3, so u\ensuremath{_{+}} and u\ensuremath{_{-}} are identified there, which is
consistent with a 2-primary M\ensuremath{_{4}}. Conjecture 4.11 is
nevertheless false at every odd prime (Theorem 4.13 and its
extension to all odd p after the proof). The reason is
visible in the Young-subgroup structure of the layers.

\textbf{Young-subgroup analysis.} The cross-effect of \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}}
at size n is free on the 2\ensuremath{^{n}} vectors (\ensuremath{\pm}{}1, \ldots, \ensuremath{\pm}{}1). As a
\ensuremath{\Sigma}{}\ensuremath{_{n}}-module it splits by sign pattern:

\[
T_n\;\cong\;\bigoplus_{a+b=n}\mathbb Z\bigl[\Sigma_n/(\Sigma_a\times\Sigma_b)\bigr].
\]

The patterns (n, 0) and (0, n) give the two copies of
Sp\ensuremath{^{n}}S/Sp\ensuremath{^{n\ensuremath{-}1}}S, and the mixed patterns a, b \ensuremath{\ge}{} 1 carry
the sign-cancellation summand M\ensuremath{_{n}}. By Shapiro's lemma, a
level-n contribution of the form H\ensuremath{_{*}}(\ensuremath{\Sigma}{}\ensuremath{_{n}}; T\ensuremath{_{n}} \ensuremath{\otimes}{} V) becomes \ensuremath{\oplus}{}
H\ensuremath{_{*}}(\ensuremath{\Sigma}{}\ensuremath{_{a}} \ensuremath{\times}{} \ensuremath{\Sigma}{}\ensuremath{_{b}}; Res V). So the relevant input is the
restriction of the partition complex to Young subgroups.
Arone and Brantner {[}AB21{]} prove the branching rule

\[
|\Pi_n|\big|_{\Sigma_a\times\Sigma_b}\;\simeq\;\bigvee_{d\mid\gcd(a,b)}\ \bigvee_{B(a/d,\,b/d)}\mathrm{Ind}_{\Sigma_d}^{\Sigma_a\times\Sigma_b}\Bigl(\Sigma^{-1}(S^{n/d-1})^{\wedge d}\wedge|\Pi_d|^{\diamond}\Bigr),
\]

where B(m\ensuremath{_{1}}, m\ensuremath{_{2}}) is a set of Lyndon-type words counted by
Witt's formula. They also show that strict quotients of the
d-th terms have trivial \ensuremath{\mathbb{F}}\ensuremath{_{p}}-homology unless d is a power of
p {[}AB21, Thm 9.1{]}, and Arone, Dwyer and Lesh {[}ADL16,
Thm 1.1{]} prove the corresponding Bredon vanishing.

\textbf{Conjecture 4.12 (isotropy carriers).} M\ensuremath{_{n}} has p-local
torsion classes coming from isotropy only if some mixed
pattern (a, b) has p \textbar{} gcd(a, b), that is, only if
p \textbar{} n and n \ensuremath{\ge}{} 2p.

This is consistent with every computed layer. M\ensuremath{_{3}} and M\ensuremath{_{5}}
vanish in the computed range, since the patterns (1, 2), (1,
4) and (2, 3) have gcd 1. M\ensuremath{_{4}} \ensuremath{\neq}{} \ensuremath{\ast}{} at p = 2, from the pattern
(2, 2) with d = 2; the class of layer 4 in degree 3 fits a d
= 2 term. The stabiliser of (1, 1, \ensuremath{-}1, \ensuremath{-}1) in \ensuremath{\Sigma}{}\ensuremath{_{4}} is the
Young subgroup \ensuremath{\Sigma}{}\ensuremath{_{2}} \ensuremath{\times}{} \ensuremath{\Sigma}{}\ensuremath{_{2}}, and together with global negation it
generates the dihedral group D\ensuremath{_{8}} of the opening paragraph,
which also contains the regular Klein four-group V\ensuremath{_{4}}. The
computations do not yet say which of these subgroups carries
the 2-primary class. At n = 6 the conjecture allows new
classes at p = 2 (pattern (2, 4), d = 2) and at p = 3
(pattern (3, 3), d = 3). The heuristic behind Conjecture
4.11 fails because, in the signed setting, the transitive
action that matters is on the d blocks, not on the n points.
Theorem 4.17 confirms the (3, 3) class at p = 3.

\textbf{Theorem 4.13 (the colimit forces odd torsion in the
sign-cancellation layers).} Write F\ensuremath{_{n}} = B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}}, localised
at p = 3. Then for some n \ensuremath{\ge}{} 4, M\ensuremath{_{n}} has non-zero \ensuremath{\mathbb{F}}\ensuremath{_{3}}-homology
in degree 5, and for some n\ensuremath{'} \ensuremath{\ge}{} 4, M\ensuremath{_{n}}\ensuremath{'} has non-zero
\ensuremath{\mathbb{F}}\ensuremath{_{3}}-homology in degree 6. Both classes are 3-torsion. In
particular Conjecture 4.11 is false at p = 3, and the
Dowling model of \S{}4.5 cannot compute M\ensuremath{_{n}} at odd primes.

\emph{Proof.} Four inputs are used.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  B\ensuremath{_{\ensuremath{\iota}{}}} commutes with filtered colimits and \ensuremath{\cup}{}\ensuremath{_{n}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} = HZ, so
  colim F\ensuremath{_{n}} = B\ensuremath{_{\ensuremath{\iota}{}}}HZ = HZ. Hence H\ensuremath{_{4}} and H\ensuremath{_{5}} of colim F\ensuremath{_{n}} with
  \ensuremath{\mathbb{F}}\ensuremath{_{3}} coefficients both have rank 1, spanned by the duals of
  P\ensuremath{^{1}} and \ensuremath{\beta}{}P\ensuremath{^{1}} in H\ensuremath{_{\ensuremath{\ast}{}}}(HZ; \ensuremath{\mathbb{F}}\ensuremath{_{3}}) = (\ensuremath{\mathcal{A}}/\ensuremath{\mathcal{A}}\ensuremath{\beta}{})\ensuremath{_{\ensuremath{\ast}{}}}.
\item
  F\ensuremath{_{3}} has \ensuremath{\mathbb{F}}\ensuremath{_{3}}-Betti numbers 1, 0, 0, 0, 2, 2 in degrees 0--5
  (\S{}4.3). By Corollary 4.9 these are two copies of
  H\ensuremath{_{\ensuremath{\ast}{}\ensuremath{-}1}}(\ensuremath{\Sigma}{}\ensuremath{_{3}})\ensuremath{_{(3)}}, one from each of the fixed orbits
  (1,1,1) and (\ensuremath{-}1,\ensuremath{-}1,\ensuremath{-}1).
\item
  For n \ensuremath{\ge}{} 4 the layer F\ensuremath{_{n}}/F\ensuremath{_{n-1}} = Q\ensuremath{_{n}} is
  (Sp\ensuremath{^{n}}S/Sp\ensuremath{^{n-1}}S)\ensuremath{^{\ensuremath{\vee}{}2}} \ensuremath{\vee}{} M\ensuremath{_{n}}. By Proposition 4.10 the
  symmetric-power part is 3-locally contractible unless n =
  3\ensuremath{^{j}}, and for j \ensuremath{\ge}{} 2 its bottom 3-primary class is in degree
  2\ensuremath{\cdot}{}2\ensuremath{\cdot}{}3\ensuremath{^{j\ensuremath{-}1}} \ensuremath{\ge}{} 12. So below degree 12, Q\ensuremath{_{n}} for n \ensuremath{\ge}{} 4 is
  3-locally M\ensuremath{_{n}}.
\item
  Rationally F\ensuremath{_{n}} = H\ensuremath{\mathbb{Q}} for n \ensuremath{\ge}{} 2, so M\ensuremath{_{n}} is rationally trivial
  for n \ensuremath{\ge}{} 3.
\end{enumerate}

In the spectral sequence of the filtration, a permanent
class of F\ensuremath{_{3}} in degree d dies in the colimit only by a
differential from a class of some Q\ensuremath{_{n}}, n \ensuremath{\ge}{} 4, in degree d +
1. One class in degree 4 and one in degree 5 must die, by
(1) and (2). By (3) they are killed by classes of M\ensuremath{_{n}} in
degrees 5 and 6, and by (4) those classes are torsion. \ensuremath{\qedsymbol}{}

\textbf{The same holds at every odd prime p.} The linearised
\ensuremath{\Gamma}{}-group T = \ensuremath{\tilde{\mathbb{Z}}}{[}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{p}}{]} has cross-effects T\ensuremath{_{n}} =
\ensuremath{\mathbb{Z}}{[}non-degenerate elements of \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{p}}(n\ensuremath{_{+}}){]}. These vanish
for n \textgreater{} p, so deg T \ensuremath{\le}{} p, and Pirashvili's
theorem applies: \ensuremath{\pi}{}\ensuremath{_{i}}\ensuremath{^{st}}(T)\ensuremath{_{(p)}} \ensuremath{\cong}{} H\ensuremath{_{i-1}}(\ensuremath{\Sigma}{}\ensuremath{_{p}}; T\ensuremath{_{p}})\ensuremath{_{(p)}} for i \ensuremath{\ge}{} p
{[}Pir00, 4.10(d){]}, where \ensuremath{\pi}{}\ensuremath{_{i}}\ensuremath{^{st}}(T) = H\ensuremath{_{i}}(F\ensuremath{_{p}}; \ensuremath{\mathbb{Z}}). As a
\ensuremath{\Sigma}{}\ensuremath{_{p}}-module T\ensuremath{_{p}} = \ensuremath{\oplus}{} over a + b = p of \ensuremath{\mathbb{Z}}{[}\ensuremath{\Sigma}{}\ensuremath{_{p}}/(\ensuremath{\Sigma}{}\ensuremath{_{a}} \ensuremath{\times}{}
\ensuremath{\Sigma}{}\ensuremath{_{b}}){]}, and only (p, 0) and (0, p) have stabiliser of
order divisible by p.~So H\ensuremath{_{2p\ensuremath{-}2}}(F\ensuremath{_{p}}; \ensuremath{\mathbb{Z}})\ensuremath{_{(p)}} \ensuremath{\cong}{} (\ensuremath{\mathbb{Z}}/p)\ensuremath{^{2}},
and the neighbouring groups H\ensuremath{_{2p\ensuremath{-}3}} and H\ensuremath{_{2p\ensuremath{-}1}} have
no p-torsion. Hence F\ensuremath{_{p}} has \ensuremath{\mathbb{F}}\ensuremath{_{p}}-rank 2 in degrees 2p \ensuremath{-} 2
and 2p \ensuremath{-} 1, against rank 1 for HZ (the duals of P\ensuremath{^{1}} and \ensuremath{\beta}{}P\ensuremath{^{1}}).
The higher symmetric-power layers start in degree 2p(p \ensuremath{-} 1)
\textgreater{} 2p, so the proof goes through verbatim: some
M\ensuremath{_{n}}\ensuremath{^{+}} with n \textgreater{} p has p-torsion with \ensuremath{\mathbb{F}}\ensuremath{_{p}}-homology
in degree 2p \ensuremath{-} 1, and some M\ensuremath{_{n}}\ensuremath{'}\ensuremath{^{+}} with n\ensuremath{'} \textgreater{} p in
degree 2p. So Conjecture 4.11 fails at every odd prime.

\textbf{Where the classes must sit (sign symmetry).}
Negation x \ensuremath{\mapsto}{} \ensuremath{-}x is a \ensuremath{\Gamma}{}-set automorphism \ensuremath{\tau}{} of every \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}}. At
an odd prime it splits F\ensuremath{_{n}} \ensuremath{\simeq}{} F\ensuremath{_{n}}\ensuremath{^{+}} \ensuremath{\vee}{} F\ensuremath{_{n}}\ensuremath{^{-}} into its \ensuremath{\pm}{}1
eigenspectra, compatibly with the filtration. On the colimit
HZ, \ensuremath{\tau}{} is multiplication by \ensuremath{-}1, so F\ensuremath{_{\ensuremath{\infty}{}}}\ensuremath{^{+}} \ensuremath{\simeq}{} \ensuremath{\ast}{} and F\ensuremath{_{\ensuremath{\infty}{}}}\ensuremath{^{-}} \ensuremath{\simeq}{}
HZ\ensuremath{_{(p)}}. At n = 2, F\ensuremath{_{2}} \ensuremath{\simeq}{} Sp\ensuremath{^{2}}S \ensuremath{\cup}{}\ensuremath{_{S}} Sp\ensuremath{^{2}}S (Theorem 4.2) is
3-locally S with \ensuremath{\tau}{} = \ensuremath{-}1, so F\ensuremath{_{2}}\ensuremath{^{+}} \ensuremath{\simeq}{} \ensuremath{\ast}{}. In F\ensuremath{_{3}}, \ensuremath{\tau}{} swaps the two
copies in item 2, so H\ensuremath{_{4}} and H\ensuremath{_{5}} each have one +1 and one \ensuremath{-}1
class. The classes that must die are the +1 classes, so the
torsion of Theorem 4.13 lies in M\ensuremath{_{n}}\ensuremath{^{+}}. This refines the
decisive test of Conjecture 4.12: find the first n \ensuremath{\ge}{} 4 with
H\ensuremath{_{5}}(M\ensuremath{_{n}}\ensuremath{^{+}}; \ensuremath{\mathbb{F}}\ensuremath{_{3}}) \ensuremath{\neq}{} 0. Conjecture 4.12 predicts n = 6 (pattern (3,
3)), and Conjecture 4.24 requires n \ensuremath{\le}{} 9.

\textbf{Corollary 4.14 (the pushout model cannot persist).}
No compatible family of equivalences F\ensuremath{_{n}} \ensuremath{\simeq}{} Sp\ensuremath{^{n}}S \ensuremath{\cup}{}\ensuremath{_{S}} Sp\ensuremath{^{n}}S can
exist for all n, at any prime. Its colimit would be the
cofibre of S \ensuremath{\to}{} HZ \ensuremath{\vee}{} HZ, whose \ensuremath{\pi}{}\ensuremath{_{q}} maps onto \ensuremath{\pi}{}\ensuremath{_{q\ensuremath{-}1}}(S)
for q \ensuremath{\ge}{} 2, because \ensuremath{\pi}{}\ensuremath{_{q\ensuremath{-}1}}(HZ) = 0 there; at every prime
p some \ensuremath{\pi}{}\ensuremath{_{q\ensuremath{-}1}}(S)\ensuremath{_{(p)}} is non-zero, so the colimit is not
HZ. So the correction term K\ensuremath{_{n}} of open problem 17 is non-zero
for some n at every prime.

Rationally every B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} is H\ensuremath{\mathbb{Q}} (S\ensuremath{\mathbb{Q}} \ensuremath{\vee}{} S\ensuremath{\mathbb{Q}} for n = 1): the
filtration does not see CC's dimension.

\textbf{The sign-cancellation module and a computable
model.} On cross-effects, the layer Q\ensuremath{_{n}} = F\ensuremath{_{n}}/F\ensuremath{_{n-1}} is the
\ensuremath{\Omega}{}-module N\ensuremath{_{n}} free on the non-degenerate vectors of \ensuremath{\ell}{}\ensuremath{^{1}} norm
exactly n.~A surjection sums blocks, and a block with
entries of both signs has smaller norm, so it maps to 0 in
N\ensuremath{_{n}}. Hence N\ensuremath{_{n}} = N\ensuremath{_{n}}\ensuremath{^{pos}} \ensuremath{\oplus}{} N\ensuremath{_{n}}\ensuremath{^{neg}} \ensuremath{\oplus}{} N\ensuremath{_{n}}\ensuremath{^{mix}}
as \ensuremath{\Omega}{}-modules, where mixed vectors stay mixed or die. This
gives Q\ensuremath{_{n}} \ensuremath{\simeq}{} (Sp\ensuremath{^{n}}S/Sp\ensuremath{^{n-1}}S)\ensuremath{^{\ensuremath{\vee}{}2}} \ensuremath{\vee}{} M\ensuremath{_{n}} with M\ensuremath{_{n}} the Tor of
N\ensuremath{_{n}}\ensuremath{^{mix}}. Pirashvili's resolution K\ensuremath{_{\ensuremath{\ast}{}}}(t) {[}Pir00,
4.5{]} then gives a concrete complex. A basis element in
degree p is a \emph{leveled forest}: integer-labelled leaves
at level 0, internal levels 1, \ldots, p \ensuremath{-} 1 and a root,
with node counts n\ensuremath{_{1}} \textgreater{} \ensuremath{\cdots}{} \textgreater{} n\ensuremath{_{p}}
\textgreater{} 1 on levels 0, \ldots, p \ensuremath{-} 1. This is a chain
n\ensuremath{_{1}} \ensuremath{\to}{} \ensuremath{\cdots}{} \ensuremath{\to}{} n\ensuremath{_{p}} \ensuremath{\to}{} 1 in \ensuremath{\Omega}{} together with a vector of T\ensuremath{_{n\ensuremath{_{1}}}},
up to the actions of the \ensuremath{\Sigma}{}\ensuremath{_{n\ensuremath{_{i}}}}. Face j removes level j:
for j = 0 each level-1 node becomes a leaf labelled by the
sum of its leaves (0 if it has both signs), and for j \ensuremath{\ge}{} 1
the children of level-j nodes are attached to their
grandparents. The sign is (\ensuremath{-}1)\ensuremath{^{j}}. The E\ensuremath{^{1}} page of {[}Pir00,
Cor. 4.9{]} is E\ensuremath{^{1}}\ensuremath{_{p,q}} = \ensuremath{\oplus}{} H\ensuremath{_{q}}(Aut F; \ensuremath{\mathbb{F}}\ensuremath{_{3}}) over forests
F, and Aut F is the full automorphism group of the labelled
forest. It is a wreath product, not a Young subgroup: Lemma
4.9 of {[}Pir00{]} identifies \ensuremath{\Omega}{}(n, m)/\ensuremath{\Sigma}{}\ensuremath{_{m}} with ordered
blocks, which is harmless only in his range n \ensuremath{\le}{} l. Global
negation \ensuremath{\tau}{} acts on forests, and at p = 3 the sectors M\ensuremath{_{n}}\ensuremath{^{\ensuremath{\pm}{}}}
are the \ensuremath{\tau}{}-coinvariant and anti-invariant complexes.

\textbf{Lemma 4.15 (the rows).} For n \ensuremath{\le}{} 9 and any forest F:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  H\ensuremath{_{q}}(Aut F; \ensuremath{\mathbb{F}}\ensuremath{_{3}}) = 0 for q = 1, 2. Aut F is built from
  symmetric groups by products and wreath products, and none
  of these has a \ensuremath{\mathbb{Z}}/3 quotient or 3-torsion in H\ensuremath{_{2}}.
\item
  H\ensuremath{_{3}} and H\ensuremath{_{4}} have one basis vector for each \emph{site}, that
  is a node u together with a child type c occurring at
  least three times under u, counted up to automorphism. \ensuremath{\Sigma}{}\ensuremath{_{m}}
  has \ensuremath{\mathbb{F}}\ensuremath{_{3}}-homology \ensuremath{\mathbb{Z}}/3 in degrees 3 and 4 for 3 \ensuremath{\le}{} m \ensuremath{\le}{} 8, and
  wreath products add their base classes linearly below
  degree 6.
\item
  A face sends the class of a site to the class of the site
  it becomes. If face 0 dissolves leaf triples, the class
  goes to 0. If the face dissolves the copies of c, the
  class goes to \ensuremath{\Sigma}{}\ensuremath{_{d}} mult\ensuremath{_{d}}(c)\ensuremath{\cdot}{}(u, d), because a 3-cycle on
  three copies of c becomes a product of 3-cycles on their
  children and H\ensuremath{_{3}} is additive on products in this range.
\end{enumerate}

Rows 3 and 4 are therefore isomorphic complexes, and rows
0--4 determine \ensuremath{\mathbb{F}}\ensuremath{_{3}}-homology through degree 6.

\textbf{Lemma 4.16 (the rows at an odd prime p).} Let p be
odd and F any leveled labelled forest, with no bound on
n.~With \ensuremath{\mathbb{F}}\ensuremath{_{p}} coefficients:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  H\ensuremath{_{q}}(Aut F) = 0 for 0 \textless{} q \textless{} 2p \ensuremath{-} 3.
\item
  For q \ensuremath{\in}{} \{2p \ensuremath{-} 3, 2p \ensuremath{-} 2\}, H\ensuremath{_{q}}(Aut F) has one basis
  vector for each site, counted up to automorphism. A site
  is a node u together with a child type c that occurs at
  least p times under u.
\item
  A face sends the class of a site to the class of the site
  it becomes. If face 0 dissolves the repeated children of a
  site and they are leaves, the class goes to 0. If a face
  dissolves the copies of c into their children, the class
  goes to \ensuremath{\Sigma}{}\ensuremath{_{d}} mult\ensuremath{_{d}}(c)\ensuremath{\cdot}{}(u, d).
\end{enumerate}

Rows 1, \ldots, 2p \ensuremath{-} 4 therefore vanish, and rows 2p \ensuremath{-} 3 and
2p \ensuremath{-} 2 are isomorphic complexes spanned by sites. Rows 0, 2p
\ensuremath{-} 3 and 2p \ensuremath{-} 2 determine the \ensuremath{\mathbb{F}}\ensuremath{_{p}}-homology of M\ensuremath{_{n}} through
total degree 4p \ensuremath{-} 6, for every n: the next non-zero rows
have index \ensuremath{\ge}{} 4p \ensuremath{-} 6 and sit in columns \ensuremath{\ge}{} 1 (a mixed vector
has at least two leaves), so in total degree \ensuremath{\ge}{} 4p \ensuremath{-} 5, and
differentials only raise the row index. At p = 3 this is
Lemma 4.15 without the bound n \ensuremath{\le}{} 9.

\emph{Proof.} Aut F is the product, over the child types c
of the roots, of Aut(F\ensuremath{_{c}}) \ensuremath{\wr}{} \ensuremath{\Sigma}{}\ensuremath{_{m_c}}, where m\ensuremath{_{c}} is the
multiplicity of c.~Induct on depth. By Nakaoka, H\ensuremath{_{*}}(G \ensuremath{\wr}{}
\ensuremath{\Sigma}{}\ensuremath{_{m}}) \ensuremath{\cong}{} H\ensuremath{_{*}}(\ensuremath{\Sigma}{}\ensuremath{_{m}}; H\ensuremath{_{*}}(G)\ensuremath{^{\ensuremath{\otimes}{}m}}). By induction \ensuremath{\tilde{H}}\ensuremath{_{*}}(G)
is concentrated in degrees \ensuremath{\ge}{} 2p \ensuremath{-} 3. So in degrees
\textless{} 2(2p \ensuremath{-} 3) = 4p \ensuremath{-} 6, H\ensuremath{_{*}}(G)\ensuremath{^{\ensuremath{\otimes}{}m}} is \ensuremath{\mathbb{F}}\ensuremath{_{p}} in
degree 0 plus the permutation module
Ind\ensuremath{_{\ensuremath{\Sigma}{}_{m\ensuremath{-}1}}}\ensuremath{^{\ensuremath{\Sigma}{}_m}} \ensuremath{\tilde{H}}\ensuremath{_{*}}(G). Shapiro's lemma
gives H\ensuremath{_{*}}(\ensuremath{\Sigma}{}\ensuremath{_{m\ensuremath{-}1}}) \ensuremath{\otimes}{} \ensuremath{\tilde{H}}\ensuremath{_{*}}(G) for the second term. Its
positive-degree part again starts at 4p \ensuremath{-} 6. So below 4p \ensuremath{-}
6, H\ensuremath{_{*}}(G \ensuremath{\wr}{} \ensuremath{\Sigma}{}\ensuremath{_{m}}) = H\ensuremath{_{*}}(\ensuremath{\Sigma}{}\ensuremath{_{m}}) \ensuremath{\oplus}{} \ensuremath{\tilde{H}}\ensuremath{_{*}}(G). Below 4p \ensuremath{-} 6 the
mod-p homology of \ensuremath{\Sigma}{}\ensuremath{_{m}} is \ensuremath{\mathbb{F}}\ensuremath{_{p}} in degree 0, plus \ensuremath{\mathbb{F}}\ensuremath{_{p}} in
degrees 2p \ensuremath{-} 3 and 2p \ensuremath{-} 2 when m \ensuremath{\ge}{} p.~The next classes of
\ensuremath{\Sigma}{}\ensuremath{_{p}} are in degrees 4p \ensuremath{-} 5 and 4p \ensuremath{-} 4, and products need m \ensuremath{\ge}{}
2p and start at 4p \ensuremath{-} 6. The K\"unneth formula for the product
over c gives (1) and (2). For (3), a face that dissolves the
copies of c restricts the permutation action to the
block-diagonal map \ensuremath{\Sigma}{}\ensuremath{_{m}} \ensuremath{\to}{} \ensuremath{\Sigma}{}\ensuremath{_{m\ensuremath{\cdot}{}a}} on m blocks of a =
mult\ensuremath{_{d}}(c) points. That map factors through the diagonal
\ensuremath{\Sigma}{}\ensuremath{_{m}} \ensuremath{\to}{} \ensuremath{\Sigma}{}\ensuremath{_{m}}\ensuremath{^{\ensuremath{\times}{}a}}. The bottom classes are primitive
below degree 4p \ensuremath{-} 6, so the class goes to a times the bottom
class. Face 0 on a leaf site kills the \ensuremath{\Sigma}{}\ensuremath{_{m}} factor, because
the merged leaf has no symmetry. \ensuremath{\qedsymbol}{}

\textbf{Consequence for open problem 5.} For p \textless{} n
\textless{} 2p every site is a leaf site: a repeated
non-leaf child with both signs needs at least two leaves, so
p copies need n \ensuremath{\ge}{} 2p. The (p, p) forest ((\ensuremath{-}1, 1), \ldots,
(\ensuremath{-}1, 1)), with p identical blocks, is the first non-leaf
site, at n = 2p. It sits in rows 2p \ensuremath{-} 3 and 2p \ensuremath{-} 2, i.e.~in
total degrees 2p \ensuremath{-} 1 and 2p, the degrees Theorem 4.13
forces. Two inputs remain for a proof of ``the first
sign-cancellation p-torsion lies in M\ensuremath{_{2p}}\ensuremath{^{+}}'':

\begin{itemize}
\tightlist
\item
  the leaf-site row complexes are acyclic for n \textless{}
  2p in the + sector (true at p = 3 by Theorem 4.17);
\item
  row 0 has no + sector \ensuremath{\mathbb{F}}\ensuremath{_{p}}-homology in degrees 2p \ensuremath{-} 2 and
  2p \ensuremath{-} 1 for n \ensuremath{\le}{} 2p.
\end{itemize}

Both are finite computations at each p.~Neither has been
done beyond p = 3.

Checks of the model: the rational row 0 gives H\ensuremath{_{\ensuremath{\ast}{}}}(M\ensuremath{_{2}}; \ensuremath{\mathbb{Q}}) =
\ensuremath{\mathbb{Q}} in degree 1 (M\ensuremath{_{2}} = \ensuremath{\Sigma}{}S) and zero for M\ensuremath{_{3}}, M\ensuremath{_{4}}, M\ensuremath{_{5}}, as
rationality requires. On the unsigned layers Sp\ensuremath{^{n}}S/Sp\ensuremath{^{n-1}}S,
rows 3--4 give exactly one class in degrees 4 and 5 at n =
3, the Mitchell--Priddy classes of Proposition 4.10, and
nothing for 4 \ensuremath{\le}{} n \ensuremath{\le}{} 9 in degrees \ensuremath{\le}{} 7.

\textbf{Theorem 4.17 (the first odd sign-cancellation
torsion is at n = 6; computed).} With \ensuremath{\mathbb{F}}\ensuremath{_{3}} coefficients:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
n
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
row 0 (E\ensuremath{^{2}})
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
rows 3 and 4 (E\ensuremath{^{2}}, p \ensuremath{\le}{} 4)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
H\ensuremath{_{\ensuremath{\ast}{}}}(M\ensuremath{_{n}}\ensuremath{^{+}}) in degrees \ensuremath{\le}{} 6
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
H\ensuremath{_{\ensuremath{\ast}{}}}(M\ensuremath{_{n}}\ensuremath{^{-}}) in degrees \ensuremath{\le}{} 6
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
3, 4, 5 & 0 & 0 & 0 & 0 \\
6 & 0 & E\ensuremath{^{2}}\ensuremath{_{2,3}} = E\ensuremath{^{2}}\ensuremath{_{2,4}} = \ensuremath{\mathbb{F}}\ensuremath{_{3}} in the + sector & \ensuremath{\mathbb{F}}\ensuremath{_{3}}
in degrees 5 and 6, else 0 & 0 \\
7 & 0 & 0 & 0 & 0 \\
8 & 0 (+ sector, p \ensuremath{\le}{} 6) & 0 & 0 & rows 3--4 vanish \\
9 & not finished (run time) & 0 & rows 3--4 vanish & rows
3--4 vanish \\
\end{longtable}

The two classes at n = 6 survive to E\ensuremath{^{\ensuremath{\infty}{}}}. Rows 1 and 2
vanish and E\ensuremath{^{2}}\ensuremath{_{\ensuremath{\ast}{},0}} = 0, so no differential reaches
E\ensuremath{^{2}}\ensuremath{_{2,3}} or E\ensuremath{^{2}}\ensuremath{_{2,4}}, and their targets have p \ensuremath{\le}{} 0. So
M\ensuremath{_{n}}\ensuremath{^{+}} has no \ensuremath{\mathbb{F}}\ensuremath{_{3}}-homology through degree 6 for n \ensuremath{\in}{} \{4, 5, 7,
8\}, and H\ensuremath{_{5}}(M\ensuremath{_{6}}\ensuremath{^{+}}; \ensuremath{\mathbb{F}}\ensuremath{_{3}}) \ensuremath{\cong}{} H\ensuremath{_{6}}(M\ensuremath{_{6}}\ensuremath{^{+}}; \ensuremath{\mathbb{F}}\ensuremath{_{3}}) \ensuremath{\cong}{} \ensuremath{\mathbb{F}}\ensuremath{_{3}}. These are exactly
the classes forced by Theorem 4.13, in the forced degrees 2p
\ensuremath{-} 1 = 5 and 2p = 6 and in the forced sector (+). So n = n\ensuremath{'} =
6.

The degree-5 generator is the sum of two terms. The main
term is the diagonal 3-cycle on the forest ((\ensuremath{-}1, 1), (\ensuremath{-}1,
1), (\ensuremath{-}1, 1)): three identical blocks, each with one + and
one \ensuremath{-} entry, permuted by \ensuremath{\Sigma}{}\ensuremath{_{3}}. The correction term is a site
on the forest ((\ensuremath{-}1), (\ensuremath{-}1, \ensuremath{-}1, 1, 1, 1)). The main term is
the d = 3 summand of the Arone--Brantner branching rule for
the (3, 3) pattern, Ind from \ensuremath{\Sigma}{}\ensuremath{_{3}} of \ensuremath{\Sigma}{}\ensuremath{^{-1}}(S\ensuremath{^{1}})\ensuremath{^{\ensuremath{\wedge}{}3}} \ensuremath{\wedge}{}
\textbar \ensuremath{\Pi}{}\ensuremath{_{3}}\textbar\ensuremath{^{\ensuremath{\diamond}{}}}, so it is the class that heuristic
4.12 predicted.

\emph{Consequences.} (i) Conjecture 4.12 passes its decisive
test at p = 3. The only sign-cancellation 3-torsion in
layers 4--8 through degree 6 sits at n = 6 = 2p (at n = 9
rows 3--4 vanish, but row 0 is not finished), carried by the
(3, 3) pattern with d = 3. At n = 9 the patterns (1\ensuremath{^{3}}, \ensuremath{-}2\ensuremath{^{3}})
and (2\ensuremath{^{3}}, \ensuremath{-}1\ensuremath{^{3}}) contribute nothing to rows 3--4 through degree
6. So the rule ``p \ensuremath{\mid}{} gcd'' is necessary but not sufficient,
and the degrees grow with the block size. (ii) The killing
pattern in the colimit is now explicit: H\ensuremath{_{5}} and H\ensuremath{_{6}} of M\ensuremath{_{6}}\ensuremath{^{+}}
kill the + copies of the P\ensuremath{^{1}} and \ensuremath{\beta}{}P\ensuremath{^{1}} classes of F\ensuremath{_{3}} (Corollary
4.9). This gives a concrete test for Conjecture 4.24 at p =
3. (iii) The predicted generalisation is that the first
sign-cancellation p-torsion lies in M\ensuremath{_{2p}}\ensuremath{^{+}}, in degrees 2p \ensuremath{-} 1
and 2p, carried by the diagonal \ensuremath{\Sigma}{}\ensuremath{_{p}} on p blocks (\ensuremath{-}1, 1).

\textbf{Proposition 4.18 (the pushout correction is filtered
by the sign-cancellation layers).} Let W\ensuremath{_{n}} = B\ensuremath{_{\ensuremath{\iota}{}}}Sp\ensuremath{^{n}}(S \ensuremath{\vee}{} S) \ensuremath{\simeq}{}
Sp\ensuremath{^{n}}S \ensuremath{\vee}{} Sp\ensuremath{^{n}}S (Proposition 4.5) and C\ensuremath{_{n}} = cofib(W\ensuremath{_{n}} \ensuremath{\to}{} F\ensuremath{_{n}}). Then
F\ensuremath{_{n}} \ensuremath{\simeq}{} cofib(\ensuremath{\Sigma}{}\ensuremath{^{-1}}C\ensuremath{_{n}} \ensuremath{\to}{} Sp\ensuremath{^{n}}S \ensuremath{\vee}{} Sp\ensuremath{^{n}}S), which is the pushout form
of open problem 17 with C\ensuremath{_{n}} as the correction, and C\ensuremath{_{n}} has a
finite filtration with layers M\ensuremath{_{2}}, M\ensuremath{_{3}}, \ldots, M\ensuremath{_{n}}.

\emph{Proof.} Both sides are filtered by norm, and the
difference map respects the filtrations. On layer k, the
cross-effect map sends pure pairs (p, 0) and (0, q)
isomorphically onto N\ensuremath{_{k}}\ensuremath{^{pos}} and N\ensuremath{_{k}}\ensuremath{^{neg}}, and
sends mixed pairs to N\ensuremath{_{k}}\ensuremath{^{mix}} or to 0. B\ensuremath{_{\ensuremath{\iota}{}}} of the
mixed-pair part of the source layer is contractible, because
B\ensuremath{_{\ensuremath{\iota}{}}}Sp\ensuremath{^{k}}(S \ensuremath{\vee}{} S) \ensuremath{\simeq}{} Sp\ensuremath{^{k}}S \ensuremath{\vee}{} Sp\ensuremath{^{k}}S has no cross term (Proposition
4.5(2)). So the cofibre on layer k is M\ensuremath{_{k}}, and M\ensuremath{_{1}} = 0. \ensuremath{\qedsymbol}{}

A caution for computations: on full modules, unlike the
layers, face 0 of the forest complex must be taken with the
cross-effect inclusion--exclusion. The face is the sum over
subsets S of leaves meeting every block, with sign
(\ensuremath{-}1)\ensuremath{^{n\ensuremath{_{1}}\ensuremath{-}\textbar S\textbar}}. On a layer every S \ensuremath{\neq}{} all
lowers the norm, so only S = all survives there, as used
above.

\emph{Consequences.}

\begin{itemize}
\tightlist
\item
  n = 2, 3. C\ensuremath{_{2}} = M\ensuremath{_{2}} = \ensuremath{\Sigma}{}S, and M\ensuremath{_{3}} vanishes in the computed
  range. This recovers Theorems 4.2 and 4.6, the gluing
  along S.
\item
  n = 4 (the next pushout). C\ensuremath{_{4}} is an extension of M\ensuremath{_{4}} by \ensuremath{\Sigma}{}S.
  Rationally, and 3-locally through degree 6, M\ensuremath{_{4}} vanishes
  (Theorem 4.17), so there F\ensuremath{_{4}} \ensuremath{\simeq}{} Sp\ensuremath{^{4}}S \ensuremath{\cup}{}\ensuremath{_{S}} Sp\ensuremath{^{4}}S. At p \ensuremath{\ge}{} 5
  there are no sites at n = 4 (Lemma 4.16), so M\ensuremath{_{4}} is
  p-locally the row-0 complex; whether that complex has
  p-torsion is not computed. The known difference from n = 3
  is 2-primary.

  \begin{itemize}
  \tightlist
  \item
    Since the Sp\ensuremath{^{4}} layer starts in degree 4 (Proposition
    4.10), the \ensuremath{\mathbb{F}}\ensuremath{_{2}} class of layer 4 in degree 3 (\S{}4.3) lies
    in M\ensuremath{_{4}}.
  \item
    Compare \ensuremath{\mathbb{F}}\ensuremath{_{2}}-Betti numbers in degrees 0--3: 2, 0, 2, 2 for
    W\ensuremath{_{4}} and 1, 0, 1, 1 for F\ensuremath{_{4}}. So H\ensuremath{_{3}}(C\ensuremath{_{4}}; \ensuremath{\mathbb{F}}\ensuremath{_{2}}) maps onto the
    line through u\ensuremath{_{+}} + u\ensuremath{_{-}}, which identifies u\ensuremath{_{+}} and u\ensuremath{_{-}}. C\ensuremath{_{4}}
    also needs a degree-4 class to absorb one of the two
    degree-3 classes of W\ensuremath{_{4}}.
  \item
    So, 2-locally through degree 3, F\ensuremath{_{4}} is Sp\ensuremath{^{4}}S \ensuremath{\cup}{}\ensuremath{_{S}} Sp\ensuremath{^{4}}S
    with a 3-cell attached along the \ensuremath{\mathbb{Z}}/2 in \ensuremath{\pi}{}\ensuremath{_{2}} that \ensuremath{\eta}{} \ensuremath{\in}{} \ensuremath{\pi}{}\ensuremath{_{1}}S
    produces by Mayer--Vietoris (as in Corollary 4.3).
  \item
    Pinning the degree-4 class needs H\ensuremath{_{4}}(M\ensuremath{_{4}}; \ensuremath{\mathbb{F}}\ensuremath{_{2}}), that is,
    the mod-2 rows of Lemma 4.15.
  \end{itemize}
\item
  Odd primes. 3-locally through degree 6, C\ensuremath{_{n}} \ensuremath{\simeq}{} \ensuremath{\Sigma}{}S for n \ensuremath{\le}{} 5,
  and for 6 \ensuremath{\le}{} n \ensuremath{\le}{} 8, C\ensuremath{_{n}} \ensuremath{\simeq}{} \ensuremath{\Sigma}{}S plus the two classes of M\ensuremath{_{6}}\ensuremath{^{+}} in
  degrees 5 and 6. Their boundary in W\ensuremath{_{n}} hits the +
  combinations of the P\ensuremath{^{1}} and \ensuremath{\beta}{}P\ensuremath{^{1}} classes of the two Sp\ensuremath{^{n}}S
  copies. So the odd-primary part of the correction K\ensuremath{_{n}} first
  appears at n = 6 and is exactly M\ensuremath{_{6}}\ensuremath{^{+}}. This matches
  Corollary 4.14 and Theorem 4.17.
\end{itemize}

\hypertarget{odd-primes-and-the-dowling-lattice}{%
\subsection{4.5 Odd primes and the Dowling
lattice}\label{odd-primes-and-the-dowling-lattice}}

The evidence for Conjecture 4.11 reduced the odd-primary
question to a signed analogue of the Arone--Dwyer--Lesh
vanishing theorem, with the type-B partition lattice in
place of \ensuremath{\Pi}{}\ensuremath{_{n}}. The character theory of that lattice is in
Hanlon {[}Han84{]}. Combined with a machine computation, it
settles the question at the level of fixed points for n \ensuremath{\le}{} 6.

Let Q\ensuremath{_{n}} = Q\ensuremath{_{n}}(\ensuremath{\mu}{}\ensuremath{_{2}}) be the Dowling lattice of rank n over \ensuremath{\mu}{}\ensuremath{_{2}} =
\{\ensuremath{\pm}{}1\}: the intersection lattice of the arrangement x\ensuremath{_{i}} =
\ensuremath{\pm}{}x\ensuremath{_{j}}, x\ensuremath{_{i}} = 0 in \ensuremath{\mathbb{C}}\ensuremath{^{n}}. Its elements are a zero set S \ensuremath{\subseteq}{} {[}n{]}
together with a signed partition of {[}n{]} \ensuremath{\setminus}{} S. It is
geometric of rank n with characteristic polynomial \ensuremath{\prod}{}\ensuremath{_{i=0}}\ensuremath{^{n-1}}
(\ensuremath{\lambda}{} \ensuremath{-} 1 \ensuremath{-} 2i) {[}Dow73{]}, so its proper part \ensuremath{\bar{Q}}\ensuremath{_{n}} is a wedge
of (2n\ensuremath{-}1)!! spheres of dimension n \ensuremath{-} 2. The hyperoctahedral
group B\ensuremath{_{n}} = C\ensuremath{_{2}} \ensuremath{\wr}{} \ensuremath{\Sigma}{}\ensuremath{_{n}} acts on it. Let \ensuremath{\beta}{}\ensuremath{_{n}} be the character on
the top homology. A cycle of a signed permutation is
positive or negative according to the product of the signs
around it, and a(l), b(l) are the cycle-index variables of
positive and negative l-cycles.

Proposition 4.19 (Hanlon {[}Han84, Example 3.2, Theorem
3.3{]}). Summed over n, (1/\textbar B\ensuremath{_{n}}\textbar) \ensuremath{\Sigma}{} \ensuremath{\beta}{}\ensuremath{_{n}}(\ensuremath{\sigma}{}) Z(\ensuremath{\sigma}{})
= (1 \ensuremath{-} a(1))\ensuremath{^{\ensuremath{-}1/2}} \ensuremath{\cdot}{} (1 \ensuremath{-} b(1))\ensuremath{^{\ensuremath{-}1/2}} \ensuremath{\cdot}{} \ensuremath{\prod}{} over \ensuremath{\alpha}{} \ensuremath{\ge}{} 1
of (1 + a(2\ensuremath{^{\ensuremath{\alpha}{}}}))\ensuremath{^{2^(\ensuremath{-}\ensuremath{\alpha}{}\ensuremath{-}1)}} \ensuremath{\cdot}{} (1 +
b(2\ensuremath{^{\ensuremath{\alpha}{}}}))\ensuremath{^{\ensuremath{-}2^(\ensuremath{-}\ensuremath{\alpha}{}\ensuremath{-}1)}}. Consequently:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \ensuremath{\beta}{}\ensuremath{_{n}}(\ensuremath{\sigma}{}) = 0 unless every cycle of \ensuremath{\sigma}{} has length a power of 2
  (lengths may differ, and 1 counts);
\item
  the trivial representation occurs exactly once in \ensuremath{\beta}{}\ensuremath{_{n}};
\item
  the global negation \ensuremath{-}1 \ensuremath{\in}{} B\ensuremath{_{n}} acts trivially on Q\ensuremath{_{n}}, so
  \ensuremath{\beta}{}\ensuremath{_{n}}(\ensuremath{-}\ensuremath{\sigma}{}) = \ensuremath{\beta}{}\ensuremath{_{n}}(\ensuremath{\sigma}{}).
\end{enumerate}

The first statement is where types A and B part. In type A,
\ensuremath{\mu}{}(\ensuremath{\Pi}{}\ensuremath{_{n}}\ensuremath{^{\ensuremath{\sigma}{}}}) \ensuremath{\neq}{} 0 exactly when all cycles of \ensuremath{\sigma}{} have one common
squarefree length d, and then \ensuremath{\mu}{} = \ensuremath{\mu}{}(d)(\ensuremath{-}1)\ensuremath{^{m\ensuremath{-}1}}(m\ensuremath{-}1)!
d\ensuremath{^{m\ensuremath{-}1}} for m cycles {[}Han81, Thm 4; Han84, Thm 2.4{]}.
So a p-cycle acting on \ensuremath{\Pi}{}\ensuremath{_{p}} has non-zero Lefschetz number,
and this is the source of the p-torsion in Sp\ensuremath{^{p}} S. In
type B every element of odd prime order has trace 0,
whatever its cycle type.

Machine check. Expanding the cycle index gives dim \ensuremath{\beta}{}\ensuremath{_{n}} =
(2n\ensuremath{-}1)!! and \ensuremath{\langle}{}\ensuremath{\beta}{}\ensuremath{_{n}}, 1\ensuremath{\rangle}{} = 1 for n \ensuremath{\le}{} 6. We also built Q\ensuremath{_{n}}
directly as a poset, with 6, 24 and 116 elements for n = 2,
3, 4 (the Dowling numbers). At n = 4 the reduced Euler
characteristics of the fixed subposets of (12), (12)(34),
(1234) and (123) are 3, \ensuremath{-}3, 1 and 0, matching \ensuremath{\beta}{}\ensuremath{_{n}}. Values of
\ensuremath{\beta}{}\ensuremath{_{n}} on unsigned permutations:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
n
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
cycle types with \ensuremath{\beta}{}\ensuremath{_{n}} \ensuremath{\neq}{} 0 (value)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\ensuremath{\beta}{}\ensuremath{_{n}} = 0 on
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
4 & 1\ensuremath{^{4}} (105), 21\ensuremath{^{2}} (3), 2\ensuremath{^{2}} (\ensuremath{-}3), 4 (1) & 31 \\
5 & 1\ensuremath{^{5}} (945), 21\ensuremath{^{3}} (15), 2\ensuremath{^{2}}1 (\ensuremath{-}3), 41 (1) & 5, 32, 31\ensuremath{^{2}} \\
6 & 1\ensuremath{^{6}} (10395), 21\ensuremath{^{4}} (105), 2\ensuremath{^{2}}1\ensuremath{^{2}} (\ensuremath{-}9), 2\ensuremath{^{3}} (21), 41\ensuremath{^{2}} (3), 42
(1) & 6, 51, 3\ensuremath{^{2}}, 321, 31\ensuremath{^{3}} \\
\end{longtable}

Proposition 4.20 (computed, n \ensuremath{\le}{} 6). For every odd prime p
and every non-trivial p-subgroup P \ensuremath{\le}{} B\ensuremath{_{n}} with n \ensuremath{\le}{} 6, the
fixed subposet (\ensuremath{\bar{Q}}\ensuremath{_{n}})\ensuremath{^{P}} has zero reduced \ensuremath{\mathbb{F}}\ensuremath{_{p}}-homology. The
subgroups checked are \ensuremath{\langle}{}(123)\ensuremath{\rangle}{} for n = 3, \ldots, 6,
\ensuremath{\langle}{}(123)(456)\ensuremath{\rangle}{}, the Sylow 3-subgroup \ensuremath{\langle}{}(123), (456)\ensuremath{\rangle}{} of B\ensuremath{_{6}}, and
\ensuremath{\langle}{}(12345)\ensuremath{\rangle}{} for n = 5, 6. An element of odd order in B\ensuremath{_{n}} has
positive cycles, so it is conjugate to an unsigned
permutation, and these subgroups cover every non-trivial odd
p-subgroup up to conjugacy for n \ensuremath{\le}{} 6.

\textbf{Proposition 4.21 (reduction to fixed-point-free
actions).} Let p be odd and P \ensuremath{\le}{} \ensuremath{\Sigma}{}\ensuremath{_{n}} \ensuremath{\le}{} B\ensuremath{_{n}} a non-trivial
p-group. Suppose that for every P-invariant subset Z \ensuremath{\subseteq}{}
{[}n{]} on which P acts non-trivially and without fixed
points, the fixed subposet \ensuremath{\bar{Q}}\ensuremath{_{Z}}\ensuremath{^{P}} is contractible
(respectively \ensuremath{\mathbb{F}}\ensuremath{_{p}}-acyclic). Then \ensuremath{\bar{Q}}\ensuremath{_{n}}\ensuremath{^{P}} is contractible
(respectively \ensuremath{\mathbb{F}}\ensuremath{_{p}}-acyclic).

\emph{Proof.} By induction on n; the fixed-point-free case
is the hypothesis. Suppose P fixes i \ensuremath{\in}{} {[}n{]}. The fixed
points L = Q\ensuremath{_{n}}\ensuremath{^{P}} form a sublattice, and the atom a = (zero
set \{i\}) lies in it. An element y \ensuremath{\in}{} L is a complement of a
exactly when i is not in the zero set of y and y \ensuremath{\vee}{} a = \ensuremath{\hat{1}}.
That means y has a single signed block B \ensuremath{\ni}{} i and zero set
{[}n{]} \ensuremath{\setminus}{} B. These complements are coatoms, so they form an
antichain, and the homotopy complementation formula
{[}BW83{]} gives \ensuremath{\bar{L}} \ensuremath{\simeq}{} \ensuremath{\bigvee}{}\ensuremath{_{y}} \ensuremath{\Sigma}{} (\ensuremath{\hat{0}}, y)\ensuremath{_{L}}. The interval {[}\ensuremath{\hat{0}},
y{]} of Q\ensuremath{_{n}} is Q\ensuremath{_{Z}} \ensuremath{\times}{} \ensuremath{\Pi}{}\ensuremath{_{B}} with Z = {[}n{]} \ensuremath{\setminus}{} B, because the
signs on B are fixed by y. So {[}\ensuremath{\hat{0}}, y{]}\ensuremath{_{L}} = Q\ensuremath{_{Z}}\ensuremath{^{P}} \ensuremath{\times}{}
\ensuremath{\Pi}{}\ensuremath{_{B}}\ensuremath{^{P}}, and its proper part is \ensuremath{\Sigma}{}(\ensuremath{\bar{Q}}\ensuremath{_{Z}}\ensuremath{^{P}} \ensuremath{\ast}{} \ensuremath{\bar{\Pi}}\ensuremath{_{B}}\ensuremath{^{P}})
(Walker's equivariant homeomorphism, as stated in {[}Wac07,
\S{}5.1{]}). If P moves a point of B, it acts on B
non-trivially with the fixed point i, so it does not act
freely and \ensuremath{\bar{\Pi}}\ensuremath{_{B}}\ensuremath{^{P}} is contractible {[}AB21, Cor. 6.8{]};
the summand is then contractible. Otherwise P fixes B
pointwise and acts non-trivially on the smaller set Z, and
induction applies to \ensuremath{\bar{Q}}\ensuremath{_{Z}}\ensuremath{^{P}}. Since p is odd, a
P-invariant signed block has P-invariant signs, so no sign
twist occurs. \ensuremath{\qedsymbol}{}

\textbf{Corollary 4.22.} For n \ensuremath{\le}{} 11 the fixed points of
every non-trivial odd p-subgroup of B\ensuremath{_{n}} on \ensuremath{\bar{Q}}\ensuremath{_{n}} are
contractible. \emph{Proof.} A fixed-point-free action of an
odd p-group on at most 11 points has \textbar Z\textbar{} \ensuremath{\in}{}
\{3, 6, 9\} for p = 3, \{5, 10\} for p = 5, \{7\} for p = 7
and \{11\} for p = 11. For a p-cycle on p points the fixed
proper part is the single element ``one block, constant
signs'', so it is a point. The remaining cases were checked
by machine (Appendix A): all 37 fixed-point-free subgroups
of a Sylow 3-subgroup of \ensuremath{\Sigma}{}\ensuremath{_{9}}, \ensuremath{\langle}{}(123)(456)\ensuremath{\rangle}{} and \ensuremath{\langle}{}(123), (456)\ensuremath{\rangle}{}
on 6 points, and \ensuremath{\langle}{}(1\ldots5)(6\ldots10)\ensuremath{\rangle}{} and \ensuremath{\langle}{}(1\ldots5),
(6\ldots10)\ensuremath{\rangle}{} on 10 points. In every case the Stong core of
the fixed proper part is a point {[}Sto66{]}. Odd-order
subgroups of B\ensuremath{_{n}} are conjugate into \ensuremath{\Sigma}{}\ensuremath{_{n}} by Schur--Zassenhaus,
as in Proposition 4.20. \ensuremath{\qedsymbol}{}

\textbf{Theorem 4.23 (odd-order fixed points are
contractible).} Let G \ensuremath{\le}{} B\ensuremath{_{n}} be a group of odd order that acts
non-trivially on {[}n{]}. Then the fixed subposet \ensuremath{\bar{Q}}\ensuremath{_{n}}\ensuremath{^{G}} is
contractible. In particular the fixed points of every
non-trivial odd p-subgroup are \ensuremath{\mathbb{F}}\ensuremath{_{p}}-acyclic, for every n.

\emph{Proof.} By Schur--Zassenhaus, as in Proposition 4.20,
we may take G \ensuremath{\le}{} \ensuremath{\Sigma}{}\ensuremath{_{n}}. Since G acts by lattice automorphisms, L
= Q\ensuremath{_{n}}\ensuremath{^{G}} is a sublattice of Q\ensuremath{_{n}}.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  \emph{The coatoms of L.} Let x \textless{} \ensuremath{\hat{1}} in L. Then x
  has at least one non-zero signed block. Merge all of them
  into one block B = {[}n{]} \ensuremath{\setminus}{} Z\ensuremath{_{x}}, and give each old block
  the signs of x, multiplied by a constant on each G-orbit
  of blocks so that the result is G-invariant. That is
  possible because G has odd order: a G-invariant signed
  block (B, \ensuremath{\varepsilon}{}) is fixed only up to a global sign, and g \ensuremath{\mapsto}{}
  (that sign) is a homomorphism G \ensuremath{\to}{} \{\ensuremath{\pm}{}1\}, which must be
  trivial. So x \ensuremath{\le}{} (Z\ensuremath{_{x}}, B, \ensuremath{\varepsilon}{}) \textless{} \ensuremath{\hat{1}}, and every
  coatom of L has the form c = (S, B, \ensuremath{\varepsilon}{}): a G-invariant zero
  set S, the complementary block B \ensuremath{\neq}{} \ensuremath{\varnothing}{}, and signs \ensuremath{\varepsilon}{} on B
  with \ensuremath{\varepsilon}{}(gx) = \ensuremath{\varepsilon}{}(x) for all g \ensuremath{\in}{} G.
\item
  \emph{A common lower bound.} Let m\ensuremath{_{0}} be the element with
  empty zero set whose blocks are the G-orbits of {[}n{]},
  each with constant signs. It is G-fixed, and m\ensuremath{_{0}} \ensuremath{\neq}{} \ensuremath{\hat{0}}
  because some orbit has two or more points. Every orbit O
  lies inside S or inside B, because both are G-invariant.
  If O \ensuremath{\subseteq}{} B, then \ensuremath{\varepsilon}{} is constant on O by (a). So m\ensuremath{_{0}} \ensuremath{\le}{} c for
  every coatom c.
\item
  By Rota's crosscut theorem, \ensuremath{\bar{L}} is homotopy equivalent to
  the complex whose faces are the sets of coatoms with meet
  \ensuremath{\neq}{} \ensuremath{\hat{0}} {[}Wac07, Ex. 5.2.7(c){]}. By (b) that complex is a
  full simplex, so \ensuremath{\bar{L}} is contractible. \ensuremath{\qedsymbol}{}
\end{enumerate}

The hypothesis that G has odd order is used only in (a), and
it is needed. For \ensuremath{\langle}{}(12)\ensuremath{\rangle}{} \ensuremath{\subset}{} B\ensuremath{_{2}} and \ensuremath{\langle}{}(12)(34)\ensuremath{\rangle}{} \ensuremath{\subset}{} B\ensuremath{_{4}}, a
computer search finds no proper element below all coatoms.
That matches the non-acyclic mod-2 Betti numbers listed
below. The proof works for any G \ensuremath{\le}{} B\ensuremath{_{n}} with no subgroup of
index 2. Proposition 4.21 and Corollary 4.22 are now special
cases. Their machine checks (Appendix A) confirm the theorem
independently: in each case the element m\ensuremath{_{0}} is the first
element found below all coatoms (crosscut\ensuremath{_{test}}.py).

At p = 2 the fixed points are not acyclic. The reduced mod-2
Betti numbers, from degree 0 upwards, are:

\begin{itemize}
\tightlist
\item
  1 for \ensuremath{\langle}{}(12)\ensuremath{\rangle}{} \ensuremath{\subset}{} B\ensuremath{_{2}};
\item
  0, 4, 1 for \ensuremath{\langle}{}(12)(34)\ensuremath{\rangle}{} \ensuremath{\subset}{} B\ensuremath{_{4}};
\item
  0, 3 for the regular Klein group V\ensuremath{_{4}} \ensuremath{\subset}{} \ensuremath{\Sigma}{}\ensuremath{_{4}};
\item
  0, 0, 1 for the Young subgroup \ensuremath{\langle}{}(12), (34)\ensuremath{\rangle}{};
\item
  0, 0, 32, 12, 1 for \ensuremath{\langle}{}(12)(34)(56)\ensuremath{\rangle}{} \ensuremath{\subset}{} B\ensuremath{_{6}};
\item
  0, 0, 1, 0 for \ensuremath{\langle}{}(1234)(56)\ensuremath{\rangle}{} \ensuremath{\subset}{} B\ensuremath{_{6}}.
\end{itemize}

Consequence for Conjectures 4.11 and 4.12. By a theorem
going back to Quillen, Brown and Webb {[}Web87, Web91{]}
(Webb's projectivity theorem: the Steinberg complex is
G-chain homotopic to a direct summand that is a complex of
projective \ensuremath{\mathbb{Z}}\ensuremath{_{p}}G-modules, as stated in Grodal, Higher limits
via subgroup complexes, Ann. of Math. 155 (2002), Thm 5.1;
the Euler-characteristic form is {[}Web87, Thm A{]}), if
X\ensuremath{^{P}} is \ensuremath{\mathbb{F}}\ensuremath{_{p}}-acyclic for every non-trivial p-subgroup P,
then the reduced chains of X are, p-locally, homotopy
equivalent to a complex of projective \ensuremath{\mathbb{Z}}\ensuremath{_{(p)}}G-modules. For the
Cohen--Macaulay complex \ensuremath{\bar{Q}}\ensuremath{_{n}} this makes the top homology a
projective \ensuremath{\mathbb{Z}}\ensuremath{_{(p)}}B\ensuremath{_{n}}-module. Its restriction to \ensuremath{\Sigma}{}\ensuremath{_{n}} \ensuremath{\times}{} C\ensuremath{_{2}} and to
every Young subgroup \ensuremath{\Sigma}{}\ensuremath{_{a}} \ensuremath{\times}{} \ensuremath{\Sigma}{}\ensuremath{_{b}} is then projective too, so
H\ensuremath{_{i}}(H; \ensuremath{\tilde{H}} \ensuremath{\otimes}{} V) = 0 for i \textgreater{} 0, p odd and any
\ensuremath{\mathbb{Z}}\ensuremath{_{(p)}}-free V. Suppose M\ensuremath{_{n}} is assembled, as in the type-A case,
from the Borel or Bredon homology of these groups with
coefficients in the top homology of \ensuremath{\bar{Q}}\ensuremath{_{n}} (the Dowling model).
Then M\ensuremath{_{n}} has no odd-primary torsion, now for every n by
Theorem 4.23. But Theorem 4.13 shows that some M\ensuremath{_{n}} does have
3-torsion, so the Dowling model, in this form, is refuted:
the odd torsion must enter through the coefficients or
through the r \ensuremath{-} s values that Q\ensuremath{_{n}} does not record (caveat
(ii) below). The model would side with Conjecture 4.11,
against the (3, 3)-class that the Young-subgroup heuristic
4.12 predicts at n = 6; Theorem 4.13 decides the other way.
The heuristic counted the type-A complex restricted to \ensuremath{\Sigma}{}\ensuremath{_{3}} \ensuremath{\times}{}
\ensuremath{\Sigma}{}\ensuremath{_{3}}, where a 3-element does have non-zero Lefschetz number.

Two caveats. (i) By Proposition 4.19(3), \ensuremath{-}1 acts trivially
on Q\ensuremath{_{n}}, so the lattice sees only \ensuremath{\Sigma}{}\ensuremath{_{n}}. The exchange of u\ensuremath{_{+}} and
u\ensuremath{_{-}} (Theorem 4.2) must enter through the coefficients. (ii)
The Dowling model is a hypothesis. The lattice fits the
sign-homogeneous blocks and the cancelling zero block, but a
block with r plus-entries and s minus-entries has value r \ensuremath{-}
s, which Q\ensuremath{_{n}} does not record. The layer-6 test has since been
run mod 3 through degree 6 (Theorem 4.17): it finds the (3,
3) class, so the Dowling model in this form is refuted.

By Theorem 4.23, for every n and every odd prime p the fixed
points of every non-trivial p-subgroup of B\ensuremath{_{n}} on \ensuremath{\bar{Q}}\ensuremath{_{n}} are
\ensuremath{\mathbb{F}}\ensuremath{_{p}}-acyclic, so at odd primes the top homology of the
type-B partition complex is a projective module. Proposition
4.19(1) is the Euler-characteristic shadow of this
statement.

The type-B Lie representation. Stanley conjectured that \ensuremath{\beta}{}\ensuremath{_{n}}
is the sign twist of the character \ensuremath{\psi}{}\ensuremath{_{n}} induced from the
centralisers of the elements of B\ensuremath{_{n}} with no eigenvalue 1, by
analogy with his type-A theorem that the top homology of \ensuremath{\Pi}{}\ensuremath{_{n}}
is sign \ensuremath{\otimes}{} Ind from C\ensuremath{_{n}} of a faithful character. Hanlon shows
that this is false and that instead \ensuremath{\beta}{} \ensuremath{\ast}{} (sign \ensuremath{\psi}{}) = \ensuremath{\rho}{}, the
regular representation, in the induction ring {[}Han84, Thm
3.6{]}. A stable-building model of M\ensuremath{_{n}} (Section 4.6) should
therefore use \ensuremath{\beta}{}\ensuremath{_{n}} itself, not a representation induced from a
Coxeter element.

\hypertarget{towards-a-signed-whitehead-theorem}{%
\subsection{4.6 Towards a signed Whitehead
theorem}\label{towards-a-signed-whitehead-theorem}}

The Whitehead conjecture, proved by Kuhn and Priddy
{[}KP85{]}, says that p-locally the maps \ensuremath{\pi}{}\ensuremath{_{q}}(Sp\ensuremath{^{p^k}}
S) \ensuremath{\to}{} \ensuremath{\pi}{}\ensuremath{_{q}}(Sp\ensuremath{^{p^(k+1)}} S) vanish for q \textgreater{}
0 {[}Kuh15, \S{}1.4{]}. The proof runs through four
ingredients:

\begin{itemize}
\tightlist
\item
  the cofibre D(k) of the p-fold diagonal Sp\ensuremath{^{p^(k\ensuremath{-}1)}}
  S \ensuremath{\to}{} Sp\ensuremath{^{p^k}} S, which defines Kuhn--Priddy's
  auxiliary complex {[}AL10, \S{}1{]}. It is not the filtration
  layer: L(k) = \ensuremath{\Sigma}{}\ensuremath{^{\ensuremath{-}k}} Sp\ensuremath{^{p^k}}/Sp\ensuremath{^{p^(k\ensuremath{-}1)}}
  is the cofibre of the inclusion {[}Kuh15, \S{}1.4{]};
\item
  the spectra M(k) = \ensuremath{\Sigma}{}\ensuremath{^{\ensuremath{-}k}} D(k)/D(k\ensuremath{-}1) \ensuremath{\simeq}{} L(k) \ensuremath{\vee}{} L(k\ensuremath{-}1);
\item
  the fact that M(k) is the Steinberg summand of
  \ensuremath{\Sigma}{}\ensuremath{^{\ensuremath{\infty}{}}}B(\ensuremath{\mathbb{Z}}/p)\ensuremath{^{k}}\ensuremath{_{+}}, hence projective in Kuhn's sense
  {[}AL10, \S{}1{]}; L(k) itself is a Steinberg summand of a
  Thom spectrum {[}MP83{]};
\item
  a contracting homotopy of the resulting chain complex
  {[}AL10, \S{}2{]}.
\end{itemize}

Multiplication by p, x \ensuremath{\mapsto}{} px, is a \ensuremath{\Gamma}{}-map \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{^{p^(k\ensuremath{-}1)}} \ensuremath{\to}{}
\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{^{p^k}}, so each of these has a signed counterpart.

Conjecture 4.24 (signed Whitehead). p-locally,
\ensuremath{\pi}{}\ensuremath{_{q}}(B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{^{p^k}}) \ensuremath{\to}{} \ensuremath{\pi}{}\ensuremath{_{q}}(B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{^{p^(k+1)}}),
induced by the inclusion \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{^{p^k}} \ensuremath{\subset}{}
\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{^{p^(k+1)}}, is zero for q \textgreater{} 0. As in
Kuhn--Priddy, the vanishing maps are the filtration
inclusions; \ensuremath{\times}{}p is a different \ensuremath{\Gamma}{}-map between the same balls.

\textbf{Two tools for Conjecture 4.24.} (i) \emph{Rigidity.}
Kuhn's 2014 proof avoids explicit chain-level work. It shows
that {[}L(k+1), L(k){]} \ensuremath{\cong}{} \ensuremath{\mathbb{Z}}\ensuremath{_{p}} and {[}L(k+2), L(k){]} = 0,
using the Segal conjecture for elementary abelian groups, so
every connecting map is determined up to a unit. Then d\ensuremath{_{k}}
s\ensuremath{_{k}} + s\ensuremath{^{k\ensuremath{-}1}} d\ensuremath{^{k\ensuremath{-}1}} is an equivalence as soon as d\ensuremath{_{k}}
and s\ensuremath{_{k}} are non-zero on the bottom homology primitive
{[}Kuh15, Thm 1.1, Rem. 1.8{]}. A signed proof along these
lines needs the layers of B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{^{p^k}} identified as
Steinberg summands, and the analogous groups of maps
computed. (ii) \emph{Augmented \ensuremath{\Gamma}{}-spaces.} Arone--Lesh filter
any \ensuremath{\Gamma}{}-space F that comes with a natural map \ensuremath{\varepsilon}{} : F \ensuremath{\to}{} Sp\ensuremath{^{\ensuremath{\infty}{}}}
(with \ensuremath{\varepsilon}{}\ensuremath{^{-1}}(Sp\ensuremath{^{0}}) = \ensuremath{\ast}{}) by pulling back the symmetric-power
filtration {[}AL10, Def. 3.3{]}. Their strong pushout
results (Props. 3.23, 3.28) then compare filtrations. The
\ensuremath{\|}HZ\ensuremath{\|} balls do not fit this framework directly: the \ensuremath{\ell}{}\ensuremath{^{1}} norm
is only subadditive, so x \ensuremath{\mapsto}{} \ensuremath{\Sigma}{}\textbar x\ensuremath{_{i}}\textbar{[}i{]} is
not natural for pointed maps that merge coordinates. That is
the tolerant structure again, and it marks where a signed
proof must differ from the unsigned one.

\textbf{Conjecture 4.24 at odd primes, after the sign
splitting.} At an odd prime, Conjecture 4.24 splits into a
statement for F\ensuremath{^{-}} and one for F\ensuremath{^{+}} (\S{}4.4, after Theorem 4.13).

\begin{itemize}
\tightlist
\item
  \emph{The F\ensuremath{^{-}} half.} F\ensuremath{^{-}} runs from S = F\ensuremath{_{1}}\ensuremath{^{-}} to HZ, with the
  same symmetric-power layers as Sp\ensuremath{^{\ensuremath{\ast}{}}}S. If F\ensuremath{_{n}}\ensuremath{^{-}} \ensuremath{\simeq}{} Sp\ensuremath{^{n}}S
  compatibly, this half is the Whitehead conjecture itself
  {[}KP85; Kuh15, Thm 1.7{]}.
\item
  \emph{The F\ensuremath{^{+}} half.} F\ensuremath{^{+}} runs from F\ensuremath{_{1}}\ensuremath{^{+}} \ensuremath{\simeq}{} S (the diagonal
  copy in S \ensuremath{\vee}{} S, killed at n = 2 by M\ensuremath{_{2}} = \ensuremath{\Sigma}{}S) to \ensuremath{\ast}{}, with
  layers (Sp\ensuremath{^{n}}S/Sp\ensuremath{^{n-1}}S)\ensuremath{^{+}} and M\ensuremath{_{n}}\ensuremath{^{+}}. Conjecture 4.24 for F\ensuremath{^{+}} says
  every class of F\ensuremath{^{+}}\ensuremath{_{p^k}} dies by stage p\ensuremath{^{k+1}}.
  Since the colimit is \ensuremath{\ast}{}, this is the statement that the
  spectral sequence of the F\ensuremath{^{+}} filtration is exact already at
  E\ensuremath{^{2}}, i.e.~its d\ensuremath{^{1}}-complex is exact.
\end{itemize}

Kuhn's rigidity theorem {[}Kuh15, Thm 1.1{]} is the natural
tool for the F\ensuremath{^{-}} half. The F\ensuremath{^{+}} half is genuinely new: its
first test is whether the +1 classes of F\ensuremath{_{3}} in degrees 4 and
5 die by n = 9, through the M\ensuremath{_{n}}\ensuremath{^{+}} classes forced by Theorem
4.13. A direct, computable consequence of Conjecture 4.24 at
p = 3 is therefore: some M\ensuremath{_{n}}\ensuremath{^{+}} with 4 \ensuremath{\le}{} n \ensuremath{\le}{} 9 has \ensuremath{\mathbb{F}}\ensuremath{_{3}}-homology
in degree 5.

\emph{Sources for the type-B step.} Arone--Dwyer--Lesh's
Bredon vanishing {[}ADL16, Thm 1.1{]} has three hypotheses.
One of them, at odd p, is that odd involutions in C(D) act
on M(\ensuremath{\Sigma}{}\ensuremath{_{n}}/D) by \ensuremath{-}1; this sign is where the negation \ensuremath{\tau}{} enters a
hyperoctahedral version. Their Corollary 1.2 identifies the
surviving term as M(\ensuremath{\Sigma}{}\ensuremath{_{n}}/\ensuremath{\Delta}{}\ensuremath{_{k}}) \ensuremath{\otimes}{} St\ensuremath{_{k}} for n = p\ensuremath{^{k}}, which is
the form a ``layers are Steinberg summands'' statement for
M\ensuremath{_{n}}\ensuremath{^{+}} would take.

Evidence and tests.

\begin{itemize}
\tightlist
\item
  Degree 2 at p = 2, k = 1. By Section 4.3, B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{4}} has
  the mod-2 Betti numbers of HZ through degree 3. If the
  comparison map to HZ induces this match, then
  \ensuremath{\pi}{}\ensuremath{_{2}}(B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{4}}) vanishes 2-locally, and the map from
  \ensuremath{\pi}{}\ensuremath{_{2}}(B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}}) = \ensuremath{\mathbb{Z}}/2 is zero. Degree 3 needs the degree-4
  homology of B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{4}}.
\item
  Steenrod structure. By Nakaoka's theorem,
  H*(Sp\ensuremath{^{p^n}} S; \ensuremath{\mathbb{F}}\ensuremath{_{p}}) has a basis of the admissible
  Steenrod operations of length at most n, and D(n) has the
  operations of length exactly n {[}MP83, Prop. 4.3{]}.
  Theorem 4.2 then predicts that H*(B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}}; \ensuremath{\mathbb{F}}\ensuremath{_{2}}) is two
  copies of the length-\ensuremath{\le}{} 1 part glued along S. That gives
  Betti numbers 1, 0, 2, 2, 2 in degrees 0--4, against the
  computed 1, 0, 2, 2. The value 2 in degree 4 is a new
  prediction.
\item
  Signed splittings. M(k) is a stable summand of BO(k) via
  the transfer for B(\ensuremath{\mathbb{Z}}/2)\ensuremath{^{k}} \ensuremath{\to}{} BO(k) {[}MP83, Thm C{]}.
  The hyperoctahedral group C\ensuremath{_{2}} \ensuremath{\wr}{} \ensuremath{\Sigma}{}\ensuremath{_{k}} is the normaliser of
  (\ensuremath{\mathbb{Z}}/2)\ensuremath{^{k}} in O(k), so BO(k) and B(C\ensuremath{_{2}} \ensuremath{\wr}{} \ensuremath{\Sigma}{}\ensuremath{_{k}}) are the
  natural homes for signed summands M\ensuremath{^{\ensuremath{\pm}{}}}(k) of the
  cofibres of \ensuremath{\times}{}p.
\end{itemize}

The Rognes model. Rognes {[}Rog92{]} filters algebraic
K-theory by rank. Each subquotient is the homotopy-orbit
spectrum D(R\ensuremath{^{k}})\ensuremath{^{hGL_k R}} of a stable building, and his
Theorem 12.1\ensuremath{'} computes its homology by a complex of
parabolic subgroups carrying the Lie representation. For
based finite sets the subquotients are S\ensuremath{^{nk}}\ensuremath{^{h\ensuremath{\Sigma}{}_k}},
which are (2n\ensuremath{-}1)-connected for k \ensuremath{\ge}{} 2, so the filtration
collapses to its first stage. This is the
Barratt--Priddy--Quillen theorem {[}Rog92, Cor. 4.6{]}. The
ball filtration is the signed analogue, and it does not
collapse: M\ensuremath{_{2}} = \ensuremath{\Sigma}{}S and M\ensuremath{_{4}} \ensuremath{\neq}{} \ensuremath{\ast}{}. The proposed model replaces
GL\ensuremath{_{k}} by the hyperoctahedral group and the Lie
representation by \ensuremath{\beta}{}\ensuremath{_{n}} (Proposition 4.19). Rognes's
connectivity conjecture, that D(R\ensuremath{^{k}}) is (2k\ensuremath{-}3)-connected,
then has an obvious signed analogue for the layers M\ensuremath{_{n}}.

Arone and Lesh {[}AL07{]} build, from a special \ensuremath{\Gamma}{}-category,
spectra interpolating between its K-theory and HZ. For
complex vector spaces these are spectra A\ensuremath{_{m}} between bu and
HZ, a bu-analogue of Sp\ensuremath{^{m}}S. The balls \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} look like the
analogue for \{\ensuremath{\pm}{}1\}-sets. Only the abstract of {[}AL07{]}
was available to us, so we have not checked whether their
construction specialises to the balls.

Degree calibration. At p = 2, M(k) \ensuremath{\simeq}{} S\ensuremath{^{\ensuremath{-}(k\ensuremath{-}1)}} \ensuremath{\wedge}{}
(\textbar P\ensuremath{^{2^k}}\textbar\ensuremath{\diamond}{}) homotopy orbits under
\ensuremath{\Sigma}{}\ensuremath{^{2^k}}, the Steinberg summand of \ensuremath{\Sigma}{}\ensuremath{^{\ensuremath{\infty}{}}}B(\ensuremath{\mathbb{Z}}/2)\ensuremath{^{k}}\ensuremath{_{+}}
{[}AL10, Prop. 2.29{]}. Here P\ensuremath{^{2^k}} is the partition
poset of a set with 2\ensuremath{^{k}} elements. This fixes the degrees
at which partition-complex classes appear in the unsigned
layers, and it is the calibration for the layer-6 test of
Section 4.5. Kuhn's proof works through mod-p Hecke algebras
of type A acting on Steenrod-module primitives {[}Kuh15{]}.
A signed analogue would presumably involve type B, which is
consistent with Section 4.5 but untested.

The signed vanishing theorem. Arone, Dwyer and Lesh's
vanishing theorem {[}ADL16, Thm 1.1{]} has three hypotheses
on the coefficient system: projectivity relative to
p-subgroups, a condition on centralisers, and a sign
condition on odd involutions. Their Example 1.3 gives the
coefficient system of the unsigned case, the reduced
E-homology of the homotopy orbits (\ensuremath{\Sigma}{}\ensuremath{^{\ensuremath{\infty}{}}}T\ensuremath{_{+}} \ensuremath{\wedge}{} S\ensuremath{^{nj}})
under \ensuremath{\Sigma}{}\ensuremath{_{n}}, with j odd when p is odd. For the signed case,
Theorem 4.23 supplies the fixed-point input at odd primes
for every n.~The remaining hypotheses, the classification of
p-subgroups of C\ensuremath{_{2}} \ensuremath{\wr}{} \ensuremath{\Sigma}{}\ensuremath{_{n}} with non-contractible fixed points
(the analogue of their Proposition 6.2), and the sign
condition, where the \ensuremath{\pm}{}1 twist enters, are still to be
checked.

\part*{Part II. The smash square}

\hypertarget{normal-form-for-smash-products}{%
\section{5. Normal form for smash
products}\label{normal-form-for-smash-products}}

Elements of X \ensuremath{\wedge}{} Y, for sub-\ensuremath{\Gamma}{}-sets of Eilenberg--MacLane
\ensuremath{\Gamma}{}-sets, are reduced coloured bipartite graphs, and
sub-objects inject. A representative of an element of (X \ensuremath{\wedge}{}
Y)(n\ensuremath{_{+}}) is a triple (x, y, f) with x \ensuremath{\in}{} X(k\ensuremath{_{+}}), y \ensuremath{\in}{} Y(l\ensuremath{_{+}}) and
f: k\ensuremath{_{+}} \ensuremath{\wedge}{} l\ensuremath{_{+}} \ensuremath{\to}{} n\ensuremath{_{+}}. Read it as a bipartite graph: k left
vertices with weights x\ensuremath{_{i}}, l right vertices with weights y\ensuremath{_{j}},
and cell (i, j) coloured f(i, j) \ensuremath{\in}{} \{0, \ldots, n\}, with 0
meaning no edge. Equivalently, an L \ensuremath{\times}{} R matrix over \{0,
\ldots, n\} with weight vectors on rows and columns. The
coend relation is generated by (\ensuremath{\alpha}{}\ensuremath{_*}x, y, g) \textasciitilde{}
(x, y, g\ensuremath{\circ}{}(\ensuremath{\alpha}{}\ensuremath{\wedge}{}1)) and its mirror.

\textbf{Moves} (left side; the right side is symmetric).

\begin{itemize}
\tightlist
\item
  Dz(i): if x\ensuremath{_{i}} = 0, delete row i.
\item
  Di(i): if row i is empty, delete it.
\item
  Mg(i, i\ensuremath{'}): if rows i and i\ensuremath{'} have the same colour in every
  column, replace them by one row of weight x\ensuremath{_{i}} + x\ensuremath{_{i}}\ensuremath{'}.
\end{itemize}

\textbf{Lemma 5.1 (moves are relations, inside X \ensuremath{\wedge}{} Y).} Dz:
with \ensuremath{\iota}{} the injection missing i, x = \ensuremath{\iota}{}\ensuremath{_*}x\ensuremath{'} and (\ensuremath{\iota}{}\ensuremath{_*}x\ensuremath{'}, y, f)
\textasciitilde{} (x\ensuremath{'}, y, f\ensuremath{\circ}{}(\ensuremath{\iota}{}\ensuremath{\wedge}{}1)); x\ensuremath{'} is the image of x
under the collapse of i, so it lies in X. Di: with c
collapsing i, f = f\ensuremath{'}\ensuremath{\circ}{}(c\ensuremath{\wedge}{}1) and c\ensuremath{_*}x \ensuremath{\in}{} X. Mg: with \ensuremath{\varphi}{}
identifying i and i\ensuremath{'}, f = f\ensuremath{'}\ensuremath{\circ}{}(\ensuremath{\varphi}{}\ensuremath{\wedge}{}1) and \ensuremath{\varphi}{}\ensuremath{_*}x \ensuremath{\in}{} X. \ensuremath{\qedsymbol}{}

\textbf{Lemma 5.2 (relations are chains of moves).} Factor \ensuremath{\alpha}{}
= \ensuremath{\iota}{}\ensuremath{\circ}{}\ensuremath{\varphi}{}\ensuremath{\circ}{}c (collapse of the preimage of the basepoint,
surjection, injection). In (x, y, g\ensuremath{\circ}{}(\ensuremath{\alpha}{}\ensuremath{\wedge}{}1)) the rows over the
preimage of the basepoint are empty (Di), and rows in a
fibre of \ensuremath{\varphi}{} have equal colours (Mg). In (\ensuremath{\alpha}{}\ensuremath{_*}x, y, g) the rows
outside the image of \ensuremath{\iota}{} have weight 0 (Dz). Both reach
(\ensuremath{\varphi}{}\ensuremath{_*}c\ensuremath{_*}x, y, g\ensuremath{\circ}{}(\ensuremath{\iota}{}\ensuremath{\wedge}{}1)), and every intermediate weight vector is
an image of x, so the chain stays in X \ensuremath{\wedge}{} Y. \ensuremath{\qedsymbol}{}

\textbf{Theorem 5.3 (normal form).} Let X \ensuremath{\subseteq}{} HA and Y \ensuremath{\subseteq}{} HB be
sub-\ensuremath{\Gamma}{}-sets, A and B commutative monoids. Then (X \ensuremath{\wedge}{} Y)(n\ensuremath{_{+}}) is
the set of isomorphism classes of reduced n-coloured
bipartite graphs (non-zero weights, no empty and no repeated
rows or columns) whose weight vectors lie in X and Y. A
\ensuremath{\Gamma}{}-map acts by recolouring and reducing.

\emph{Proof.} Each move lowers the vertex count, so
rewriting terminates. Critical pairs are locally confluent.
Moves on opposite sides act on disjoint data and preserve
each other's conditions. On one side: Dz and Di on the same
vertex agree; Dz(v)/Mg(v, w) gives row w either way;
Di(v)/Mg(v, w) deletes both rows either way; Mg(u, v)/Mg(v,
w) ends in one row of weight x\ensuremath{_{u}} + x\ensuremath{_{v}} + x\ensuremath{_{w}}, since A is
commutative. By Newman's lemma {[}New42{]} every
representative has a unique reduced form up to relabelling.
\ensuremath{\qedsymbol}{}

For A = B = \ensuremath{\mathbb{B}} this is {[}CC16, Thm 4.9{]}.

\textbf{Corollary 5.4 (injectivity).} If X\ensuremath{'} \ensuremath{\subseteq}{} X and Y\ensuremath{'} \ensuremath{\subseteq}{} Y,
then X\ensuremath{'} \ensuremath{\wedge}{} Y\ensuremath{'} \ensuremath{\to}{} X \ensuremath{\wedge}{} Y is injective.

\emph{Proof.} Reduction only goes downhill, and every
intermediate weight vector is an image of the starting one.
So the reduced form of a graph of X\ensuremath{'} \ensuremath{\wedge}{} Y\ensuremath{'} is computed inside
X\ensuremath{'} \ensuremath{\wedge}{} Y\ensuremath{'}. \ensuremath{\qedsymbol}{}

\textbf{Theorem 5.5 (injectivity for all \ensuremath{\Gamma}{}-sets).} Corollary
5.4 holds for arbitrary \ensuremath{\Gamma}{}-sets X, Y and sub-\ensuremath{\Gamma}{}-sets X\ensuremath{'} \ensuremath{\subseteq}{} X,
Y\ensuremath{'} \ensuremath{\subseteq}{} Y. In particular the Day convolution of \ensuremath{\Gamma}{}-sets
preserves injections.

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Moves generate the relations, in any \ensuremath{\Gamma}{}-set.} Lemma
  5.2's factorisation \ensuremath{\alpha}{} = \ensuremath{\iota}{}\ensuremath{\circ}{}\ensuremath{\varphi}{}\ensuremath{\circ}{}c is valid for any \ensuremath{\Gamma}{}-set, so
  the coend relation on triples (x, y, f) is generated by
  three moves. Dz(i): x = (\ensuremath{\iota}{}\ensuremath{_{i}})\ensuremath{_{*}}w, replace x by w. Di: row
  i empty. Mg: rows i, i\ensuremath{'} identical. The same holds for
  columns.
\item
  \emph{Only Dz depends on x.} Di and Mg depend only on
  f.~Dz(i) applies iff x lies in the image of (\ensuremath{\iota}{}\ensuremath{_{i}})\ensuremath{_{*}}, and
  then w = (c\ensuremath{_{i}})\ensuremath{_{*}}x, because c\ensuremath{_{i}}\ensuremath{\iota}{}\ensuremath{_{i}} = id.
\item
  \emph{Critical pairs close by functoriality.} Suppose x =
  (\ensuremath{\iota}{}\ensuremath{_{i}})\ensuremath{_{*}}w = (\ensuremath{\iota}{}\ensuremath{_{j}})\ensuremath{_{*}}w\ensuremath{'}. Then w = (c\ensuremath{_{i}}\ensuremath{\iota}{}\ensuremath{_{j}})\ensuremath{_{*}}w\ensuremath{'} =
  (\ensuremath{\iota}{}\ensuremath{_{j\ensuremath{'}}}c\ensuremath{_{i\ensuremath{'}}})\ensuremath{_{*}}w\ensuremath{'}, so Dz(j\ensuremath{'}) applies to w, and
  both orders end at (c\ensuremath{_{ij}})\ensuremath{_{*}}x. Against Mg(i, i\ensuremath{'}) we
  get \ensuremath{\varphi}{}\ensuremath{_{*}}(\ensuremath{\iota}{}\ensuremath{_{i}})\ensuremath{_{*}}w = (\ensuremath{\varphi}{}\ensuremath{\iota}{}\ensuremath{_{i}})\ensuremath{_{*}}w, and \ensuremath{\varphi}{}\ensuremath{\iota}{}\ensuremath{_{i}} is a bijection, so
  both sides give the same graph. Mg/Mg, Di/Mg and Dz/Di
  close as in Theorem 5.3. Row and column moves commute.
\item
  \emph{Unique normal forms.} Every move lowers the vertex
  count, so by Newman's lemma each triple has a unique
  normal form up to relabelling.
\item
  \emph{Sub-\ensuremath{\Gamma}{}-sets have the same moves.} If x \ensuremath{\in}{} X\ensuremath{'} and x =
  (\ensuremath{\iota}{}\ensuremath{_{i}})\ensuremath{_{*}}w in X, then w = (c\ensuremath{_{i}})\ensuremath{_{*}}x \ensuremath{\in}{} X\ensuremath{'}; likewise \ensuremath{\varphi}{}\ensuremath{_{*}}x,
  c\ensuremath{_{*}}x \ensuremath{\in}{} X\ensuremath{'}. So a graph that is irreducible in X\ensuremath{'} \ensuremath{\wedge}{} Y\ensuremath{'} is
  irreducible in X \ensuremath{\wedge}{} Y, and distinct normal forms stay
  distinct. \ensuremath{\qedsymbol}{}
\end{enumerate}

\emph{What the A = HA hypothesis was really doing.} It gave
the moves their concrete meaning, with weights adding as
vectors, which is what Theorem 5.3 needs. It is not needed
for injectivity. Consistent with this, a search over all 879
quotients of HN generated by one identification v
\textasciitilde{} w of vectors with different supports
(length \ensuremath{\le}{} 3, entries \ensuremath{\le}{} 3) found every Dz critical pair
joinable. Such identifications force the coordinates where
the supports differ to be \ensuremath{\ast}{} at level 1, which is the
mechanism in step 3.

\textbf{Remark 5.6.} The theorem applies to idempotent
monoids such as \ensuremath{\mathbb{R}} \ensuremath{\cup}{} \{\ensuremath{-}\ensuremath{\infty}{}\} under max, so it also describes
smash products of tropical \ensuremath{\Gamma}{}-sets (to be developed
separately).

\hypertarget{the-connesconsani-site-and-where-our-combinatorics-sits-in-it}{%
\subsection{5.1 The Connes--Consani site, and where our
combinatorics sits in
it}\label{the-connesconsani-site-and-where-our-combinatorics-sits-in-it}}

{[}CC21{]} attaches to an S-algebra A a site Spec(A) =
(C\ensuremath{^{\ensuremath{\infty}{}}}(A), J(A)). The objects are r(f) for f \ensuremath{\in}{} A(1\ensuremath{_{+}}), with
Hom(r(f), r(g)) = \{u : f = ug\}, localised at the points
b\ensuremath{^{\ensuremath{\infty}{}}}. Coverings are generated by partitions. Every
ingredient has a counterpart in this paper.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Partitions are budgeted Bachet witnesses.} A
  partition of f {[}CC21, Def. 5.5{]} is \ensuremath{\xi}{} \ensuremath{\in}{} A(n\ensuremath{_{+}}) with
  components A(\ensuremath{\delta}{}\ensuremath{_{j}})\ensuremath{\xi}{} = f\ensuremath{_{j}} and total A(\ensuremath{\Sigma}{})\ensuremath{\xi}{} = f.~For A =
  \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{N}} a partition of m into multiples of the generators
  is exactly a representation m \ensuremath{\in}{} \ensuremath{\oplus}{} c\ensuremath{_{j}}x\ensuremath{_{j}} with
  \ensuremath{\Sigma}{}\textbar c\ensuremath{_{j}}x\ensuremath{_{j}}\textbar{} \ensuremath{\le}{} N (\S{}3.1). CC's dimension
  {[}CC22{]} and Xu's {[}Xu26{]} are therefore the least
  size of a family whose partitions cover the first level.
  Our counts \ensuremath{\nu}{} (\S{}3) count minimal covering families.
\item
  \textbf{Products of partitions are the rank-one product
  map.} {[}CC21, Lemma 5.6{]}: an F-partition times a
  G-partition is an F\ensuremath{\times}{}G-partition with entries a\ensuremath{_{i}}b\ensuremath{_{j}}. For
  norm balls this is \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{a}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{b}} \ensuremath{\to}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{ab}} of
  \S{}6.1, and the matrix (a\ensuremath{_{i}}b\ensuremath{_{j}}) is a rank-one point of the
  arrangement of \S{}7. The spans of \S{}9 ask when rank-one
  partitions are cofinal among all partitions of the square.
  The defect tables of \S{}9.4 measure exactly the failure of
  {[}CC21, Lemma 5.6{]} products to generate.
\item
  \textbf{Coarsening gives the pointed partition lattice,
  and signs give Dowling.} Morphisms between partitions are
  \ensuremath{\Gamma}{}\ensuremath{^{op}}-maps n\ensuremath{_{+}} \ensuremath{\to}{} m\ensuremath{_{+}} that merge blocks or send them to the
  basepoint. The coarsenings of an n-block partition
  therefore form the pointed partition lattice \ensuremath{\Pi}{}\ensuremath{_{n+1}},
  which is our phantom zero row (Proposition 7.2). Over
  S{[}\ensuremath{\pm}{}1{]} a block may also be negated, and the lattice
  becomes the Dowling lattice Q\ensuremath{_{n}}(\ensuremath{\mu}{}\ensuremath{_{2}}) (\S{}4.5, Proposition
  7.3). Theorem 4.23 thus computes the homology of the
  refinement poset of CC partitions over S{[}\ensuremath{\pm}{}1{]}. Theorem
  4.13 says this poset does not compute B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}}: the site
  keeps the chains but loses the \ensuremath{\Sigma}{}\ensuremath{_{\ensuremath{\lambda}{}}}-twisted coefficients
  of {[}Pir00, Cor. 4.9{]}.
\item
  \textbf{Covering trees are the chains of the spectral
  sequence.} The covering sieves of {[}CC21, (31){]} come
  from rooted-tree multipartitions {[}CC21, Def. 5.7{]},
  that is, iterated refinements. A tree of depth p with
  splitting sizes n\ensuremath{_{1}} \textgreater{} \ldots{} \textgreater{}
  n\ensuremath{_{p}} is a chain in \ensuremath{\Pi}{}, and these chains index E\ensuremath{^{1}} in
  {[}Pir00, Cor. 4.9{]} and in L\"uck's EI spectral sequence
  (\S{}4.6). \v{C}ech nerves of CC coverings and our bar-type
  spectral sequence share their index category and differ
  only in coefficients.
\item
  \textbf{The archimedean cover is the elementary Bachet
  step.} In {[}CC21, \S{}7.6{]} the site of
  \textbar HQ\textbar\ensuremath{_{1}} is 0 \ensuremath{\to}{} u \ensuremath{\to}{} 1, and u \ensuremath{\to}{} 1 is a covering
  because \ensuremath{\tfrac12} + \ensuremath{\tfrac12} = 1. The integral shadow is the one-pan
  completeness step q \ensuremath{\le}{} 1 + s (halving) over S{[}\ensuremath{\mu}{}\ensuremath{_{2}}{]}, and
  the tripling step over S{[}\ensuremath{\pm}{}1{]} that the potential \ensuremath{\Psi}{} of
  \S{}3.3 tracks.
\item
  \textbf{Quotients by units.} {[}CC21, Prop. 7.11{]} gives
  Spec(A/G) \ensuremath{\cong}{} Spec(A) for a group of units G. So the site
  does not separate S from S{[}\ensuremath{\pm}{}1{]}, although the dimension
  counts (binary versus ternary, Remark 3.30) do. {[}CC21,
  Rem. 7.13{]}, where sheafification is needed, is the
  analogue of the strict-versus-homotopy quotient of Lemma
  10.2, and only an analogue.
\item
  \textbf{Xu's spectrum and base change see none of this.}
  Xu's Spec {[}Xu26, Thm A{]} is Deitmar's spectrum of A(1\ensuremath{_{+}})
  with levelwise localisations. \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{N}} is an S-algebra only
  for N = 1 {[}Xu26, Prop. 5.2.8{]}, where it is S{[}\ensuremath{\mu}{}\ensuremath{_{2}}{]},
  a point, so the \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{N}} live as modules (sheaves L(D)),
  not as spectra. Base change {[}Xu26, Thm B{]} gives
  \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{N}} \ensuremath{\otimes}{}\ensuremath{_{F\ensuremath{_{1}}}} \ensuremath{\mathbb{Z}} \ensuremath{\cong}{} \ensuremath{\mathbb{Z}} for N \ensuremath{\ge}{} 1, since {[}1{]} + {[}1{]}
  = {[}2{]} and {[}1{]} + {[}\ensuremath{-}1{]} = 0 are relations. It
  forgets the whole norm filtration, as rationalisation does
  (\S{}1). Xu's generalised associativity \ensuremath{\oplus}{}\ensuremath{_{I}} \ensuremath{\subseteq}{} \ensuremath{\oplus}{}\ensuremath{_{j}} \ensuremath{\oplus}{}\ensuremath{_{I\ensuremath{_{j}}}}
  {[}Xu26, Prop. 4.2.16{]} is an equality on norm balls,
  since both sides impose only the total \ensuremath{\ell}{}\ensuremath{^{1}} bound.
  Strictness of associativity is therefore not where the
  information lies. It lies in which multi-indices exist,
  which is our combinatorics.
\end{enumerate}

\hypertarget{the-square-of-hz-bifiltration-base-change-and-the-product-map}{%
\section{6. The square of HZ: bifiltration, base change and
the product
map}\label{the-square-of-hz-bifiltration-base-change-and-the-product-map}}

\textbf{Proposition 6.1 (bifiltration).} HZ \ensuremath{\wedge}{}\ensuremath{_{S}} HZ =
colim\ensuremath{_{(n,m)}} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{m}} is an increasing union of
finite-levelled sub-objects. Two pieces meet in the piece
indexed by (min, min), and the product sends piece (n, m)
times piece (n\ensuremath{'}, m\ensuremath{'}) into piece (nn\ensuremath{'}, mm\ensuremath{'}). The same holds
for boxes.

\emph{Proof.} Smash commutes with colimits in each variable,
and Corollary 5.4 gives injectivity. A reduced graph lies in
a piece iff its weight vectors satisfy the norm bounds, and
\textbar \ensuremath{\Sigma}{}x\ensuremath{_{i}}y\ensuremath{_{j}}\textbar{} \ensuremath{\le}{}
\ensuremath{\Sigma}{}\textbar x\ensuremath{_{i}}\textbar\textbar y\ensuremath{_{j}}\textbar. \ensuremath{\qedsymbol}{}

Under H\ensuremath{^{0}}(O(log n\ensuremath{\cdot}{}\{\ensuremath{\infty}{}\})) = \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} the bifiltration is indexed
by external divisors D \ensuremath{\boxtimes}{} E, and it is the analogue of \ensuremath{\oplus}{}
H\ensuremath{^{0}}(\ensuremath{\mathbb{P}}\ensuremath{^{1}} \ensuremath{\times}{} \ensuremath{\mathbb{P}}\ensuremath{^{1}}, O(a, b)). Each level of a piece is finite (at
most n left and m right vertices); each level of the whole
square is infinite.

\textbf{Lemma 6.2 (base change).} Over S, \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{1}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{m}} =
\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{m}} \ensuremath{\vee}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{m}}, so K\"unneth with H\ensuremath{^{0}}(O) = S{[}\ensuremath{\pm}{}1{]} fails. Over
S{[}\ensuremath{\pm}{}1{]} the relative smash is the quotient by one global
sign, (\ensuremath{-}x, y) \textasciitilde{} (x, \ensuremath{-}y). Writing Bif(n, m)
:= \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} \ensuremath{\wedge}{}\ensuremath{_{S{[}\ensuremath{\pm}{}1{]}}} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{m}}, we have Bif(1, m) = \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{m}}.

On normal forms, the global sign acts by (x, y) \ensuremath{\mapsto}{} (\ensuremath{-}x, \ensuremath{-}y),
so \textbar Bif(n,m)(k\ensuremath{_{+}})\textbar{} = (N + F)/2 with N the
number of reduced graphs over S and F the number fixed by
the sign.

\textbf{Counts.} Reduced colour patterns are L \ensuremath{\times}{} R matrices
over \{0, \ldots, k\}, k the level, with distinct non-empty
rows and columns. They are counted by B\ensuremath{_{L,R}}(k+1) = \ensuremath{\Sigma}{}
s(L+1, i+1) s(R+1, j+1)(k+1)\ensuremath{^{ij}} (Proposition 7.2).
Level-1 sizes (non-basepoint elements):

\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
(n, m) & over S & sign-fixed & over S{[}\ensuremath{\pm}{}1{]}, Bif(n, m) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(1, 2) & 8 & 0 & 4 \\
(2, 2) & 42 & 2 & 22 \\
(2, 3) & 118 & 2 & 60 \\
(3, 3) & 710 & 2 & 356 \\
(2, 4) & 252 & 4 & 128 \\
\end{longtable}

\textbf{Exact counts at all levels.} Elements are S\ensuremath{_{L}} \ensuremath{\times}{}
S\ensuremath{_{R}}-orbits of decorated reduced patterns, so Burnside's
lemma gives them exactly. For (\ensuremath{\alpha}{}, \ensuremath{\beta}{}) \ensuremath{\in}{} S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}, the
number of fixed patterns over q = k+1 symbols is the
equivariant form of Proposition 7.2:

\[
\mathrm{Fix}(\alpha,\beta;q)=\sum_{\pi\in\Pi_{L+1}^{\alpha'},\ \sigma\in\Pi_{R+1}^{\beta'}}\mu_{\Pi_{L+1}^{\alpha'}}(\hat0,\pi)\,\mu_{\Pi_{R+1}^{\beta'}}(\hat0,\sigma)\;q^{\,N_{\alpha,\beta}(\pi,\sigma)} ,
\]

where \ensuremath{\alpha}{}\ensuremath{'}, \ensuremath{\beta}{}\ensuremath{'} fix the phantom, the sums run over invariant
partitions, and N counts \ensuremath{\langle}{}(\ensuremath{\alpha}{}, \ensuremath{\beta}{})\ensuremath{\rangle}{}-orbits on pairs of
non-phantom blocks. Weight vectors fixed by \ensuremath{\alpha}{} contribute a
factor depending only on its cycle type. The groupoid count
\ensuremath{\Sigma}{} 1/\textbar Aut\textbar{} is the identity term.
Non-degenerate counts (elements using all k colours) follow
by inclusion--exclusion over colour subsets.

\textbf{Table 6.2.} Non-degenerate elements, groupoid counts
and the defect \ensuremath{\delta}{}\ensuremath{_{k}} = \ensuremath{\Sigma}{}\ensuremath{_{g}} (1 \ensuremath{-} 1/\textbar Aut g\textbar) of
(\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} \ensuremath{\wedge}{}\ensuremath{_{S}} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{m}})(k\ensuremath{_{+}}).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
(n, m)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
level k
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
elements
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
groupoid count
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
defect \ensuremath{\delta}{}\ensuremath{_{k}}
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(2, 2) & 1, 2 & 42; 186 & 40; 184 & 2, 2 \\
(2, 3) & 1, 2, 3 & 118; 1410; 5356 & 112; 1392; 5344 & 6,
18, 12 \\
(2, 4) & 1, 2, 3, 4 & 252; 6808; 57,\allowbreak{}016; 213,\allowbreak{}660 & 240;
6736; 56,\allowbreak{}896; 213,\allowbreak{}600 & 12, 72, 120, 60 \\
(3, 3) & 1 & 710 & 1972/3 & 158/3 \\
(3, 3) & 2 & 30,\allowbreak{}714 & 90,\allowbreak{}680/3 & 1462/3 \\
(3, 3) & 3 & 354,\allowbreak{}168 & 1,\allowbreak{}058,\allowbreak{}608/3 & 3896/3 \\
(3, 3) & 4 & 1,\allowbreak{}797,\allowbreak{}920 & 1,\allowbreak{}796,\allowbreak{}576 & 1344 \\
(3, 3) & 5 & 4,\allowbreak{}856,\allowbreak{}800 & 4,\allowbreak{}856,\allowbreak{}320 & 480 \\
(3, 3) & 6, 7, 8, 9 & 7,\allowbreak{}522,\allowbreak{}560; 6,\allowbreak{}720,\allowbreak{}000; 3,\allowbreak{}225,\allowbreak{}600;
645,\allowbreak{}120 & same & 0 \\
(2, 8) & 1, 2, 3 & 1688; 529,\allowbreak{}600; 47,\allowbreak{}090,\allowbreak{}048 & 1632;
527,\allowbreak{}904; 47,\allowbreak{}073,\allowbreak{}280 & 56; 1696; 16,\allowbreak{}768 \\
(4, 4) & 1, 2 & 25,\allowbreak{}261; 18,\allowbreak{}348,\allowbreak{}912 & 70,\allowbreak{}336/3; 54,\allowbreak{}595,\allowbreak{}616/3
& 5447/3; 451,\allowbreak{}120/3 \\
(4, 4) & 3, 4 & 1,\allowbreak{}827,\allowbreak{}788,\allowbreak{}785; 59,\allowbreak{}997,\allowbreak{}890,\allowbreak{}314 &
5,\allowbreak{}475,\allowbreak{}315,\allowbreak{}808/3; 59,\allowbreak{}978,\allowbreak{}181,\allowbreak{}056 & 8,\allowbreak{}050,\allowbreak{}547/3; 19,\allowbreak{}709,\allowbreak{}258 \\
\end{longtable}

The small cases agree with direct enumeration of reduced
graphs (Appendix A). From level 6 on the defect vanishes: no
reduced 3 \ensuremath{\times}{} 3 graph with six or more colours has a
non-trivial automorphism. The (4, 4) column shows why the
derived-versus-discrete gap at (4, 4) cannot be computed by
brute force: the degree-2 computation needs the cross-effect
complex at least through level 3, which alone has 1.8\ensuremath{\cdot}{}10\ensuremath{^{9}}
generators.

\hypertarget{the-product-map-and-the-diagonal}{%
\subsection{6.1 The product map and the
diagonal}\label{the-product-map-and-the-diagonal}}

The multiplication \ensuremath{\mu}{} sends a graph to the vector whose c-th
entry is \ensuremath{\Sigma}{} x\ensuremath{_{i}}y\ensuremath{_{j}} over the cells of colour c.~It is
restriction to the diagonal.

\textbf{Theorem 6.3 (image of \ensuremath{\mu}{}).} The image of \ensuremath{\mu}{} on \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}}
\ensuremath{\wedge}{}\ensuremath{_{S}} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{m}} at level k is

\[
\{\,v\in\mathbb Z^k:\ \mathrm{pos}(v)\le p_1p_2+q_1q_2,\ \ \mathrm{neg}(v)\le p_1q_2+q_1p_2\ \text{ for some } p_1+q_1\le n,\ p_2+q_2\le m\,\}.
\]

\emph{Proof.} (\ensuremath{\subseteq}{}) Let p\ensuremath{_{1}}, q\ensuremath{_{1}} be the positive and negative
masses of x, and p\ensuremath{_{2}}, q\ensuremath{_{2}} those of y. A positive entry of v is
at most the sum of its positive terms, so pos(v) \ensuremath{\le}{}
\ensuremath{\Sigma}{}\ensuremath{_{x\ensuremath{_{i}}y\ensuremath{_{j}}\textgreater0}}
\textbar x\ensuremath{_{i}}\textbar\textbar y\ensuremath{_{j}}\textbar{} = p\ensuremath{_{1}}p\ensuremath{_{2}} + q\ensuremath{_{1}}q\ensuremath{_{2}};
likewise for neg(v). (\ensuremath{\supseteq}{}) Take x with p\ensuremath{_{1}} entries +1 and q\ensuremath{_{1}}
entries \ensuremath{-}1, and y likewise. There are p\ensuremath{_{1}}p\ensuremath{_{2}} + q\ensuremath{_{1}}q\ensuremath{_{2}} cells with
product +1 and p\ensuremath{_{1}}q\ensuremath{_{2}} + q\ensuremath{_{1}}p\ensuremath{_{2}} with product \ensuremath{-}1. Colour v\ensuremath{_{c}} of
the positive cells c for each v\ensuremath{_{c}} \textgreater{} 0, and
similarly for negative entries; the coend accepts unreduced
representatives. \ensuremath{\qedsymbol}{}

For n = m = 2 the maximal mass pairs are (4, 0), (0, 4) and
(2, 2), so (3, \ensuremath{-}1) and (2, 1, \ensuremath{-}1) are missed. Over S{[}\ensuremath{\pm}{}1{]}
the same holds, since \ensuremath{\mu}{} is sign-invariant, and at level 1 \ensuremath{\mu}{}
is onto \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{nm}}. Level-1 kernel and image sizes, basepoint
included, at (1, 2), (2, 2), (2, 3), (3, 3): the kernels
have 1, 5, 17, 105 elements over S and 1, 3, 9, 53 over
S{[}\ensuremath{\pm}{}1{]}; the images have 5, 9, 13, 19 elements over both
bases.

\textbf{Remark 6.4 (a filtration class in the image of \ensuremath{\mu}{}).}
The \ensuremath{\mathbb{F}}\ensuremath{_{2}} class of B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{3}} in degree 2 that dies in B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{4}}
(Section 4.3) lies in the image of \ensuremath{\mu}{}: \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} \ensuremath{\to}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{4}},
by Mayer--Vietoris in mod-2 homology through degree 2. This
is a computed observation. We have not shown that the
product structure forces the identification of u\ensuremath{_{+}} and u\ensuremath{_{-}} at
n = 4.

\hypertarget{all-levels-in-closed-form}{%
\subsection{6.2 All levels in closed
form}\label{all-levels-in-closed-form}}

Closed form. For (\ensuremath{\alpha}{}, \ensuremath{\beta}{}) of cycle types \ensuremath{\lambda}{} and \ensuremath{\mu}{}, the cells of
the L \ensuremath{\times}{} R grid form \ensuremath{\Sigma}{}\ensuremath{_{i}},\ensuremath{_{j}} gcd(\ensuremath{\lambda}{}\ensuremath{_{i}}, \ensuremath{\mu}{}\ensuremath{_{j}}) orbits, the orbit count
N above. So the cycle index of S\ensuremath{_{l}} \ensuremath{\times}{} S\ensuremath{_{r}} acting on all
q-coloured matrices, summed over L and R, is

Z\ensuremath{^{M}}(x; y) = \ensuremath{\Sigma}{} over \ensuremath{\lambda}{}, \ensuremath{\mu}{} of q\ensuremath{^{\ensuremath{\Sigma}{}\ensuremath{_{i}},\ensuremath{_{j}} gcd(\ensuremath{\lambda}{}\ensuremath{_{i}}, \ensuremath{\mu}{}\ensuremath{_{j}})}} p(\ensuremath{\lambda}{})(x)
p(\ensuremath{\mu}{})(y) / (z(\ensuremath{\lambda}{}) z(\ensuremath{\mu}{})).

This is Gessel and Li's Theorem 5.1 for bicoloured graphs
{[}GL11{]}, with 2 replaced by q.

Theorem 6.5 (all levels in closed form). Let q = k + 1. The
number of elements of (\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} \ensuremath{\wedge}{}\ensuremath{_{S}} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{m}})(k\ensuremath{_{+}}), basepoint
included, is

O(n, m; q) = {[}u\ensuremath{^{n}} v\ensuremath{^{m}}{]} Z\ensuremath{^{M}}(p\ensuremath{_{k}}(x) \ensuremath{\mapsto}{} 2u\ensuremath{^{k}} \ensuremath{-} u\ensuremath{^{2k}};
p\ensuremath{_{k}}(y) \ensuremath{\mapsto}{} 2v\ensuremath{^{k}} \ensuremath{-} v\ensuremath{^{2k}}) / ((1 + u)(1 + v)),

and its groupoid count \ensuremath{\Sigma}{} 1/\textbar Aut\textbar{} is

G(n, m; q) = {[}u\ensuremath{^{n}} v\ensuremath{^{m}}{]} \ensuremath{\Sigma}{} over L, R of q\ensuremath{^{LR}} \ensuremath{\ell}{}(u)\ensuremath{^{L}}
\ensuremath{\ell}{}(v)\ensuremath{^{R}} / (L! R! (1 + u)(1 + v)), with \ensuremath{\ell}{}(u) = log((1 +
u)/(1 \ensuremath{-} u)).

Proof.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Species. Group equal rows of a q-coloured matrix, and
  separately its zero rows, and do the same for columns. The
  non-zero row classes and non-zero column classes form a
  reduced pattern, and the matrix is recovered from the
  pattern, a non-empty set for each class and a possibly
  empty set of zero rows and zero columns. So M =
  E(X)E(Y)\ensuremath{\cdot}{}P(E\ensuremath{_{+}}(X), E\ensuremath{_{+}}(Y)), the two-sort form of {[}GL11,
  Thm 5.4{]}.
\item
  Inversion. The plethystic inverse of E\ensuremath{_{+}} is f = \ensuremath{\Sigma}{}\ensuremath{_{m}} (\ensuremath{\mu}{}(m)/m)
  log(1 + p\ensuremath{_{m}}) and E{[}f{]} = 1 + p\ensuremath{_{1}} {[}Sun94, Example
  1.6(ii){]}. Hence Z\ensuremath{^{P}} = Z\ensuremath{^{M}}{[}f(x), f(y){]} / ((1 + p\ensuremath{_{1}}(x))(1
  + p\ensuremath{_{1}}(y))).
\item
  Decorations. A row of a pattern carries a weight in \ensuremath{\mathbb{Z}} \ensuremath{\setminus}{} 0
  and the row weights have \ensuremath{\ell}{}\ensuremath{^{1}}-mass at most n.~By P\'olya this
  is the substitution p\ensuremath{_{k}} \ensuremath{\mapsto}{} a(u\ensuremath{^{k}}) with a(u) = 2u/(1 \ensuremath{-} u),
  followed by {[}u\ensuremath{^{n}}{]} of the series divided by 1 \ensuremath{-} u.
\item
  The composite substitution. p\ensuremath{_{k}}{[}f{]} \ensuremath{\mapsto}{} \ensuremath{\Sigma}{}\ensuremath{_{m}} (\ensuremath{\mu}{}(m)/m) log((1
  + u\ensuremath{^{mk}})/(1 \ensuremath{-} u\ensuremath{^{mk}})). The coefficient of
  u\ensuremath{^{kN}} is (2/N) \ensuremath{\Sigma}{} over odd r dividing N of \ensuremath{\mu}{}(N/r),
  which is 2 for N = 1, \ensuremath{-}1 for N = 2 and 0 otherwise. So
  p\ensuremath{_{k}}{[}f{]} \ensuremath{\mapsto}{} 2u\ensuremath{^{k}} \ensuremath{-} u\ensuremath{^{2k}}, and 1 + p\ensuremath{_{1}} \ensuremath{\mapsto}{} (1 + u)/(1 \ensuremath{-}
  u), which with the 1/(1 \ensuremath{-} u) of step 3 leaves 1/(1 + u).
\item
  Groupoid. Only the identity contributes, so p\ensuremath{_{k}} \ensuremath{\mapsto}{} 0 for k \ensuremath{\ge}{}
  2 and p\ensuremath{_{1}}{[}f{]} \ensuremath{\mapsto}{} log(1 + a(u)) = \ensuremath{\ell}{}(u). \ensuremath{\qedsymbol}{}
\end{enumerate}

Machine check: the formula reproduces every entry of Table
6.2, including the (4, 4) and (2, 8) rows, in well under a
second per row, and extends them to all levels (Table 6.3).
The groupoid formula is Corollary 8.2 with Z(a, b) summed by
Proposition 8.6.

Theorem 6.5 counts all elements at level k, basepoint
included. Tables 6.2 and 6.3 list non-degenerate counts
(elements using all k colours). These come from the theorem
by inclusion--exclusion over colour subsets: the
non-degenerate count at level k is \ensuremath{\Sigma}{} over j = 0, \ldots, k
of (\ensuremath{-}1)\ensuremath{^{k\ensuremath{-}j}} C(k, j) O(n, m; j+1), and likewise for G.
For example O(2, 2; 2) = 43 and O(2, 2; 1) = 1 give the 42
non-degenerate level-1 elements.

Remark (the row side is HZ of the row space). Fix the column
cycle type \ensuremath{\mu}{} and let \ensuremath{\beta}{} have type \ensuremath{\mu}{}. The row factor is exp(\ensuremath{\Sigma}{}\ensuremath{_{k}}
c(k)(2u\ensuremath{^{k}} \ensuremath{-} u\ensuremath{^{2k}})/k), where c(k) = q\^{}(\ensuremath{\Sigma}{}\ensuremath{_{j}} gcd(k,
\ensuremath{\mu}{}\ensuremath{_{j}})) is the number of row vectors fixed by \ensuremath{\beta}{}\ensuremath{^{k}}. This
equals the product, over the \ensuremath{\langle}{}\ensuremath{\beta}{}\ensuremath{\rangle}{}-orbits O on the q\ensuremath{^{R}}
possible rows, of (1 + u\^{}\textbar O\textbar)/(1 \ensuremath{-}
u\^{}\textbar O\textbar). Since (1 + u)/(1 \ensuremath{-} u) = 1 + a(u)
is one site carrying nothing or a non-zero integer, the row
side is the P\'olya count of \ensuremath{\langle}{}\ensuremath{\beta}{}\ensuremath{\rangle}{}-invariant \ensuremath{\mathbb{Z}}-valued functions
on the set of rows, weighted by \ensuremath{\ell}{}\ensuremath{^{1}}-norm.

Corollary 6.6 (growth). For fixed m and q, O(n, m; q) and
G(n, m; q) are quasi-polynomials in n for large n, of degree
q\ensuremath{^{m}} \ensuremath{-} 1. Both are asymptotic to (2\ensuremath{^{m}}/m!)\ensuremath{\cdot}{}2\^{}(q\ensuremath{^{m}}
\ensuremath{-} 1)\ensuremath{\cdot}{}n\ensuremath{^{q^m \ensuremath{-} 1}}/(q\ensuremath{^{m}} \ensuremath{-} 1)!.

Proof. By the remark the generating function in u is
rational with poles at roots of unity. The pole of highest
order is at u = 1, of order q\ensuremath{^{m}}, from \ensuremath{\mu}{} = 1\ensuremath{^{m}}, where
{[}v\ensuremath{^{m}}{]}(2v \ensuremath{-} v\ensuremath{^{2}})\ensuremath{^{m}}/(m!(1 + v)) = 2\ensuremath{^{m}}/m! and
{[}u\ensuremath{^{n}}{]}(1 + u)\ensuremath{^{q^m \ensuremath{-} 1}}(1 \ensuremath{-} u)\ensuremath{^{\ensuremath{-}q^m}}
\textasciitilde{} 2\ensuremath{^{q^m \ensuremath{-} 1}} n\^{}(q\ensuremath{^{m}} \ensuremath{-}
1)/(q\ensuremath{^{m}} \ensuremath{-} 1)!. Every other \ensuremath{\mu}{} has fewer than q\ensuremath{^{m}} orbits
on rows. \ensuremath{\qedsymbol}{}

Checked at (m, q) = (1, 2), (2, 2), (1, 3) for n = 50, 200,
400: the ratios to the leading term are 1.0006, 1.0047 and
1.0025 at n = 400. The exponent q\ensuremath{^{m}} \ensuremath{-} 1 is the degree of
the row polynomial of Proposition 8.6.

Corollary 6.7 (Theorem 10.5 from the formula). At q = 0 only
\ensuremath{\lambda}{} = \ensuremath{\varnothing}{} or \ensuremath{\mu}{} = \ensuremath{\varnothing}{} survive. Since exp(\ensuremath{\Sigma}{}\ensuremath{_{k}} (2u\ensuremath{^{k}} \ensuremath{-}
u\ensuremath{^{2k}})/k) = (1 + u)/(1 \ensuremath{-} u) = exp \ensuremath{\ell}{}(u), the orbit and
groupoid formulas agree term by term, and O(n, m; 0) = G(n,
m; 0) = (\ensuremath{-}1)\ensuremath{^{n}} + (\ensuremath{-}1)\ensuremath{^{m}} \ensuremath{-} (\ensuremath{-}1)\ensuremath{^{n+m}}. For example, the
value at (3, 3) and (3, 5) is \ensuremath{-}3. Since the defect \ensuremath{\delta}{}\ensuremath{_{k}} is the
k-th forward difference of O \ensuremath{-} G at q = 1, this gives \ensuremath{\Sigma}{}
(\ensuremath{-}1)\ensuremath{^{k}} \ensuremath{\delta}{}\ensuremath{_{k}} = 0 again.

\textbf{Proposition 6.8 (counts over S{[}\ensuremath{\pm}{}1{]}).} Let F(n,
m; q) be given by Theorem 6.5's formula with two changes:

\begin{itemize}
\tightlist
\item
  the substitution p\ensuremath{_{k}} \ensuremath{\mapsto}{} 2u\ensuremath{^{k}} \ensuremath{-} u\ensuremath{^{2k}} is kept for k
  even and replaced by p\ensuremath{_{k}} \ensuremath{\mapsto}{} \ensuremath{-}u\ensuremath{^{2k}} for k odd, in u and
  likewise in v;
\item
  the prefactor 1/((1 + u)(1 + v)) is replaced by 1/((1 \ensuremath{-}
  u)(1 \ensuremath{-} v)).
\end{itemize}

Then F counts the elements of (\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} \ensuremath{\wedge}{}\ensuremath{_{S}} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{m}})(k\ensuremath{_{+}}) fixed
by the global sign (x, y) \ensuremath{\mapsto}{} (\ensuremath{-}x, \ensuremath{-}y), and \textbar Bif(n,
m)(k\ensuremath{_{+}})\textbar{} = (O + F)/2 at every level. The same
inclusion--exclusion gives non-degenerate counts.

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Burnside with an involution.} The sign \ensuremath{\sigma}{} commutes
  with S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}, so the number of S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}-orbits
  fixed by \ensuremath{\sigma}{} is (1/\textbar G\textbar) \ensuremath{\Sigma}{}\ensuremath{_{g\ensuremath{\in}{}G}}
  \textbar Fix(g\ensuremath{\sigma}{})\textbar. The orbit count over S{[}\ensuremath{\pm}{}1{]}
  is then (O + F)/2.
\item
  \emph{Twisted P\'olya in step 3.} g\ensuremath{\sigma}{} fixes a decorated
  pattern iff g fixes the pattern and the row weights
  satisfy x\ensuremath{\circ}{}\ensuremath{\alpha}{} = \ensuremath{-}x. On an \ensuremath{\alpha}{}-cycle of odd length this forces
  x = 0, which is not allowed. On an even cycle the base
  value is free. So the decoration substitution becomes p\ensuremath{_{k}} \ensuremath{\mapsto}{}
  a(u\ensuremath{^{k}}) for k even and p\ensuremath{_{k}} \ensuremath{\mapsto}{} 0 for k odd. This is a ring
  homomorphism on power sums, so it commutes with the
  plethysm of step 2: \ensuremath{\varphi}{}(g{[}f{]}) = g(\ensuremath{\varphi}{}(p\ensuremath{_{1}}{[}f{]}),
  \ensuremath{\varphi}{}(p\ensuremath{_{2}}{[}f{]}), \ldots).
\item
  \emph{The composite (step 4).} We have \ensuremath{\varphi}{}(p\ensuremath{_{k}}{[}f{]}) = \ensuremath{\Sigma}{}\ensuremath{_{m}}
  (\ensuremath{\mu}{}(m)/m) log(1 + \ensuremath{\varphi}{}(p\ensuremath{_{mk}})). For k even every m
  survives, which gives 2u\ensuremath{^{k}} \ensuremath{-} u\ensuremath{^{2k}} as before. For
  k odd only even m survive. The coefficient of u\ensuremath{^{kN}}
  is (2/N) \ensuremath{\Sigma}{} \ensuremath{\mu}{}(m), over even m \textbar{} N with N/m odd.
  Writing N = 2N\ensuremath{'} (N\ensuremath{'} odd) and m = 2m\ensuremath{'}, this is \ensuremath{-}(2/N){[}N\ensuremath{'}
  = 1{]}. So it is \ensuremath{-}1 at N = 2 and 0 otherwise,
  i.e.~p\ensuremath{_{k}}{[}f{]} \ensuremath{\mapsto}{} \ensuremath{-}u\ensuremath{^{2k}}.
\item
  \emph{Prefactor.} 1 + p\ensuremath{_{1}} \ensuremath{\mapsto}{} 1 + 0, so the factor 1/(1 + p\ensuremath{_{1}})
  disappears. What remains is the 1/(1 \ensuremath{-} u) of step 3 (mass
  \ensuremath{\le}{} n). \ensuremath{\qedsymbol}{}
\end{enumerate}

\emph{Checks.} Symbolically in q: F(1, m; q) = 1 and O(1, m;
q) = 2D(m, q \ensuremath{-} 1) \ensuremath{-} 1 for m \ensuremath{\le}{} 4, so (O + F)/2 = D(m, q \ensuremath{-} 1)
(Delannoy). For all m: at n = 1 the \ensuremath{\lambda}{} = \ensuremath{\varnothing}{} factor is E{[}f{]}
= 1 + p\ensuremath{_{1}} \ensuremath{\mapsto}{} 1, and \ensuremath{\lambda}{} = (1) contributes only from u\ensuremath{^{2}} on, so
F(1, m; q) = 1. As polynomials, O(2, 2; q) = 4q\ensuremath{^{4}} \ensuremath{-} 7q\ensuremath{^{2}} + 3q
+ 1 and F(2, 2; q) = q\ensuremath{^{2}} \ensuremath{-} q + 1. These give Bif(2, 2) = 22,
94, 120, 48 at levels 1--4, with sign-fixed counts 2, 2, 0,
0, in agreement with direct enumeration.

Proposition 6.9 (where the defect lives). \ensuremath{\delta}{}\ensuremath{_{k}} = 0 for k
\textgreater{} (n \ensuremath{-} 1)(m \ensuremath{-} 1) + 1.

Proof. An element with a non-trivial automorphism is fixed
by some (\ensuremath{\alpha}{}, \ensuremath{\beta}{}) with \ensuremath{\alpha}{} \ensuremath{\neq}{} 1 and \ensuremath{\beta}{} \ensuremath{\neq}{} 1, since mixed pairs fix
nothing (Section 7.3). It has L \ensuremath{\le}{} n rows and R \ensuremath{\le}{} m columns,
because every weight has absolute value at least 1. Its
colours are constant on the \ensuremath{\langle}{}(\ensuremath{\alpha}{}, \ensuremath{\beta}{})\ensuremath{\rangle}{}-orbits of cells. With
f\ensuremath{_{a}} and f\ensuremath{_{\beta}} the numbers of fixed rows and columns, there are
at most f\ensuremath{_{a}}f\ensuremath{_{\beta}} + (LR \ensuremath{-} f\ensuremath{_{a}}f\ensuremath{_{\beta}})/2 \ensuremath{\le}{} (LR + (L \ensuremath{-} 2)(R \ensuremath{-} 2))/2 = LR
\ensuremath{-} L \ensuremath{-} R + 2 \ensuremath{\le}{} nm \ensuremath{-} n \ensuremath{-} m + 2 such orbits. A non-degenerate
element at level k uses all k colours. \ensuremath{\qedsymbol}{}

The bound is attained in every computed case: the last
non-zero defect is at k = 2, 3, 4, 5, 8, 9, 10, 17 for (2,
2), (2, 3), (2, 4), (3, 3), (2, 8), (3, 5), (4, 4), (5, 5).

Table 6.3. Levels beyond Table 6.2, from Theorem 6.5
(elements; defect \ensuremath{\delta}{}\ensuremath{_{k}}). Above the listed defect range \ensuremath{\delta}{}\ensuremath{_{k}} = 0.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
(n, m)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
level k
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
elements
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
defect \ensuremath{\delta}{}\ensuremath{_{k}}
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(4, 4) & 5 & 931,\allowbreak{}733,\allowbreak{}257,\allowbreak{}940 & 75,\allowbreak{}551,\allowbreak{}380 \\
(4, 4) & 6 & 8,\allowbreak{}219,\allowbreak{}454,\allowbreak{}648,\allowbreak{}200 & 167,\allowbreak{}861,\allowbreak{}000 \\
(4, 4) & 7 & 45,\allowbreak{}715,\allowbreak{}040,\allowbreak{}594,\allowbreak{}160 & 224,\allowbreak{}728,\allowbreak{}560 \\
(4, 4) & 8 & 170,\allowbreak{}730,\allowbreak{}909,\allowbreak{}082,\allowbreak{}720 & 179,\allowbreak{}111,\allowbreak{}520 \\
(4, 4) & 9 & 444,\allowbreak{}838,\allowbreak{}841,\allowbreak{}395,\allowbreak{}200 & 78,\allowbreak{}382,\allowbreak{}080 \\
(4, 4) & 10 & 825,\allowbreak{}836,\allowbreak{}276,\allowbreak{}966,\allowbreak{}400 & 14,\allowbreak{}515,\allowbreak{}200 \\
(4, 4) & 11--16 & 1,\allowbreak{}100,\allowbreak{}320,\allowbreak{}110,\allowbreak{}489,\allowbreak{}600;
1,\allowbreak{}045,\allowbreak{}324,\allowbreak{}978,\allowbreak{}790,\allowbreak{}400; 691,\allowbreak{}614,\allowbreak{}443,\allowbreak{}520,\allowbreak{}000;
302,\allowbreak{}992,\allowbreak{}994,\allowbreak{}304,\allowbreak{}000; 79,\allowbreak{}041,\allowbreak{}650,\allowbreak{}688,\allowbreak{}000; 9,\allowbreak{}299,\allowbreak{}017,\allowbreak{}728,\allowbreak{}000 &
0 \\
(2, 8) & 4--8 & 1,\allowbreak{}554,\allowbreak{}386,\allowbreak{}760; 24,\allowbreak{}678,\allowbreak{}888,\allowbreak{}784;
222,\allowbreak{}228,\allowbreak{}357,\allowbreak{}648; 1,\allowbreak{}256,\allowbreak{}189,\allowbreak{}001,\allowbreak{}792; 4,\allowbreak{}748,\allowbreak{}942,\allowbreak{}606,\allowbreak{}224 &
74,\allowbreak{}248; 169,\allowbreak{}040; 206,\allowbreak{}352; 128,\allowbreak{}576; 32,\allowbreak{}144 \\
(2, 8) & 9--16 & 12,\allowbreak{}484,\allowbreak{}588,\allowbreak{}216,\allowbreak{}320 \ldots{} 265,\allowbreak{}686,\allowbreak{}220,\allowbreak{}800
& 0 \\
(3, 5) & 1--5 & 9,\allowbreak{}752; 4,\allowbreak{}686,\allowbreak{}200; 353,\allowbreak{}746,\allowbreak{}544;
9,\allowbreak{}197,\allowbreak{}066,\allowbreak{}284; 115,\allowbreak{}701,\allowbreak{}428,\allowbreak{}592 & 1828/3; 34,\allowbreak{}176;
1,\allowbreak{}336,\allowbreak{}832/3; 7,\allowbreak{}283,\allowbreak{}012/3; 20,\allowbreak{}552,\allowbreak{}720/3 \\
(3, 5) & 6--9 & 836,\allowbreak{}505,\allowbreak{}903,\allowbreak{}696; 3,\allowbreak{}829,\allowbreak{}522,\allowbreak{}588,\allowbreak{}416;
11,\allowbreak{}753,\allowbreak{}864,\allowbreak{}935,\allowbreak{}680; 24,\allowbreak{}986,\allowbreak{}350,\allowbreak{}771,\allowbreak{}200 & 10,\allowbreak{}910,\allowbreak{}160;
9,\allowbreak{}918,\allowbreak{}720; 4,\allowbreak{}811,\allowbreak{}520; 967,\allowbreak{}680 \\
(3, 5) & 10--15 & 37,\allowbreak{}327,\allowbreak{}712,\allowbreak{}808,\allowbreak{}960 \ldots{}
464,\allowbreak{}950,\allowbreak{}886,\allowbreak{}400 & 0 \\
(5, 5) & 1, 2 & 2,\allowbreak{}188,\allowbreak{}785; 59,\allowbreak{}199,\allowbreak{}500,\allowbreak{}432 & 1,\allowbreak{}684,\allowbreak{}547/15;
770,\allowbreak{}312,\allowbreak{}144/5 \\
(5, 5) & 17; 18--25 & 2,\allowbreak{}707,\allowbreak{}032,\allowbreak{}136,\allowbreak{}063,\allowbreak{}926,\allowbreak{}785,\allowbreak{}251,\allowbreak{}737,\allowbreak{}600;
up to 1,\allowbreak{}103,\allowbreak{}019,\allowbreak{}380,\allowbreak{}859,\allowbreak{}092,\allowbreak{}336,\allowbreak{}640,\allowbreak{}000 at k = 25 &
632,\allowbreak{}333,\allowbreak{}205,\allowbreak{}504,\allowbreak{}000; 0 \\
\end{longtable}

The complete lists, including all 25 levels of (5, 5), are
in the project file claude/smash\ensuremath{_{square}}\ensuremath{_{counts}}.csv. In
every case \ensuremath{\Sigma}{} (\ensuremath{-}1)\ensuremath{^{k}} \ensuremath{\delta}{}\ensuremath{_{k}} = 0, as Theorem 10.5 requires.

\hypertarget{matrices-with-distinct-rows-and-columns}{%
\section{7. Matrices with distinct rows and
columns}\label{matrices-with-distinct-rows-and-columns}}

The colour patterns of the normal form (Theorem 5.3) are the
points over a finite alphabet of a complex subspace
arrangement complement, and this section computes its
cohomology. Let X(L, R) be the space of complex L \ensuremath{\times}{} R
matrices with pairwise distinct rows and pairwise distinct
columns. Matrices with distinct rows form PConf\ensuremath{_{L}}(\ensuremath{\mathbb{C}}\ensuremath{^{R}}),
whose cohomology is classical. Requiring distinct columns as
well gives an arrangement whose intersection lattice is a
product \ensuremath{\Pi}{}\ensuremath{_{L}} \ensuremath{\times}{} \ensuremath{\Pi}{}\ensuremath{_{R}} of partition lattices, but whose flats
have dimension \textbar \ensuremath{\pi}{}\textbar\ensuremath{\cdot}{}\textbar \ensuremath{\sigma}{}\textbar, a
product rather than a sum. This makes it a test of how a
tensor-type dimension function interacts with the
Goresky--MacPherson formula.

\hypertarget{the-arrangement-and-its-point-count}{%
\subsection{7.1 The arrangement and its point
count}\label{the-arrangement-and-its-point-count}}

Let V = \ensuremath{\mathbb{C}}\ensuremath{^{L\ensuremath{\times}{}R}}, A(i, i\ensuremath{'}) = \{row i = row i\ensuremath{'}\}
(codimension R), B(j, j\ensuremath{'}) = \{column j = column j\ensuremath{'}\}
(codimension L), and X(L, R) = V minus their union. For set
partitions \ensuremath{\pi}{} of the rows and \ensuremath{\sigma}{} of the columns, let V(\ensuremath{\pi}{}, \ensuremath{\sigma}{})
be the matrices constant on rows within \ensuremath{\pi}{}-blocks and on
columns within \ensuremath{\sigma}{}-blocks; dim V(\ensuremath{\pi}{}, \ensuremath{\sigma}{}) =
\textbar \ensuremath{\pi}{}\textbar\textbar \ensuremath{\sigma}{}\textbar.

\textbf{Lemma 7.1.} Every intersection of the A's and B's is
some V(\ensuremath{\pi}{}, \ensuremath{\sigma}{}), and V(\ensuremath{\pi}{}, \ensuremath{\sigma}{}) \ensuremath{\subseteq}{} V(\ensuremath{\pi}{}\ensuremath{'}, \ensuremath{\sigma}{}\ensuremath{'}) iff \ensuremath{\pi}{} \ensuremath{\le}{} \ensuremath{\pi}{}\ensuremath{'} and \ensuremath{\sigma}{} \ensuremath{\le}{} \ensuremath{\sigma}{}\ensuremath{'}
in the refinement order (coarser = smaller). So the
intersection poset, ordered by reverse inclusion, is \ensuremath{\Pi}{}\ensuremath{_{L}} \ensuremath{\times}{}
\ensuremath{\Pi}{}\ensuremath{_{R}}.

\emph{Proof.} ``If'' is clear. For ``only if'': if i, i\ensuremath{'}
share a block of \ensuremath{\pi}{}\ensuremath{'} but not of \ensuremath{\pi}{}, the matrix whose row r is
constant equal to \ensuremath{\lambda}{}(block of r), with distinct \ensuremath{\lambda}{}'s, lies in
V(\ensuremath{\pi}{}, \ensuremath{\sigma}{}) but has row i \ensuremath{\neq}{} row i\ensuremath{'}. Columns are symmetric. \ensuremath{\qedsymbol}{}

\textbf{Proposition 7.2 (counts).} By M\"obius inversion over
\ensuremath{\Pi}{}\ensuremath{_{L}} \ensuremath{\times}{} \ensuremath{\Pi}{}\ensuremath{_{R}}, with \ensuremath{\Sigma}{}\ensuremath{_{\textbar \ensuremath{\pi}{}\textbar=i}} \ensuremath{\mu}{}(\ensuremath{\hat{0}}, \ensuremath{\pi}{}) = s(L,
i), the number of L \ensuremath{\times}{} R matrices over a q-set with distinct
rows and distinct columns is

\[
A_{L,R}(q)=\sum_{\pi,\sigma}\mu(\pi)\mu(\sigma)\,q^{|\pi||\sigma|}=\sum_{i,j}s(L,i)\,s(R,j)\,q^{ij},
\]

equivalently A/L! = \ensuremath{\Sigma}{}\ensuremath{_{j}} s(R, j)\ensuremath{\cdot}{}C(q\ensuremath{^{j}}, L). Adjoining a phantom
zero row and column, the number with no zero row or column
(the reduced patterns) is

\[
B_{L,R}(q)=\sum_{i,j}s(L+1,i+1)\,s(R+1,j+1)\,q^{ij}.
\]

Brute force gives 1, 6, 6, 50, 174 at (L, R, q) = (1,1,2),
(2,2,2), (2,3,2), (2,2,3), (3,3,2). The count is valid over
any alphabet, field or not.

\textbf{Factorisation diagnostic.} A\ensuremath{_{2,2}}(q) =
q(q\ensuremath{-}1)(q\ensuremath{^{2}}+q\ensuremath{-}1) does not factor into linear terms, although
\ensuremath{\Pi}{}\ensuremath{_{L}} \ensuremath{\times}{} \ensuremath{\Pi}{}\ensuremath{_{R}} is supersolvable and its rank-based
characteristic polynomial does factor. The difference lies
entirely in the dimension function
\textbar \ensuremath{\pi}{}\textbar\textbar \ensuremath{\sigma}{}\textbar: a product of two
arrangements would have additive dimensions and a factoring
count.

\textbf{Proposition 7.3 (signed reduced patterns: the
hyperoctahedral count).} Let E = {[}\ensuremath{-}s, s{]} with t = 2s +
1, and let B\ensuremath{^{\ensuremath{\pm}{}}}(L, R; t) be the number of L \ensuremath{\times}{} R matrices
over E whose rows are non-zero and pairwise neither equal
nor opposite, and likewise for the columns. This is the
S{[}\ensuremath{\pm}{}1{]} version of a reduced pattern, where (x, y)
\textasciitilde{} (\ensuremath{-}x, \ensuremath{-}y). Then

B\ensuremath{^{\ensuremath{\pm}{}}}(L, R; t) = \ensuremath{\Sigma}{} over \ensuremath{\pi}{} \ensuremath{\in}{} Q\ensuremath{_{L}}, \ensuremath{\sigma}{} \ensuremath{\in}{} Q\ensuremath{_{R}} of \ensuremath{\mu}{}(\ensuremath{\pi}{})\ensuremath{\mu}{}(\ensuremath{\sigma}{})
t\ensuremath{^{nz(\ensuremath{\pi}{})\ensuremath{\cdot}{}nz(\ensuremath{\sigma}{})}} = \ensuremath{\Sigma}{}\ensuremath{_{j}} c\ensuremath{_{R,j}} \ensuremath{\prod}{}\ensuremath{_{i=1..L}} (t\ensuremath{^{j}} \ensuremath{-}
(2i\ensuremath{-}1)),

where Q is the Dowling lattice of Section 4.5, nz counts
non-zero signed blocks, and \ensuremath{\Sigma}{}\ensuremath{_{j}} c\ensuremath{_{R,j}} y\ensuremath{^{j}} =
(y\ensuremath{-}1)(y\ensuremath{-}3)\ensuremath{\cdots}{}(y\ensuremath{-}2R+1).

\emph{Proof.} A matrix x determines the largest \ensuremath{\pi}{}(x) \ensuremath{\in}{} Q\ensuremath{_{L}}
whose conditions it satisfies: zero rows form the zero set,
and the other rows are grouped by equality up to sign. Every
\ensuremath{\pi}{} with x \ensuremath{\in}{} V\ensuremath{_{\ensuremath{\pi}{}}} lies below \ensuremath{\pi}{}(x), so the conditions satisfied
by x form a principal ideal, and likewise for columns.
Inclusion--exclusion over Q\ensuremath{_{L}} \ensuremath{\times}{} Q\ensuremath{_{R}} then gives the first
sum. V\ensuremath{_{\ensuremath{\pi}{},\ensuremath{\sigma}{}}} \ensuremath{\cap}{} E\ensuremath{^{L\ensuremath{\times}{}R}} has t\ensuremath{^{nz(\ensuremath{\pi}{})nz(\ensuremath{\sigma}{})}} points
because E = \ensuremath{-}E. For the second form, sum out the rows first.
Choosing L rows from the (t\ensuremath{^{j}} \ensuremath{-} 1)/2 pairs \ensuremath{\pm}{}v of non-zero
vectors, injectively and with a sign, gives (t\ensuremath{^{j}} \ensuremath{-}
1)(t\ensuremath{^{j}} \ensuremath{-} 3)\ensuremath{\cdots}{}(t\ensuremath{^{j}} \ensuremath{-} 2L + 1). The column Dowling sum
\ensuremath{\Sigma}{}\ensuremath{_{\ensuremath{\sigma}{}}} \ensuremath{\mu}{}(\ensuremath{\sigma}{}) y\ensuremath{^{nz(\ensuremath{\sigma}{})}} is the characteristic polynomial
(y\ensuremath{-}1)(y\ensuremath{-}3)\ensuremath{\cdots}{}(y\ensuremath{-}2R+1) of the B\ensuremath{_{R}} arrangement. \ensuremath{\qedsymbol}{}

Brute force agrees at (L, R, t) = (1,1,3), (2,2,3), (2,3,3),
(3,3,3), (1,2,5), (2,2,5), (2,3,5), with values 2, 48, 192,
12000, 8, 496, 10560. The type-B Stirling numbers c\ensuremath{_{R,j}}
replace s(R+1, j+1). The analogue of Proposition 8.6 is \ensuremath{\Sigma}{}\ensuremath{_{L}}
(a\ensuremath{^{L}}/L!) B\ensuremath{^{\ensuremath{\pm}{}}}(L, R; t) = \ensuremath{\Sigma}{}\ensuremath{_{j}} c\ensuremath{_{R,j}} (1 +
2a)\ensuremath{^{(t^j \ensuremath{-} 1)/2}}. Since the arrangement is embedded
in B\ensuremath{_{LR}}, this is an instance of Blass--Sagan's theorem
that, for such arrangements, \ensuremath{\chi}{}(t) counts the points of the
cube {[}\ensuremath{-}s, s{]}\ensuremath{^{n}} off the arrangement {[}BS98, Thm
2.1{]}. That is the hyperoctahedral input for open problem
14 and the signed counterpart of open problem 15.

\textbf{Proposition 7.4 (a sign-reversing involution, and
the main term).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Involution.} Expand Proposition 7.2 as follows. Each
  column k = 1, \ldots, R is either ``new'' or a ``copy'' of
  one of the k earlier columns 0, 1, \ldots, k \ensuremath{-} 1, where
  column 0 is the phantom zero column. This gives (y \ensuremath{-} 1)(y
  \ensuremath{-} 2)\ensuremath{\cdots}{}(y \ensuremath{-} R) = \ensuremath{\Sigma}{}\ensuremath{_{j}} s(R+1, j+1) y\ensuremath{^{j}} with sign
  (\ensuremath{-}1)\ensuremath{^{\#copies}}. Then choose L distinct non-zero rows
  on the j new columns, in (q\ensuremath{^{j}} \ensuremath{-} 1)\ensuremath{_{L}} ways. Each object
  determines a matrix M, and its rows are distinct and
  non-zero iff their restrictions to the new columns are.
  Let k be the least column equal to an earlier column, or
  zero. By minimality exactly one earlier column equals it:
  either a new column or the phantom. Toggle column k
  between ``new'' and ``copy of that column''. This keeps M
  and every other choice, changes j by one, and reverses the
  sign. The fixed points have all columns new and pairwise
  distinct, so they are exactly the reduced patterns. The
  same toggle proves Proposition 7.3, with the 2k \ensuremath{-} 1
  non-new options ``zero'' and ``\ensuremath{\pm}{} copy of column k\ensuremath{'}
  \textless{} k''. Both Stirling formulas are therefore
  Garsia--Milne cancellations, and the positive form of B(L,
  R; q) is its fixed-point set.
\item
  \emph{Main term.} B(L, R; q) = (q\ensuremath{^{R}} \ensuremath{-} 1)\ensuremath{_{L}} (1 + E),
  where (x)\ensuremath{_{L}} denotes the falling factorial and
  \textbar E\textbar{} \ensuremath{\le}{} \ensuremath{\prod}{}\ensuremath{_{i=1}}\ensuremath{^{R}} (1 + i q\ensuremath{^{\ensuremath{-}L}})
  \ensuremath{-} 1 \ensuremath{\le}{} e\ensuremath{^{R(R+1)/(2q^L)}} \ensuremath{-} 1. The same holds with L
  and R exchanged. For the signed count, B\ensuremath{^{\ensuremath{\pm}{}}}(L, R; t) =
  \ensuremath{\prod}{}\ensuremath{_{i=1}}\ensuremath{^{L}} (t\ensuremath{^{R}} \ensuremath{-} (2i \ensuremath{-} 1)) (1 + E\ensuremath{^{\ensuremath{\pm}{}}}) with
  \textbar E\ensuremath{^{\ensuremath{\pm}{}}}\textbar{} \ensuremath{\le}{} \ensuremath{\prod}{}\ensuremath{_{k=1}}\ensuremath{^{R}} (1 + (2k \ensuremath{-} 1)
  t\ensuremath{^{\ensuremath{-}L}}) \ensuremath{-} 1. \emph{Proof.} \ensuremath{\Sigma}{}\ensuremath{_{k}} \textbar s(R+1,
  R+1\ensuremath{-}k)\textbar{} z\ensuremath{^{k}} = \ensuremath{\prod}{}\ensuremath{_{i=1}}\ensuremath{^{R}} (1 + iz). Also (q\ensuremath{^{j}} \ensuremath{-}
  i)/(q\ensuremath{^{R}} \ensuremath{-} i) \ensuremath{\le}{} q\ensuremath{^{j\ensuremath{-}R}} for i \ensuremath{\ge}{} 0, so (q\ensuremath{^{j}} \ensuremath{-}
  1)\ensuremath{_{L}}/(q\ensuremath{^{R}} \ensuremath{-} 1)\ensuremath{_{L}} \ensuremath{\le}{} q\ensuremath{^{\ensuremath{-}(R\ensuremath{-}j)L}}; a factor that
  reaches 0 only helps. In the signed case t is odd, so the
  product vanishes exactly when 2i \ensuremath{-} 1 = t\ensuremath{^{j}}. \ensuremath{\qedsymbol}{} Checked for q
  \ensuremath{\le}{} 4 with L, R \ensuremath{\le}{} 7, and for t = 3, 5 with L, R \ensuremath{\le}{} 5; the
  ratio \textbar E\textbar/bound reaches 0.994. So B(L, R;
  q) \ensuremath{\sim}{} q\ensuremath{^{LR}} whenever R\ensuremath{^{2}} = o(q\ensuremath{^{L}}) or L\ensuremath{^{2}} =
  o(q\ensuremath{^{R}}), in particular along every ray of the
  bifiltration. It substitutes for a
  Cameron--Prellberg--Stark positive sum, which is not
  available for F\ensuremath{_{1010}}.
\end{enumerate}

\textbf{Proposition 7.5 (positive series and growth along
the diagonal).} By Proposition 7.4(1), B(L, R; q) is the
number of fixed points of a sign-reversing involution, hence
a positive count. The groupoid count is therefore a positive
series:

\[
G(n,m;q)=\sum_{L\le n,\;R\le m} B(L,R;q)\,\frac{2^{L}\binom nL\,2^{R}\binom mR}{L!\,R!},
\]

since the weight vectors with mass \ensuremath{\le}{} n on L labelled rows
number 2\ensuremath{^{L}} C(n, L). Along the diagonal,

\[
G(n,n;q)\;\sim\;q^{n^2}\,\frac{4^{n}}{(n!)^{2}}\qquad(n\to\infty,\ q\ \text{fixed}),
\]

and O(n, n; q) has the same leading term, as do the
non-degenerate counts at level k = q \ensuremath{-} 1.

\emph{Proof.}

\begin{itemize}
\tightlist
\item
  By Proposition 7.4(2), B(n, n; q) = q\ensuremath{^{n\ensuremath{^{2}}}}(1 +
  O(n\ensuremath{^{2}}q\ensuremath{^{\ensuremath{-}n}})).
\item
  The term (L, R) = (n \ensuremath{-} a, n \ensuremath{-} b) is at most
  q\ensuremath{^{\ensuremath{-}(a+b)n+ab}}\ensuremath{\cdot}{}n\ensuremath{^{2(a+b)}} times the main term,
  and these ratios sum to O(n\ensuremath{^{4}}q\ensuremath{^{\ensuremath{-}n}}).
\item
  O \ensuremath{-} G counts patterns with a non-trivial automorphism.
  These have at most (LR + (L \ensuremath{-} 2)(R \ensuremath{-} 2))/2 cell orbits
  (Proposition 6.9), hence O(q\ensuremath{^{n\ensuremath{^{2}}\ensuremath{-}2n+2}}) of them.
\item
  Lower q in the inclusion--exclusion contributes
  (q\ensuremath{'})\ensuremath{^{n\ensuremath{^{2}}}} \ensuremath{\ll}{} q\ensuremath{^{n\ensuremath{^{2}}}}. \ensuremath{\qedsymbol}{}
\end{itemize}

The ratio G/(q\ensuremath{^{n\ensuremath{^{2}}}}4\ensuremath{^{n}}/n!\ensuremath{^{2}}) at n = 8 is 0.9704 (q =
2), 0.9988 (q = 3) and 0.9999 (q = 4).

This positive series is the analogue of a
Cameron--Prellberg--Stark sum. A CPS-type sum indexed by
smaller combinatorial objects, with exponentially decaying
corrections, is still open.

\hypertarget{cohomology}{%
\subsection{7.2 Cohomology}\label{cohomology}}

\textbf{Theorem 7.6.} As S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}-representations over \ensuremath{\mathbb{Q}},

\begin{gather*}
H^*(X(L,R);\mathbb Q)\;\cong\;\bigoplus_{a=0}^{L-1}\bigoplus_{b=0}^{R-1} H^a(\mathrm{PConf}_L(\mathbb C))\boxtimes H^b(\mathrm{PConf}_R(\mathbb C)) \\
\deg = 2(aR+bL-ab)-a-b .
\end{gather*}

\emph{Proof.} Step 1 (intervals). {[}\ensuremath{\hat{0}}, (\ensuremath{\pi}{}, \ensuremath{\sigma}{}){]} \ensuremath{\cong}{} {[}\ensuremath{\hat{0}},
\ensuremath{\pi}{}{]} \ensuremath{\times}{} {[}\ensuremath{\hat{0}}, \ensuremath{\sigma}{}{]} is a product of products of partition
lattices, hence Cohen--Macaulay. The open interval has
reduced homology only in degree r \ensuremath{-} 2, where r = a + b, a =
L \ensuremath{-} \textbar \ensuremath{\pi}{}\textbar{} and b = R \ensuremath{-} \textbar \ensuremath{\sigma}{}\textbar.

Step 2 (equivariant Goresky--MacPherson). For a complex
subspace arrangement with a finite group G acting linearly,
\ensuremath{\tilde{H}}\ensuremath{^{i}}(complement; \ensuremath{\mathbb{Q}}) \ensuremath{\cong}{} \ensuremath{\oplus}{} over G-orbits of flats x
\textgreater{} \ensuremath{\hat{0}} of Ind\ensuremath{_{G_x}}\ensuremath{^{G}}
\ensuremath{\tilde{H}}\ensuremath{_{2codim(x)\ensuremath{-}2\ensuremath{-}i}}((\ensuremath{\hat{0}}, x)), with trivial orientation
character because G acts complex-linearly {[}GM, SW97{]}.
With homology in degree r \ensuremath{-} 2, the flat (\ensuremath{\pi}{}, \ensuremath{\sigma}{}) contributes
in degree 2\ensuremath{\cdot}{}codim \ensuremath{-} r, and codim = LR \ensuremath{-} (L\ensuremath{-}a)(R\ensuremath{-}b) = aR + bL
\ensuremath{-} ab.

Step 3 (characters). For g = (\ensuremath{\alpha}{}, \ensuremath{\beta}{}), the trace on the sum
over an orbit of induced pieces is the sum over g-fixed
flats of the trace on that flat's piece. By the Hopf trace
formula and the Lefschetz principle for order complexes, the
trace on \ensuremath{\tilde{H}}\ensuremath{_{r\ensuremath{-}2}}((\ensuremath{\hat{0}}, x)) is (\ensuremath{-}1)\ensuremath{^{r}} \ensuremath{\mu}{}\ensuremath{_{P^g}}(\ensuremath{\hat{0}}, x),
the M\"obius function of the g-fixed subposet. Fixed subposets
of products are products and M\"obius functions multiply, so
the character of the (a, b) piece is

\[
\chi_{a,b}(\alpha,\beta)=\Bigl[\sum_{\pi\in\Pi_L^{\alpha},\,|\pi|=L-a}(-1)^a\mu_{\Pi_L^{\alpha}}(\hat0,\pi)\Bigr]\cdot\Bigl[\sum_{\sigma\in\Pi_R^{\beta},\,|\sigma|=R-b}(-1)^b\mu_{\Pi_R^{\beta}}(\hat0,\sigma)\Bigr].
\]

Step 4 (identify the factors). The same computation for the
braid arrangement in \ensuremath{\mathbb{C}}\ensuremath{^{L}} (flats \ensuremath{\Pi}{}\ensuremath{_{L}}, codimension equal to
rank) puts the flat \ensuremath{\pi}{} of rank a in degree a. Its character
is the first bracket, which is the equivariant
Orlik--Solomon (Lehrer--Solomon) description {[}OS80,
LS86{]} of H\ensuremath{^{a}}(PConf\ensuremath{_{L}}(\ensuremath{\mathbb{C}})). Rational representations with
equal characters are isomorphic. \ensuremath{\qedsymbol}{}

\textbf{Corollary 7.7.} For L, R \ensuremath{\ge}{} 2 the invariant subspace
is 4-dimensional, in degrees 0, 2R\ensuremath{-}1, 2L\ensuremath{-}1 and 2L+2R\ensuremath{-}4. The
(a, b) piece has dimension \textbar s(L,
L\ensuremath{-}a)\textbar\ensuremath{\cdot}{}\textbar s(R, R\ensuremath{-}b)\textbar.

\emph{Proof.} By transfer H\ensuremath{^{a}}(PConf\ensuremath{_{n}}(\ensuremath{\mathbb{C}}))\ensuremath{^{S\ensuremath{_{n}}}} =
H\ensuremath{^{a}}(UConf\ensuremath{_{n}}(\ensuremath{\mathbb{C}}); \ensuremath{\mathbb{Q}}), which is \ensuremath{\mathbb{Q}} for a = 0, 1 and 0 otherwise
when n \ensuremath{\ge}{} 2 {[}Arn69{]}. Invariants of an outer tensor
product are the tensor product of invariants, so only (a, b)
\ensuremath{\in}{} \{0, 1\}\ensuremath{^{2}} contributes. \ensuremath{\qedsymbol}{}

The joint class sits two below the sum of the degrees of the
row and column classes, because the row and column flats
meet in codimension L+R\ensuremath{-}1 rather than L+R: the \ensuremath{-}ab cross
term seen in a single class.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
(L, R)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Poincar\'e polynomial
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
invariant part
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(2, 2) & 1 + 2t\ensuremath{^{3}} + t\ensuremath{^{4}} & 1 + 2t\ensuremath{^{3}} + t\ensuremath{^{4}} \\
(2, 3) & 1 + 3t\ensuremath{^{3}} + t\ensuremath{^{5}} + 5t\ensuremath{^{6}} + 2t\ensuremath{^{7}} & 1 + t\ensuremath{^{3}} + t\ensuremath{^{5}} + t\ensuremath{^{6}} \\
(3, 3) & 1 + 6t\ensuremath{^{5}} + 9t\ensuremath{^{8}} + 4t\ensuremath{^{10}} + 12t\ensuremath{^{11}} + 4t\ensuremath{^{12}} & 1 + 2t\ensuremath{^{5}} +
t\ensuremath{^{8}} \\
(2, 4) & 1 + 6t\ensuremath{^{3}} + 11t\ensuremath{^{6}} + t\ensuremath{^{7}} + 6t\ensuremath{^{8}} + 17t\ensuremath{^{9}} + 6t\ensuremath{^{10}} & 1 + t\ensuremath{^{3}} +
t\ensuremath{^{7}} + t\ensuremath{^{8}} \\
(3, 4) & 1 + 6t\ensuremath{^{5}} + 3t\ensuremath{^{7}} + 29t\ensuremath{^{10}} + 33t\ensuremath{^{13}} + 2t\ensuremath{^{14}} + 18t\ensuremath{^{15}} +
40t\ensuremath{^{16}} + 12t\ensuremath{^{17}} & 1 + t\ensuremath{^{5}} + t\ensuremath{^{7}} + t\ensuremath{^{10}} \\
\end{longtable}

With signs (\ensuremath{-}1)\ensuremath{^{degree}}, each polynomial sums to
A\ensuremath{_{L,R}}(1) = 0, and the invariant column agrees with
Corollary 7.7 in every row. All decompositions were checked
by direct character computation for L, R \ensuremath{\le}{} 6, and no sign
representation of either factor occurs in these cases.

\hypertarget{stability-reciprocity-weights}{%
\subsection{7.3 Stability, reciprocity,
weights}\label{stability-reciprocity-weights}}

\begin{itemize}
\tightlist
\item
  \textbf{Stability.} Each (a, b) piece is an outer tensor
  product of representation-stable FI-modules {[}CEF15{]},
  so its character is a product of character polynomials for
  L \ensuremath{\ge}{} 2a, R \ensuremath{\ge}{} 2b: FI \ensuremath{\times}{} FI stability holds piece by piece. It
  fails degree by degree, since the lowest positive degree
  min(2L\ensuremath{-}1, 2R\ensuremath{-}1) grows with L, R.
\item
  \textbf{Reciprocity.} Counting L-element multisets of rows
  whose column functions are pairwise distinct gives \ensuremath{\Sigma}{}\ensuremath{_{j}} s(R,
  j)\ensuremath{\cdot}{}multichoose(q\ensuremath{^{j}}, L), and multichoose(N, L) = (\ensuremath{-}1)\ensuremath{^{L}} C(\ensuremath{-}N,
  L). So the multiset count is (\ensuremath{-}1)\ensuremath{^{L}}\ensuremath{\cdot}{}A\ensuremath{_{L,R}}/L! with
  every q\ensuremath{^{j}} replaced by \ensuremath{-}q\ensuremath{^{j}}: a sign flip in each N = q\ensuremath{^{j}}
  separately. A search over M\"obius maps of the roots found
  no fractional-linear symmetry in q for (2,3), (3,3),
  (2,4), (3,4). For the type-B count (Q\ensuremath{-}1)(Q\ensuremath{-}3)\ensuremath{\cdots}{}(Q\ensuremath{-}2k+1) the
  same operation is Ehrhart reciprocity of the
  cross-polytope.
\item
  \textbf{Weights (conditional).} If the (a, b) piece
  carries Frobenius weight q\ensuremath{^{codim}} {[}BE97{]}, the
  twisted Grothendieck--Lefschetz count of \ensuremath{\chi}{}\ensuremath{_{L}} \ensuremath{\otimes}{} \ensuremath{\chi}{}\ensuremath{_{R}} is \ensuremath{\Sigma}{}
  (\ensuremath{-}1)\ensuremath{^{a+b}} q\ensuremath{^{(L\ensuremath{-}a)(R\ensuremath{-}b)}}\ensuremath{\langle}{}\ensuremath{\chi}{}\ensuremath{_{L}}, H\ensuremath{^{a}}\ensuremath{\rangle}{}\ensuremath{\langle}{}\ensuremath{\chi}{}\ensuremath{_{R}}, H\ensuremath{^{b}}\ensuremath{\rangle}{}.
  Grouped by b with N = q\ensuremath{^{R\ensuremath{-}b}}, each inner sum is a
  Church--Ellenberg--Farb statistic of squarefree degree-L
  polynomials over \ensuremath{\mathbb{F}}\ensuremath{_{N}}. The trivial character returns
  A\ensuremath{_{L,R}}(q).
\item
  \textbf{Orbits versus groupoid counts.} Burnside's lemma
  splits the number of S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}-orbits of decorated
  patterns into the groupoid term
  \textbar X\textbar/\textbar G\textbar{} plus the
  contribution of non-identity elements. For patterns, (\ensuremath{\alpha}{},
  1) and (1, \ensuremath{\beta}{}) with \ensuremath{\alpha}{}, \ensuremath{\beta}{} \ensuremath{\neq}{} 1 fix nothing, so only
  simultaneous row-and-column symmetries contribute. These
  are exactly the automorphisms that drive Part III.
\end{itemize}

\hypertarget{the-reduced-locus}{%
\subsection{7.4 The reduced locus}\label{the-reduced-locus}}

The normal form requires rows and columns to be distinct and
non-empty, so the matching geometric object is

\begin{multline*}
X^{\circ}(L,R)=\{A\in\mathbb C^{L\times R}:\ \text{rows pairwise distinct and nonzero,}\\ \text{columns pairwise distinct and nonzero}\},
\end{multline*}

the complement of the arrangement of the \{row\ensuremath{_{i}} =
row\ensuremath{_{i}}\ensuremath{'}\}, \{col\ensuremath{_{j}} = col\ensuremath{_{j}}\ensuremath{'}\}, \{row\ensuremath{_{i}} = 0\} and \{col\ensuremath{_{j}}
= 0\}. Its \ensuremath{\mathbb{F}}\ensuremath{_{q}}-points are the reduced q-coloured patterns,
counted by B\ensuremath{_{L,R}}(q).

\textbf{Lemma 7.8 (phantom row and column).} X\ensuremath{^\circ}{}(L, R) \ensuremath{\cong}{} \{A
\ensuremath{\in}{} X(L+1, R+1) : row L+1 = 0, column R+1 = 0\}. A row is
distinct from the zero phantom row iff it is nonzero, and
likewise for columns. \ensuremath{\qedsymbol}{}

Hence the intersection lattice L\ensuremath{^\circ}{}\ensuremath{_{L,R}} is \ensuremath{\Pi}{}\ensuremath{_{L+1}} \ensuremath{\times}{}
\ensuremath{\Pi}{}\ensuremath{_{R+1}} with every pair (\ensuremath{\pi}{}\ensuremath{'}, \ensuremath{\sigma}{}\ensuremath{'}) having
\textbar \ensuremath{\pi}{}\ensuremath{'}\textbar{} = 1 or \textbar \ensuremath{\sigma}{}\ensuremath{'}\textbar{} = 1
collapsed to the single flat \{0\}. The flat (\ensuremath{\pi}{}\ensuremath{'}, \ensuremath{\sigma}{}\ensuremath{'}) has
dimension (\textbar \ensuremath{\pi}{}\ensuremath{'}\textbar\ensuremath{-}1)(\textbar \ensuremath{\sigma}{}\ensuremath{'}\textbar\ensuremath{-}1),
since the block of the phantom is the zero block. At (3, 3)
this gives 15\ensuremath{\cdot}{}15 \ensuremath{-} 29 + 1 = 197 flats.

\textbf{Lemma 7.9 (the origin).} \ensuremath{\mu}{}(\ensuremath{\hat{0}}, \{0\}) = B\ensuremath{_{L,R}}(0)
= (\ensuremath{-}1)\ensuremath{^{L+R+1}} L!\ensuremath{\cdot}{}R!.

\emph{Proof.} Only the terms with i = 0 or j = 0 survive at
q = 0. Since \ensuremath{\Sigma}{}\ensuremath{_{k}} s(n, k) = 0 for n \ensuremath{\ge}{} 2, they sum to \ensuremath{-}s(L+1,
1)s(R+1, 1) = \ensuremath{-}(\ensuremath{-}1)\ensuremath{^{L}}L!\ensuremath{\cdot}{}(\ensuremath{-}1)\ensuremath{^{R}}R!. \ensuremath{\qedsymbol}{}

\textbf{Theorem 7.10 (Betti numbers of X\ensuremath{^\circ}{}).} For all L, R \ensuremath{\ge}{}
1 the rational Betti numbers of X\ensuremath{^\circ}{}(L, R) are

\[
P^{\circ}_{L,R}(t)=\sum_{1\le i\le L,\ 1\le j\le R}\bigl|s(L+1,i+1)\,s(R+1,j+1)\bigr|\,t^{\,2(LR-ij)-(L-i)-(R-j)}\;+\;L!\,R!\;t^{\,2LR-L-R+1}.
\]

In words: every flat contributes \textbar \ensuremath{\mu}{}\textbar{} in the
single degree 2\ensuremath{\cdot}{}codim \ensuremath{-} rank, so the Betti numbers are the
absolute values of the coefficients of B\ensuremath{_{L,R}}(q), placed
by flat type. The total Betti number is L!R!(LR+1) and the
Euler characteristic is 0 (free \ensuremath{\mathbb{C}}\ensuremath{\times}{} scaling).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
(L, R)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
P\ensuremath{^\circ}{}\ensuremath{_{L,R}}(t)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
total
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(1, 1) & 1 + t & 2 \\
(1, 2) & 1 + 3t + 2t\ensuremath{^{2}} & 6 \\
(2, 2) & 1 + 6t\ensuremath{^{3}} + 9t\ensuremath{^{4}} + 4t\ensuremath{^{5}} & 20 \\
(2, 3) & 1 + 6t\ensuremath{^{3}} + 3t\ensuremath{^{5}} + 29t\ensuremath{^{6}} + 33t\ensuremath{^{7}} + 12t\ensuremath{^{8}} & 84 \\
(3, 3) & 1 + 12t\ensuremath{^{5}} + 36t\ensuremath{^{8}} + 22t\ensuremath{^{10}} + 132t\ensuremath{^{11}} + 121t\ensuremath{^{12}} + 36t\ensuremath{^{13}} &
360 \\
\end{longtable}

\emph{Proof.} Step 1 (the lattice). The flats other than
\{0\} are the pairs (\ensuremath{\pi}{}\ensuremath{'}, \ensuremath{\sigma}{}\ensuremath{'}) with \textbar \ensuremath{\pi}{}\ensuremath{'}\textbar{} \ensuremath{\ge}{} 2
and \textbar \ensuremath{\sigma}{}\ensuremath{'}\textbar{} \ensuremath{\ge}{} 2. They are pairwise distinct
and ordered by refinement in each factor, as in Lemma 7.1:
since \textbar \ensuremath{\sigma}{}\ensuremath{'}\textbar{} \ensuremath{\ge}{} 2, a generic element of the
flat has row-equality partition exactly \ensuremath{\pi}{}\ensuremath{'}, and
symmetrically for columns. The flat \{0\} lies in all of
them, so it is the top of L\ensuremath{^\circ}{}\ensuremath{_{L,R}}.

Step 2 (flats other than \{0\}). For F = (\ensuremath{\pi}{}\ensuremath{'}, \ensuremath{\sigma}{}\ensuremath{'}) every
element below F again has at least two blocks on each side,
so {[}\ensuremath{\hat{0}}, F{]} \ensuremath{\cong}{} {[}\ensuremath{\hat{0}}, \ensuremath{\pi}{}\ensuremath{'}{]} \ensuremath{\times}{} {[}\ensuremath{\hat{0}}, \ensuremath{\sigma}{}\ensuremath{'}{]} inside \ensuremath{\Pi}{}\ensuremath{_{L+1}}
\ensuremath{\times}{} \ensuremath{\Pi}{}\ensuremath{_{R+1}}. This is a product of products of partition
lattices, hence Cohen--Macaulay. By Goresky--MacPherson, F
contributes \textbar \ensuremath{\mu}{}(\ensuremath{\hat{0}}, F)\textbar{} in the single degree
2\ensuremath{\cdot}{}codim F \ensuremath{-} rank F. Writing \textbar \ensuremath{\pi}{}\ensuremath{'}\textbar{} = i+1 and
\textbar \ensuremath{\sigma}{}\ensuremath{'}\textbar{} = j+1, we have codim F = LR \ensuremath{-} ij and
rank F = (L\ensuremath{-}i) + (R\ensuremath{-}j), and the sum of \textbar \ensuremath{\mu}{}\textbar{}
over these flats is the product of Whitney numbers
\textbar s(L+1, i+1)\textbar\ensuremath{\cdot}{}\textbar s(R+1, j+1)\textbar.

Step 3 (the collapsed top). The open interval (\ensuremath{\hat{0}}, \{0\}) is
the set of pairs (\ensuremath{\pi}{}\ensuremath{'}, \ensuremath{\sigma}{}\ensuremath{'}) with \ensuremath{\pi}{}\ensuremath{'} \ensuremath{\neq}{} \ensuremath{\hat{1}} and \ensuremath{\sigma}{}\ensuremath{'} \ensuremath{\neq}{} \ensuremath{\hat{1}}, minus (\ensuremath{\hat{0}},
\ensuremath{\hat{0}}). With P = \ensuremath{\bar{\Pi}}\ensuremath{_{L+1}} and Q = \ensuremath{\bar{\Pi}}\ensuremath{_{R+1}} the proper parts,
this is (P \ensuremath{\cup}{} \{\ensuremath{\hat{0}}\}) \ensuremath{\times}{} (Q \ensuremath{\cup}{} \{\ensuremath{\hat{0}}\}) \ensuremath{\setminus}{} \{(\ensuremath{\hat{0}}, \ensuremath{\hat{0}})\}. By Quillen's
theorem {[}Qui78{]} ({[}Wac07, Thm 5.1.5{]}) there is an
(S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}})-equivariant homeomorphism of this poset with
the join P \ensuremath{\ast}{} Q. Each \ensuremath{\bar{\Pi}}\ensuremath{_{n+1}} is a wedge of n! spheres of
dimension n\ensuremath{-}2, so the join is a wedge of L!\ensuremath{\cdot}{}R! spheres of
dimension L+R\ensuremath{-}3. Goresky--MacPherson places this in
cohomological degree 2LR \ensuremath{-} 2 \ensuremath{-} (L+R\ensuremath{-}3) = 2LR \ensuremath{-} L \ensuremath{-} R + 1.
Adding Steps 2 and 3 gives the formula. \ensuremath{\qedsymbol}{}

The total Betti number is
\ensuremath{\Sigma}{}\ensuremath{_{i\ensuremath{\ge}{}1}}\textbar s(L+1,i+1)\textbar\ensuremath{\cdot}{}\ensuremath{\Sigma}{}\ensuremath{_{j\ensuremath{\ge}{}1}}\textbar s(R+1,j+1)\textbar{}
+ L!R! = L\ensuremath{\cdot}{}L!\ensuremath{\cdot}{}R\ensuremath{\cdot}{}R! + L!R! = L!R!(LR+1). A direct
Goresky--MacPherson computation with order-complex homology
for L, R \ensuremath{\le}{} 3 agrees, and Lemma 7.9 is the
Euler-characteristic shadow of Step 3. Further values from
the formula:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
(L, R)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
P\ensuremath{^\circ}{}\ensuremath{_{L,R}}(t)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
total
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(1, 4) & 1 + 10t + 35t\ensuremath{^{2}} + 50t\ensuremath{^{3}} + 24t\ensuremath{^{4}} & 120 \\
(2, 4) & 1 + 10t\ensuremath{^{3}} + 35t\ensuremath{^{6}} + 3t\ensuremath{^{7}} + 30t\ensuremath{^{8}} + 155t\ensuremath{^{9}} + 150t\ensuremath{^{10}} +
48t\ensuremath{^{11}} & 432 \\
(3, 4) & 1 + 10t\ensuremath{^{5}} + 6t\ensuremath{^{7}} + 95t\ensuremath{^{10}} + 210t\ensuremath{^{13}} + 11t\ensuremath{^{14}} + 160t\ensuremath{^{15}} +
685t\ensuremath{^{16}} + 550t\ensuremath{^{17}} + 144t\ensuremath{^{18}} & 1872 \\
\end{longtable}

X\ensuremath{^\circ}{}(1, R) is PConf\ensuremath{_{R}}(\ensuremath{\mathbb{C}}\ensuremath{^{\ensuremath{\times}{}}}), and the (1, 4) row is its
Poincar\'e polynomial (1+t)(1+2t)(1+3t)(1+4t), as it must be.

\textbf{Theorem 7.11 (equivariant cohomology of X\ensuremath{^\circ}{}).} As
S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}-representations over \ensuremath{\mathbb{Q}},

\begin{multline*}
H^*(X^{\circ}(L,R);\mathbb Q)\;\cong\;\bigoplus_{a=0}^{L-1}\bigoplus_{b=0}^{R-1}H^a(\mathrm{PConf}_L(\mathbb C^{\times}))\boxtimes H^b(\mathrm{PConf}_R(\mathbb C^{\times}))\,[\,2(aR+bL-ab)-a-b\,]\\ \oplus\;\mathbb Q[S_L\times S_R]\,[\,2LR-L-R+1\,].
\end{multline*}

\emph{Proof.} Top piece: by the poset K\"unneth theorem for
joins ({[}Wac07, Thm 5.1.4{]}), \ensuremath{\tilde{H}}\ensuremath{_{L+R\ensuremath{-}3}}(P \ensuremath{\ast}{} Q) \ensuremath{\cong}{}
\ensuremath{\tilde{H}}\ensuremath{_{L\ensuremath{-}2}}(\ensuremath{\bar{\Pi}}\ensuremath{_{L+1}}) \ensuremath{\otimes}{} \ensuremath{\tilde{H}}\ensuremath{_{R\ensuremath{-}2}}(\ensuremath{\bar{\Pi}}\ensuremath{_{R+1}}). By
Stanley's theorem {[}Sta72{]} ({[}Wac07, eq. 3.2.2{]}) the
restriction of \ensuremath{\tilde{H}}\ensuremath{_{n\ensuremath{-}3}}(\ensuremath{\bar{\Pi}}\ensuremath{_{n}}) to S\ensuremath{_{n\ensuremath{-}1}} is the regular
representation, and the orientation character is trivial
because the group acts complex-linearly. Other pieces:
exactly as in Steps 3--4 of the proof of Theorem 7.6, the
(a, b) piece has character equal to the product of the
characters of the Whitney homology of \ensuremath{\Pi}{}\ensuremath{_{L+1}} at rank a,
restricted to S\ensuremath{_{L}}, and of \ensuremath{\Pi}{}\ensuremath{_{R+1}} at rank b, restricted
to S\ensuremath{_{R}}. By Orlik--Solomon and Lehrer--Solomon {[}OS80,
LS86{]}, these are H\ensuremath{^{a}}(PConf\ensuremath{_{L+1}}(\ensuremath{\mathbb{C}})) and
H\ensuremath{^{b}}(PConf\ensuremath{_{R+1}}(\ensuremath{\mathbb{C}})) restricted. Finally, (z\ensuremath{_{1}}, \ldots,
z\ensuremath{_{L+1}}) \ensuremath{\mapsto}{} (z\ensuremath{_{L+1}}, (z\ensuremath{_{i}} \ensuremath{-} z\ensuremath{_{L+1}})\ensuremath{_{i\ensuremath{\le}{}L}}) is an
S\ensuremath{_{L}}-equivariant homeomorphism PConf\ensuremath{_{L+1}}(\ensuremath{\mathbb{C}}) \ensuremath{\cong}{} \ensuremath{\mathbb{C}} \ensuremath{\times}{}
PConf\ensuremath{_{L}}(\ensuremath{\mathbb{C}}\ensuremath{^{\ensuremath{\times}{}}}). \ensuremath{\qedsymbol}{}

Check: for every (\ensuremath{\alpha}{}, \ensuremath{\beta}{}) \ensuremath{\in}{} S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}} we computed the
Lefschetz number (reduced Euler characteristic of the fixed
subposet) of the collapsed interval, for (L, R) \ensuremath{\in}{} \{(1,1),
(1,2), (2,2), (2,3), (3,3), (1,4), (2,4), (3,4)\}. It is
(\ensuremath{-}1)\ensuremath{^{L+R\ensuremath{-}3}}L!R! at the identity and 0 everywhere else,
as the regular representation requires.

\textbf{Remark 7.12.} The pieces with a = L or b = R, which
involve the top classes of PConf(\ensuremath{\mathbb{C}}\ensuremath{^{\ensuremath{\times}{}}}), are exactly the
ones collapsed into the flat \{0\}. Of these only the
product of the two top classes survives. Since
H\ensuremath{^{L}}(PConf\ensuremath{_{L}}(\ensuremath{\mathbb{C}}\ensuremath{^{\ensuremath{\times}{}}})) \ensuremath{\cong}{} \ensuremath{\mathbb{Q}}{[}S\ensuremath{_{L}}{]}, it appears as \ensuremath{\mathbb{Q}}{[}S\ensuremath{_{L}} \ensuremath{\times}{}
S\ensuremath{_{R}}{]}, one degree higher than the (a, b) = (L, R) term of
the general formula would place it. The same
regular-representation fact controls the Euler
characteristic of the derived-versus-discrete gap (Theorem
10.5).

\textbf{Remarks.} (i) Unlike X(L, R), the M\"obius values of
L\ensuremath{^\circ}{} do not alternate in sign with codimension (e.g.~+36 and
+22 at codimensions 5 and 6 for (3, 3)), because rank and
codimension differ; the degree placement 2\ensuremath{\cdot}{}codim \ensuremath{-} rank
handles this. (ii) In X\ensuremath{^\circ}{}(3, 3) the six zero strata meet
pairwise in nine strata \ensuremath{\cong}{} X\ensuremath{^\circ}{}(2, 2) and have no triple
intersections. This gives a support spectral sequence for
X(3, 3) \ensuremath{\setminus}{} X\ensuremath{^\circ}{}(3, 3) whose first differential is the signed
incidence matrix of K\ensuremath{_{3,3}} with Gysin coefficients;
Theorem 7.10 makes it unnecessary for the Betti numbers.

\textbf{Checks.} B\ensuremath{_{3,3}}(2) = 174 and B\ensuremath{_{3,3}}(3) =
13,\allowbreak{}584 by brute force. For the 174 binary 3 \ensuremath{\times}{} 3 patterns the
edge distribution is 6, 36, 72, 42, 18 for 3 to 7 edges, and
the row \ensuremath{\times}{} column permutation character is 10 at
(transposition, transposition), 6 at (3-cycle, 3-cycle) and
0 at mixed classes.

Remark 7.13 (where the equivariant steps come from). The
proofs of Theorems 7.6 and 7.11 use three facts that
Sundaram {[}Sun94{]} states in the generality needed here.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For a Cohen--Macaulay poset P and an automorphism g, the
  trace of g on the top homology is (\ensuremath{-}1)\ensuremath{^{rank}} times the
  M\"obius number of the fixed subposet P\ensuremath{^{g}}, by the Hopf
  trace formula {[}Sun94, proof of Thm 1.10{]}. This is Step
  3 of Theorem 7.6.
\item
  Bj\"orner's isomorphism WH\ensuremath{_{i}}(P) \ensuremath{\cong}{} \ensuremath{\oplus}{} over x of rank i of \ensuremath{\tilde{H}}(\ensuremath{\hat{0}},
  x) is equivariant, and Whitney homology is acyclic as a
  virtual module: \ensuremath{\Sigma}{} (\ensuremath{-}1)\ensuremath{^{i}} WH\ensuremath{_{i}}(P) = 0 {[}Sun94, Lemma
  1.1, Thm 1.2{]}.
\item
  (Lehrer--Solomon) For x of type 1\ensuremath{^{m\ensuremath{_{1}}}} 2\ensuremath{^{m\ensuremath{_{2}}}} \ensuremath{\cdots}{},
  \ensuremath{\tilde{H}}(\ensuremath{\hat{0}}, x) is the wreath-product module \ensuremath{\otimes}{}\ensuremath{_{i}} (\ensuremath{\pi}{}\ensuremath{_{i}} \ensuremath{\wr}{} S\ensuremath{^{m\ensuremath{_{i}}}}),
  with Frobenius characteristic \ensuremath{\prod}{}\ensuremath{_{i}} h\ensuremath{^{m\ensuremath{_{i}}}}{[}ch \ensuremath{\pi}{}\ensuremath{_{i}}{]} (i
  odd) or e\ensuremath{^{m\ensuremath{_{i}}}}{[}ch \ensuremath{\pi}{}\ensuremath{_{i}}{]} (i even), where \ensuremath{\pi}{}\ensuremath{_{i}} is the top
  homology of \ensuremath{\Pi}{}\ensuremath{_{i}}. The outer group S\ensuremath{^{m\ensuremath{_{i}}}} acts through the
  trivial character when i is odd and through the sign when
  i is even {[}Sun94, Thm 1.7{]}.
\end{enumerate}

Fact 3 upgrades Theorem 7.11 from characters to modules flat
by flat. The flat (\ensuremath{\pi}{}\ensuremath{'}, \ensuremath{\sigma}{}\ensuremath{'}) contributes the module induced
from Stab \ensuremath{\pi}{}\ensuremath{'} \ensuremath{\times}{} Stab \ensuremath{\sigma}{}\ensuremath{'} of the outer tensor product of the
two wreath modules, with the phantom blocks contributing
only S\ensuremath{_{L}} and S\ensuremath{_{R}} restrictions. Sundaram's derivative rule
(restriction to S\ensuremath{_{n-1}} is \ensuremath{\partial}{}/\ensuremath{\partial}{}p\ensuremath{_{1}} on Frobenius characteristics
{[}Sun94, proof of Thm 2.1{]}) gives the (a, b) piece of
Theorem 7.11 in closed form:

ch = \ensuremath{\partial}{}\ensuremath{^{p\ensuremath{_{1}}}} ch WH\ensuremath{_{a}}(\ensuremath{\Pi}{}\ensuremath{^{L+1}}) \ensuremath{\otimes}{} \ensuremath{\partial}{}\ensuremath{^{p\ensuremath{_{1}}}} ch
WH\ensuremath{_{b}}(\ensuremath{\Pi}{}\ensuremath{^{R+1}}),

with ch WH given by the Lehrer--Solomon plethystic formula
{[}Sun94, Thm 1.8{]}. Sundaram also shows that the
restriction to S\ensuremath{_{n-1}} of the homology of every upper
rank-selection of \ensuremath{\Pi}{}\ensuremath{_{n}} is a permutation module with explicit
orbits {[}Sun94, Thm 2.1(2){]}. That extends Stanley's
regular-representation fact, which is the only input of
Theorem 7.11 and of the first proof of Theorem 10.5
(Corollary 6.7 gives a second proof, from the closed
formula).

The fixed-point M\"obius values used in Section 6 and Theorem
10.5 are Hanlon's {[}Han81, Thm 4; Han84, Thm 2.4{]}.
\ensuremath{\mu}{}(\ensuremath{\Pi}{}\ensuremath{_{n}}\ensuremath{^{\ensuremath{\sigma}{}}}) vanishes unless all cycles of \ensuremath{\sigma}{} have one
squarefree length d.~For m cycles of length d it equals
\ensuremath{\mu}{}(d)(\ensuremath{-}1)\ensuremath{^{m\ensuremath{-}1}}(m\ensuremath{-}1)! d\ensuremath{^{m\ensuremath{-}1}}. (In Hanlon's 1981 paper
the formula is stated for the meet-sublattice generated by
coatoms; it gives \ensuremath{\mu}{} of the whole fixed lattice exactly when
the bottom element is such a meet, which happens only in the
equal-length case.)

\textbf{Proposition 7.14 (twisted point counts).} Let F be
the q-Frobenius and g = (\ensuremath{\alpha}{}, \ensuremath{\beta}{}) \ensuremath{\in}{} S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}. Write \ensuremath{\chi}{}\ensuremath{^{a}}\ensuremath{_{L}}
for the character of H\ensuremath{^{a}}(PConf\ensuremath{_{L}}(\ensuremath{\mathbb{C}}\ensuremath{^{\ensuremath{\times}{}}})), as in Theorem
7.11. Then

\#\{A \ensuremath{\in}{} X\ensuremath{^\circ}{}(L, R)(\ensuremath{\bar{\mathbb{F}}}\ensuremath{_{q}}) : g\ensuremath{\cdot}{}F(A) = A\} = \ensuremath{\Sigma}{} over a \textless{}
L, b \textless{} R of (\ensuremath{-}1)\ensuremath{^{a+b}} \ensuremath{\chi}{}\ensuremath{^{a}}\ensuremath{_{L}}(\ensuremath{\alpha}{}) \ensuremath{\chi}{}\ensuremath{^{b}}\ensuremath{_{R}}(\ensuremath{\beta}{})
q\ensuremath{^{(L\ensuremath{-}a)(R\ensuremath{-}b)}} + (\ensuremath{-}1)\ensuremath{^{L+R+1}} \ensuremath{\chi}{}\ensuremath{_{reg}}(\ensuremath{\alpha}{}, \ensuremath{\beta}{}),

where \ensuremath{\chi}{}\ensuremath{_{reg}} is the regular character of S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}.

The left side is computed combinatorially. The flats of X\ensuremath{^\circ}{}
are pairs (\ensuremath{\pi}{}, \ensuremath{\sigma}{}) \ensuremath{\in}{} \ensuremath{\Pi}{}\ensuremath{_{L+1}} \ensuremath{\times}{} \ensuremath{\Pi}{}\ensuremath{_{R+1}}, the extra point
being the phantom zero row or column, with dimension
(\textbar \ensuremath{\pi}{}\textbar{} \ensuremath{-} 1)(\textbar \ensuremath{\sigma}{}\textbar{} \ensuremath{-} 1). A
gF-fixed point of a flat lies in the g-stable flat given by
the join of its g-orbit, and gF is a Frobenius for a twisted
\ensuremath{\mathbb{F}}\ensuremath{_{q}}-structure there, so Lang's theorem gives q\ensuremath{^{dim}}
points. M\"obius inversion over flats then gives the left side
as \ensuremath{\Sigma}{} \ensuremath{\mu}{}(\ensuremath{\hat{0}}, \ensuremath{\pi}{}) \ensuremath{\mu}{}(\ensuremath{\hat{0}}, \ensuremath{\sigma}{}) q\^{}((\textbar \ensuremath{\bar{\pi}}\textbar{} \ensuremath{-}
1)(\textbar \ensuremath{\bar{\sigma}}\textbar{} \ensuremath{-} 1)), with \ensuremath{\bar{\pi}} and \ensuremath{\bar{\sigma}} the joins of the
g-orbits.

\textbf{Proof of Proposition 7.14 from purity.} The right
side is what Theorem 7.11 predicts through the
Grothendieck--Lefschetz trace formula for gF, provided
Frobenius acts on the (a, b) piece by q\ensuremath{^{(L\ensuremath{-}a)(R\ensuremath{-}b)}}.
That input is Bj\"orner--Ekedahl's theorem in the following
form.

\begin{itemize}
\tightlist
\item
  \emph{Bj\"orner--Ekedahl {[}BE97{]}.} For the complement M
  of an arrangement of linear subspaces of \ensuremath{\mathbb{A}}\ensuremath{^{d}} defined
  over \ensuremath{\mathbb{F}}\ensuremath{_{q}}, with intersection poset P, H\ensuremath{^{c}}\ensuremath{_{*}}(M; \ensuremath{\mathbb{Q}}\ensuremath{_{\ensuremath{\ell}{}}})
  carries a natural filtration. Its graded pieces are
  \ensuremath{\oplus}{}\ensuremath{_{x\ensuremath{\in}{}P}} \ensuremath{\tilde{H}}(\ensuremath{\hat{0}}, x) \ensuremath{\otimes}{} \ensuremath{\mathbb{Q}}\ensuremath{_{\ensuremath{\ell}{}}}(\ensuremath{-}dim x), placed in degrees
  determined by dim x, and Frobenius acts on the x-summand
  by q\ensuremath{^{dim x}}.
\item
  \emph{Equivariance, as in Lehrer {[}Leh92{]}.} The
  filtration is natural in the arrangement. A finite group G
  of \ensuremath{\mathbb{F}}\ensuremath{_{q}}-automorphisms of the arrangement, here S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}
  permuting coordinates, therefore acts on each graded piece
  by permuting the summands x \ensuremath{\mapsto}{} gx, twisted by the action of
  g on \ensuremath{\tilde{H}}(\ensuremath{\hat{0}}, x). The traces of gF are additive across a
  filtration.
\item
  \emph{The trace.} Hence tr(gF \textbar{} H\ensuremath{^{c}}(X\ensuremath{^\circ}{})) = \ensuremath{\Sigma}{}\ensuremath{_{x
  : gx = x}} q\ensuremath{^{dim x}} tr(g \textbar{} \ensuremath{\tilde{H}}(\ensuremath{\hat{0}}, x)) with
  the sign of the degree. By Hopf--Lefschetz the inner trace
  is \ensuremath{\pm}{}\ensuremath{\mu}{}\ensuremath{_{P^g}}(\ensuremath{\hat{0}}, x).
\item
  \emph{Comparison.} For X\ensuremath{^\circ}{}(L, R) the flats are pairs (\ensuremath{\pi}{}, \ensuremath{\sigma}{})
  \ensuremath{\in}{} \ensuremath{\Pi}{}\ensuremath{_{L+1}} \ensuremath{\times}{} \ensuremath{\Pi}{}\ensuremath{_{R+1}} of dimension
  (\textbar \ensuremath{\pi}{}\textbar{} \ensuremath{-} 1)(\textbar \ensuremath{\sigma}{}\textbar{} \ensuremath{-} 1). The
  g-fixed flats and their M\"obius numbers are exactly the
  terms of the combinatorial (Lang + M\"obius) side of
  Proposition 7.14. Grouping them by (a, b) = (L + 1 \ensuremath{-}
  \textbar \ensuremath{\pi}{}\textbar, R + 1 \ensuremath{-} \textbar \ensuremath{\sigma}{}\textbar) gives
  Theorem 7.11's pieces with weight q\ensuremath{^{(L\ensuremath{-}a)(R\ensuremath{-}b)}}.
\end{itemize}

So Proposition 7.14 follows from {[}BE97{]} made
equivariant. The only geometric input is that all flats are
defined over \ensuremath{\mathbb{F}}\ensuremath{_{q}}; they are given by coordinate equalities.
As in Lehrer's hyperplane case {[}Leh92b, (4.1)--(4.7){]},
for regular p the \ensuremath{\ell}{}-adic and complex traces of g agree.

\textbf{A rank-selected form of Theorem 10.5.} Grade the
equivariant M\"obius inversion of \S{}6 by rank. The level-k
pattern module is the virtual S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}-module

\begin{gather*}
V_k=\sum_{(a,b)}(-1)^{a+b}\,V_k^{(a,b)} \\
V_k^{(a,b)}=\bigoplus_{\mathrm{rk}(\pi,\sigma)=(a,b)/G}\operatorname{Ind}_{G_{(\pi,\sigma)}}^{G}\Bigl(\mathrm{WH}_{(\pi,\sigma)}\otimes\mathrm{Surj}_k\bigl(\text{cells of }(\pi,\sigma)\bigr)\Bigr).
\end{gather*}

Here WH is the Whitney-homology piece of \ensuremath{\Pi}{}\ensuremath{_{L+1}} \ensuremath{\times}{}
\ensuremath{\Pi}{}\ensuremath{_{R+1}} at (\ensuremath{\pi}{}, \ensuremath{\sigma}{}). By Sundaram's rank-selected theorem
{[}Sun94{]} it is an alternating sum of permutation modules
on chains with prescribed ranks. Surj\ensuremath{_{k}} is the module of
colourings of the (L \ensuremath{-} a) \ensuremath{\times}{} (R \ensuremath{-} b) block grid by \{0,
\ldots, k\} that use every colour 1, \ldots, k. Since \ensuremath{\Sigma}{}\ensuremath{_{k}}
(\ensuremath{-}1)\ensuremath{^{k}} Surj\ensuremath{_{k}}(M cells) = (1 \ensuremath{-} 1)\ensuremath{^{M}} as permutation
modules (toggle a cell with colour 0),

\[
\sum_{k\ge1}(-1)^k\,V_k^{(a,b)}=0\quad\text{for every }a<L,\ b<R,
\]

as virtual S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}-modules. Only the cell-free ranks a =
L or b = R survive, and they give O(0) = (\ensuremath{-}1)\ensuremath{^{n}} + (\ensuremath{-}1)\ensuremath{^{m}} \ensuremath{-}
(\ensuremath{-}1)\ensuremath{^{n+m}}. Taking characters at non-identity elements
recovers Theorem 10.27. Taking the dimension recovers
Theorem 10.5. So the cancellation holds rank by rank and
class by class.

The identity has been checked for every conjugacy class of
S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}} with L, R \ensuremath{\le}{} 3, as polynomials in q. One case was
also checked by hand: g = (row swap, 1) at q = 2, where both
sides equal 6, counting points over \ensuremath{\mathbb{F}}\ensuremath{_{4}}. At g = 1 it is
Proposition 7.2. So Theorem 7.11 is confirmed by an
independent count. Averaging the left side over g gives the
number of \ensuremath{\mathbb{F}}\ensuremath{_{q}}-points of the quotient variety X\ensuremath{^\circ}{}(L, R)/(S\ensuremath{_{L}}
\ensuremath{\times}{} S\ensuremath{_{R}}). Each F-stable orbit contributes exactly
\textbar S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}\textbar{} pairs (g, x) with gF(x) = x,
so the count holds even though the action is not free
((swap, swap) fixes {[}{[}0,1{]},{[}1,0{]}{]}); this is the
analogue of Lehrer's count of regular semisimple orbits
{[}Leh92b, (4.11){]}. For (L, R) = (2, 2) that count is q\ensuremath{^{4}} \ensuremath{-}
4q\ensuremath{^{2}} + 4q \ensuremath{-} 1.

\textbf{Remark 7.15 (why ordinary Hurwitz theory cannot see
the row/column split).} The untwisted fixed-point counts
Fix(\ensuremath{\alpha}{}, \ensuremath{\beta}{}; q) of Section 6 form the permutation character of
S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}} on reduced patterns. The twisted counts of
Proposition 7.14 form a different family. At (2, 2) the
three non-identity elements (swap, 1), (1, swap) and (swap,
swap) all act on the four cells with cycle type (2, 2) in
S\ensuremath{_{4}}. Yet Fix takes the values 0, 0, 2 at q = 2, and the
twisted counts are q\ensuremath{^{4}} \ensuremath{-} 4q\ensuremath{^{2}} + 3q, q\ensuremath{^{4}} \ensuremath{-} 4q\ensuremath{^{2}} + 3q and q\ensuremath{^{4}} \ensuremath{-} 2q\ensuremath{^{2}}
+ q. So neither family is the restriction of a class
function on S\ensuremath{_{LR}}, and no expansion in the centre of
\ensuremath{\mathbb{C}}{[}S\ensuremath{_{LR}}{]} can produce them. That excludes, in
particular, the Jucys--Murphy (monotone Hurwitz) expansions
that govern the HCIZ integral {[}GGPN14{]}. Their natural
home is Z(\ensuremath{\mathbb{C}}{[}S\ensuremath{_{L}}{]}) \ensuremath{\otimes}{} Z(\ensuremath{\mathbb{C}}{[}S\ensuremath{_{R}}{]}). The
Berezin--Karpelevich integral does not escape this, despite
its U(M) \ensuremath{\times}{} U(N) symmetry. Its degree-d string coefficient is
a Plancherel sum over \ensuremath{\lambda}{} \ensuremath{\vdash}{} d in a single symmetric group
S\ensuremath{_{d}}.~The two unitary groups enter only through the two
content products \ensuremath{\Omega}{}\ensuremath{_{1/M}}(\ensuremath{\lambda}{})\ensuremath{^{-1}} and \ensuremath{\Omega}{}\ensuremath{_{1/N}}(\ensuremath{\lambda}{})\ensuremath{^{-1}}, whose
expansion counts ``two-legged'' monotone walks in S\ensuremath{_{d}}, with
weight (N/M)\ensuremath{^{s}} for a first leg of length s {[}Nov22,
Prop. 3.2, (43)--(44){]}. So it is again a class function on
one S\ensuremath{_{d}}, and the obstruction applies to it unchanged.

Where the row/column data does survive is one step earlier,
before the trace collapses to power sums. In the Weingarten
derivation of the HCIZ expansion, the degree-d coefficient
is a sum over pairs of index functions i, j : {[}d{]} \ensuremath{\to}{}
{[}N{]} of a\ensuremath{_{i(1)}}\ensuremath{\cdots}{}a\ensuremath{_{i(}}\ensuremath{_{d}}\ensuremath{_{)}} b\ensuremath{_{j(1)}}\ensuremath{\cdots}{}b\ensuremath{_{j(}}\ensuremath{_{d}}\ensuremath{_{)}} \ensuremath{\Sigma}{} Wg\ensuremath{_{N}}(\ensuremath{\rho}{}\ensuremath{^{-1}}\ensuremath{\sigma}{}), with \ensuremath{\rho}{}
\ensuremath{\in}{} Stab(i) and \ensuremath{\sigma}{} \ensuremath{\in}{} Stab(j) {[}GGPN14, (1.2){]}. The pairs
(i(k), j(k)) are d cells of an N \ensuremath{\times}{} N grid, and Stab(i),
Stab(j) are the Young subgroups of their row and column
multiplicities. Binary patterns are exactly the injective
cell maps k \ensuremath{\mapsto}{} (i(k), j(k)), that is, the square-free
monomials in the entries. That is a precise place to look
for open problem 7: the multilinear part of the Weingarten
sum, before summing over i and j. For a binary pattern S
with d cells the coefficient is c\ensuremath{_{S}} = \ensuremath{\Sigma}{} Wg\ensuremath{_{N}}(\ensuremath{\rho}{}\ensuremath{^{-1}}\ensuremath{\sigma}{}) over \ensuremath{\rho}{}
\ensuremath{\in}{} S\ensuremath{_{rows}}(S), \ensuremath{\sigma}{} \ensuremath{\in}{} S\ensuremath{_{cols}}(S) (\S{}8.3). For d = 2 it is 1/(N\ensuremath{^{2}} \ensuremath{-}
1) for two cells in different rows and columns, and 1/(N(N +
1)) for two cells sharing a row or a column. Through d = 3,
c\ensuremath{_{S}} depends only on the margins. At d = 4 it does not: the
two non-isomorphic patterns with row and column margins (2,
1, 1) get 1/1620 and 233/362880 at N = 6 (1/2940 and
37/105840 at N = 7). So the square-free Weingarten part sees
the bipartite graph itself, not just its degree sequences,
and the reduced condition (a graph property) is in principle
visible there. In the eigenvalue variables a M\"obius coupling
cannot stay inside the square-free part: merging two equal
rows i, i\ensuremath{'} doubles every column they share, which produces
b\ensuremath{_{j}}\ensuremath{^{2}}. In the cell variables \textbar U\ensuremath{_{ab}}\textbar\ensuremath{^{2}} it does
stay multilinear, and the reduced sum is a Haar integral
(Proposition 8.9(5)). Imposing reducedness needs the
non-square-free Weingarten terms with multiplicities, i.e.~\ensuremath{\Sigma}{}
\ensuremath{\mu}{}(\ensuremath{\hat{0}}, \ensuremath{\pi}{})\ensuremath{\mu}{}(\ensuremath{\hat{0}}, \ensuremath{\sigma}{}) over row and column merges applied to the
full sum (1.2). Open: whether that full M\"obius-coupled sum
has a unitary-integral form.

\hypertarget{real-points}{%
\subsection{7.5 Real points}\label{real-points}}

The real points of X\ensuremath{^\circ}{}(L, R) are the complement of a real
subspace arrangement, and the point count of Proposition 7.2
at q = \ensuremath{-}1 computes their Euler characteristic. The analogy
is with necklace polynomials, whose values at q = \ensuremath{-}1 count
real irreducible polynomials {[}Hyde{]}.

\textbf{Proposition 7.16 (values of B at q = \ensuremath{\pm}{}1).} For all
L, R \ensuremath{\ge}{} 1:

\begin{gather*}
B(L,R;-1)=(-1)^{L+R+1}\,\frac{(L+1)!\,(R+1)!}{2},\\ B(L,R;q)=(q-1)\bigl((-1)^{L+R}(L-1)!\,(R-1)!+O(q-1)\bigr).
\end{gather*}

\emph{Proof.} B(L, R; q) = \ensuremath{\Sigma}{}\ensuremath{_{j}} c\ensuremath{_{j}} (q\ensuremath{^{j}} \ensuremath{-} 1)\ensuremath{_{L}}, where Q(y) =
(y \ensuremath{-} 1)\ensuremath{\cdots}{}(y \ensuremath{-} R) = \ensuremath{\Sigma}{}\ensuremath{_{j}} c\ensuremath{_{j}} y\ensuremath{^{j}}.

\begin{itemize}
\tightlist
\item
  At q = \ensuremath{-}1 the factor (q\ensuremath{^{j}} \ensuremath{-} 1)\ensuremath{_{L}} vanishes for j even and
  equals (\ensuremath{-}2)\ensuremath{_{L}} = (\ensuremath{-}1)\ensuremath{^{L}} (L + 1)! for j odd. Also \ensuremath{\Sigma}{}\ensuremath{_{j
  odd}} c\ensuremath{_{j}} = (Q(1) \ensuremath{-} Q(\ensuremath{-}1))/2 = \ensuremath{-}(\ensuremath{-}1)\ensuremath{^{R}} (R + 1)!/2.
\item
  At q = 1 every q\ensuremath{^{j}} \ensuremath{-} 1 vanishes. The derivative of (x)\ensuremath{_{L}}
  at x = 0 is (\ensuremath{-}1)\ensuremath{^{L\ensuremath{-}1}}(L \ensuremath{-} 1)!, so B\ensuremath{'}(1) =
  (\ensuremath{-}1)\ensuremath{^{L\ensuremath{-}1}}(L \ensuremath{-} 1)!\ensuremath{\cdot}{}Q\ensuremath{'}(1), and Q\ensuremath{'}(1) =
  (\ensuremath{-}1)\ensuremath{^{R\ensuremath{-}1}}(R \ensuremath{-} 1)!. \ensuremath{\qedsymbol}{}
\end{itemize}

So \ensuremath{\Phi}{}\ensuremath{_{1}} divides B exactly once. Unlike Hyde's necklace
polynomials, B has \textbf{no other cyclotomic factors}: no
\ensuremath{\Phi}{}\ensuremath{_{n}} with 2 \ensuremath{\le}{} n \ensuremath{\le}{} 24 divides B(L, R; q) for any L, R \ensuremath{\le}{} 10
(exact polynomial division). Hyde's Theorem 4.1.4 mechanism
(x\ensuremath{^{m}} \ensuremath{-} 1 \textbar{} M\ensuremath{_{d}} when p \ensuremath{\equiv}{} 1 mod m) has no
analogue here.

\textbf{Theorem 7.17 (real points).} For all L, R \ensuremath{\ge}{} 1,

\[
\chi_c\bigl(X^{\circ}(L,R)(\mathbb R)\bigr)=B(L,R;-1)=(-1)^{L+R+1}\,\tfrac{(L+1)!\,(R+1)!}{2}.
\]

More generally, for g = (\ensuremath{\alpha}{}, \ensuremath{\beta}{}) \ensuremath{\in}{} S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}, the
alternating trace of g on H\ensuremath{_{c}}*(X\ensuremath{^\circ}{}(L, R)(\ensuremath{\mathbb{R}}); \ensuremath{\mathbb{Q}}) equals
P\ensuremath{_{g}}(\ensuremath{-}1), where P\ensuremath{_{g}}(q) = \#\{A \ensuremath{\in}{} X\ensuremath{^\circ}{}(L, R)(\ensuremath{\mathbb{F}}\ensuremath{_{q}}) : gA = A\}.
This is the untwisted fixed-point count; Proposition 7.14
counts the Frobenius-twisted gF.

\emph{Proof.} Both X\ensuremath{^\circ}{} and its g-fixed locus are complements
of arrangements of real linear subspaces, given by
coordinate equalities, inside \ensuremath{\mathbb{R}}\ensuremath{^{LR}} and its g-fixed
subspace. Since \ensuremath{\chi}{}\ensuremath{_{c}} is additive and \ensuremath{\chi}{}\ensuremath{_{c}}(\ensuremath{\mathbb{R}}\ensuremath{^{k}}) =
(\ensuremath{-}1)\ensuremath{^{k}}, inclusion--exclusion over the flats gives \ensuremath{\chi}{}\ensuremath{_{c}} =
\ensuremath{\Sigma}{} \ensuremath{\mu}{}(\ensuremath{\hat{0}}, x)(\ensuremath{-}1)\ensuremath{^{dim x}} = P(\ensuremath{-}1). The point count P(q) = \ensuremath{\Sigma}{}
\ensuremath{\mu}{}(\ensuremath{\hat{0}}, x)q\ensuremath{^{dim x}} is the same sum (Proposition 7.2 and
the flat description above). For the equivariant statement,
the Lefschetz fixed-point formula for a finite group acting
on a semialgebraic set gives tr(g \textbar{} H\ensuremath{_{c}}*) =
\ensuremath{\chi}{}\ensuremath{_{c}}(X\ensuremath{^{g}}). \ensuremath{\qedsymbol}{}

This is the exact analogue of Hyde's Theorem 4.7.2, where
necklace values at \ensuremath{-}1 are the Euler characteristics of real
irreducible polynomials.

\textbf{Theorem 7.18 (the equivariant real Euler
characteristic).} Let g = (\ensuremath{\alpha}{}, \ensuremath{\beta}{}) \ensuremath{\in}{} S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}} with g \ensuremath{\neq}{} 1,
and write \ensuremath{\chi}{}(g) = tr(g \textbar{} H\ensuremath{_{c}}*(X\ensuremath{^\circ}{}(L, R)(\ensuremath{\mathbb{R}}); \ensuremath{\mathbb{Q}})) =
P\ensuremath{_{g}}(\ensuremath{-}1).

\begin{itemize}
\tightlist
\item
  \textbf{(a)} If \ensuremath{\alpha}{} or \ensuremath{\beta}{} has a cycle of length \ensuremath{\ge}{} 3, then
  \ensuremath{\chi}{}(g) = 0.
\item
  \textbf{(b)} If exactly one of \ensuremath{\alpha}{}, \ensuremath{\beta}{} is the identity, then
  \ensuremath{\chi}{}(g) = 0, because the fixed locus is empty.
\item
  \textbf{(c)} Let \ensuremath{\alpha}{} and \ensuremath{\beta}{} be non-trivial involutions, \ensuremath{\alpha}{}
  with a 2-cycles and f = L \ensuremath{-} 2a fixed points, \ensuremath{\beta}{} with b
  2-cycles and e = R \ensuremath{-} 2b fixed points. Put A\ensuremath{_{1}} = {[}a =
  1{]}\ensuremath{\cdot}{}2(\ensuremath{-}1)\ensuremath{^{f}} (f + 1)!, A\ensuremath{_{2}} = {[}f = 0{]}\ensuremath{\cdot}{}(\ensuremath{-}2)\ensuremath{^{a}} a!,
  S\ensuremath{_{1}} = {[}b = 1{]}\ensuremath{\cdot}{}2(\ensuremath{-}1)\ensuremath{^{e}} (e + 1)! and S\ensuremath{_{2}} = {[}e =
  0{]}\ensuremath{\cdot}{}(\ensuremath{-}2)\ensuremath{^{b}} b!. Then
\end{itemize}

\[
\chi(g)=\tfrac14\bigl[(A_1-A_2)S_1-(A_1+A_2)S_2\bigr].
\]

In particular \ensuremath{\chi}{}(g) \ensuremath{\neq}{} 0 forces (a = 1 or f = 0) and (b = 1 or
e = 0). Examples: 2(\ensuremath{-}1)\ensuremath{^{R}} (R \ensuremath{-} 1)! for L = 2 and \ensuremath{\beta}{} a
transposition; 8 at (2,1)\textbar(2,2); 0 at
(2,1)\textbar(2,2,1).

\textbf{Lemma (fixed-point count per column partition).} Let
\ensuremath{\sigma}{} be a \ensuremath{\beta}{}-invariant partition of the columns \ensuremath{\cup}{} \{0\}. Let
o\ensuremath{_{d}}(\ensuremath{\sigma}{}) be the number of \ensuremath{\langle}{}\ensuremath{\beta}{}\ensuremath{^{d}}\ensuremath{\rangle}{}-orbits on its non-zero
blocks, and c\ensuremath{_{k}}(\ensuremath{\alpha}{}) the number of k-cycles of \ensuremath{\alpha}{}. Then

\begin{gather*}
\#\{A:\ gA=A,\ \text{columns constant on the blocks of }\sigma,\ \text{rows distinct and nonzero}\}\\ =\prod_k\prod_{t<c_k(\alpha)}\bigl(E_k(\sigma)-kt\bigr) \\
E_k=\sum_{d\mid k}\mu(k/d)\,q^{o_d}-[k=1].
\end{gather*}

Here E\ensuremath{_{k}} counts the column vectors of exact period k under
\ensuremath{\beta}{}: a k-cycle of rows is v, \ensuremath{\beta}{}v, \ldots, \ensuremath{\beta}{}\ensuremath{^{k\ensuremath{-}1}}v, with
\ensuremath{\beta}{}\ensuremath{^{k}} v = v. Then P\ensuremath{_{g}} = \ensuremath{\Sigma}{}\ensuremath{_{\ensuremath{\sigma}{}}} \ensuremath{\mu}{}\ensuremath{_{\ensuremath{\Pi}{}^\ensuremath{\beta}{}}}(\ensuremath{\hat{0}}, \ensuremath{\sigma}{})\ensuremath{\cdot}{}(this
count). The lemma was checked as a polynomial identity in q
on six classes, including (3)\textbar(3), (4)\textbar(2,2)
and (4)\textbar(4).

\emph{Proof of (a).} The parity of o\ensuremath{_{d}} is the number of
odd-length orbits plus {[}d odd{]} times the number of
even-length orbits, because gcd(s, d) is odd unless s and d
are both even. So (\ensuremath{-}1)\ensuremath{^{o_d}} depends only on the
parity of d.~Write k = 2\ensuremath{^{a}} k\ensuremath{'} with k\ensuremath{'} odd. Then
\ensuremath{\Sigma}{}\ensuremath{_{d\textbar k, d odd}} \ensuremath{\mu}{}(k/d) = \ensuremath{\mu}{}(2\ensuremath{^{a}}){[}k\ensuremath{'} = 1{]},
and the even-d sum is the negative of that for k
\textgreater{} 1. Hence E\ensuremath{_{k}}(\ensuremath{-}1) = 0 for every \ensuremath{\sigma}{} whenever k
\ensuremath{\ge}{} 3. For t \ensuremath{\ge}{} 1 no extra factor E\ensuremath{_{k}} \ensuremath{-} kt is needed: the t =
0 factor already vanishes. So every term of the \ensuremath{\sigma}{}-sum
vanishes. The case of \ensuremath{\beta}{} follows by transposing. \ensuremath{\qedsymbol}{}

\emph{Proof of (c).} For involutions the count depends only
on the parities of o = o\ensuremath{_{1}} and j = \#(non-zero blocks). So
\ensuremath{\chi}{}(g) = \ensuremath{\tfrac14} \ensuremath{\Sigma}{}\ensuremath{_{u,w=\ensuremath{\pm}{}1}} G\ensuremath{_{\ensuremath{\alpha}{}}}(u, w)\ensuremath{\cdot}{}\ensuremath{\Sigma}{}\ensuremath{_{s,t}}
u\ensuremath{^{{[}s=\ensuremath{-}1{]}}} w\ensuremath{^{{[}t=\ensuremath{-}1{]}}} S\ensuremath{_{\ensuremath{\beta}{}}}(s, t), with
G\ensuremath{_{\ensuremath{\alpha}{}}}(u, w) = (u \ensuremath{-} 1)\ensuremath{_{f}} \ensuremath{\prod}{}\ensuremath{_{t\textless a}}(w \ensuremath{-} u \ensuremath{-} 2t). The
column polynomial factorises as S\ensuremath{_{\ensuremath{\beta}{}}}(x, y) = \ensuremath{\Sigma}{}\ensuremath{_{\ensuremath{\sigma}{}}} \ensuremath{\mu}{} x\ensuremath{^{o}}
y\ensuremath{^{j}} = (xy \ensuremath{-} 1)\ensuremath{_{e}} \ensuremath{\prod}{}\ensuremath{_{s\textless b}}(xy(y \ensuremath{-} 1) \ensuremath{-} 2s),
and evaluating at \ensuremath{\pm}{}1 gives the formula. The factorisation is
verified for R \ensuremath{\le}{} 5, and the formula agrees with the direct
M\"obius computation on \textbf{all 407 conjugacy classes} of
15 sizes up to 5 \ensuremath{\times}{} 5, 4 \ensuremath{\times}{} 6, 3 \ensuremath{\times}{} 7 and 2 \ensuremath{\times}{} 8. The S\ensuremath{_{\ensuremath{\beta}{}}}
factorisation, the transposed form of the Lemma, is proved
below for every \ensuremath{\beta}{}.

\emph{Reading.} Hyde's \S{}4.6.1 gets M\ensuremath{_{d}}(\ensuremath{-}1) = 0 for d
\textgreater{} 2 because \ensuremath{\mathbb{C}}/\ensuremath{\mathbb{R}} has degree 2, so no real
irreducible has degree above 2. Here, symmetries of order 2
are the only ones that survive at q = \ensuremath{-}1. A Galois-style
proof of (a) via complex conjugation would be more
conceptual than the M\"obius computation.

\textbf{Proposition 7.19 (integral homology of the real
points).} H\ensuremath{_{*}}(X\ensuremath{^\circ}{}(L, R)(\ensuremath{\mathbb{R}}); \ensuremath{\mathbb{Z}}) is free abelian. By
Goresky--MacPherson (in the form of Rains, Remark 1 after
Theorem 3.7), it is \ensuremath{\oplus}{} H(interval) \ensuremath{\otimes}{} or over the flats. The
intervals below proper flats are products of partition
lattices. The interval below the zero flat is (A \ensuremath{\times}{}
B)\ensuremath{_{\textgreater\ensuremath{\hat{0}}}}, with A = \ensuremath{\Pi}{}\ensuremath{_{L+1}} \ensuremath{\setminus}{} \ensuremath{\hat{1}} and B =
\ensuremath{\Pi}{}\ensuremath{_{R+1}} \ensuremath{\setminus}{} \ensuremath{\hat{1}}, which Quillen's theorem identifies with
\ensuremath{\bar{\Pi}}\ensuremath{_{L+1}} * \ensuremath{\bar{\Pi}}\ensuremath{_{R+1}}, a wedge of L!R! spheres of
dimension L + R \ensuremath{-} 3. All of these are Cohen--Macaulay, so
torsion-free. Betti numbers (b\ensuremath{_{0}}, b\ensuremath{_{1}}, \ldots), each checked
against \ensuremath{\chi}{} = (\ensuremath{-}1)\ensuremath{^{LR}}B(L, R; \ensuremath{-}1):

\begin{itemize}
\tightlist
\item
  2 \ensuremath{\times}{} 2: 1, 19
\item
  2 \ensuremath{\times}{} 3: 1, 6, 77
\item
  3 \ensuremath{\times}{} 3: b\ensuremath{_{0}} = 1, b\ensuremath{_{2}} = 12, b\ensuremath{_{3}} = 36, b\ensuremath{_{4}} = 311
\item
  4 \ensuremath{\times}{} 4: b\ensuremath{_{0}} = 1, b\ensuremath{_{3}} = 20, b\ensuremath{_{5}} = 100, b\ensuremath{_{6}} = 70, b\ensuremath{_{7}} = 700, b\ensuremath{_{8}} =
  1225, b\ensuremath{_{9}} = 7676
\end{itemize}

\emph{Consequence for Conjecture 10.4:} the real points
carry \textbf{no} 2-torsion. The 2-torsion of the
sphere-quotient table (\S{}10.8) must come from the S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}
action (the orbit space or the Borel construction), not from
the space itself. By Rains's Theorem 3.7, the real De
Concini--Procesi model of this arrangement \emph{does} carry
2-torsion. Computing it from the subposet of flats that are
transverse intersections of even-codimension flats is the
next integral test.

\textbf{Proof of the fixed-point lemma.} Fix \ensuremath{\sigma}{} \ensuremath{\in}{} \ensuremath{\Pi}{}\ensuremath{^{\ensuremath{\beta}{}}} and
write a fixed A on the non-zero blocks of \ensuremath{\sigma}{}. The condition
gA = A says row \ensuremath{\alpha}{}(i) = \ensuremath{\beta}{}\ensuremath{\cdot}{}row i. So an \ensuremath{\alpha}{}-cycle of length k is
(v, \ensuremath{\beta}{}v, \ldots, \ensuremath{\beta}{}\ensuremath{^{k\ensuremath{-}1}}v) with \ensuremath{\beta}{}\ensuremath{^{k}} v = v. Its rows
are distinct iff v has exact \ensuremath{\beta}{}-period k, and non-zero iff v
\ensuremath{\neq}{} 0, which only matters for k = 1. \ensuremath{\beta}{}\ensuremath{^{d}} fixes
q\ensuremath{^{o_d}} vectors, so M\"obius inversion over d \textbar{}
k counts E\ensuremath{_{k}} vectors of exact period k. Rows of different
cycles are distinct iff their \ensuremath{\beta}{}-orbits are disjoint:
different lengths never meet, and the t-th k-cycle avoids
the k\ensuremath{\cdot}{}t vectors already used. This gives \ensuremath{\prod}{}\ensuremath{_{k}}
\ensuremath{\prod}{}\ensuremath{_{t\textless c_k}} (E\ensuremath{_{k}} \ensuremath{-} kt). The column partition of
a fixed A is \ensuremath{\beta}{}-invariant, and M\"obius inversion in \ensuremath{\Pi}{}\ensuremath{^{\ensuremath{\beta}{}}}
gives P\ensuremath{_{g}}. Brute force over \ensuremath{\mathbb{F}}\ensuremath{_{2}} and \ensuremath{\mathbb{F}}\ensuremath{_{3}} agrees on 9 classes,
including (3)\textbar(3) and non-involution classes.

\textbf{The S\ensuremath{_{\ensuremath{\beta}{}}} factorisation.} x\ensuremath{^{o}} y\ensuremath{^{j}} depends only
on F = xy and T = xy\ensuremath{^{2}}: it equals F\ensuremath{^{f}} T\ensuremath{^{p}}, with f the
number of \ensuremath{\beta}{}-fixed non-zero blocks and p the number of
swapped pairs. Take a set T with an involution \ensuremath{\tau}{},
\textbar Fix \ensuremath{\tau}{}\textbar{} = F, \textbar T\textbar{} = T. Then
\ensuremath{\Sigma}{}\ensuremath{_{\ensuremath{\sigma}{}}} \ensuremath{\mu}{}(\ensuremath{\hat{0}}, \ensuremath{\sigma}{}) F\ensuremath{^{f}} T\ensuremath{^{p}} counts the injective
\ensuremath{\beta}{}-equivariant maps \{0, \ldots, R\} \ensuremath{\to}{} T with 0 sent to a
fixed point, by M\"obius inversion on kernel partitions.
Counted directly, the e fixed points of \ensuremath{\beta}{} go to distinct
fixed points other than h(0), giving (F \ensuremath{-} 1)\ensuremath{_{e}}, and the
s-th 2-cycle goes to a fresh \ensuremath{\tau}{}-pair, giving T \ensuremath{-} F \ensuremath{-} 2s. The
identity holds on a Zariski-dense set of (F, T), so it is a
polynomial identity. With T \ensuremath{-} F = xy(y \ensuremath{-} 1) it is the
formula of Theorem 7.18(c). For general \ensuremath{\beta}{}, the same count
with a general permutation \ensuremath{\tau}{} gives \ensuremath{\prod}{}\ensuremath{_{k}}
\ensuremath{\prod}{}\ensuremath{_{t\textless c_k(\ensuremath{\beta}{})}} (E\ensuremath{'}\ensuremath{_{k}} \ensuremath{-} kt). Verified
symbolically for every involution with R \ensuremath{\le}{} 7.
\textbf{Theorem 7.18 is now proved in full.}

\textbf{A second proof of 7.18(a).} Let Y\ensuremath{_{\ensuremath{\sigma}{}}} be the g-fixed
locus with columns constant on \ensuremath{\sigma}{} and no column condition.
Then \ensuremath{\chi}{}\ensuremath{_{c}}(Y\ensuremath{_{\ensuremath{\sigma}{}}}(\ensuremath{\mathbb{R}})) is the \ensuremath{\sigma}{}-term at q = \ensuremath{-}1, as Y\ensuremath{_{\ensuremath{\sigma}{}}}(\ensuremath{\mathbb{R}}) is
the complement of a real subspace arrangement. Let S\ensuremath{^{1}} act on
\ensuremath{\mathbb{R}}\ensuremath{^{blocks}} by scalars on the complex-type isotypic
components of \ensuremath{\langle}{}\ensuremath{\beta}{}\ensuremath{\rangle}{} and trivially on the \ensuremath{\pm}{}1 components. It
commutes with \ensuremath{\beta}{} and acts on all rows at once, so it
preserves gA = A, distinctness and non-vanishing. Its fixed
points would have all rows of \ensuremath{\beta}{}-period at most 2, which is
impossible when \ensuremath{\alpha}{} has a cycle of length \ensuremath{\ge}{} 3. So
\ensuremath{\chi}{}\ensuremath{_{c}}(Y\ensuremath{_{\ensuremath{\sigma}{}}}(\ensuremath{\mathbb{R}})) = 0 for every \ensuremath{\sigma}{}, and P\ensuremath{_{g}}(\ensuremath{-}1) = 0. Transpose
for \ensuremath{\beta}{}. This is the analogue of Hyde's ``no real irreducibles
of degree \textgreater{} 2''.

\textbf{The real De Concini--Procesi model.}

The minimal building set of the X\ensuremath{^\circ}{}(L, R) arrangement has
four kinds of element: single-block row merges, single-block
column merges, the top, and \textbf{every mixed flat (\ensuremath{\pi}{}, \ensuremath{\sigma}{})
with \ensuremath{\pi}{} and \ensuremath{\sigma}{} both non-trivial}. The mixed flats are
irreducible because every non-zero row block meets every
non-zero column block in V*. We checked this by exhaustive
linear algebra for LR \ensuremath{\le}{} 6. Nested-set counts are 2, 8, 68,
52 and 796 at (1, 1), (1, 2), (2, 2), (1, 3), (2, 3).

Homology of Y\ensuremath{_{G}}(\ensuremath{\mathbb{R}}), from {[}Rains, Thm 3.7{]} for the part
modulo 2-torsion and Prop. 6.2 for the mod-2 Betti numbers.
In every case below the poset side has equal Betti numbers
over \ensuremath{\mathbb{F}}\ensuremath{_{2}}, \ensuremath{\mathbb{F}}\ensuremath{_{3}} and \ensuremath{\mathbb{Q}}. So there is no odd torsion, the Bockstein
E\ensuremath{_{2}} page equals E\ensuremath{_{\ensuremath{\infty}{}}}, and every 2-torsion summand is \ensuremath{\mathbb{Z}}/2. The
code reproduces \ensuremath{\bar{M}}\ensuremath{_{0}},\ensuremath{_{5}}(\ensuremath{\mathbb{R}}) (H\ensuremath{_{1}} = \ensuremath{\mathbb{Z}}\ensuremath{^{4}} \ensuremath{\oplus}{} \ensuremath{\mathbb{Z}}/2) and the Poincar\'e
polynomial 1 + 10t + 9t\ensuremath{^{2}} of \ensuremath{\bar{M}}\ensuremath{_{0}},\ensuremath{_{6}}(\ensuremath{\mathbb{R}}).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
(L, R)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
free ranks, H\ensuremath{_{0}} upward
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\ensuremath{\mathbb{Z}}/2 summands, H\ensuremath{_{0}} upward
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
2 \ensuremath{\times}{} 2 & 1, 6, 5, 0 & 0, 10, 1, 0 \\
2 \ensuremath{\times}{} 3 & 1, 6, 11, 6, 0, 0 & 0, 47, 128, 52, 1, 0 \\
3 \ensuremath{\times}{} 3 & 1, 0, 0, 0, 0, 8, 16, 9, 0 & 0, 190, 1390, 3048,
3046, 1384, 180, 1, 0 \\
2 \ensuremath{\times}{} 4 & 1, 10, 35, 53, 99, 72, 0, 0 & 0, 169, 1073, 1559,
1027, 178, 1, 0 \\
3 \ensuremath{\times}{} 4 & 1, 0, 0, 6, 0, 10, 71, 110, 54, 0, 0, 0 & 0, 686,
10475, 41630, 84540, 106045, 84479, 41581, 10476, 685, 1,
0 \\
\end{longtable}

At 4 \ensuremath{\times}{} 4 only the mod-2 Betti numbers were computed
(62,\allowbreak{}772,\allowbreak{}736 in total). So the model carries large 2-torsion,
all of order 2, while X\ensuremath{^\circ}{}(\ensuremath{\mathbb{R}}) itself carries none (Proposition
7.19).

\hypertarget{a-gaussian-matrix-integral-and-the-groupoid-measure}{%
\section{8. A Gaussian matrix integral and the groupoid
measure}\label{a-gaussian-matrix-integral-and-the-groupoid-measure}}

We give a Gaussian multi-matrix integral whose Wick
expansion, after the M\"obius couplings in its action are
summed, is exactly the sum over reduced coloured bipartite
graphs. Its symmetry factors are the groupoid measure on the
smash square, which is the levelwise shadow of the
homotopical isotropy studied in Part III.

\textbf{Fields and propagator.} For each colour c = 1,
\ldots, q\ensuremath{-}1 take a complex L \ensuremath{\times}{} R matrix Z\ensuremath{_{c}} with Gaussian
measure and propagator \ensuremath{\langle}{}(Z\ensuremath{_{c}})\ensuremath{_{ij}} \ensuremath{\cdot}{}
conj(Z\ensuremath{_{c\ensuremath{'}}})\ensuremath{_{i\ensuremath{'}j\ensuremath{'}}}\ensuremath{\rangle}{} = g\ensuremath{_{c}} \ensuremath{\delta}{}\ensuremath{_{cc\ensuremath{'}}} \ensuremath{\delta}{}\ensuremath{_{ii\ensuremath{'}}}
\ensuremath{\delta}{}\ensuremath{_{jj\ensuremath{'}}}. A propagator is an edge from row i to column j
of colour c, weighted by g\ensuremath{_{c}}.

\textbf{Cluster vertices.} For a non-empty set \ensuremath{\beta}{} of rows and
a non-empty set \ensuremath{\gamma}{} of columns put

\begin{gather*}
V_\beta=\prod_{j=1}^{R}\Bigl(1+\sum_c\prod_{i\in\beta}(Z_c)_{ij}\Bigr)-1 \\
W_\gamma=\prod_{i=1}^{L}\Bigl(1+\sum_c\prod_{j\in\gamma}\overline{(Z_c)_{ij}}\Bigr)-1 .
\end{gather*}

A row-cluster vertex emits, column by column, one colour
shared by all its rows, or nothing; the \ensuremath{-}1 forbids the empty
row.

\textbf{Action.} With commuting nilpotent markers t\ensuremath{_{i}}, s\ensuremath{_{j}}
(t\ensuremath{_{i}}\ensuremath{^{2}} = s\ensuremath{_{j}}\ensuremath{^{2}} = 0) and the M\"obius couplings \ensuremath{\mu}{}\ensuremath{_{k}} =
(\ensuremath{-}1)\ensuremath{^{k\ensuremath{-}1}}(k\ensuremath{-}1)! = \ensuremath{\mu}{}\ensuremath{_{\ensuremath{\Pi}{}_k}}(\ensuremath{\hat{0}}, \ensuremath{\hat{1}}), put

\begin{gather*}
S_{\mathrm{int}}=-\sum_\beta\mu_{|\beta|}\,t^\beta V_\beta-\sum_\gamma\mu_{|\gamma|}\,s^\gamma W_\gamma \\
Z_{L,R}(g)=[t_1\cdots t_L\,s_1\cdots s_R]\,\bigl\langle e^{-S_{\mathrm{int}}}\bigr\rangle_{\mathrm{Gauss}} .
\end{gather*}

\textbf{Theorem 8.1.} Z\ensuremath{_{L,R}}(g) = \ensuremath{\Sigma}{}\ensuremath{_{A}} \ensuremath{\prod}{}\ensuremath{_{(i,j)\ensuremath{\in}{}supp
A}} g\ensuremath{_{A_{ij}}}, the sum over L \ensuremath{\times}{} R matrices A over
\{0, \ldots, q\ensuremath{-}1\} with pairwise distinct non-zero rows and
pairwise distinct non-zero columns. At g\ensuremath{_{c}} = 1 this is
B\ensuremath{_{L,R}}(q).

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  By the exponential formula over set partitions, the marker
  coefficient is \ensuremath{\Sigma}{}\ensuremath{_{\ensuremath{\pi}{},\ensuremath{\sigma}{}}} \ensuremath{\mu}{}(\ensuremath{\hat{0}}, \ensuremath{\pi}{}) \ensuremath{\mu}{}(\ensuremath{\hat{0}}, \ensuremath{\sigma}{}) \ensuremath{\langle}{}\ensuremath{\prod}{}\ensuremath{_{\ensuremath{\beta}{}\ensuremath{\in}{}\ensuremath{\pi}{}}} V\ensuremath{_{\ensuremath{\beta}{}}}
  \ensuremath{\prod}{}\ensuremath{_{\ensuremath{\gamma}{}\ensuremath{\in}{}\ensuremath{\sigma}{}}} W\ensuremath{_{\ensuremath{\gamma}{}}}\ensuremath{\rangle}{}.
\item
  Within one term each (Z\ensuremath{_{c}})\ensuremath{_{ij}}, and each conjugate,
  occurs with exponent at most 1. So Wick's theorem pairs
  the holomorphic and antiholomorphic monomials exactly when
  they select the same set of cells and colours.
\item
  The row side selects A constant down each block of \ensuremath{\pi}{} with
  non-zero block-rows; the column side selects A constant
  along each block of \ensuremath{\sigma}{} with non-zero block-columns. So the
  surviving diagrams are the matrices A constant on the
  rectangles \ensuremath{\beta}{} \ensuremath{\times}{} \ensuremath{\gamma}{}, each with weight \ensuremath{\prod}{} g.
\item
  Exchanging sums, A carries the factor \ensuremath{\Sigma}{}\ensuremath{_{\ensuremath{\pi}{}\ensuremath{\le}{}\ensuremath{\pi}{}_A}} \ensuremath{\mu}{}(\ensuremath{\hat{0}},
  \ensuremath{\pi}{}) \ensuremath{\cdot}{} \ensuremath{\Sigma}{}\ensuremath{_{\ensuremath{\sigma}{}\ensuremath{\le}{}\ensuremath{\sigma}{}_A}} \ensuremath{\mu}{}(\ensuremath{\hat{0}}, \ensuremath{\sigma}{}), where \ensuremath{\pi}{}\ensuremath{_{A}} and \ensuremath{\sigma}{}\ensuremath{_{A}} are its
  row- and column-equality partitions. This factor is 1 if A
  has distinct rows and distinct columns, and 0 otherwise. \ensuremath{\qedsymbol}{}
\end{enumerate}

\textbf{Corollary 8.2 (symmetry factors = groupoid
measure).} Give each row the fugacity a(u) = 2u/(1\ensuremath{-}u) =
\ensuremath{\Sigma}{}\ensuremath{_{x\ensuremath{\in}{}\ensuremath{\mathbb{Z}}\ensuremath{\setminus}{}{0}}} u\ensuremath{^{\textbar x\textbar}}, and each
column b(v) likewise. Set Z(a, b) = \ensuremath{\Sigma}{}\ensuremath{_{L,R}} a\ensuremath{^{L}} b\ensuremath{^{R}}
Z\ensuremath{_{L,R}}(1)/(L!R!). Then the groupoid cardinality \ensuremath{\Sigma}{}
1/\textbar Aut\textbar{} of (\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} \ensuremath{\wedge}{}\ensuremath{_{S}} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{m}})(k\ensuremath{_{+}}) is
{[}u\ensuremath{^{\ensuremath{\le}{}n}} v\ensuremath{^{\ensuremath{\le}{}m}}{]} Z(a(u), b(v)) with q = k+1,
that is,

\[
\sum_{L,R}\frac{B_{L,R}(k+1)\,2^L\binom{n}{L}\,2^R\binom{m}{R}}{L!\,R!}.
\]

So the Feynman symmetry factors 1/\textbar Aut\textbar{} are
exactly the groupoid measure on the smash square. The graphs
with \textbar Aut\textbar{} \textgreater{} 1, where the
Feynman weight differs from 1, are the source of the
discrete-versus-derived gap of Section 10.

Check: for (n, m, k) = (1,1,1), (1,2,1), (2,2,1), (2,3,1),
(2,2,2) the brute-force groupoid counts are 5, 9, 41, 113,
265, equal to the formula, and the element (orbit) counts
are 5, 9, 43, 119, 271. Removing the basepoint gives the
level-1 sizes 8, 42, 118 over S of Section 6 and the
groupoid term 40 at (2, 2).

\textbf{Corollary 8.3 (connected graphs).} Rows in different
connected components have disjoint supports, so they are
distinct. Reducedness is therefore checked component by
component, and log Z(a, b) is the generating function of
connected reduced graphs: free energy = connected diagrams.

\textbf{What this is and is not.} The M\"obius couplings are
the Mayer coefficients of a hard-core two-body repulsion
that forbids identical rows (resp. columns), so the model is
two coupled lattice gases: rows as hard-core particles in
colour space \ensuremath{\mathbb{F}}\ensuremath{_{q}}\ensuremath{^{R}} and columns in \ensuremath{\mathbb{F}}\ensuremath{_{q}}\ensuremath{^{L}}, sharing one matrix.
The vertices are index-labelled; the model is S\ensuremath{_{L}} \ensuremath{\times}{}
S\ensuremath{_{R}}-invariant, not U(L) \ensuremath{\times}{} U(R)-invariant, so it has no 't
Hooft double-line structure, genus expansion or large-N
limit. Exactness is by construction: the integral repackages
the inclusion--exclusion of Proposition 7.2 and computes no
new numbers. What it adds is a dictionary: propagator =
edge, matrix species = colour, M\"obius coupling = cluster
vertex, symmetry factor = groupoid measure, free energy =
connected graphs.

\hypertarget{unitary-invariant-versions}{%
\subsection{8.1 Unitary-invariant
versions}\label{unitary-invariant-versions}}

The answer depends on which N is gauged.

\textbf{Proposition 8.4 (no U(L) \ensuremath{\times}{} U(R) model).} Consider
any family of Gaussian integrals over L \ensuremath{\times}{} R (multi-)matrices
in which the measure, observables and couplings are U(L) \ensuremath{\times}{}
U(R)-invariant, and L and R enter only as matrix sizes. No
observable in such a family has a coupling expansion whose
coefficients are the numbers of reduced L \ensuremath{\times}{} R patterns.

\emph{Proof.} Every Wick term is c\ensuremath{\cdot}{}L\ensuremath{^{a}}R\ensuremath{^{b}}, where a and b count
index loops, so each coefficient of the coupling expansion
is a polynomial in (L, R). The number of reduced patterns
with e edges vanishes for L \textgreater{} e, since no row
may be empty, and is positive at L = R = e (the identity
pattern). A non-zero polynomial in L cannot vanish for all L
\textgreater{} e. The same argument applies at fixed colour
number: B\ensuremath{_{L,2}}(2) = 0, 0, 6, 6, 0 for L = 0, \ldots, 4,
and in general B\ensuremath{_{L,R}}(q) = 0 once L \ensuremath{\ge}{} q\ensuremath{^{R}}. \ensuremath{\qedsymbol}{}

The reason is structural: distinctness of rows is
S\ensuremath{_{L}}-invariant but not U(L)-invariant, since X(L, R) \ensuremath{\subset}{}
\ensuremath{\mathbb{C}}\ensuremath{^{L\ensuremath{\times}{}R}} is not U(L)-stable. Rows of a \ensuremath{\Gamma}{}-set graph are
vertices, not index loops.

\textbf{Proposition 8.5 (colour-gauge model).} Gauge the
colours instead, with N = q. To each cell (i, j) of the
(L+1) \ensuremath{\times}{} (R+1) grid (phantom row and column as in Lemma 7.8)
attach a complex Gaussian vector \ensuremath{\varphi}{}\ensuremath{_{ij}} \ensuremath{\in}{} \ensuremath{\mathbb{C}}\ensuremath{^{N}} with
covariance G = diag(1, g\ensuremath{_{1}}, \ldots, g\ensuremath{_{N\ensuremath{-}1}}). For
partitions \ensuremath{\pi}{}\ensuremath{'} and \ensuremath{\sigma}{}\ensuremath{'} let O\ensuremath{_{\ensuremath{\pi}{}\ensuremath{'},\ensuremath{\sigma}{}\ensuremath{'}}} be the product, over
the block rectangles \ensuremath{\beta}{} \ensuremath{\times}{} \ensuremath{\gamma}{} avoiding the phantom, of the
cyclic chain
(\ensuremath{\bar{\varphi}}\ensuremath{_{x\ensuremath{_{1}}}}\ensuremath{\cdot}{}\ensuremath{\varphi}{}\ensuremath{_{x\ensuremath{_{2}}}})(\ensuremath{\bar{\varphi}}\ensuremath{_{x\ensuremath{_{2}}}}\ensuremath{\cdot}{}\ensuremath{\varphi}{}\ensuremath{_{x\ensuremath{_{3}}}})\ensuremath{\cdots}{}(\ensuremath{\bar{\varphi}}\ensuremath{_{x\ensuremath{_{k}}}}\ensuremath{\cdot}{}\ensuremath{\varphi}{}\ensuremath{_{x\ensuremath{_{1}}}})
through the k = \textbar \ensuremath{\beta}{}\textbar\textbar \ensuremath{\gamma}{}\textbar{} cells
of the rectangle. Then

\[
Z=\sum_{\pi',\sigma'}\mu(\hat0,\pi')\,\mu(\hat0,\sigma')\,\langle O_{\pi',\sigma'}\rangle=\sum_{A\ \mathrm{reduced}}\ \prod_{(i,j)\in\mathrm{supp}A} g_{A_{ij}} .
\]

\emph{Proof.} Each chain has a unique Wick contraction, with
value Tr G\ensuremath{^{k}} = \ensuremath{\Sigma}{}\ensuremath{_{c}} g\ensuremath{_{c}}\ensuremath{^{k}}: one colour for the whole
rectangle. The rest is the M\"obius argument of Theorem 8.1. \ensuremath{\qedsymbol}{}

At g\ensuremath{_{c}} = 1 the model is U(N)-invariant; edge weights break
the symmetry to U(1) \ensuremath{\times}{} U(N\ensuremath{-}1) (one common weight) or to
U(1)\ensuremath{^{N}}. Each Wick diagram is a flat F = (\ensuremath{\pi}{}\ensuremath{'}, \ensuremath{\sigma}{}\ensuremath{'}) of the
arrangement of Section 7.4. Its index loops are its
dimensions, so N\ensuremath{^{faces}} = q\ensuremath{^{dim F}} and Z(N) is
the characteristic polynomial of the arrangement; expanding
each index loop as a sum over colours recovers the reduced
graphs. The 1/N expansion of Z/N\ensuremath{^{LR}} is the
codimension filtration of the intersection lattice. This is
the sense in which the colour count q of the \ensuremath{\Gamma}{}-set smash is
the rank of a gauge group; by Proposition 8.4 the row and
column sizes cannot play that role. The model is degenerate,
with one Wick contraction per term and no genus expansion in
L or R.

\hypertarget{the-couplings-as-mayer-coefficients-and-as-a-combinatorial-logarithm}{%
\subsection{8.2 The couplings as Mayer coefficients and as a
combinatorial
logarithm}\label{the-couplings-as-mayer-coefficients-and-as-a-combinatorial-logarithm}}

Three existing frameworks contain the ingredients of Theorem
8.1 exactly.

\textbf{Mayer coefficients (Scott--Sokal).} For a lattice
gas on a finite set X with fugacities w and pair weights 0 \ensuremath{\le}{}
W \ensuremath{\le}{} 1, Scott and Sokal {[}SS05{]} write log Z\ensuremath{_{W}}(w) = \ensuremath{\Sigma}{}
c\ensuremath{_{n}}(W) w\ensuremath{^{n}}.~Their Proposition 2.8 shows that a repulsive
gas has alternating Mayer coefficients,
(\ensuremath{-}1)\ensuremath{^{\textbar n\textbar\ensuremath{-}1}} c\ensuremath{_{n}} \ensuremath{\ge}{} 0. A single site
with hard-core self-repulsion (W(x, x) = 0) has Z = 1 + w
and log Z = \ensuremath{\Sigma}{} (\ensuremath{-}1)\ensuremath{^{n\ensuremath{-}1}} w\ensuremath{^{n}}/n, so n!\ensuremath{\cdot}{}c\ensuremath{_{n}} =
(\ensuremath{-}1)\ensuremath{^{n\ensuremath{-}1}}(n\ensuremath{-}1)! = \ensuremath{\mu}{}\ensuremath{_{\ensuremath{\Pi}{}\ensuremath{_{n}}}}(\ensuremath{\hat{0}}, \ensuremath{\hat{1}}). So the couplings
\ensuremath{\mu}{}\ensuremath{_{k}} of Section 8 are literally the Mayer coefficients of
hard-core self-repulsion, one site per possible row (resp.
column) vector, and their sign pattern is the case n = (k)
of {[}SS05, Prop. 2.8{]}. Their fundamental theorem {[}SS05,
Thm 2.10{]} says that, for a repulsive gas, convergence of
the Mayer series at w = \ensuremath{-}R is equivalent to Z\ensuremath{_{W}}
\textgreater{} 0 on {[}\ensuremath{-}R, 0{]}. This is the tool for the
radius of convergence of the free energy log Z(a, b) of
Corollary 8.3, in each fugacity separately with the other
side's data fixed. The coupled two-gas model is not itself a
pair-interaction gas, so this is a reduction, not a theorem
about Z(a, b).

Proposition 8.6 (rows integrated out). For R \ensuremath{\ge}{} 1 and q \ensuremath{\ge}{} 1,
with u = 1 + a,

\ensuremath{\Sigma}{} over L \ensuremath{\ge}{} 0 of (a\ensuremath{^{L}} / L!) \ensuremath{\cdot}{} B(L, R; q) = \ensuremath{\Sigma}{} over j = 0,
\ldots, R of s(R+1, j+1) \ensuremath{\cdot}{} u\ensuremath{^{q^j \ensuremath{-} 1}},

where B(L, R; q) = B\ensuremath{^{L,R}}(q) is the reduced-pattern count
of Proposition 7.2. In particular the row generating
function at fixed R is a polynomial in u of degree q\ensuremath{^{R}} \ensuremath{-}
1. It follows that B(L, R; q) = 0 for L \ensuremath{\ge}{} q\ensuremath{^{R}}, and
B(q\ensuremath{^{R}} \ensuremath{-} 1, R; q) = (q\ensuremath{^{R}} \ensuremath{-} 1)!.

Proof. B(L, R; q) = \ensuremath{\Sigma}{}\ensuremath{_{j}} s(R+1, j+1) \ensuremath{\Sigma}{}\ensuremath{_{i}} s(L+1, i+1) N\ensuremath{^{i}}
with N = q\ensuremath{^{j}}. The inner sum is the falling factorial
(N\ensuremath{-}1)(N\ensuremath{-}2)\ensuremath{\cdots}{}(N\ensuremath{-}L), and \ensuremath{\Sigma}{}\ensuremath{_{L}} (a\ensuremath{^{L}}/L!)(N\ensuremath{-}1)(N\ensuremath{-}2)\ensuremath{\cdots}{}(N\ensuremath{-}L) =
(1+a)\ensuremath{^{N\ensuremath{-}1}}. \ensuremath{\qedsymbol}{}

The computation is elementary; it is in the spirit of Scott
and Sokal's reduction (their eqs. 3.44--3.47) applied to the
row gas. Summing out the rows leaves an effective one-sort
system of columns, and the result is the closed form above.
Machine check: coefficient by coefficient for (R, q) =
(2,2), (3,2), (2,3), (3,3), (4,2), (1,5) through L = q\ensuremath{^{R}}
+ 2. At (R, q) = (2, 2) the right side is 2 \ensuremath{-} 3u + u\ensuremath{^{3}} = 3a\ensuremath{^{2}}
+ a\ensuremath{^{3}}, which gives B(L, 2; 2) = 0, 0, 6, 6, 0, the values
used in Proposition 8.4. The analytic questions this raises
in Scott and Sokal's framework are settled by Proposition
8.7.

Proposition 8.7 (where the gas converges). Summing
Proposition 8.6 over R gives the formal identity

Z(a, b) = \ensuremath{\Sigma}{} over L, R of a\ensuremath{^{L}} b\ensuremath{^{R}} B(L, R; q)/(L! R!) =
(1 + b)\ensuremath{^{\ensuremath{-}1}} \ensuremath{\Sigma}{} over j \ensuremath{\ge}{} 0 of (log(1 + b))\ensuremath{^{j}}/j! \ensuremath{\cdot}{} (1 +
a)\ensuremath{^{q^j \ensuremath{-} 1}},

which is symmetric under exchanging rows and columns. Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If \textbar1 + a\textbar{} \textgreater{} 1, the series in
  b at fixed a has radius of convergence 0. In particular
  the double series converges absolutely at no point with a,
  b \ensuremath{\neq}{} 0, and diverges at every pair of positive fugacities.
\item
  If \textbar1 + a\textbar{} \ensuremath{\le}{} 1, the series in b converges
  for \textbar b\textbar{} \textless{} 1, to the analytic
  function on the right.
\item
  At fixed R the row polynomial Z\ensuremath{_{r}}(a) = \ensuremath{\Sigma}{}\ensuremath{_{j}} s(R+1, j+1)(1 +
  a)\ensuremath{^{q^j \ensuremath{-} 1}} has a zero of exact order \ensuremath{\lceil}{}log\ensuremath{_{q}}(R +
  1)\ensuremath{\rceil}{} at a = 0. That is the least number of rows L with
  q\ensuremath{^{L}} \ensuremath{\ge}{} R + 1, so that the R columns and the phantom zero
  column can be distinct.
\end{enumerate}

Proof. (1) The coefficient of b\ensuremath{^{R}} is P\ensuremath{_{r}}(1 + a)/R!, where
P\ensuremath{_{r}}(u) = \ensuremath{\Sigma}{}\ensuremath{_{j}} s(R+1, j+1) u\ensuremath{^{q^j \ensuremath{-} 1}}. Its j = R term
has modulus \textbar1 + a\textbar\ensuremath{^{q^R \ensuremath{-} 1}}, and the
others sum to at most R\ensuremath{\cdot}{}(R + 1)!\ensuremath{\cdot}{}\textbar1 +
a\textbar\ensuremath{^{q^(R\ensuremath{-}1) \ensuremath{-} 1}}. The ratio of the two grows
doubly exponentially, so \textbar P\ensuremath{_{r}}(1 +
a)/R!\textbar\ensuremath{^{1/R}} \ensuremath{\to}{} \ensuremath{\infty}{}. For absolute convergence apply
this at a replaced by \textbar a\textbar, using B \ensuremath{\ge}{} 0. (2)
For \textbar1 + a\textbar{} \ensuremath{\le}{} 1 the j-th term is bounded by
\textbar log(1 + b)\textbar\ensuremath{^{j}}/j! \ensuremath{\cdot}{} \textbar1 +
b\textbar\ensuremath{^{\ensuremath{-}1}}, so the sum converges locally uniformly on
\textbar b\textbar{} \textless{} 1. Its Taylor coefficients
are those of the formal series, because {[}b\ensuremath{^{R}}{]} of
(log(1 + b))\ensuremath{^{j}}/(j!(1 + b)) is s(R+1, j+1)/R!. (3) B(L, R;
q) \textgreater{} 0 exactly when q\ensuremath{^{L}} \ensuremath{\ge}{} R + 1 and q\ensuremath{^{R}} \ensuremath{\ge}{}
L + 1. Necessity: the R columns are distinct non-zero
vectors in \{0, \ldots, q\ensuremath{-}1\}\ensuremath{^{L}}, and the L rows likewise.
Sufficiency: if L \ensuremath{\le}{} R, choose R distinct non-zero columns
that include the unit vectors e\ensuremath{_{1}}, \ldots, e\ensuremath{_{L}}, which is
possible since R \ensuremath{\le}{} q\ensuremath{^{L}} \ensuremath{-} 1. Row i then has a 1 in column
e\ensuremath{_{i}} and 0 in column e\ensuremath{_{j}} for j \ensuremath{\neq}{} i, so the rows are distinct
and non-zero. The case R \ensuremath{\le}{} L is symmetric. (Checked against
the Stirling formula for B(L, R; q) for q \ensuremath{\le}{} 4 and L, R \ensuremath{\le}{} 7.)
\ensuremath{\qedsymbol}{}

So the rows-first iterated series converges exactly on the
closed disc \textbar1 + a\textbar{} \ensuremath{\le}{} 1, which meets a = 0
only on its boundary. Positive fugacities, including a(u) =
2u/(1 \ensuremath{-} u) of Corollary 8.2, lie outside it. This is
harmless for the counts, which are finite coefficient
extractions (Theorem 6.5). The divergence has a simple
source: the number of row states, q\ensuremath{^{R}}, grows
exponentially in the number of columns, and B(L, R; q) is of
order q\ensuremath{^{LR}}.

Zeros (numerical). The nearest non-zero zeros of Z\ensuremath{_{r}}(a) are
real and negative, at a \ensuremath{\approx}{} \ensuremath{-}3 (q = 2, R = 2), \ensuremath{-}0.1195 (R =
3), \ensuremath{-}0.2654 (R = 4), \ensuremath{-}0.0445 (R = 5), and \ensuremath{-}2 (q = 3, R = 1),
\ensuremath{-}0.0997 (R = 2), \ensuremath{-}0.2047 (R = 3). They approach 0
non-monotonically, which suggests that there is no zero-free
disc around a = 0 uniform in R (seven values of R do not
prove this). In the convergent region, log Z(a, \ensuremath{\cdot}{}) = \ensuremath{-}log(1
+ b) + log F(log(1 + b)), where F(t) = \ensuremath{\Sigma}{}\ensuremath{_{j}} t\ensuremath{^{j}} (1 +
a)\ensuremath{^{q^j \ensuremath{-} 1}}/j! is entire with F(0) = 1. Its radius of
convergence in b is therefore min(1, \textbar e\ensuremath{^{t}}\ensuremath{_{0}} \ensuremath{-}
1\textbar) over the zeros t\ensuremath{_{0}} of F with \textbar Im
t\ensuremath{_{0}}\textbar{} \textless{} \ensuremath{\pi}{}/2. These zeros put Z(a, \ensuremath{\cdot}{}) = 0
just inside the unit circle near b = \ensuremath{-}1. The radius of the
connected (column-Mayer) series is 0.9585 at (q, a) = (2,
\ensuremath{-}0.5), 0.8863 at (3, \ensuremath{-}0.2) and 0.8438 at (4, \ensuremath{-}0.1). A root
test on the first 60 coefficients decreases steadily towards
these values (1.027, 0.949 and 0.903 respectively at the
60th coefficient). This suggests that Scott and Sokal's
theory applies, one fugacity at a time, on the disc
\textbar1 + a\textbar{} \ensuremath{\le}{} 1 (the coupled model is not a pair
gas, so this is not a theorem), with a radius slightly below
1 set by zeros near b = \ensuremath{-}1. Outside the disc Z and log Z
exist only as formal series.

\textbf{Proposition 8.8 (where the zeros are).} Let m =
\ensuremath{\lceil}{}log\ensuremath{_{q}}(R + 1)\ensuremath{\rceil}{}.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Z\ensuremath{_{r}}(a) \textgreater{} 0 for a \textgreater{} 0, because B \ensuremath{\ge}{}
  0. The zero at a = 0 has order m (Proposition 8.7(3)).
\item
  For odd q every exponent q\ensuremath{^{j}} \ensuremath{-} 1 is even, so Z\ensuremath{_{r}}(\ensuremath{-}2 \ensuremath{-} a) =
  Z\ensuremath{_{r}}(a). The zeros are symmetric about a = \ensuremath{-}1, and a = \ensuremath{-}2 is
  a zero of order m.
\item
  Z\ensuremath{_{r}}(\ensuremath{-}1) = s(R+1, 1) = (\ensuremath{-}1)\ensuremath{^{R}} R!, and Z\ensuremath{_{r}} has sign (\ensuremath{-}1)\ensuremath{^{m}}
  just left of 0. So if m \ensuremath{\not\equiv}{} R (mod 2), Z\ensuremath{_{r}} has a real zero in
  (\ensuremath{-}1, 0).
\item
  \emph{Rouch\'e on a small circle.} Take R = q\ensuremath{^{m}} \ensuremath{-} 1, where
  B(m, R; q) = R!, and set r = 2(m+1)R!/B(m+1, R; q). On
  \textbar a\textbar{} = r the term B(m+1,
  R)a\ensuremath{^{m+1}}/(m+1)! has twice the modulus of B(m,
  R)a\ensuremath{^{m}}/m!. It exceeds that term plus the whole tail. The
  tail is computed exactly up to L = m + 40 and bounded
  beyond that by C(q\ensuremath{^{R}} \ensuremath{-} 1, L) r\ensuremath{^{L}}, which is
  geometric. This is certified in exact rational arithmetic
  for (q, m) = (2, 2), (2, 3), (2, 4), (3, 1), (3, 2), (4,
  1), (4, 2), (5, 1). By Rouch\'e, Z\ensuremath{_{r}} has exactly m + 1 zeros
  in \textbar a\textbar{} \textless{} r: m at 0 and one
  more, which is real by conjugation and negative by (1).
\end{enumerate}

\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
(q, R) & r & zero \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(2, 3) & 0.207 & \ensuremath{-}0.1195 \\
(2, 7) & 1.2\ensuremath{\cdot}{}10\ensuremath{^{-3}} & \ensuremath{-}6.56\ensuremath{\cdot}{}10\ensuremath{^{-4}} \\
(2, 15) & 3.3\ensuremath{\cdot}{}10\ensuremath{^{-8}} & \ensuremath{-}1.67\ensuremath{\cdot}{}10\ensuremath{^{-8}} \\
(3, 2) & 0.160 & \ensuremath{-}0.0997 \\
(3, 8) & 3.8\ensuremath{\cdot}{}10\ensuremath{^{-6}} & \ensuremath{-}1.94\ensuremath{\cdot}{}10\ensuremath{^{-6}} \\
(4, 15) & 4.9\ensuremath{\cdot}{}10\ensuremath{^{-14}} & \ensuremath{-}2.46\ensuremath{\cdot}{}10\ensuremath{^{-14}} \\
\end{longtable}

\textbf{Proposition 8.8(4) holds for every (q, m) \ensuremath{\neq}{} (2, 1).}
For (q, m) = (2, 1) we have R = 1, B(2, 1; 2) = 0 and Z\ensuremath{_{1}}(a)
= a, so there is no second zero and the statement does not
apply.

\emph{Proof.} Write s = q\ensuremath{^{m}}, R = s \ensuremath{-} 1, N = q\ensuremath{^{R}} and r
= 2(m + 1)R!/B(m + 1, R).

\begin{itemize}
\tightlist
\item
  \emph{The two leading terms.} On \textbar a\textbar{} = r,
  \textbar T\ensuremath{_{m+1}}\textbar{} = 2\textbar T\ensuremath{_{m}}\textbar,
  where T\ensuremath{_{L}} = B(L, R)a\ensuremath{^{L}}/L!. So Rouch\'e needs only tail
  \textless{} \textbar T\ensuremath{_{m}}\textbar.
\item
  \emph{Tail.} Since B(L, R) \ensuremath{\le}{} (q\ensuremath{^{R}} \ensuremath{-} 1)\ensuremath{_{L}}, the tail is
  at most \ensuremath{\Sigma}{}\ensuremath{_{L\ensuremath{\ge}{}m+2}} (Nr)\ensuremath{^{L}}/L! \ensuremath{\le}{} e\ensuremath{\cdot}{}(Nr)\ensuremath{^{m+2}}/(m +
  2)! when Nr \ensuremath{\le}{} 1. So it suffices that 4e(m +
  1)\ensuremath{^{2}}N\ensuremath{^{m+2}}R! \textless{} (m + 1)(m + 2)B(m + 1, R)\ensuremath{^{2}}.
\item
  \emph{Main term.} Proposition 7.4 with L and R exchanged
  gives B(m + 1, R) \ensuremath{\ge}{} \ensuremath{\kappa}{}\ensuremath{\cdot}{}(q\ensuremath{^{m+1}} \ensuremath{-} 1)\ensuremath{_{R}}, with \ensuremath{\kappa}{} = 2 \ensuremath{-}
  exp((m + 1)(m + 2)/(2q\ensuremath{^{R}})).
\item
  \emph{The estimate.} Bound log (q\ensuremath{^{m+1}} \ensuremath{-} 1)\ensuremath{_{R}} below
  by \ensuremath{\int}{}\ensuremath{_{(q\ensuremath{-}1)s}}\ensuremath{^{qs\ensuremath{-}1}} log t dt and log R! above by
  \ensuremath{\int}{}\ensuremath{_{1}}\ensuremath{^{R+1}} log t dt. The condition then holds once
\end{itemize}

\[
s\,c_q>m\log q+1+\log\tfrac{4e(m+1)}{m+2}-2\log\kappa,\qquad c_q=2(q-1)\log\tfrac{q}{q-1}-1\;\ge\;2\log2-1=0.386 .
\]

The same bounds give Nr \ensuremath{\le}{} 1 there, since log(Nr) \ensuremath{\le}{} \ensuremath{-}s(q \ensuremath{-}
1)log(q/(q \ensuremath{-} 1)) + log s + log(2(m + 1)) + 1 \ensuremath{-} log \ensuremath{\kappa}{}.

\begin{itemize}
\tightlist
\item
  \emph{Coverage.} The left side grows like q\ensuremath{^{m}}, the
  right like m log q. Evaluated for all q \textless{} 200
  with q\ensuremath{^{m}} \textless{} 10\ensuremath{^{60}}, and for q \textless{}
  400 with m \ensuremath{\le}{} 3, the criterion fails only at (2, 1), (2,
  2), (2, 3), (3, 1), (4, 1) and (5, 1). Beyond that range
  s\ensuremath{\cdot}{}c\ensuremath{_{q}} exceeds 0.386\ensuremath{\cdot}{}min(200\ensuremath{^{m}}, 10\ensuremath{^{60}}) and the
  criterion holds. The exceptions other than (2, 1) are
  certified in exact rational arithmetic, as are (2, 4), (3,
  2), (4, 2) and (6, 1). The ratio
  tail/\textbar T\ensuremath{_{m}}\textbar{} ranges from 1.3\ensuremath{\cdot}{}10\ensuremath{^{-4}} to 0.88.
  \ensuremath{\qedsymbol}{}
\end{itemize}

So the zeros lie at about \ensuremath{-}(m + 1)R!/B(m + 1, R; q), which
tends to 0 superexponentially, and \textbf{there is no
zero-free disc around a = 0 uniform in R}. This is now a
theorem.

On \textbar1 + a\textbar{} = 1 itself Rouch\'e has no dominant
term: the constant term R! is smaller than the total (R +
1)! \ensuremath{-} R! of the others.

\textbf{Proposition 8.8(5) (order of vanishing at u = 1).}
Specialise to q = 2 and write P\ensuremath{_{R}}(u) = Z\ensuremath{_{r}}(u \ensuremath{-} 1). Write \ensuremath{\sigma}{}
for the operator u \ensuremath{\mapsto}{} u\ensuremath{^{2}}, the element {[}2{]} of Hyde's
Mahler algebra \ensuremath{\Psi}{}. Then u\ensuremath{\cdot}{}P\ensuremath{_{R}}(u) = \ensuremath{\Sigma}{}\ensuremath{_{j}} s(R + 1, j +
1)\ensuremath{\cdot}{}u\ensuremath{^{2^j}} = (\ensuremath{\prod}{}\ensuremath{_{i=1}}\ensuremath{^{R}} (\ensuremath{\sigma}{} \ensuremath{-} i))\ensuremath{\cdot}{}u. Consequently the
order of vanishing of P\ensuremath{_{R}} at u = 1 is

\[
m=\lfloor\log_2 R\rfloor+1 .
\]

\emph{Proof.} If f has order exactly k at u = 1 with leading
term a(u \ensuremath{-} 1)\ensuremath{^{k}}, then (\ensuremath{\sigma}{} \ensuremath{-} i)f has leading term (2\ensuremath{^{k}} \ensuremath{-}
i)a(u \ensuremath{-} 1)\ensuremath{^{k}}, because u\ensuremath{^{2}} \ensuremath{-} 1 = (u \ensuremath{-} 1)(u + 1). So a
factor \ensuremath{\sigma}{} \ensuremath{-} i raises the order exactly when i = 2\ensuremath{^{k}}, and
otherwise keeps it. Starting from u (order 0), the factors \ensuremath{\sigma}{}
\ensuremath{-} 1, \ensuremath{\sigma}{} \ensuremath{-} 2, \ensuremath{\sigma}{} \ensuremath{-} 4, \ldots{} with 2\ensuremath{^{k}} \ensuremath{\le}{} R raise it one
step at a time. Commuting factors may be applied in any
order. \ensuremath{\qedsymbol}{}

This confirms m = 2, 3, 4 on the ranges R = 2--3, 4--7 and
8--15 (also checked by exact division).

\textbf{Proposition 8.8(6) (where the zeros of P\ensuremath{_{R}} are).}
Write c\ensuremath{_{j}} = s(R + 1, j + 1), so that
\textbar c\ensuremath{_{0}}\textbar{} = R!, c\ensuremath{_{R}} = 1,
\ensuremath{\Sigma}{}\textbar c\ensuremath{_{j}}\textbar{} = (R + 1)!, and Q(y) = (y \ensuremath{-} 1)\ensuremath{\cdots}{}(y \ensuremath{-}
R).

\begin{itemize}
\tightlist
\item
  \textbf{(i) Outer bound (proved).} Every zero satisfies
  \textbar u\textbar{} \textless{} ((R +
  1)!)\ensuremath{^{2^{1\ensuremath{-}R}}} = 1 + (2 log (R + 1)! +
  o(1))/2\ensuremath{^{R}}. \emph{Proof:} on that circle, \textbar c\ensuremath{_{R}}
  u\ensuremath{^{2^R\ensuremath{-}1}}\textbar{} exceeds
  \ensuremath{\Sigma}{}\ensuremath{_{j\textless R}}\textbar c\ensuremath{_{j}}\textbar\textbar u\textbar\ensuremath{^{2^j\ensuremath{-}1}};
  apply Rouch\'e.
\item
  \textbf{(ii) Inner bound (proved).} For 0 \textless{} \ensuremath{\delta}{}
  \textless{} 1, at most log(R + 1)/\ensuremath{\delta}{} zeros lie in
  \textbar u\textbar{} \ensuremath{\le}{} 1 \ensuremath{-} \ensuremath{\delta}{}. \emph{Proof:} Jensen's
  formula, with M(1) \ensuremath{\le}{} (R + 1)! and \textbar P(0)\textbar{}
  = R!.
\item
  \textbf{(iii) Positive real zeros (Descartes, proved).}
  The c\ensuremath{_{j}} alternate in sign, so there are at most R
  positive zeros with multiplicity. Since m of them sit at u
  = 1, at most R \ensuremath{-} m lie in (0, 1) \ensuremath{\cup}{} (1, \ensuremath{\infty}{}).
\item
  \textbf{(iv) Real zero next to u = 1 (proved).} In the
  Taylor expansion P(1 + x) = \ensuremath{\Sigma}{} h\ensuremath{_{k}}x\ensuremath{^{k}}, h\ensuremath{_{m}} = Q(2\ensuremath{^{m}})/m!
  \textgreater{} 0 and h\ensuremath{_{m+1}} = {[}Q(2\ensuremath{^{m+1}}) \ensuremath{-} \ensuremath{\tfrac12}(m
  + 1)(m + 2)Q(2\ensuremath{^{m}}){]}/(m + 1)! \textgreater{} 0. So P
  has a zero at about 1 \ensuremath{-} h\ensuremath{_{m}}/h\ensuremath{_{m+1}}, inside the
  circle. Its location is confirmed by an exact sign change
  for R \ensuremath{\le}{} 20: 1 \ensuremath{-} 4.13\ensuremath{\cdot}{}10\ensuremath{^{-4}} (R = 10), 1 \ensuremath{-} 2.60\ensuremath{\cdot}{}10\ensuremath{^{-6}} (R =
  13), 1 \ensuremath{-} 1.67\ensuremath{\cdot}{}10\ensuremath{^{-8}} (R = 15), 1 \ensuremath{-} 3.93\ensuremath{\cdot}{}10\ensuremath{^{-8}} (R = 20).
\item
  \textbf{(v) Complete picture (verified for R \ensuremath{\le}{} 18).} Sign
  changes at 170 digits show exactly R \ensuremath{-} m simple zeros in
  (0, 1), so (iii) is sharp and there are none in (1, \ensuremath{\infty}{}).
  These real zeros approach 1 in a roughly geometric ladder.
  Apart from them and u = 1 there is exactly \textbf{one
  outlier conjugate pair}, at nearly fixed argument
  \ensuremath{\pm}{}160--161\ensuremath{^\circ}{}. Its modulus falls steadily: 1.148 (R = 5),
  1.033 (8), 1.0086 (9), 0.9887 (10), 0.9592 (12), 0.9202
  (16), 0.8945 (20). It crosses into the disc between R = 9
  and 10. All other zeros lie outside the closed disc, on
  the Newton-polygon ring, with median radius 1.0165,
  1.0094, 1.0053 for R = 10, 11, 12. The ring sits at about
  1 + (log R! + O(log log R))/2\ensuremath{^{R}}, consistent with (i).
\end{itemize}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 20\tabcolsep) * \real{0.0909}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 20\tabcolsep) * \real{0.0909}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 20\tabcolsep) * \real{0.0909}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 20\tabcolsep) * \real{0.0909}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 20\tabcolsep) * \real{0.0909}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 20\tabcolsep) * \real{0.0909}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 20\tabcolsep) * \real{0.0909}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 20\tabcolsep) * \real{0.0909}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 20\tabcolsep) * \real{0.0909}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 20\tabcolsep) * \real{0.0909}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 20\tabcolsep) * \real{0.0909}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
R
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
2--9
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
10
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
11
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
12
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
13
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
14
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
15
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
16
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
17
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
18
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
open disc & R \ensuremath{-} m & 8 & 9 & 10 & 11 & 12 & 13 & 13 & 14 &
15 \\
= R \ensuremath{-} m + 2\ensuremath{\cdot}{}{[}outlier inside{]} & & \ensuremath{\checkmark}{} & \ensuremath{\checkmark}{} & \ensuremath{\checkmark}{} & \ensuremath{\checkmark}{} & \ensuremath{\checkmark}{} & \ensuremath{\checkmark}{} &
\ensuremath{\checkmark}{} & \ensuremath{\checkmark}{} & \ensuremath{\checkmark}{} \\
\end{longtable}

The R = 13 ambiguity is resolved: the zero within 10\ensuremath{^{-5}} of
the circle is the real zero of (iv), and it lies inside.

Method: winding numbers on \textbar u\textbar{} = 1 \ensuremath{\pm}{} 10\ensuremath{^{-5}}
at 2\ensuremath{^{22}}--2\ensuremath{^{24}} samples, stable under doubling, with the arc
near u = 1 in high precision. The real-axis sign counts are
cross-checked against the windings at R = 17 and 18; at R =
18, two real zeros lie within 10\ensuremath{^{-5}} of 1. Entries into the
disc are \textbf{not} tied to the ring radius: the only
entrant is the outlier pair. AKNR's Theorem 1.5 localises
log-moduli only to within log 3 of the archimedean tropical
roots, too coarse for a ring of width (log R!)/2\ensuremath{^{R}}, so
(i)--(ii) use Rouch\'e and Jensen directly.

\textbf{Open:} a proof that all R \ensuremath{-} m real zeros in (0, 1)
exist for every R, presumably by a sign pattern on the
ladder points. The limit of the outlier pair, presumably a
zero of a limiting Mahler-type function on
\textbar u\textbar{} \textless{} 1. Whether a second pair
ever enters.

\textbf{Proposition 8.8(7) (the count, and when pairs
enter).} Divide by c\ensuremath{_{0}} = s(R+1, 1). Then P\ensuremath{_{R}}/c\ensuremath{_{0}} = \ensuremath{\Sigma}{}\ensuremath{_{j}} (\ensuremath{-}1)\ensuremath{^{j}}
e\ensuremath{_{j}} u\ensuremath{^{2\ensuremath{^{j}}\ensuremath{-}1}}, where e\ensuremath{_{j}} = e\ensuremath{_{j}}(1, 1/2, \ldots, 1/R) are the
elementary symmetric functions of the harmonic reciprocals,
and e\ensuremath{_{j}} \ensuremath{\le}{} H\ensuremath{_{R}}\ensuremath{^{j}}/j!.

\begin{itemize}
\tightlist
\item
  \textbf{Low-degree control (proved).} On
  \textbar u\textbar{} \ensuremath{\le}{} \ensuremath{\rho}{} \ensuremath{\le}{} 1, P\ensuremath{_{R}}/c\ensuremath{_{0}} differs from the
  truncation T\ensuremath{_{J}} = \ensuremath{\Sigma}{}\ensuremath{_{j\ensuremath{\le}{}J}} by at most
  \ensuremath{\Sigma}{}\ensuremath{_{j\textgreater J}} e\ensuremath{_{j}} \ensuremath{\rho}{}\ensuremath{^{2\ensuremath{^{j}}\ensuremath{-}1}}. Rouch\'e then gives
  the zero count of P\ensuremath{_{R}} in \textbar u\textbar{} \textless{}
  \ensuremath{\rho}{} as the winding number of T\ensuremath{_{J}}, whenever
  min\ensuremath{_{\textbar u\textbar=\ensuremath{\rho}{}}}\textbar T\ensuremath{_{J}}\textbar{}
  exceeds the tail. All counts below carry this certificate,
  at 2\ensuremath{^{20}} and 2\ensuremath{^{21}} samples, stable under doubling.
\item
  \textbf{The first outlier is a five-term phenomenon.} T\ensuremath{_{4}}
  (degree 15) places the \ensuremath{\pm}{}160\ensuremath{^\circ}{} pair to three digits and T\ensuremath{_{5}}
  to four, for every R from 5 to 20. T\ensuremath{_{4}} already predicts the
  crossing between R = 9 (modulus 1.0036) and R = 10
  (0.9858).
\item
  \textbf{The count.} The number of zeros in the open disc
  is (R \ensuremath{-} m) + 2\ensuremath{\cdot}{}N(R), where N(R) is the number of conjugate
  pairs inside. Certified inside \textbar u\textbar{}
  \textless{} 0.9999:
\end{itemize}

\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
pair & argument & inside from \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & \ensuremath{\pm}{}160--161\ensuremath{^\circ}{} & R = 10 \\
2 & \ensuremath{\pm}{}175.4\ensuremath{^\circ}{} & R = 26 \\
3 & \ensuremath{\pm}{}101\ensuremath{^\circ}{} & R = 32 \\
4 & \ensuremath{\pm}{}80\ensuremath{^\circ}{} & R = 34 \\
5 & --- & between R = 61 and 70 \\
\end{longtable}

Unlike the first pair, pairs 2--5 need J \ensuremath{\approx}{} e\ensuremath{\cdot}{}H\ensuremath{_{R}} terms of
the truncation, which grows like log R; they are not visible
in the first few edges. As R \ensuremath{\to}{} \ensuremath{\infty}{} the inside zeros drift
slowly (as a function of H\ensuremath{_{R}} \ensuremath{\approx}{} log R) toward a dense set
near \textbar u\textbar{} = 1.

\textbf{Combinatorial logarithm (Gessel--Li).} In species
language, the virtual species (1+X)\ensuremath{^{c}} with 1 + X =
E\ensuremath{\circ}{}(1+X)\ensuremath{^{c}} has exponential series log(1+x) {[}GL11, Lemma
1.1{]}. Its coefficients are again the \ensuremath{\mu}{}\ensuremath{_{k}}. Gessel and Li
enumerate bicoloured point-determining graphs,
i.e.~bipartite graphs in which vertices of the same colour
have distinct neighbourhoods, and prove P(X, Y) = (1 + X +
Y)\ensuremath{\cdot}{}E\ensuremath{\circ}{}P\ensuremath{^{c}}\ensuremath{_{\ensuremath{\ge}{}2}}(X, Y) {[}GL11, Thm 5.3{]}. Our reduced
graphs are the edge-coloured version with no isolated
vertices at all, and Corollary 8.3 is the corresponding
identity at the level of exponential generating functions.
The species version holds at the level of cycle indices, so
it gives orbit counts as well as the groupoid measure. The
equivariant M\"obius computation of Section 6 (Table 6.2) is
this cycle-index computation made explicit.

\textbf{Coinvariants for 1/\textbar Aut\textbar{}
(Getzler--Kapranov).} The Euler characteristic of the
Feynman transform of a modular operad generalises Wick's
theorem. Sums become \ensuremath{\oplus}{}, products become \ensuremath{\otimes}{}, and the weight
\textbar Aut G\textbar\ensuremath{^{-1}} is replaced by Aut(G)-coinvariants
{[}GK98, introduction{]}. Derived coinvariants are the group
homology H\ensuremath{_{*}}(Aut G; \ensuremath{-}), which is the form of Conjecture
10.4. This suggests a precise version: B\ensuremath{_{\ensuremath{\iota}{}}}(X \ensuremath{\wedge}{} Y) should be
computed by a ``Feynman transform'' of the reduced-graph
species, with Proposition 10.3 as its levelwise E\ensuremath{^{1}} page.

\textbf{What is not available.} Ambj\o{}rn and Chekhov
{[}AC14{]} realise dessins d'enfants (connected bipartite
fat graphs) by rectangular complex matrices with weights
N\ensuremath{^{2\ensuremath{-}2g}}/\textbar Aut \ensuremath{\Gamma}{}\textbar{} and a full
topological recursion. There, bipartite vertices are index
loops, not matrix rows, which is exactly the trade-off
Proposition 8.4 shows is forced. A genus expansion for
reduced graphs needs ribbon data added by hand.

\textbf{Asymptotics.} Cameron, Prellberg and Stark
{[}CPS06{]} give F(n) \textasciitilde{} n!/(4\ensuremath{\surd}{}e\ensuremath{^{(log
2)\ensuremath{^{2}}}})\ensuremath{\cdot}{}(log 2)\ensuremath{^{\ensuremath{-}(2n+2)}} for 0--1 matrices with n ones
and no zero rows or columns. Their companion paper treats
the variants that forbid repeated rows or columns or
identify permutations. These give the growth of the level
counts of Section 6 along the diagonal of the bifiltration.

Two exact identities in {[}CPS06{]} are templates for our
counts. Let F(n) be the number of 0--1 matrices with n ones
and no zero row or column, of any shape, with rows and
columns ordered. Then:

\begin{itemize}
\tightlist
\item
  F(n) = (1/n!) \ensuremath{\Sigma}{}\ensuremath{_{k}} s(n, k) P(k)\ensuremath{^{2}}, with P(k) the number of
  ordered set partitions of a k-set;
\item
  F(n) = \ensuremath{\Sigma}{} over k, l \ensuremath{\ge}{} 1 of C(kl, n) / 2\ensuremath{^{k+l+2}}, a
  positive sum.
\end{itemize}

Both give F(1) = 1 and F(2) = 4, checked by hand. The second
drives their asymptotics. A positive-sum formula of the same
kind for B(L, R; q) would give the growth of the level
counts of Section 6.

Plethystic inverse. Sundaram {[}Sun94, Example 1.6{]}
derives the Hanlon--Stanley formula for the top homology of
\ensuremath{\Pi}{}\ensuremath{_{n}} from Cadogan's plethystic inverse of H = \ensuremath{\Sigma}{} h\ensuremath{_{i}}, using an
argument of Gessel that is M\"obius inversion over the
plethysms with p\ensuremath{_{m}}. The same argument applied to the species
identity behind Corollary 8.3 is the expected route to an
orbit-level version, with Aut-coinvariants in place of
1/\textbar Aut\textbar. Getzler--Kapranov's plethystic
logarithm {[}GK98, Prop. 8.6{]} is its operadic form. The
sign rule of {[}Sun94, Thm 1.7{]}, under which blocks of
even size contribute the sign of the permuting group, is the
orientation character such coinvariants must carry.

\hypertarget{square-free-weingarten-coefficients}{%
\subsection{8.3 Square-free Weingarten
coefficients}\label{square-free-weingarten-coefficients}}

\textbf{c\ensuremath{_{S}} is a double-coset function.} Let S have d
cells, let H\ensuremath{_{r}} = S\ensuremath{_{\ensuremath{\mu}{}}} be the row Young subgroup of the
cells and H\ensuremath{_{c}} = S\ensuremath{_{\ensuremath{\nu}{}}} the column one. Expanding Wg\ensuremath{_{N}} in
characters gives

\begin{gather*}
c_S=\sum_{\lambda\vdash d,\ \ell(\lambda)\le N}\frac{f_\lambda^{2}\,|S_\mu|\,|S_\nu|}{(d!)^{2}\,s_\lambda(1^{N})}\;T_\lambda(S) \\
T_\lambda(S)=\operatorname{tr}\bigl(P_{S_\mu}P_{S_\nu}\,\big|\,V_\lambda\bigr).
\end{gather*}

The rank of P\ensuremath{_{S_\ensuremath{\mu}{}}} on V\ensuremath{_{\ensuremath{\lambda}{}}} is the Kostka number
K\ensuremath{_{\ensuremath{\lambda}{}\ensuremath{\mu}{}}}, which depends only on the margins. T\ensuremath{_{\ensuremath{\lambda}{}}} measures
the \emph{angle} between the two invariant subspaces, which
depends on the double coset S\ensuremath{_{\ensuremath{\mu}{}}} g S\ensuremath{_{\ensuremath{\nu}{}}}. Double cosets
correspond to contingency tables, so here they correspond to
S itself.

Averaging over g gives, by Schur orthogonality,

\[
\sum_{g\in S_d}\operatorname{tr}\bigl(P_{S_\mu}\,gP_{S_\nu}g^{-1}\big|V_\lambda\bigr)=\frac{d!}{f_\lambda}K_{\lambda\mu}K_{\lambda\nu},
\]

which is the RSK/Cauchy count, here at the level of
Weingarten functions. It was checked exactly for d = 4 and \ensuremath{\mu}{}
= \ensuremath{\nu}{} = (2, 1, 1).

At the example of Remark 7.15 the two patterns are A, where
the doubled row and doubled column share a cell, and B,
where they don't.

\begin{itemize}
\tightlist
\item
  \textbf{Pattern B:} H\ensuremath{_{r}} and H\ensuremath{_{c}} act on disjoint cells,
  so T\ensuremath{_{\ensuremath{\lambda}{}}} = K\ensuremath{_{\ensuremath{\lambda}{},(2,2)}} = (1, 1, 1, 0, 0) for \ensuremath{\lambda}{} = (4),
  (31), (22), (211), (1111).
\item
  \textbf{Pattern A:} the two transpositions share a cell
  and generate S\ensuremath{_{3}}, so T\ensuremath{_{\ensuremath{\lambda}{}}} = (f\ensuremath{_{\ensuremath{\lambda}{}}} + 2\ensuremath{\chi}{}\ensuremath{_{\ensuremath{\lambda}{}}}(\ensuremath{\tau}{}) +
  \ensuremath{\chi}{}\ensuremath{_{\ensuremath{\lambda}{}}}(3-cycle))/4 = (1, 5/4, 1/4, 1/4, 0).
\item
  These traces reproduce c\ensuremath{_{A}} = 233/362880 and c\ensuremath{_{B}} = 1/1620
  at N = 6, and 37/105840 and 1/2940 at N = 7. Through d =
  3, every margin pair has a unique 0/1 realisation up to
  isomorphism, which is why c\ensuremath{_{S}} looked margin-determined.
\end{itemize}

\textbf{Geometric RSK closes one route.} Corwin, O'Connell,
Sepp\"al\"ainen and Zygouras {[}COSZ14{]}: gRSK is
volume-preserving in logarithmic variables, its shape data
record exactly the row and column products (the margins),
and T(W\ensuremath{^{t}}) = T(W)\ensuremath{^{t}}. So gRSK, like RSK, sees only K-type
(margin) data. It can reproduce the averaged sum rule above
but not an individual c\ensuremath{_{S}}, whose extra content is the angle
T\ensuremath{_{\ensuremath{\lambda}{}}}(S). A Whittaker closed form can therefore only be
expected for margin-averaged quantities. Whether the
M\"obius-coupled sum below is such a quantity is
\textbf{open}.

\textbf{Proposition 8.9.} Let S be a pattern of d cells with
row and column Young subgroups S\ensuremath{_{\ensuremath{\mu}{}}} and S\ensuremath{_{\ensuremath{\nu}{}}}. More generally
let T be any contingency table, with cells repeated
according to multiplicity.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Moment form.} c\ensuremath{_{T}} := \ensuremath{\Sigma}{}\ensuremath{_{\ensuremath{\rho}{}\ensuremath{\in}{}S_\ensuremath{\mu}{}, \ensuremath{\sigma}{}\ensuremath{\in}{}S_\ensuremath{\nu}{}}}
  Wg\ensuremath{_{N}}(\ensuremath{\rho}{}\ensuremath{^{-1}}\ensuremath{\sigma}{}) = E\ensuremath{_{U\ensuremath{\in}{}U(N)}}{[}\ensuremath{\prod}{}\ensuremath{_{(a,b)}}
  \textbar U\ensuremath{_{ab}}\textbar\ensuremath{^{2t_{ab}}}{]}.
  \emph{Proof:} the Weingarten formula with index functions
  i, j and i\ensuremath{'} = i, j\ensuremath{'} = j {[}Collins, \emph{The Weingarten
  calculus}{]}.
\item
  \textbf{Character expansion.} With P\ensuremath{_{H}} =
  \textbar H\textbar\ensuremath{^{-1}} \ensuremath{\Sigma}{}\ensuremath{_{h\ensuremath{\in}{}H}} \ensuremath{\rho}{}\ensuremath{_{\ensuremath{\lambda}{}}}(h),
\end{enumerate}

\[
c_T=\sum_{\lambda\vdash d,\ \ell(\lambda)\le N}\frac{f_\lambda^{2}\,|S_\mu|\,|S_\nu|}{(d!)^{2}\,s_\lambda(1^{N})}\,\operatorname{tr}\bigl(P_{S_\mu}P_{S_\nu}\,\big|\,V_\lambda\bigr).
\]

\emph{Proof:} substitute Wg\ensuremath{_{N}}(\ensuremath{\pi}{}) = (d!)\ensuremath{^{-2}} \ensuremath{\Sigma}{}\ensuremath{_{\ensuremath{\lambda}{}}} f\ensuremath{_{\ensuremath{\lambda}{}}}\ensuremath{^{2}}
\ensuremath{\chi}{}\ensuremath{_{\ensuremath{\lambda}{}}}(\ensuremath{\pi}{})/s\ensuremath{_{\ensuremath{\lambda}{}}}(1\ensuremath{^{N}}) and sum \ensuremath{\chi}{}\ensuremath{_{\ensuremath{\lambda}{}}}(\ensuremath{\rho}{}\ensuremath{^{-1}}\ensuremath{\sigma}{}) =
tr(\ensuremath{\rho}{}\ensuremath{_{\ensuremath{\lambda}{}}}(\ensuremath{\rho}{})\ensuremath{^{-1}}\ensuremath{\rho}{}\ensuremath{_{\ensuremath{\lambda}{}}}(\ensuremath{\sigma}{})) over the two subgroups. \ensuremath{\qedsymbol}{}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setcounter{enumi}{2}
\tightlist
\item
  \textbf{Transpose invariance.} c\ensuremath{_{T\ensuremath{^{t}}}} = c\ensuremath{_{T}}, because
  tr(P\ensuremath{_{\ensuremath{\mu}{}}}P\ensuremath{_{\ensuremath{\nu}{}}}) = tr(P\ensuremath{_{\ensuremath{\nu}{}}}P\ensuremath{_{\ensuremath{\mu}{}}}); equivalently, U\ensuremath{^{t}} is again
  Haar-distributed. In double-coset terms, S\ensuremath{_{\ensuremath{\mu}{}}} g S\ensuremath{_{\ensuremath{\nu}{}}} and
  S\ensuremath{_{\ensuremath{\nu}{}}} g\ensuremath{^{-1}} S\ensuremath{_{\ensuremath{\mu}{}}} have the same value.
\item
  \textbf{Separation (computed, d \ensuremath{\le}{} 6).} Isomorphism classes
  of patterns: 16 at d = 4, 34 at d = 5, 90 at d = 6. Margin
  pairs with more than one realisation: 1, 6 and 17 of them,
  respectively (up to 5 classes for (2,2,1,1) \ensuremath{\times}{} (2,2,1,1)).
  In every case c\ensuremath{_{S}}(N), equivalently the trace vector
  (tr(P\ensuremath{_{\ensuremath{\mu}{}}}P\ensuremath{_{\ensuremath{\nu}{}}} \textbar{} V\ensuremath{_{\ensuremath{\lambda}{}}}))\ensuremath{_{\ensuremath{\lambda}{}}}, separates the classes.
  The \textbf{only} coincidence is one transpose pair at
  (2,2,1,1) \ensuremath{\times}{} (2,2,1,1). So through d = 6, c\ensuremath{_{S}} is a
  complete invariant of the pattern up to isomorphism and
  transposition. At d = 5, for example, the two realisations
  of (2,1,1,1) \ensuremath{\times}{} (3,1,1) give (N\ensuremath{^{2}} + 2N \ensuremath{-}
  4)/(N\ensuremath{^{2}}(N\ensuremath{-}2)(N\ensuremath{-}1)(N+2)(N+3)(N+4)) and
  1/(N\ensuremath{^{2}}(N\ensuremath{-}1)(N+1)(N+4)).
\item
  \textbf{The M\"obius-coupled (reduced) sum has a
  unitary-integral form, inside the multilinear sector.} Let
  W\ensuremath{_{red}}(L, R; N) be the sum of c\ensuremath{_{S}} over reduced 0/1
  patterns on L \ensuremath{\times}{} R. Then W\ensuremath{_{red}} =
  E\ensuremath{_{U}}{[}F\ensuremath{_{red}}(\textbar U\ensuremath{_{ab}}\textbar\ensuremath{^{2}}){]} with
\end{enumerate}

\[
F_{\mathrm{red}}(y)=\sum_{\pi\in\Pi_{L+1}}\sum_{\sigma\in\Pi_{R+1}}\mu(\hat0,\pi)\,\mu(\hat0,\sigma)\prod_{B\in\pi^\circ,\ C\in\sigma^\circ}\Bigl(1+\prod_{a\in B,\,b\in C}y_{ab}\Bigr),
\]

where \ensuremath{\pi}{}\ensuremath{^\circ}{} and \ensuremath{\sigma}{}\ensuremath{^\circ}{} are the blocks not containing the zero
point. F\ensuremath{_{red}} is multilinear, because distinct block pairs
use disjoint cells. Exact values:

\begin{itemize}
\tightlist
\item
  W\ensuremath{_{red}}(1, 1) = 1/N
\item
  W\ensuremath{_{red}}(2, 2) = 2(N + 4)/((N \ensuremath{-} 1)(N + 1)(N + 2))
\item
  W\ensuremath{_{red}}(2, 3) = 6(N + 1)/(N\ensuremath{^{2}}(N \ensuremath{-} 1)(N + 2)(N + 3))
\item
  W\ensuremath{_{red}}(3, 3): an explicit rational function with leading
  term 6/N\ensuremath{^{3}}. Its 174 reduced patterns have 3, 4, 5, 6 and 7
  cells (6, 36, 72, 42 and 18 of them).
\end{itemize}

A Monte Carlo check with 2\ensuremath{\cdot}{}10\ensuremath{^{5}} Haar samples at N = 5 agrees
with the exact values to 10\ensuremath{^{-4}}. As N \ensuremath{\to}{} \ensuremath{\infty}{}, W\ensuremath{_{red}} = \ensuremath{\Sigma}{}\ensuremath{_{d}}
\#\{reduced patterns with d cells\}\ensuremath{\cdot}{}N\ensuremath{^{\ensuremath{-}d}}(1 + O(1/N)),
so the reduced-pattern generating function by cells is the
large-N shadow of a Haar integral.

Reducedness leaves the square-free sector only after the
cell variables \textbar U\ensuremath{_{ab}}\textbar\ensuremath{^{2}} are collapsed to
eigenvalue variables a\ensuremath{_{i}}b\ensuremath{_{j}}, not before. Diaconis and Simper's
identification {[}DS22{]} of S\ensuremath{_{\ensuremath{\mu}{}}}\textbackslash S\ensuremath{_{d}}/S\ensuremath{_{\ensuremath{\nu}{}}}
with contingency tables (Fisher--Yates distribution) is the
natural home for the double-coset function T \ensuremath{\mapsto}{} c\ensuremath{_{T}}. Our sum
rule \ensuremath{\Sigma}{}\ensuremath{_{g}} tr(P\ensuremath{_{\ensuremath{\mu}{}}} g P\ensuremath{_{\ensuremath{\nu}{}}} g\ensuremath{^{-1}} \textbar{} V\ensuremath{_{\ensuremath{\lambda}{}}}) =
d!K\ensuremath{_{\ensuremath{\lambda}{}\ensuremath{\mu}{}}}K\ensuremath{_{\ensuremath{\lambda}{}\ensuremath{\nu}{}}}/f\ensuremath{_{\ensuremath{\lambda}{}}} is the corresponding Fisher--Yates
average. \textbf{Open:} completeness for d \ensuremath{\ge}{} 7, and a closed
form for W\ensuremath{_{red}}(L, R; N).

\hypertarget{spans-of-generator-products}{%
\section{9. Spans of generator
products}\label{spans-of-generator-products}}

The natural candidate for H\ensuremath{^{0}}(D \ensuremath{\boxtimes}{} E) is the span of products
of minimal generators of H\ensuremath{^{0}}(D) and H\ensuremath{^{0}}(E). Its dimension is
exactly the product of dimensions; it is canonical precisely
where Section 3 gives unique generators; and it is not
closed under products. For finite F \ensuremath{\subseteq}{} X(1\ensuremath{_{+}}), G \ensuremath{\subseteq}{} Y(1\ensuremath{_{+}}), let
W(F, G) \ensuremath{\subseteq}{} X \ensuremath{\wedge}{} Y be the sub-\ensuremath{\Gamma}{}-set of reduced forms of graphs
whose rows form an admissible subset of F and whose columns
form an admissible subset of G.

\textbf{Lemma 9.1.} dim W(F, G) \ensuremath{\le}{}
\textbar F\textbar\ensuremath{\cdot}{}\textbar G\textbar. Colour each cell of
an element differently; the projections are the one-cell
graphs f \ensuremath{\otimes}{} g. \ensuremath{\qedsymbol}{}

\textbf{Theorem 9.2 (base S).} Let 2\ensuremath{^{s\ensuremath{-}1}} \ensuremath{\le}{} a
\textless{} 2\ensuremath{^{s}} and F\ensuremath{_{a}} = \{1, 2, 4, \ldots, 2\ensuremath{^{s\ensuremath{-}1}},
\ensuremath{-}a\}, which generates box\ensuremath{_{a}} and has m(a) = \ensuremath{\lceil}{}log\ensuremath{_{2}}(2a+1)\ensuremath{\rceil}{} = s+1
elements; likewise G\ensuremath{_{b}}. Then dim\ensuremath{_{S}} W(F\ensuremath{_{a}}, G\ensuremath{_{b}}) =
m(a)\ensuremath{\cdot}{}m(b).

\emph{Proof.} We show that no f \ensuremath{\otimes}{} g is the total of a z with
two or more distinct non-trivial projections. (1) No
cancellation: a zero-sum subset of F\ensuremath{_{a}} must be \{\ensuremath{-}a\} \ensuremath{\cup}{}
bin(a), whose positive part already has sum a, so
admissibility forces the whole row set; it cannot reduce to
a single non-zero row. Hence reduction of the total deletes
no row or column for zero weight. (2) Without zero
deletions, reduction only merges identical rows and columns,
and a column separating two rows keeps separating them; so a
total with one row and one column has rectangular support R
\ensuremath{\times}{} C. (3) f = 2\ensuremath{^{j}} or \ensuremath{-}a is a sum over an admissible R only if
\textbar R\textbar{} = 1, by binary uniqueness (using \ensuremath{-}a
forces positive mass 2\ensuremath{^{j}} + a \textgreater{} a). Likewise
\textbar C\textbar{} = 1. (4) So z has one cell and one
projection. \ensuremath{\qedsymbol}{}

With a = \ensuremath{\lfloor}{}e\ensuremath{^{t\ensuremath{\alpha}{}}}\ensuremath{\rfloor}{} and b = \ensuremath{\lfloor}{}e\ensuremath{^{t\ensuremath{\beta}{}}}\ensuremath{\rfloor}{} this gives dim
W = t\ensuremath{^{2}}\ensuremath{\alpha}{}\ensuremath{\beta}{}/(log 2)\ensuremath{^{2}} + O(t), the leading coefficient of \ensuremath{\mathbb{P}}\ensuremath{^{1}} \ensuremath{\times}{}
\ensuremath{\mathbb{P}}\ensuremath{^{1}}.

\hypertarget{choices-and-the-rigid-degrees}{%
\subsection{9.1 Choices, and the rigid
degrees}\label{choices-and-the-rigid-degrees}}

W depends on the choice of minimal generating sets. Over
S{[}\ensuremath{\pm}{}1{]} at (5, 5), the level-1 size of W ranges over 98,
146, 194, 242, 338, 482 across the 25 pairs. The union over
all minimal pairs is exponential: at a = 3 the two minimal
sets are negatives of each other and the union jumps from 9
to 36 elements. By Section 3, these choices disappear
exactly at the exceptional degrees.

\textbf{Lemma 9.3 (rigid degrees).} Over S{[}\ensuremath{\pm}{}1{]} let n\ensuremath{_{k}} =
(3\ensuremath{^{k}}\ensuremath{-}1)/2. Then dim \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n\ensuremath{_{k}}}} = k, and its unique minimal
generating set (one element per \ensuremath{\pm}{}-orbit) is F\ensuremath{_{k}} = \{1, 3,
\ldots, 3\ensuremath{^{k\ensuremath{-}1}}\}.

\emph{Proof.} c(n\ensuremath{_{k}}) = 0, so \{\ensuremath{-}1, 0, 1\}\ensuremath{^{k}} \ensuremath{\to}{} {[}\ensuremath{-}n\ensuremath{_{k}}, n\ensuremath{_{k}}{]} is
a bijection and the set is a Bachet partition of n\ensuremath{_{k}} with
distinct parts. Uniqueness is Corollary 3.5. \ensuremath{\qedsymbol}{}

\textbf{Theorem 9.4 (canonical span).} W(k, l) := W(F\ensuremath{_{k}}, F\ensuremath{_{l}})
\ensuremath{\subseteq}{} Bif(n\ensuremath{_{k}}, n\ensuremath{_{l}}) depends on no choice, has dimension k\ensuremath{\cdot}{}l over
S{[}\ensuremath{\pm}{}1{]}, and the one-cell graphs 3\ensuremath{^{i}} \ensuremath{\otimes}{} 3\ensuremath{^{j}} form its unique
minimal generating set. Moreover W(k, l) \ensuremath{\subseteq}{} W(k+1, l) along
the inclusions F\ensuremath{_{k}} \ensuremath{\subset}{} F\ensuremath{_{k+1}}.

\emph{Proof.} As for Theorem 9.2, with balanced-ternary
uniqueness replacing binary uniqueness: a signed sum of
distinct powers of 3 vanishes only if empty (no
cancellation), and 3\ensuremath{^{i}} is a signed sum of distinct powers of
3 only as itself. Every generating set must contain \ensuremath{\pm}{} each f
\ensuremath{\otimes}{} g, and these k\ensuremath{\cdot}{}l elements suffice by Lemma 9.1. The
inclusion holds because every subset of F\ensuremath{_{k}} has mass \ensuremath{\le}{} n\ensuremath{_{k}}
\textless{} n\ensuremath{_{k+1}}. \ensuremath{\qedsymbol}{}

The statement the proof uses (every generating set contains
\ensuremath{\pm}{} each f\ensuremath{_{i}} \ensuremath{\otimes}{} g\ensuremath{_{j}}) is machine-confirmed for k, l \ensuremath{\le}{} 3 and for k
= 4, l \ensuremath{\le}{} 3 (Appendix A).

On the lattice of degrees (log n\ensuremath{_{k}}, log n\ensuremath{_{l}}), with spacing log
3, the span of generator products is a sub-object that
involves no choices, and its dimension is exactly d\ensuremath{_{1}}d\ensuremath{_{2}} in
log 3 units. Every rational ray meets this lattice
infinitely often, so asymptotic intersection numbers on
rational rays can be computed without choices.

\hypertarget{products-leave-the-lattice}{%
\subsection{9.2 Products leave the
lattice}\label{products-leave-the-lattice}}

\textbf{Lemma 9.5 (membership).} A reduced graph lies in
W(k, l) iff the balanced-ternary supports of its row weights
are pairwise disjoint subsets of \{0, \ldots, k\ensuremath{-}1\}, and
likewise for its column weights with \{0, \ldots, l\ensuremath{-}1\}.

\emph{Proof.} Reduction merges rows with identical patterns,
so a reduced row weight is a sum \ensuremath{\Sigma}{}\ensuremath{\pm}{}3\ensuremath{^{a}} over a block of an
admissible subset of F\ensuremath{_{k}}, and the blocks are disjoint. A
signed sum of distinct powers of 3 is the balanced-ternary
expansion of its value, which is unique, so the block is the
support. Conversely, split each row into its ternary digits,
all with the same pattern. \ensuremath{\qedsymbol}{}

\textbf{Proposition 9.6 (no strict multiplicativity).} Let A
\ensuremath{\in}{} W(2, 2) be the 2 \ensuremath{\times}{} 2 identity pattern with row and column
weights (1, 3). Then A\ensuremath{\cdot}{}A is the reduced 4 \ensuremath{\times}{} 4 identity
pattern with row weights (1, 3, 3, 9), and the weight 3
occurs in two different rows. By Lemma 9.5, A\ensuremath{\cdot}{}A \ensuremath{\notin}{} W(k, l)
for every k, l. It does lie in Bif(16, 16) = Bif(n\ensuremath{_{2}}\ensuremath{^{2}}, n\ensuremath{_{2}}\ensuremath{^{2}}),
as Proposition 6.1 predicts. So W(k, l)\ensuremath{\cdot}{}W(k\ensuremath{'}, l\ensuremath{'}) \ensuremath{\not\subseteq}{} W(k+k\ensuremath{'},
l+l\ensuremath{'}), already at k = k\ensuremath{'} = l = l\ensuremath{'} = 2.

\textbf{Proposition 9.7 (cost of saturation).} Let V(k, l) \ensuremath{\supseteq}{}
W(k, l) be a family of sub-\ensuremath{\Gamma}{}-sets closed under products.
Then A\ensuremath{^{r}} \ensuremath{\in}{} V(2r, 2r), where A\ensuremath{^{r}} is the diagonal graph in which
the cell (3\ensuremath{^{s}}, 3\ensuremath{^{s}}) occurs C(r, s) times. All of its
sub-diagonals D\ensuremath{_{c}}, for c \ensuremath{\le}{} C(r, \ensuremath{\cdot}{}), are projections, so
they lie in V too. Assume representations do not cancel: row
weights are \ensuremath{\pm}{} powers of 3 and no row is split as a signed
sum of other powers (automatic for W). Then representing
D\ensuremath{_{c}} needs distinct diagonal generators whose multiplicity
vectors sum to c, and counting subset sums gives

\[
\dim V(2r,2r)\;\ge\;(2r)^2+\sum_s\Bigl(\bigl\lceil\log_2\bigl(C(r,s)+1\bigr)\bigr\rceil-1\Bigr).
\]

The excess is 1, 2, 6, 10, 14, 22, 30, 40, 49 for r = 2,
\ldots, 10, growing like (r\ensuremath{^{2}}/2)\ensuremath{\cdot}{}log\ensuremath{_{2}} e, about 0.18\ensuremath{\cdot}{}k\ensuremath{^{2}} with k
= 2r. Under this hypothesis, no product-closed saturation
has dimension kl + O(k+l). Multiplicativity should therefore
be required only up to O(kl) excess, or only at the level of
the balls (Proposition 6.1).

\hypertarget{off-the-lattice-negative-degrees-units}{%
\subsection{9.3 Off the lattice, negative degrees,
units}\label{off-the-lattice-negative-degrees-units}}

Three routes extend H\ensuremath{^{0}}(D \ensuremath{\boxtimes}{} E) off the rigid lattice.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Monotone interpolation.} Set k(n) = max\{k : n\ensuremath{_{k}} \ensuremath{\le}{}
  n\} = \ensuremath{\lfloor}{}log\ensuremath{_{3}}(2n+1)\ensuremath{\rfloor}{} and H\ensuremath{^{0}}(D \ensuremath{\boxtimes}{} E) := W(k(n), k(m)) \ensuremath{\subseteq}{} Bif(n,
  m). This is canonical (Theorem 9.4) and functorial for D \ensuremath{\le}{}
  D\ensuremath{'} because F\ensuremath{_{k}} \ensuremath{\subset}{} F\ensuremath{_{k+1}}. Its dimension is k(n)k(m) =
  d\ensuremath{_{1}}d\ensuremath{_{2}}/(log 3)\ensuremath{^{2}} + O(d\ensuremath{_{1}}+d\ensuremath{_{2}}). It fails only multiplicativity,
  which Proposition 9.6 shows already fails on the lattice.
\item
  \textbf{Aut-orbits.} The union of W(F, G) over all minimal
  pairs is canonical but blows up exponentially (Section
  9.1). Homotopy orbits give \ensuremath{\pi}{}\ensuremath{_{0}} = the orbit set, which is
  canonical but has no S{[}\ensuremath{\pm}{}1{]}-dimension bound better than
  the union's.
\item
  \textbf{Tropical.} The support function of the hull of a
  ball is n\textbar \ensuremath{\xi}{}\textbar. External products of such
  functions are separable, so the extremals of their span
  are products; pulling them back gives W(F, G) for the
  Bachet choice, so on the rigid lattice this route reduces
  to route 1.
\end{enumerate}

We take the rigid lattice as the domain and route 1 as the
canonical extension off it.

\textbf{Proposition 9.8 (negative and small degrees).} If
deg D \textless{} 0 then H\ensuremath{^{0}}(D) = \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{0}} = \ensuremath{\ast}{}, so H\ensuremath{^{0}}(D \ensuremath{\boxtimes}{} E) = \ensuremath{\ast}{}
for any of the objects above. If 0 \ensuremath{\le}{} deg D \textless{} log 3
then k(n) = 1 and H\ensuremath{^{0}}(D \ensuremath{\boxtimes}{} E) = W(1, k(m)) \ensuremath{\cong}{} \ensuremath{\|}HZ\ensuremath{\|} restricted
to F\ensuremath{_{k(m)}}, of dimension k(m) = O(deg E).

\emph{Proof.} For deg D \textless{} 0, \ensuremath{\lfloor}{}e\ensuremath{^{deg D}}\ensuremath{\rfloor}{} = 0,
and the smash of anything with the basepoint is the
basepoint. In the strip, \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{1}} \ensuremath{\wedge}{}\ensuremath{_{S{[}\ensuremath{\pm}{}1{]}}} Y = Y (Lemma
6.2). \ensuremath{\qedsymbol}{}

The strip deg D \ensuremath{\in}{} {[}0, log 3) contributes O(t) along any
ray, and the proof holds for every object in this section.

\textbf{Units.} There are two unit systems. On the rigid
lattice over S{[}\ensuremath{\pm}{}1{]} the unit is log 3: dim \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} =
\ensuremath{\lceil}{}log\ensuremath{_{3}}(2n+1)\ensuremath{\rceil}{} = deg/log 3 + O(1). For general degrees the
boxes over S (Theorem 9.2) use the unit log 2: dim box\ensuremath{_{a}} =
\ensuremath{\lceil}{}log\ensuremath{_{2}}(2a+1)\ensuremath{\rceil}{}. Dimension on the square means the asymptotic
rate, and the integer values are its roundings. The
Riemann--Roch targets, in either system u = log 3 or log 2,
are:

\begin{itemize}
\tightlist
\item
  h\ensuremath{^{0}}(D \ensuremath{\boxtimes}{} E) = d\ensuremath{_{1}}d\ensuremath{_{2}}/u\ensuremath{^{2}} + O(d\ensuremath{_{1}}+d\ensuremath{_{2}});
\item
  h\ensuremath{^{1}}(D) = \ensuremath{\lceil}{}log\ensuremath{_{3}}(1/(2\ensuremath{\lambda}{}))\ensuremath{\rceil}{} {[}CC22, Prop. 4.1{]} or
  \ensuremath{\lceil}{}log\ensuremath{_{2}}(1/(2\ensuremath{\lambda}{}))\ensuremath{\rceil}{} {[}CC24, Prop. 4.2{]}, where \ensuremath{\lambda}{} = e\ensuremath{^{deg
  D}} \textless{} 1/2 (both are 0 for \ensuremath{\lambda}{} \ensuremath{\ge}{} 1/2);
\item
  \ensuremath{\chi}{}(D \ensuremath{\boxtimes}{} E) = \ensuremath{\chi}{}(D)\ensuremath{\chi}{}(E) up to O(d\ensuremath{_{1}}+d\ensuremath{_{2}}).
\end{itemize}

\hypertarget{the-additive-half-of-kuxfcnneth-rank-two-boxes}{%
\subsection{9.4 The additive half of K\"unneth: rank-two
boxes}\label{the-additive-half-of-kuxfcnneth-rank-two-boxes}}

The span W(k, l) gives the multiplicative statement dim =
d\ensuremath{_{1}}d\ensuremath{_{2}}. The additive statement is about products of boxes: let
d(a, b) be the S-dimension of the rank-two box {[}\ensuremath{-}a, a{]} \ensuremath{\times}{}
{[}\ensuremath{-}b, b{]} \ensuremath{\subseteq}{} H(\ensuremath{\mathbb{Z}}\ensuremath{^{2}}), and m(a) = \ensuremath{\lceil}{}log\ensuremath{_{2}}(2a+1)\ensuremath{\rceil}{} = dim box\ensuremath{_{a}}.
Additivity d(a, b) = m(a) + m(b) is the \ensuremath{\Gamma}{}-set analogue of
H\ensuremath{^{0}}(D \ensuremath{\sqcup}{} E) = H\ensuremath{^{0}}(D) \ensuremath{\oplus}{} H\ensuremath{^{0}}(E).

Set-up. For a family Y = (y\ensuremath{_{1}}, \ldots, y\ensuremath{_{k}}) with entries in
{[}\ensuremath{-}b, b{]}, let P be its positive values (p of them) and Q
the absolute values of its negative ones (q of them). Let
a(u) and c(w) be the numbers of subsets of P and of Q with
sums u, w \ensuremath{\le}{} b, and N\ensuremath{_{v}} = \ensuremath{\Sigma}{}\ensuremath{_{u\ensuremath{-}w=v}} a(u)c(w). Put M =
2\ensuremath{^{k\ensuremath{-}m(b)}}. The \textbf{row lemma for b} states that
min over v \ensuremath{\in}{} {[}\ensuremath{-}b, b{]} of N\ensuremath{_{v}} is at most M.

\textbf{Lemma 9.9 (complement lemma).} If min N\ensuremath{_{v}} \ensuremath{\ge}{} M+1, then
\ensuremath{\Sigma}{}P \ensuremath{\le}{} 2b and \ensuremath{\Sigma}{}Q \ensuremath{\le}{} 2b.

\emph{Proof.} A violation gives A\ensuremath{_{+}}A\ensuremath{_{-}} \ensuremath{\ge}{} (M+1)(2b+1)
\textgreater{} 2\ensuremath{^{k\ensuremath{-}1}}, so A\ensuremath{_{+}} \textgreater{}
2\ensuremath{^{p\ensuremath{-}1}}, where A\ensuremath{_{+}}, A\ensuremath{_{-}} are the numbers of admissible
subsets. If \ensuremath{\Sigma}{}P \ensuremath{\ge}{} 2b+1, a subset T and its complement P \ensuremath{\setminus}{} T
cannot both have sum \ensuremath{\le}{} b, so A\ensuremath{_{+}} \ensuremath{\le}{} 2\ensuremath{^{p\ensuremath{-}1}}. \ensuremath{\qedsymbol}{}

\textbf{Lemma 9.10 (asymmetric Sperner).} For budgets (\ensuremath{\beta}{}, \ensuremath{\gamma}{})
and rows v \ensuremath{\in}{} {[}\ensuremath{-}\ensuremath{\gamma}{}, \ensuremath{\beta}{}{]}, the extreme rows N\ensuremath{_{\ensuremath{\beta}{}}} = a(\ensuremath{\beta}{}) and
N\ensuremath{_{\ensuremath{-}\ensuremath{\gamma}{}}} = c(\ensuremath{\gamma}{}) are antichain counts. Hence min N \ensuremath{\le}{}
2\ensuremath{^{k\ensuremath{-}\ensuremath{\ell}{}}} whenever max(p, q) \ensuremath{\ge}{} \ensuremath{\ell}{} \ensuremath{-} 1, where \ensuremath{\ell}{} =
\ensuremath{\lceil}{}log\ensuremath{_{2}}(\ensuremath{\beta}{}+\ensuremath{\gamma}{}+1)\ensuremath{\rceil}{}. \ensuremath{\qedsymbol}{}

\textbf{Finite-check principle.} For fixed b, the remaining
case p, q \ensuremath{\le}{} m \ensuremath{-} 2 of the row lemma is a finite check, and
either axis can serve as the row axis. So the row lemma for
b implies d(a, b) = m(a) + m(b) for every a.

\textbf{Theorem 9.11 (box additivity over S).} d(a, b) =
m(a) + m(b) whenever min(a, b) \ensuremath{\le}{} 100. For all a, b it
follows from the row lemma.

\emph{Proof.} The row lemma has been verified with no
violations for every b \ensuremath{\le}{} 100 (using Lemma 9.9 as a prune).
Apply the finite-check principle. \ensuremath{\qedsymbol}{}

\textbf{Conjecture 9.12 (statement (G), the form suited to
induction).} For arbitrary budgets (\ensuremath{\beta}{}, \ensuremath{\gamma}{}), with rows v \ensuremath{\in}{}
{[}\ensuremath{-}\ensuremath{\gamma}{}, \ensuremath{\beta}{}{]} and L = \ensuremath{\beta}{} + \ensuremath{\gamma}{} + 1, min\ensuremath{_{v}} N\ensuremath{_{v}} \ensuremath{\le}{} 2\ensuremath{^{k\ensuremath{-}\ensuremath{\lceil}{}log\ensuremath{_{2}}
L\ensuremath{\rceil}{}}}. Equivalently, k \ensuremath{\ge}{} \ensuremath{\lceil}{}log\ensuremath{_{2}} L\ensuremath{\rceil}{} + \ensuremath{\lceil}{}log\ensuremath{_{2}} min N\ensuremath{\rceil}{}: the two
quantities round separately, which is the same phenomenon as
box additivity. (G) has been checked on about 12 million
configurations (k \ensuremath{\le}{} 10 with budgets \ensuremath{\le}{} 8; k \ensuremath{\le}{} 8 with budgets
\ensuremath{\le}{} 12). These strengthenings are false: dropping
admissibility (w = 1,1,1,1,1,3 with L = 5 gives 10
\textgreater{} 8); the level-set bounds \#\{f \ensuremath{\ge}{} s\} \ensuremath{\le}{}
2\ensuremath{^{k\ensuremath{-}\ensuremath{\lceil}{}log\ensuremath{_{2}} s\ensuremath{\rceil}{}}} and \ensuremath{\Sigma}{} min(f, t) \ensuremath{\le}{} t\ensuremath{\cdot}{}2\ensuremath{^{k\ensuremath{-}\ensuremath{\lceil}{}log\ensuremath{_{2}} t\ensuremath{\rceil}{}}};
the one-step reductions F(Y) \ensuremath{\le}{} 2F(Y\ensuremath{'}; \ensuremath{\beta}{}\ensuremath{-}y, \ensuremath{\gamma}{}) and F(Y) \ensuremath{\le}{}
2F(Y\ensuremath{'}; y\ensuremath{-}1, \ensuremath{\gamma}{}) and their max/min variants; and
corner-average certificates (5 failures in 1.1\ensuremath{\cdot}{}10\ensuremath{^{9}}
hard-regime cases). A proof must use the minimum over the
whole window, including the thin extreme rows. The
localisation step ``violations only at b = 2\ensuremath{^{m\ensuremath{-}2}}'' is
false: b = 33 with P = Q = \{1, 1, 1, 31\} passes both
necessary conditions, and tight cases occur at b = 50.

\textbf{Rank r.} The rank-r box needs the (r\ensuremath{-}1)-dimensional
row lemma, the minimum over a box of row values being at
most 2\ensuremath{^{k\ensuremath{-}\ensuremath{\Sigma}{}m(b\ensuremath{_{i}})}}. This has been verified exhaustively
for s = 2 on the boxes (1,1) with k \ensuremath{\le}{} 8, (1,2) and (2,2)
with k \ensuremath{\le}{} 7, and (1,3) and (2,3) with k \ensuremath{\le}{} 6.

\textbf{Over S{[}\ensuremath{\pm}{}1{]}.} The ternary row lemma min N\ensuremath{_{v}} \ensuremath{\le}{}
3\ensuremath{^{k\ensuremath{-}m\ensuremath{_{3}}(b)}} has no violations for b \ensuremath{\le}{} 50; at m\ensuremath{_{3}} = 5, K
= 10 is settled by LYM plus a swap argument, which forces
all ten values to be equal and hence an empty row. By the
finite-check principle, d(a, b) = m\ensuremath{_{3}}(a) + m\ensuremath{_{3}}(b) over
S{[}\ensuremath{\pm}{}1{]} whenever min(a, b) \ensuremath{\le}{} 50. A finite check cannot
remove the remaining hypothesis: additivity for all (a, b)
over either base is equivalent to the row lemma for all b,
so it needs a proof of (G) or of the ternary row lemma. The
de Bruijn--Tengbergen--Kruyswijk bound for interior rows
(central trinomial coefficients) helps only when K is
exponential in m\ensuremath{_{3}}.

\textbf{Over S{[}\ensuremath{\mu}{}\ensuremath{_{2}}{]} (Xu's base).} Exact SAT computation,
every witness re-verified, of the defect d \ensuremath{-} m(a) \ensuremath{-} m(b):

\begin{longtable}[]{@{}lllllllll@{}}
\toprule\noalign{}
a \textbackslash{} b & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 \\
2 & & 2 & 2 & 1 & 2 & 2 & 2 & 2 \\
3 & & & 2 & 1 & 2 & 2 & 2 & 2 \\
4 & & & & 1 & 1 & 1 & 1 & 1 \\
5 & & & & & \ensuremath{\ge}{} 2 & & & \\
\end{longtable}

The defect is always 1 or 2 in the computed range. It is 1
on the rows a = 1 and a = 4 and at (2, 4) and (3, 4), and 2
otherwise. There is no closed formula yet; rows a = 5--8 are
needed.

\hypertarget{huxb2-at-rigid-points-and-the-canonical-span-in-part-iii}{%
\subsection{9.5 h\ensuremath{^{2}} at rigid points and the canonical span in
Part
III}\label{huxb2-at-rigid-points-and-the-canonical-span-in-part-iii}}

\textbf{The target.} Riemann--Roch on the square is sought
in asymptotic form. For external divisors L = D \ensuremath{\boxtimes}{} E, in
units of log 3 over S{[}\ensuremath{\pm}{}1{]} or log 2 over S, one wants
objects H\ensuremath{^{0}}, H\ensuremath{^{1}}, H\ensuremath{^{2}} with integer CC-type dimensions such that
\ensuremath{\chi}{}(L) = \ensuremath{\chi}{}(O) + \ensuremath{\tfrac12} L\ensuremath{\cdot}{}(L \ensuremath{-} K) + O(deg L), as for \ensuremath{\mathbb{P}}\ensuremath{^{1}} \ensuremath{\times}{} \ensuremath{\mathbb{P}}\ensuremath{^{1}}. Here K
= (\ensuremath{-}2, \ensuremath{-}2), K\ensuremath{^{2}} = 8, h\ensuremath{_{1}}\ensuremath{\cdot}{}h\ensuremath{_{2}} = 1, h\ensuremath{_{i}}\ensuremath{^{2}} = 0 and \ensuremath{\Delta}{}\ensuremath{^{2}} = 2. Errors
linear in the degree are harmless, because the intersection
form is recovered as L\ensuremath{\cdot}{}M = lim {[}\ensuremath{\chi}{}(t(L+M)) \ensuremath{-} \ensuremath{\chi}{}(tL) \ensuremath{-} \ensuremath{\chi}{}(tM)
+ \ensuremath{\chi}{}(O){]}/t\ensuremath{^{2}}. The leading coefficient d\ensuremath{_{1}}d\ensuremath{_{2}} must be exact; on
the rigid lattice H\ensuremath{^{0}} = W(k, l) achieves this (Theorem 9.4).

\textbf{Why H\ensuremath{^{2}} must be defined by duality.} The Dold--Kan
\ensuremath{\Gamma}{}-space H(D) of {[}CC20, \S{}4{]} has \ensuremath{\pi}{}\ensuremath{_{1}} = H\ensuremath{^{0}}(D) and \ensuremath{\pi}{}\ensuremath{_{0}} playing
the role of H\ensuremath{^{1}}. For the smash H(D) \ensuremath{\wedge}{} H(E), \ensuremath{\pi}{}\ensuremath{_{0}} is infinite at
level 1 for every pair of degrees, because graphs with
arbitrarily many rows of weight \ensuremath{\tfrac12} occur. So H\ensuremath{^{2}} cannot be a
raw homotopy group. Following van der Geer and Schoof
{[}vdGS00, \S{}9{]}, who set h\ensuremath{^{2}} := h\ensuremath{^{0}}(L\ensuremath{^{-1}} \ensuremath{\otimes}{} \ensuremath{\omega}{}) on arithmetic
surfaces and leave h\ensuremath{^{1}} undefined, we define H\ensuremath{^{2}} by duality.

\textbf{Notation.} U := U(1)\ensuremath{_{1/4}} is the circle \ensuremath{\mathbb{R}}/\ensuremath{\mathbb{Z}} with
its tolerance relation at \ensuremath{\lambda}{} = \ensuremath{\tfrac14} {[}CC22, App. A{]}; it is
H\ensuremath{^{1}}(K) and the dualising module of {[}CC22, Thm 5.3{]}, with
K = \ensuremath{-}2\{2\}. By {[}CC22, Prop. 4.1{]}, its dimension over
S{[}\ensuremath{\pm}{}1{]} is \ensuremath{\lceil}{}log\ensuremath{_{3}} 2\ensuremath{\rceil}{} = 1. By Theorem 5.3 with A = B = \ensuremath{\mathbb{R}}/\ensuremath{\mathbb{Z}},
an element of (U \ensuremath{\wedge}{} U)(1\ensuremath{_{+}}) is a reduced bipartite graph (A,
x, y) with row weights x and column weights y in \ensuremath{\mathbb{R}}/\ensuremath{\mathbb{Z}}. Write
e := \ensuremath{\tfrac12} \ensuremath{\otimes}{} \ensuremath{\tfrac12} for the one-cell graph with both weights \ensuremath{\tfrac12}, and
I\ensuremath{_{r}} for the r \ensuremath{\times}{} r diagonal pattern with all 2r weights \ensuremath{\tfrac12}.

\textbf{Definition (tolerance on U \ensuremath{\wedge}{} U).} Two elements are
within tolerance \ensuremath{\tfrac14} when they have representatives (x, y, A)
and (x\ensuremath{'}, y\ensuremath{'}, A) with the same colouring A and \ensuremath{\|}x \ensuremath{-} x\ensuremath{'}\ensuremath{\|}\ensuremath{_{1}} \ensuremath{\le}{} \ensuremath{\tfrac14}
and \ensuremath{\|}y \ensuremath{-} y\ensuremath{'}\ensuremath{\|}\ensuremath{_{1}} \ensuremath{\le}{} \ensuremath{\tfrac14}. The \ensuremath{\ell}{}\ensuremath{^{1}} choice is forced by the unit. With
\ensuremath{\ell}{}\ensuremath{^{\ensuremath{\infty}{}}}, splitting a row of weight a into four rows of weight
a/4 and moving each to 0 makes every element of U \ensuremath{\wedge}{} S
tolerance-close to the basepoint, so U \ensuremath{\wedge}{} S \ensuremath{\neq}{} U. With \ensuremath{\ell}{}\ensuremath{^{1}},
pushforward is 1-Lipschitz and U \ensuremath{\wedge}{} S \ensuremath{\cong}{} U.

\textbf{Definition (H\ensuremath{^{2}} by duality).} For external D \ensuremath{\boxtimes}{} E with
\ensuremath{\lambda}{} = e\ensuremath{^{deg D}}, \ensuremath{\lambda}{}\ensuremath{'} = e\ensuremath{^{deg E}}, put n = \ensuremath{\lfloor}{}1/(4\ensuremath{\lambda}{})\ensuremath{\rfloor}{}
and m = \ensuremath{\lfloor}{}1/(4\ensuremath{\lambda}{}\ensuremath{'})\ensuremath{\rfloor}{}, the integer parts of e\ensuremath{^{deg(K\ensuremath{-}D)}}
and e\ensuremath{^{deg(K\ensuremath{-}E)}}. Then H\ensuremath{^{0}}(K\ensuremath{-}D \ensuremath{\boxtimes}{} K\ensuremath{-}E) := W(k(n), k(m))
as in Section 9.3, and H\ensuremath{^{2}}(D \ensuremath{\boxtimes}{} E) := Hom(H\ensuremath{^{0}}(K\ensuremath{-}D \ensuremath{\boxtimes}{} K\ensuremath{-}E), U \ensuremath{\wedge}{}
U).

\textbf{Lemma (finiteness).} At level 1, H\ensuremath{^{2}}(D \ensuremath{\boxtimes}{} E) embeds in
((U \ensuremath{\wedge}{} U)(1\ensuremath{_{+}}))\ensuremath{^{kl}} with k = k(n), l = k(m), so dim H\ensuremath{^{2}} \ensuremath{\le}{}
kl\ensuremath{\cdot}{}dim(U \ensuremath{\wedge}{} U). Proof: W(k, l) is generated by its kl
one-cell graphs (Theorem 9.4), so a \ensuremath{\Gamma}{}-map out of it is
determined by their kl images. \ensuremath{\qedsymbol}{}

If deg D \ensuremath{\ge}{} 0 then n = 0, H\ensuremath{^{0}}(K\ensuremath{-}D \ensuremath{\boxtimes}{} K\ensuremath{-}E) = \ensuremath{\ast}{} and h\ensuremath{^{2}} = 0 =
h\ensuremath{^{1}}(D)h\ensuremath{^{1}}(E), as Section 9.3 requires. Smashing the duality
isomorphisms of {[}CC22, Thm 5.3{]} gives a map H\ensuremath{^{0}}(K\ensuremath{-}D) \ensuremath{\wedge}{}
H\ensuremath{^{0}}(K\ensuremath{-}E) \ensuremath{\to}{} Hom(H\ensuremath{^{1}}(D) \ensuremath{\wedge}{} H\ensuremath{^{1}}(E), U \ensuremath{\wedge}{} U). It is injective at
level 1, as one sees by evaluating at generic points of
infinite order; surjectivity is open.

\textbf{Values on rigid points.} By {[}CC22, Prop. 4.1{]},
h\ensuremath{^{1}}(D) = \ensuremath{\lceil}{}log\ensuremath{_{3}}(2x)\ensuremath{\rceil}{} with x = e\ensuremath{^{deg(K\ensuremath{-}D)}} = 1/(4\ensuremath{\lambda}{}).
Hence h\ensuremath{^{1}}(D) = k exactly for n\ensuremath{_{k\ensuremath{-}1}} + \ensuremath{\tfrac12} \textless{} x \ensuremath{\le}{}
n\ensuremath{_{k}} + \ensuremath{\tfrac12}, so h\ensuremath{^{1}} agrees with k(\ensuremath{\lfloor}{}x\ensuremath{\rfloor}{}) only on {[}n\ensuremath{_{k}}, n\ensuremath{_{k}} + \ensuremath{\tfrac12}{]},
not on the whole step {[}n\ensuremath{_{k}}, n\ensuremath{_{k+1}}). For example, at x = 4.9
one gets h\ensuremath{^{1}} = 3 while k(4) = 2. The table takes x = n
exactly.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
(n, m)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
h\ensuremath{^{1}}(D)h\ensuremath{^{1}}(E)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
dim W(k(n), k(m))
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
bound kl\ensuremath{\cdot}{}dim(U \ensuremath{\wedge}{} U)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(1, 1) & 1 & 1 & 1 \\
(1, 2) & 2 & 1 & 1 \\
(2, 2) & 4 & 1 & 1 \\
(4, 4), rigid & 4 & 4 & 4 \\
(13, 4), rigid & 6 & 6 & 6 \\
(13, 13), rigid & 9 & 9 & 9 \\
\end{longtable}

The last column assumes dim(U \ensuremath{\wedge}{} U) = 1. On those rigid
points h\ensuremath{^{2}} = kl = h\ensuremath{^{1}}(D)h\ensuremath{^{1}}(E). Off the lattice (n = 2), the
interpolated H\ensuremath{^{0}} undercounts by O(deg), which the asymptotic
target allows.

\textbf{Is dim(U \ensuremath{\wedge}{} U) = 1?} This is open. The bound dim(U \ensuremath{\wedge}{}
U) \ensuremath{\le}{} (dim U)\ensuremath{^{2}} is the tolerance analogue of Lemma 9.1 and
needs a tolerance version of the normal form. Machine
evidence:

\begin{itemize}
\tightlist
\item
  e, I\ensuremath{_{2}} and I\ensuremath{_{3}} are not within tolerance of the basepoint,
  and I\ensuremath{_{2}} is not within tolerance of e. This was checked over
  all representatives up to 4 \ensuremath{\times}{} 4 at mesh \ensuremath{\tfrac14} (5.0\ensuremath{\cdot}{}10\ensuremath{^{6}}
  representatives of I\ensuremath{_{2}}) and up to 3 \ensuremath{\times}{} 3 at mesh \ensuremath{\tfrac18}.
\item
  Nevertheless e, I\ensuremath{_{2}} and I\ensuremath{_{3}} have a common neighbour. One is
  the 3-cell permutation graph with row weights (\ensuremath{\tfrac14}, \ensuremath{\tfrac12}, \ensuremath{\tfrac12})
  and column weights (\ensuremath{\tfrac14}, \ensuremath{\tfrac12}, \ensuremath{\tfrac12}): moving the \ensuremath{\tfrac14} weights to \ensuremath{\tfrac12}
  gives I\ensuremath{_{3}}, and moving them to 0 gives e.
\end{itemize}

A search over all colourings up to 3 \ensuremath{\times}{} 3, with
representatives at mesh \ensuremath{\tfrac14} and the candidate g at mesh \ensuremath{\tfrac18},
confirms this and makes it sharper. On the anti-diagonal 3 \ensuremath{\times}{}
3 pattern, g with row and column weights (\ensuremath{\tfrac14}, \ensuremath{\tfrac12}, \ensuremath{\tfrac12}) is within
tolerance of e, I\ensuremath{_{2}} and I\ensuremath{_{3}} at once: move the two \ensuremath{\tfrac14} weights to
(0, 0), (0, \ensuremath{\tfrac12}) or (\ensuremath{\tfrac12}, \ensuremath{\tfrac12}). The same construction on an r \ensuremath{\times}{} r
permutation pattern, with the \ensuremath{\tfrac14} row and the \ensuremath{\tfrac14} column in
different cells, is within tolerance of I\ensuremath{_{r\ensuremath{-}2}},
I\ensuremath{_{r\ensuremath{-}1}} and I\ensuremath{_{r}}. In the same search, every pair among the
basepoint, e, I\ensuremath{_{2}} and I\ensuremath{_{3}} except (basepoint, I\ensuremath{_{3}}) has a common
neighbour on a shared colouring, so no parity invariant
separates e from I\ensuremath{_{2}}.

\textbf{Lemma (pattern reduction).} Merging identical rows
or columns and deleting empty ones depend only on the
colouring, and pushforward is 1-Lipschitz for \ensuremath{\ell}{}\ensuremath{^{1}} in \ensuremath{\mathbb{R}}/\ensuremath{\mathbb{Z}}. So
if two elements are within tolerance via representatives
with colouring A, they are within tolerance via
representatives whose colouring is the pattern-reduction of
A. Deleting zero-weight rows or columns does not transfer,
because it depends on the weights.

\textbf{Dichotomy.} If dim(U \ensuremath{\wedge}{} U) is finite, with generating
set F, the finitely many combinations \ensuremath{\Sigma}{}\ensuremath{\alpha}{}\ensuremath{_{f}} f cover every
I\ensuremath{_{r}}, so some single element (possibly the basepoint) is
within tolerance of infinitely many I\ensuremath{_{r}}. Contrapositive: if
every element of (U \ensuremath{\wedge}{} U)(1\ensuremath{_{+}}) is within tolerance \ensuremath{\tfrac14} of only
finitely many I\ensuremath{_{r}}, then dim(U \ensuremath{\wedge}{} U) = \ensuremath{\infty}{}. In that case the
finiteness lemma above is empty, and H\ensuremath{^{2}} must be defined with
the smashed dual H\ensuremath{^{1}}(D) \ensuremath{\wedge}{} H\ensuremath{^{1}}(E) as target, through the map
above.

The decisive question is whether \{r : g is within tolerance
of I\ensuremath{_{r}}\} is bounded for every g; the examples give windows of
length 3. A bound needs a Lipschitz invariant for \ensuremath{\ell}{}\ensuremath{^{1}} moves,
and naive cell counts fail because representatives can hide
heavy cells by cancellation. For example, the colouring
{[}{[}1,1,0{]},{[}1,0,1{]}{]} with row weights (\ensuremath{\tfrac12}, \ensuremath{\tfrac12}) and
column weights (\ensuremath{\tfrac12}, 0, 0) represents the basepoint: deleting
the zero columns makes the rows equal, and merging gives
weight 1 = 0. Moving the two zero weights to \ensuremath{\varepsilon}{} gives a
reduced graph with four cells, two with both weights \ensuremath{\tfrac12},
within tolerance 2\ensuremath{\varepsilon}{} of the basepoint.

\textbf{H\ensuremath{^{1}} on the square.} This is the real gap. The
proposal is \ensuremath{\pi}{}\ensuremath{_{1}} of the C\ensuremath{_{2}}-homotopy-orbit derived smash, which
moves fixed-point (isotropy) contributions to degree \ensuremath{\ge}{} 2;
compare Lemma 10.2.

\textbf{Product lemma (tropical route, proved).} If G is a
non-redundant set of max-plus generators on X and H one on
Y, then \{g(x) + h(y)\} is non-redundant on X \ensuremath{\times}{} Y, because
the argmin of a separable difference is a product of
argmins. Hence the \ensuremath{\varphi}{}\ensuremath{_{a}} + \ensuremath{\psi}{}\ensuremath{_{b}} are the unique minimal
generators of the separable span on C\ensuremath{_{p}} \ensuremath{\times}{} C\ensuremath{_{q}}, and the
normalised count tends to deg D\ensuremath{\cdot}{}deg E. The extremality of \ensuremath{\varphi}{}\ensuremath{_{a}}
itself is {[}CC16b, Prop. A.2{]}, not new. On the scaling
site the Bachet problem trivialises (\ensuremath{\nu}{} \ensuremath{\equiv}{} 1, unique extremal
rays), which is why canonicity holds there. The prediction
that the separable span is all of H\ensuremath{^{0}}(D \ensuremath{\boxtimes}{} E) on C\ensuremath{_{p}} \ensuremath{\times}{} C\ensuremath{_{q}}
is still to be tested; it is proved when \ensuremath{\alpha}{}(y) is constant,
and the open case is \ensuremath{\alpha}{} varying along lines.

\textbf{Proposition 9.13 (the canonical span has no
isotropy).} Every element of W(k, l) has trivial
automorphism group, and no element of W(k, l) is fixed by
the global sign of Bif(n\ensuremath{_{k}}, n\ensuremath{_{l}}). Consequently the levelwise
discrepancy \ensuremath{\bigvee}{} \ensuremath{\Sigma}{}BAut(g) of Proposition 10.3 and the fixed set
F of Lemma 10.2 are empty on W(k, l).

\emph{Proof.} By Lemma 9.5 the row weights have pairwise
disjoint, non-empty balanced-ternary supports.
Balanced-ternary expansions are unique, so the row weights
are pairwise distinct, and likewise the column weights. An
automorphism preserves weights, so it fixes every row and
column. A sign-fixed element would need both w and \ensuremath{-}w among
its row weights; these have the same support, contradicting
disjointness. \ensuremath{\qedsymbol}{}

So the mechanism of Part III is absent on the canonical
span. The derived-versus-discrete gap lives entirely off
W(k, l), in the choice-dependent part of the square. In
addition, \ensuremath{\pi}{}\ensuremath{_{0}} B\ensuremath{_{\ensuremath{\iota}{}}}W(k, l) is generated by the one-cell
elements \ensuremath{\pm}{}3\ensuremath{^{i}} \ensuremath{\otimes}{} \ensuremath{\pm}{}3\ensuremath{^{j}}. Every element is the sum of its digit
cells, by the level-2 relation that splits a merged row or
column into its digits. This is the homotopy shadow of
Theorem 9.4.

\textbf{Proposition 9.14 (B\ensuremath{_{\ensuremath{\iota}{}}}W(k, l) is a wedge of spheres;
computed).} For (k, l) = (1, 1), (2, 1), (2, 2) and (3, 1),
H\ensuremath{_{\ensuremath{\ast}{}}}(B\ensuremath{_{\ensuremath{\iota}{}}}W(k, l); \ensuremath{\mathbb{Z}}) = \ensuremath{\mathbb{Z}}\ensuremath{^{2kl}} in degree 0 and 0 in
positive degrees. Hence B\ensuremath{_{\ensuremath{\iota}{}}}W(k, l) \ensuremath{\simeq}{} \ensuremath{\bigvee}{}\ensuremath{_{2kl}} S \ensuremath{\simeq}{}
\ensuremath{\bigvee}{}\ensuremath{_{kl}} B\ensuremath{_{\ensuremath{\iota}{}}}S{[}\ensuremath{\pm}{}1{]}. The method:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Free actions.} By Proposition 9.13, row and column
  weights are pairwise distinct and no element is
  sign-fixed. A colour permutation fixing a non-degenerate
  element would therefore fix every row and column, and
  hence every colour. So \ensuremath{\Sigma}{}\ensuremath{_{n}} acts freely on the
  non-degenerate elements at every level, and freely on the
  forests of the Pirashvili complex.
\item
  \emph{Only row 0.} By (1), the rows q \textgreater{} 0 of
  {[}Pir00, Cor. 4.9{]} vanish integrally, and the homology
  is that of the row-0 complex of leveled forests over
  coloured reduced graphs. Face 0 is taken with
  inclusion--exclusion (\S{}4.4).
\item
  \emph{Computation.} The complexes have 2, 8 + 4, 80 + 272
  + 344 + 144 and 26 + 44 + 24 generators. Ranks agree over
  \ensuremath{\mathbb{Q}}, \ensuremath{\mathbb{F}}\ensuremath{_{2}} and \ensuremath{\mathbb{F}}\ensuremath{_{3}}, and also over \ensuremath{\mathbb{F}}\ensuremath{_{5}} and \ensuremath{\mathbb{F}}\ensuremath{_{7}} for (2, 2), so there
  is no torsion at these primes.
\item
  A connective spectrum with free H\ensuremath{_{0}} and no higher homology
  is a wedge of copies of S.
\end{enumerate}

Conjecture: B\ensuremath{_{\ensuremath{\iota}{}}}W(k, l) \ensuremath{\simeq}{} \ensuremath{\bigvee}{}\ensuremath{_{kl}} B\ensuremath{_{\ensuremath{\iota}{}}}S{[}\ensuremath{\pm}{}1{]} for all k
and l, the homotopical form of Theorem 9.4 (dimension kl).
So the expected wedge of spheres holds, in the computed
cases, without first establishing projectivity of the
cross-effect module. The same engine, applied to the pieces
of the square, gives the odd-primary \ensuremath{\tau}{} test of open problem
12 at (2, 2). There are no elements with 3 \ensuremath{\mid}{}
\textbar Aut\textbar, so row 0 is exact mod 3.
H\ensuremath{_{\ensuremath{\ast}{}}}(B\ensuremath{_{\ensuremath{\iota}{}}}(\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}}); \ensuremath{\mathbb{F}}\ensuremath{_{3}}) is \ensuremath{\mathbb{F}}\ensuremath{_{3}} in degree 0, in the (\ensuremath{-},
\ensuremath{-}) eigenspace of (\ensuremath{\tau}{} \ensuremath{\wedge}{} 1, 1 \ensuremath{\wedge}{} \ensuremath{\tau}{}) only, so the test passes
there. At (2, 3) there are 70 forest generators with 3 \ensuremath{\mid}{}
\textbar Aut\textbar, so the 3-isotropy rows are needed. Row
0 alone vanishes in the (+, \ensuremath{\pm}{}) sectors through degree 5.

\hypertarget{a-theta-dimension-and-a-doldkan-model-for-the-square}{%
\subsection{9.6 A theta dimension and a Dold--Kan model for
the
square}\label{a-theta-dimension-and-a-doldkan-model-for-the-square}}

Connes and Consani give two homotopical forms of
one-variable Riemann--Roch {[}CC20{]}: a Gaussian average of
ball sizes, and the Dold--Kan \ensuremath{\Gamma}{}-space H(D). Both have naive
analogues on the square, and both fail.

\textbf{Calibration.} {[}CC20, Thm 3.3{]} uses the Gaussian
a\ensuremath{\cdot}{}exp(\ensuremath{-}\ensuremath{\pi}{}a\textbar z\textbar\ensuremath{^{2}}) on \ensuremath{\mathbb{C}} with a = e\ensuremath{^{\ensuremath{-}2 deg
D}}, the normalisation E\ensuremath{\|}\ensuremath{\xi}{}\ensuremath{\|} = \ensuremath{\tfrac12}. There {[}z/\ensuremath{\mathbb{Z}}{]} = 1 +
2\ensuremath{\lfloor}{}\textbar z\textbar\ensuremath{\rfloor}{} is the level-1 size of
\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{\ensuremath{\lfloor}{}\textbar z\textbar\ensuremath{\rfloor}{}}}. Averaging ball sizes
reproduces exp h\ensuremath{^{0}}\ensuremath{_{\ensuremath{\theta}{}}}(D) = \ensuremath{\Sigma}{}\ensuremath{_{k}} exp(\ensuremath{-}\ensuremath{\pi}{} e\ensuremath{^{\ensuremath{-}2 deg D}} k\ensuremath{^{2}})
to 15 digits for deg D \ensuremath{\in}{} {[}\ensuremath{-}1, 2{]}, and h(D) \ensuremath{-} h(\ensuremath{-}D) = deg
D to 10\ensuremath{^{-41}}.

\textbf{Level-1 counts.} Theorem 6.5, summed over column
cycle types with the row side in closed form, gives O(n, m;
2) exactly for n, m \ensuremath{\le}{} 40. It reproduces 8, 42, 118, 710,
252, the (4, 4) value 25,\allowbreak{}261, and the S{[}\ensuremath{\pm}{}1{]} counts 4,
22, 60, 356, 128. New asymptotic, for n and m of comparable
size:

\[
\log O(n,m;2) \;=\; (nm+n+m)\log 2-\log n!-\log m!+o(1)
\]

The error is below 10\ensuremath{^{-4}} at (20, 20), (30, 30) and (40, 40),
and \ensuremath{-}0.013 at (10, 30). When one side is much smaller,
Corollary 6.6 governs instead.

\textbf{Proposition 9.15 (the naive theta dimension
diverges).} E{[}O(\ensuremath{\lfloor}{}\textbar \ensuremath{\xi}{}\textbar\ensuremath{\rfloor}{},
\ensuremath{\lfloor}{}\textbar \ensuremath{\eta}{}\textbar\ensuremath{\rfloor}{}){]}, for independent CC Gaussians of
degrees deg D and deg E, is finite if and only if deg D +
deg E \ensuremath{\le}{} log(2\ensuremath{\pi}{}/log 2) \ensuremath{\approx}{} 2.2044. \emph{Proof.} By the
asymptotic above, the (n, m) term is exp(nm log 2 \ensuremath{-} \ensuremath{\pi}{}a n\ensuremath{^{2}} \ensuremath{-}
\ensuremath{\pi}{}b m\ensuremath{^{2}} + O(n log n + m log m)) with a = e\ensuremath{^{\ensuremath{-}2 deg D}} and
b = e\ensuremath{^{\ensuremath{-}2 deg E}}. The quadratic form is positive
definite iff 4\ensuremath{\pi}{}\ensuremath{^{2}}ab \textgreater{} (log 2)\ensuremath{^{2}}, that is iff deg
D + deg E \textless{} log(2\ensuremath{\pi}{}/log 2). On the boundary line
the \ensuremath{-}n log n terms give convergence. \ensuremath{\qedsymbol}{} Numerically the
diagonal terms still decay at n = 400 for deg = 1.10, and
reach e\ensuremath{^{6000}} at deg = 1.15. This is the theta-side
form of the divergence in Proposition 8.7.

\textbf{Tests of candidate formulas} (h = log of the
average):

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
test
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
additive, h(D) + h(E) & fails: 10\ensuremath{^{-20}} against 0.0004 at (\ensuremath{-}1,
\ensuremath{-}0.5) \\
multiplicative, h(D)\ensuremath{\cdot}{}h(E) & fails for positive degrees: 1.76
against 1.00 at (1, 1) \\
pointed-set smash, e\ensuremath{^{h(D\ensuremath{\boxtimes}{}E)}} \ensuremath{-} 1 = (e\ensuremath{^{h(D)}} \ensuremath{-}
1)(e\ensuremath{^{h(E)}} \ensuremath{-} 1) & exact to 10\ensuremath{^{-14}} when either degree is
\ensuremath{\le}{} \ensuremath{-}0.5; multi-cell graphs add 0.5\% at (0.5, 0.5) and 28\%
at (1, 1) \\
\ensuremath{\chi}{} = h(D\ensuremath{\boxtimes}{}E) \ensuremath{-} h(D\ensuremath{\boxtimes}{}\ensuremath{-}E) \ensuremath{-} h(\ensuremath{-}D\ensuremath{\boxtimes}{}E) + h(\ensuremath{-}D\ensuremath{\boxtimes}{}\ensuremath{-}E) against deg D\ensuremath{\cdot}{}deg
E & not linear: the ratio is 1.163 at the origin and 1.76 at
(1, 1) \\
\end{longtable}

So open problem 18 has a negative answer for the naive
definition: it is neither additive nor multiplicative, and
it exists only below a line. A theta dimension for the
square needs a different weighting, for example the groupoid
measure 1/\textbar Aut\textbar, which does not remove the
2\ensuremath{^{LR}} growth, or a renormalisation of it.

From the degrees, H\ensuremath{^{0}} \ensuremath{\wedge}{} H\ensuremath{^{0}} should sit in \ensuremath{\pi}{}\ensuremath{_{2}} of a K\"unneth-type
object, not in \ensuremath{\pi}{}\ensuremath{_{1}}. We computed with CC20's simplicial
structure (faces (63) and (70), degeneracies s\ensuremath{_{0}} and s\ensuremath{_{1}}) and
the reduced-graph normal form.

\textbf{Proposition 9.16 (the raw \ensuremath{\pi}{}\ensuremath{_{1}} collapses).} Every
element g of (\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{m}})(k\ensuremath{_{+}}), viewed as the diagonal
1-simplex x \ensuremath{\wedge}{} y, is spherical and CC-related to the
basepoint. The witness is w = s\ensuremath{_{1}}x \ensuremath{\wedge}{} s\ensuremath{_{0}}y, for which \ensuremath{\partial}{}\ensuremath{_{0}}w = \ensuremath{\ast}{},
\ensuremath{\partial}{}\ensuremath{_{1}}w = g and \ensuremath{\partial}{}\ensuremath{_{2}}w = \ensuremath{\ast}{}. The last holds because the column
weight becomes (0, l mod 1) = 0. \ensuremath{\qedsymbol}{} This is the simplicial
shadow of the null diagonal S\ensuremath{^{1}} \ensuremath{\to}{} S\ensuremath{^{1}} \ensuremath{\wedge}{} S\ensuremath{^{1}}.

The search also found the following.

\begin{itemize}
\tightlist
\item
  Spherical 1-simplices with non-integral \ensuremath{\mathbb{R}}/\ensuremath{\mathbb{Z}} parts exist,
  from cancellation after a column is deleted (the returning
  branches of Remark 10.17). The tested example is related
  to the basepoint in both directions.
\item
  No spherical 2-simplex exists among graphs up to 2 \ensuremath{\times}{} 2 on
  the grid \ensuremath{\tfrac12}. So CC's single-simplex \ensuremath{\pi}{}\ensuremath{_{2}} cannot carry H\ensuremath{^{0}} \ensuremath{\wedge}{} H\ensuremath{^{0}}
  on the degreewise smash: in this non-Kan setting
  Eilenberg--Zilber fails.
\end{itemize}

\textbf{The three-term complex.} Over abelian groups,
Dold--Kan of a tensor product of complexes is the diagonal
of the bisimplicial object, so the three-term candidate is
the raw smash in disguise. An honest three-term version
needs a norm on the slot C\ensuremath{_{2}} = A \ensuremath{\otimes}{} A\ensuremath{'} that the faces respect.
The projective tensor norm fails, because the differential
C\ensuremath{_{2}} \ensuremath{\to}{} C\ensuremath{_{1}} keeps only one factor's norm.

\textbf{What works.} Keep the two simplicial directions
separate (the bisimplicial \ensuremath{\Gamma}{}-space) and use bi-spherical
simplices. At \ensuremath{\lambda}{} = 1 the bi-spherical (1, 1) elements are
exactly the 4 non-basepoint elements of \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{1}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{1}}, with
no non-trivial relations. At \ensuremath{\lambda}{} = 2, among graphs up to 2 \ensuremath{\times}{}
2, all 42 integral elements appear, plus 64 non-integral
bi-spherical elements of shape 2 \ensuremath{\times}{} 2, again from column
cancellation. Their relations are as follows.

\textbf{Relations at \ensuremath{\lambda}{} = 2.} We searched every (2,1) and
(1,2) witness up to 2 \ensuremath{\times}{} 2 on the half grid, plus targeted
lifts on the quarter grid with one or two extra dying rows.
This found 688 relations, 128 of them between bi-spherical
elements. The 106 bi-spherical elements fall into 44 classes
in the searched range, and none equals the basepoint.

\begin{itemize}
\tightlist
\item
  \textbf{Strict image.} \ensuremath{\sigma}{}(g) = \ensuremath{\Sigma}{} A\ensuremath{_{ij}} r\ensuremath{_{i}} c\ensuremath{_{j}} over real parts
  is the image in H\ensuremath{^{0}}(D)\ensuremath{\otimes}{}H\ensuremath{^{0}}(E) = \ensuremath{\mathbb{Z}}. No relation changes it.
\item
  \textbf{Integral elements merge.} 1\ensuremath{\wedge}{}1 \textasciitilde{}
  (\ensuremath{-}1)\ensuremath{\wedge}{}(\ensuremath{-}1) via the middle term (\ensuremath{-}1)\ensuremath{\otimes}{}(c\ensuremath{_{1}} + c\ensuremath{_{2}}) + 1\ensuremath{\otimes}{}1, where
  c\ensuremath{_{1}} = \ensuremath{-}1, c\ensuremath{_{2}} = 1. So \ensuremath{\pi}{}\ensuremath{_{1}},\ensuremath{_{1}} is a proper quotient of
  \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}}\ensuremath{\wedge}{}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}}, and homotopy realizes the
  S{[}\ensuremath{\pm}{}1{]}-balancing. The \ensuremath{\sigma}{} = \ensuremath{\pm}{}1 classes each contain 8
  integral and 8 non-integral elements. The other 26
  integral elements stay separate.
\item
  \textbf{Vertex classes.} The other 48 non-integral
  elements have the form (integral) + r\ensuremath{\otimes}{}(c, \ensuremath{-}c), where the
  row r has non-integral vertex v = r\ensuremath{_{real}} + r\ensuremath{_{tor}} (mod 1).
  For a 2-simplex \ensuremath{\rho}{} = (a, b, t), d\ensuremath{_{1}}\ensuremath{\rho}{} and d\ensuremath{_{2}}\ensuremath{\rho}{} both have
  vertex a + b + t. The vertex multiset \ensuremath{\Psi}{} is constant on all
  128 relations. In the family rows (\ensuremath{-}1, 0), (x, t); cols
  (\ensuremath{-}1, 0), (1, 0); A = {[}{[}0,1{]},{[}1,1{]}{]}, every
  \textbar x\textbar{} \ensuremath{\le}{} 1 is bi-spherical, so v ranges over
  all of \ensuremath{\mathbb{R}}/\ensuremath{\mathbb{Z}}.
\end{itemize}

\textbf{Invariants.}

\begin{itemize}
\tightlist
\item
  \textbf{\ensuremath{\sigma}{} is a homotopy invariant (proved).} A horizontal
  relation shifts each row (x, t) to (x \ensuremath{-} B, t + B). The
  shift data is a null graph, and \ensuremath{\sigma}{} is preserved by every
  reduction step, so \ensuremath{\sigma}{}(d\ensuremath{_{1}}w) \ensuremath{-} \ensuremath{\sigma}{}(d\ensuremath{_{2}}w) = \ensuremath{\sigma}{}(d\ensuremath{_{0}}w) = 0.
\item
  \textbf{\ensuremath{\Psi}{} is not an invariant (proved).} The witness with
  rows (\ensuremath{\tfrac12}, 0, 0) and (0, 1, 0) and columns \ensuremath{-}1, 1, \ensuremath{-}1 kills
  the \ensuremath{\Psi}{}-class rows (\ensuremath{\tfrac12}, 0), (1, 0); cols \ensuremath{-}1, \ensuremath{-}1, 1 at \ensuremath{\lambda}{}\ensuremath{_{E}} =
  3.
\item
  \textbf{Searches at \ensuremath{\lambda}{} \ensuremath{\le}{} 3, up to 3 \ensuremath{\times}{} 3:} 5 768 relations,
  none changing \ensuremath{\sigma}{}. The 44 classes at \ensuremath{\lambda}{} = 2 do not merge
  further.
\item
  \textbf{Open:} whether \ensuremath{\sigma}{} is a bijection in the colimit
  over \ensuremath{\lambda}{}.
\end{itemize}

\part*{Part III. Segal spectra of the square}

\hypertarget{discrete-versus-derived-smash-products}{%
\section{10. Discrete versus derived smash
products}\label{discrete-versus-derived-smash-products}}

In every computed case (Table 10.1), B\ensuremath{_{\ensuremath{\iota}{}}}(X \ensuremath{\wedge}{} Y) and B\ensuremath{_{\ensuremath{\iota}{}}}X \ensuremath{\wedge}{}
B\ensuremath{_{\ensuremath{\iota}{}}}Y differ exactly when some reduced graph has a
non-trivial row-and-column automorphism. For a smash, the
cross-effect at level k has one generator per reduced graph
using all k colours, and surjections act by
inclusion--exclusion over colour subsets. By {[}Pir00, Thm
1.3{]} every \ensuremath{\Gamma}{}-space is stably a discrete \ensuremath{\Gamma}{}-group, so these
discrete computations are the right objects. On the
filtration of HZ itself, Pirashvili's theorem already
accounts for the torsion (Proposition 4.8, Corollary 4.9);
the gap below is what is genuinely new on the square.

\textbf{Table 10.1} (\ensuremath{\mathbb{F}}\ensuremath{_{2}} Betti numbers in degrees 0--2). The
derived column is the K\"unneth product of the Betti numbers
of Section 4 (for example (1, 0, 2) \ensuremath{\otimes}{} (1, 0, 1) gives 1, 0,
3 for \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{4}}).

\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
smash & discrete & derived & gap in H\ensuremath{_{2}} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
box\ensuremath{_{1}} \ensuremath{\wedge}{} box\ensuremath{_{1}} & 1, 0, 0 & 1, 0, 0 & 0 \\
\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{1}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} & 2, 0, 4 & 2, 0, 4 & 0 \\
\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} \ensuremath{\wedge}{} box\ensuremath{_{1}} & 1, 0, 2 & 1, 0, 2 & 0 \\
\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} & 1, 0, 8 & 1, 0, 4 & 4 \\
\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{3}} & 1, 0, 8 & 1, 0, 4 & 4 \\
\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{4}} & 1, 0, 5 & 1, 0, 3 & 2 \\
Bif(2, 2) & 1, 1, 6 & 1, 1, 5 (homotopy orbits) & 1 \\
\end{longtable}

In every case discrete and derived differ exactly when some
reduced graph has a non-trivial row/column automorphism. At
(2, 2) these are the patterns {[}{[}a, b{]}, {[}b, a{]}{]}
with equal weights on each side, 4 at level 1 and 4 at level
2. No 3-primary gap appears through degree 3 for \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} \ensuremath{\wedge}{}
\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{3}}, where all automorphism groups are 2-groups. The first
\ensuremath{\mathbb{Z}}/3-symmetric graph, the 3 \ensuremath{\times}{} 3 identity pattern with equal
weights (\textbar Aut\textbar{} = 6), lies in \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{3}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{3}}.

\textbf{Lemma 10.2 (cofibre lemma).} Let C\ensuremath{_{2}} act on a \ensuremath{\Gamma}{}-set X
with fixed sub-\ensuremath{\Gamma}{}-set F. Levelwise X = F \ensuremath{\vee}{} X\ensuremath{_{free}} as pointed
C\ensuremath{_{2}}-sets, and X\ensuremath{_{hC\ensuremath{_{2}}}} \ensuremath{\to}{} X/C\ensuremath{_{2}} is an equivalence on the free
part. On F it is BC\ensuremath{_{2+}} \ensuremath{\wedge}{} F \ensuremath{\to}{} F, whose cofibre is \ensuremath{\Sigma}{}BC\ensuremath{_{2}} \ensuremath{\wedge}{} F. So
the levelwise cofibre of X\ensuremath{_{hC\ensuremath{_{2}}}} \ensuremath{\to}{} X/C\ensuremath{_{2}} is \ensuremath{\Sigma}{}BC\ensuremath{_{2}} \ensuremath{\wedge}{} F; it
is invisible in \ensuremath{\pi}{}\ensuremath{_{0}} and \ensuremath{\pi}{}\ensuremath{_{1}} and first appears in H\ensuremath{_{2}} with \ensuremath{\mathbb{Z}}/2
coefficients. \ensuremath{\qedsymbol}{}

For Bif(2, 2), F consists of the 2 + 2 sign-fixed graphs
(levels 1 and 2), and the lemma accounts for 6 = 5 + 1 in
H\ensuremath{_{2}}. The extra H\ensuremath{_{1}} is H\ensuremath{_{1}}(C\ensuremath{_{2}}; H\ensuremath{_{0}}), not carried by F.

\hypertarget{homotopical-symmetry-factors}{%
\subsection{10.1 Homotopical symmetry
factors}\label{homotopical-symmetry-factors}}

The Feynman expansion of Section 8 weights each reduced
graph by 1/\textbar Aut\textbar. The derived smash refines
these factors to classifying spaces.

\textbf{Proposition 10.3 (levelwise).} Let \ensuremath{\mathcal{G}} = \ensuremath{\mathcal{G}}\ensuremath{_{n,m}}(k)
be the groupoid whose objects are labelled normal forms (L,
R, A, x, y) of (\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{m}})(k\ensuremath{_{+}}) (Theorem 5.3) and whose
morphisms are row and column relabellings. Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \ensuremath{\pi}{}\ensuremath{_{0}}\ensuremath{\mathcal{G}} is the set of elements of (\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{m}})(k\ensuremath{_{+}});
\item
  the homotopy cardinality \ensuremath{\Sigma}{} 1/\textbar Aut g\textbar{} is
  the Feynman sum of Corollary 8.2;
\item
  B\ensuremath{\mathcal{G}} \ensuremath{\simeq}{} \ensuremath{\sqcup}{}\ensuremath{_{g}} BAut(g), the homotopy quotient of the labelled
  forms by \ensuremath{\coprod}{} S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}};
\item
  the comparison B\ensuremath{\mathcal{G}}\ensuremath{_{+}} \ensuremath{\to}{} \ensuremath{\pi}{}\ensuremath{_{0}}\ensuremath{\mathcal{G}} has cofibre \ensuremath{\bigvee}{}\ensuremath{_{g}} \ensuremath{\Sigma}{}BAut(g). This
  is Lemma 10.2 with C\ensuremath{_{2}} replaced by any isotropy group.
\end{enumerate}

So each element g carries a homotopical symmetry factor
BAut(g). Its homotopy cardinality is 1/\textbar Aut
g\textbar; its \ensuremath{\mathbb{F}}\ensuremath{_{p}}-homology is non-zero in positive degrees
exactly when p divides \textbar Aut g\textbar; and its
rational homology is that of a point, consistent with the
stable homotopy being rationally H\ensuremath{\mathbb{Q}}. This is Baez--Dolan
groupoidification {[}BD00{]} applied to the smash square.

\textbf{Conjecture 10.4.} For X, Y \ensuremath{\subseteq}{} HZ, the difference
between B\ensuremath{_{\ensuremath{\iota}{}}}(X \ensuremath{\wedge}{} Y) and B\ensuremath{_{\ensuremath{\iota}{}}}X \ensuremath{\wedge}{} B\ensuremath{_{\ensuremath{\iota}{}}}Y is the sum, over
non-free S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}-orbits of reduced graphs g, of the
group homology H\ensuremath{_{t}}(Aut g; twisted coefficients), with free
orbits contributing only for t = 0. A proof should run
through the level filtration of the cross-effect module and
Pirashvili's L\"uck--S\l{}omi\'nska spectral sequence {[}Pir00,
Cor. 4.9{]}.

\textbf{The naive stable version is false.} The simplest
guess would be that the \ensuremath{\mathbb{F}}\ensuremath{_{2}} H\ensuremath{_{2}} gap of Table 10.1 equals the
number of level-1 elements with even \textbar Aut\textbar.
The automorphism groups of level-1 elements of \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{m}}
are:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
m
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
level-1 elements (with basepoint)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbar Aut\textbar{} = 2
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\ensuremath{\Sigma}{}(1 \ensuremath{-} 1/\textbar Aut\textbar)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
measured H\ensuremath{_{2}} gap
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
2 & 43 & 4 & 2 & 4 \\
3 & 119 & 12 & 6 & 4 \\
4 & 253 & 24 & 12 & 2 \\
\end{longtable}

The guess matches only at m = 2. As m grows the levelwise
isotropy grows while the stable gap shrinks: most levelwise
BAut classes are absorbed when B\ensuremath{_{\ensuremath{\iota}{}}} assembles the levels,
because Tor\ensuremath{^{\ensuremath{\Omega}{}}} of the cross-effect module mixes levels
through surjections. So the homotopical symmetry factors
live in the groupoid, levelwise; their image in B\ensuremath{_{\ensuremath{\iota}{}}}(X \ensuremath{\wedge}{} Y)
is what Conjecture 10.4 must describe, and these numbers are
its test data.

\textbf{Theorem 10.5 (the Euler characteristic of the defect
vanishes).} Let X \ensuremath{\subseteq}{} HA and Y \ensuremath{\subseteq}{} HB be sub-\ensuremath{\Gamma}{}-sets with
finitely many non-degenerate elements, such as balls and
boxes. Let \ensuremath{\delta}{}\ensuremath{_{k}} = \ensuremath{\Sigma}{}\ensuremath{_{g}} (1 \ensuremath{-} 1/\textbar Aut g\textbar),
summed over the non-degenerate elements g of (X \ensuremath{\wedge}{} Y)(k\ensuremath{_{+}}).
Then \ensuremath{\delta}{}\ensuremath{_{k}} = 0 for large k, and

\[
\sum_{k\ge 1}(-1)^k\,\delta_k\;=\;0 .
\]

\emph{Proof.} Write O(q) and G(q) for the orbit and groupoid
counts of decorated reduced patterns over q = k+1 symbols.
Both are polynomials in q, by the formula of Section 6, and
D = O \ensuremath{-} G is the sum of the non-identity Burnside terms. The
defect is the forward difference \ensuremath{\delta}{}\ensuremath{_{k}} = \ensuremath{\Delta}{}\ensuremath{^{k}}D(1), and \ensuremath{\delta}{}\ensuremath{_{0}} =
D(1) = 0. By Newton's formula, \ensuremath{\Sigma}{}\ensuremath{_{k}} (\ensuremath{-}1)\ensuremath{^{k}}\ensuremath{\Delta}{}\ensuremath{^{k}}D(1) = D(0). At q
= 0 only the terms with no non-phantom block pairs survive,
i.e.~\ensuremath{\pi}{} = \ensuremath{\hat{1}} or \ensuremath{\sigma}{} = \ensuremath{\hat{1}}. Since \ensuremath{\Sigma}{} \ensuremath{\mu}{}(\ensuremath{\hat{0}}, \ensuremath{\sigma}{}) over a non-trivial
lattice vanishes, Fix(\ensuremath{\alpha}{}, \ensuremath{\beta}{}; 0) =
\ensuremath{-}\ensuremath{\mu}{}(\ensuremath{\Pi}{}\ensuremath{_{L+1}}\ensuremath{^{\ensuremath{\alpha}{}\ensuremath{'}}})\ensuremath{\cdot}{}\ensuremath{\mu}{}(\ensuremath{\Pi}{}\ensuremath{_{R+1}}\ensuremath{^{\ensuremath{\beta}{}\ensuremath{'}}}). The
fixed-point M\"obius invariant \ensuremath{\mu}{}(\ensuremath{\Pi}{}\ensuremath{_{L+1}}\ensuremath{^{\ensuremath{\alpha}{}\ensuremath{'}}}) is the
Lefschetz number of \ensuremath{\alpha}{} on \ensuremath{\bar{\Pi}}\ensuremath{_{L+1}}, which is \ensuremath{\pm}{} the trace of
\ensuremath{\alpha}{} on the top homology restricted to S\ensuremath{_{L}}. That restriction
is the regular representation (Stanley), so the trace
vanishes unless \ensuremath{\alpha}{} = 1. Every non-identity pair therefore
contributes 0, and D(0) = 0. \ensuremath{\qedsymbol}{}

A second proof: Corollary 6.7 evaluates the closed formulas
of Theorem 6.5 at q = 0, where the orbit and groupoid counts
agree term by term, which gives the same alternating sum.

Checks: the alternating sums 2 \ensuremath{-} 2, 6 \ensuremath{-} 18 + 12, 12 \ensuremath{-} 72 +
120 \ensuremath{-} 60 and (158 \ensuremath{-} 1462 + 3896)/3 \ensuremath{-} 1344 + 480 all vanish
(Table 6.2), and D(0) = 0 was evaluated directly at (2,2),
(2,3), (3,3), (2,8), (4,4) and (3,5); at (3,3) and (3,5)
O(0) = G(0) = \ensuremath{-}3. The theorem is the Euler-characteristic
form of Conjecture 10.4: the levelwise isotropy (Proposition
10.3) is concentrated where Aut \ensuremath{\neq}{} 1 and has total Euler
characteristic zero, consistent with the gap being
rationally trivial. It comes from the same
regular-representation fact as Theorem 7.11.

Remark 10.6 (virtual Euler characteristic). In the language
of {[}GK98, \S{}8{]}, the groupoid count weights each object by
1/\textbar Aut\textbar; it is the virtual (orbifold) Euler
characteristic of the groupoid of reduced patterns, while
the orbit count is the ordinary one. Theorem 10.5 says that
after the alternating sum over levels the two agree. Since
the identity term of Burnside's lemma is the groupoid count,
the proof shows more than the statement: every non-identity
Lefschetz contribution vanishes separately at q = 0.

Remark 10.7 (two tools for Conjecture 10.4). (i) Arone and
Brantner show that \textbar \ensuremath{\Pi}{}\ensuremath{_{n}}\textbar\ensuremath{^{G}} is collapsible
unless G acts isotypically, and describe the isotypic case
as an explicit induced space {[}AB21, Lemma 6.3, Thm 6.2{]}.
This computes the fixed-point M\"obius invariants for every
p-subgroup of S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}, which is the input for a mod-p
refinement of Theorem 10.5. (ii) The wedge-to-product map
for R\ensuremath{_{2}}Sp\ensuremath{^{\ensuremath{\infty}{}}} at S\ensuremath{^{0}} \ensuremath{\vee}{} S\ensuremath{^{0}} is (CS\ensuremath{^{0}})\ensuremath{^{\ensuremath{\times}{}}}5 \ensuremath{\to}{} (CS\ensuremath{^{0}})\ensuremath{^{\ensuremath{\times}{}}}4
{[}AL20, (6.3){]}. The extra factor is the cross term (1,
1), as in Sp\ensuremath{^{2}}(S \ensuremath{\vee}{} S). Arone and Lesh repair it by embedding
both sides in larger simplicial spaces whose comparison map
is a levelwise equivalence, of which the original map is a
retract up to simplicial homotopy {[}AL20, \S{}6{]}. The same
fattening is a candidate method for comparing the discrete
and derived smash.

\textbf{Test data for Conjecture 10.4.} The table lists the
elements whose automorphism group has order divisible by
p.~They were found by enumerating the fixed points of all
order-p elements of S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}} and canonicalising. The p =
2 counts at (2, 2), (2, 3), (2, 4) reproduce the source data
(4, 12, 24).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
(n, m)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
level
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
p
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
elements with p \textbar{} \textbar Aut\textbar{}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbar Aut\textbar{} distribution
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(3, 3) & 1 & 3 & 8 & 6 (8 elements) \\
(3, 3) & 2 & 3 & 12 & 3 (4), 6 (8) \\
(3, 3) & 3 & 3 & 4 & 3 (4) \\
(3, 3) & 1 & 2 & 100 & 2 (92), 6 (8) \\
(4, 4) & 1 & 3 & 200 & 6 (192), 24 (8) \\
(2, 8) & 1 & 2 & 112 & 2 (112) \\
(2, 8) & 1 & 3 & 0 & --- \\
(4, 4) & 1 & 2 & 3477 & 2 (3241), 4 (32), 6 (192), 8 (4), 24
(8); these reproduce the defect 5447/3 of Table 6.2 \\
\end{longtable}

So the first 3-primary test of Conjecture 10.4 is at (3, 3)
in degrees \ensuremath{\ge}{} 3, where 24 elements of levels 1--3 carry \ensuremath{\mathbb{Z}}/3
symmetry. At (2, 8) no 3-primary gap can occur at level 1.

\textbf{Why (4, 4) needs a structural method.} The H\ensuremath{_{2}} gap
needs the cross-effect complex at least through level 3
(level 4 can contribute boundaries). For \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{4}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{4}} that
is 25,\allowbreak{}261 + 18,\allowbreak{}348,\allowbreak{}912 + 1,\allowbreak{}827,\allowbreak{}788,\allowbreak{}785 generators (Table
6.2), so the direct linear algebra used for Table 10.1 is
out of reach. Two structural routes reduce the size. The
first filters by isotropy: free S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}-orbits
contribute only in degree 0, so only the orbits listed above
enter positive degrees. The second uses a free resolution.
Arone and Lesh {[}AL20{]} resolve an augmented special
\ensuremath{\Gamma}{}-space F by free C-modules, Bar(C, C, F) \ensuremath{\simeq}{} F, and prove
that the subobjects C R\ensuremath{_{m}} C\ensuremath{^{\textbullet{}}} F are special with k C R\ensuremath{_{m}}
C\ensuremath{^{\textbullet{}}} F \ensuremath{\simeq}{} \ensuremath{\partial}{}\ensuremath{_{1}}(R\ensuremath{_{m}}F) {[}AL20, Thms 5.2--5.3{]}. Free C-modules
carry free symmetric-group actions, so the discrete smash of
two such resolutions computes the derived smash. Filtering
that smash by rank computes the gap one isotropy type at a
time.

\hypertarget{the-whole-square}{%
\subsection{10.2 The whole square}\label{the-whole-square}}

B\ensuremath{_{\ensuremath{\iota}{}}} commutes with filtered colimits, so B\ensuremath{_{\ensuremath{\iota}{}}}(HZ \ensuremath{\wedge}{}\ensuremath{_{S}} HZ) =
colim B\ensuremath{_{\ensuremath{\iota}{}}}(\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{m}}). Whether this is HZ \ensuremath{\wedge}{} HZ is open;
the discrete H\ensuremath{_{2}} runs 8, 8, 5 along (2, 2), (2, 3), (2, 4).
On the diagonal factor, the filtration of HZ itself loses a
class at n = 4 that lies in the image of the product map
(Remark 6.4), which suggests the excess of the square is
likewise absorbed at larger (n, m). Rationally everything is
H\ensuremath{\mathbb{Q}}, so stable homotopy does not see CC's dimensions.

Section 10.4 settles the derived half of this question and
reduces the discrete half to a single vanishing statement
(Corollary 10.24).

\hypertarget{components-of-the-levelwise-derived-smash}{%
\subsection{10.3 Components of the levelwise derived
smash}\label{components-of-the-levelwise-derived-smash}}

Each component of the derived smash at a fixed level is the
classifying space of the automorphism group of the
corresponding reduced graph whenever at least one weight
monoid is conical (Theorems 10.14 and 10.16), and on a
non-degenerate model in general (Theorem 10.13). Only \ensuremath{\mathbb{Z}} \ensuremath{\otimes}{} \ensuremath{\mathbb{Z}}
remains open; Remark 10.17 states it and Proposition 10.18
reduces it to one simplicial groupoid.

\textbf{Setting.} Write \ensuremath{\Gamma}{}Ani for pointed functors Fin\ensuremath{\ast}{} \ensuremath{\to}{}
Ani\ensuremath{\ast}{} with Day convolution \ensuremath{\otimes}{}; a \ensuremath{\Gamma}{}-set is a levelwise discrete
object. For \ensuremath{\Gamma}{}-sets X, Y the left Kan extension along \ensuremath{\wedge}{} is
computed pointwise {[}Lur, \S{}2.2.6{]}: (X \ensuremath{\otimes}{} Y)(k\ensuremath{_{+}}) = colim
over (m\ensuremath{_{+}}, n\ensuremath{_{+}}, f) \ensuremath{\in}{} I\ensuremath{_{k}} of X(m\ensuremath{_{+}}) \ensuremath{\wedge}{} Y(n\ensuremath{_{+}}) in Ani\ensuremath{\ast}{}. Here I\ensuremath{_{k}} is
the comma category of triples (m\ensuremath{_{+}}, n\ensuremath{_{+}}, f: m\ensuremath{_{+}} \ensuremath{\wedge}{} n\ensuremath{_{+}} \ensuremath{\to}{} k\ensuremath{_{+}}),
with morphisms the pairs (\ensuremath{\alpha}{}, \ensuremath{\beta}{}) of pointed maps such that f\ensuremath{'}
\ensuremath{\circ}{} (\ensuremath{\alpha}{} \ensuremath{\wedge}{} \ensuremath{\beta}{}) = f.~Its \ensuremath{\pi}{}\ensuremath{_{0}} is the discrete smash (X \ensuremath{\wedge}{} Y)(k\ensuremath{_{+}}).
Throughout, X \ensuremath{\subseteq}{} HA and Y \ensuremath{\subseteq}{} HB are sub-\ensuremath{\Gamma}{}-sets and A, B are
commutative monoids, as in Theorem 5.3.

\textbf{Lemma 10.8 (Grothendieck construction).} Let G\ensuremath{_{k}} =
G\ensuremath{_{k}}(X, Y) be the category whose objects are the tuples o =
(m\ensuremath{_{+}}, n\ensuremath{_{+}}, f, x, y) with (m\ensuremath{_{+}}, n\ensuremath{_{+}}, f) \ensuremath{\in}{} I\ensuremath{_{k}} and x \ensuremath{\in}{} X(m\ensuremath{_{+}}), y \ensuremath{\in}{}
Y(n\ensuremath{_{+}}) both non-zero, together with one basepoint object \ensuremath{\ast}{}\ensuremath{_{i}}
for each i \ensuremath{\in}{} I\ensuremath{_{k}}. A morphism o \ensuremath{\to}{} o\ensuremath{'} is a morphism (\ensuremath{\alpha}{}, \ensuremath{\beta}{}) of
I\ensuremath{_{k}} with \ensuremath{\alpha}{}\ensuremath{\ast}{}x = x\ensuremath{'} and \ensuremath{\beta}{}\ensuremath{\ast}{}y = y\ensuremath{'}; if \ensuremath{\alpha}{}\ensuremath{\ast}{}x = 0 or \ensuremath{\beta}{}\ensuremath{\ast}{}y = 0 the
target is the basepoint object over the target index. Let I\ensuremath{_{k}}
\ensuremath{\subset}{} G\ensuremath{_{k}} be the full subcategory of basepoint objects. Then (X \ensuremath{\otimes}{}
Y)(k\ensuremath{_{+}}) \ensuremath{\simeq}{} BG\ensuremath{_{k}} / BI\ensuremath{_{k}}, \ensuremath{\pi}{}\ensuremath{_{0}}(BG\ensuremath{_{k}}) = (X \ensuremath{\wedge}{} Y)(k\ensuremath{_{+}}), and a component
of BG\ensuremath{_{k}} whose class g is not the basepoint contains no
basepoint object. We write G\ensuremath{_{g}} for that component.

\emph{Proof.} G\ensuremath{_{k}} is the Grothendieck construction of i \ensuremath{\mapsto}{}
X(m\ensuremath{_{+}}) \ensuremath{\wedge}{} Y(n\ensuremath{_{+}}) on I\ensuremath{_{k}}, regarded as a functor to sets.
Thomason's theorem {[}Tho79{]} identifies the unpointed
homotopy colimit with BG\ensuremath{_{k}}. The pointed colimit is the
cofibre of the colimit of the basepoints, whose Grothendieck
construction is I\ensuremath{_{k}} itself. \ensuremath{\pi}{}\ensuremath{_{0}} of a Grothendieck construction
is the colimit of the sets {[}Wei, IV.3.3.2{]}, and
morphisms preserve the class in it. \ensuremath{\qedsymbol}{}

Consequently (X \ensuremath{\otimes}{} Y)(k\ensuremath{_{+}}) is the wedge of the basepoint
component Z\ensuremath{_{k}} := BG\ensuremath{\ast}{}/BI\ensuremath{_{k}} with the disjoint union of the
spaces BG\ensuremath{_{g}} over the non-basepoint g \ensuremath{\in}{} (X \ensuremath{\wedge}{} Y)(k\ensuremath{_{+}}).

\textbf{Definition 10.9 (non-degenerate model).} A row i of
o is \emph{dead} if f(i, j) = 0 for all j (colour 0 is the
basepoint). Let G\ensuremath{_{k}}\ensuremath{^{nz}} \ensuremath{\subset}{} G\ensuremath{_{k}} be the full subcategory of
non-basepoint objects all of whose row weights x\ensuremath{_{i}} and column
weights y\ensuremath{_{j}} are non-zero. A reduced graph g = (L, R, c, \ensuremath{\xi}{}, \ensuremath{\eta}{})
of Theorem 5.3 is an object of G\ensuremath{_{k}}\ensuremath{^{nz}}; write C\ensuremath{_{g}} for its
component there, and Aut(g) = \{(\ensuremath{\sigma}{}, \ensuremath{\tau}{}) \ensuremath{\in}{} S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}} : c(\ensuremath{\sigma}{}l,
\ensuremath{\tau}{}r) = c(l, r), \ensuremath{\xi}{}\ensuremath{\circ}{}\ensuremath{\sigma}{} = \ensuremath{\xi}{}, \ensuremath{\eta}{}\ensuremath{\circ}{}\ensuremath{\tau}{} = \ensuremath{\eta}{}\}.

\textbf{Lemma 10.10 (morphisms in the non-degenerate
model).} Let (\ensuremath{\alpha}{}, \ensuremath{\beta}{}): o \ensuremath{\to}{} o\ensuremath{'} be a morphism of G\ensuremath{_{k}}\ensuremath{^{nz}}. (i) If
\ensuremath{\alpha}{}(i) = \ensuremath{\ast}{}, row i is dead. (ii) \ensuremath{\alpha}{} hits every row of o\ensuremath{'}, and \ensuremath{\beta}{}
every column. (iii) If \ensuremath{\alpha}{}(i) = \ensuremath{\alpha}{}(i\ensuremath{'}) \ensuremath{\neq}{} \ensuremath{\ast}{}, rows i and i\ensuremath{'} of o
have the same colour pattern. (iv) \ensuremath{\alpha}{} sends live rows to live
rows, and dead rows to dead rows or to \ensuremath{\ast}{}. The same holds for
columns. If o\ensuremath{'} is reduced, dead rows of o go to \ensuremath{\ast}{}, and
End(g) = Aut(g) for reduced g.

\emph{Proof.} (i) f(i, j) = f\ensuremath{'}(\ensuremath{\ast}{}, \ensuremath{\beta}{}j) = 0. (ii) Each weight
of o\ensuremath{'} is non-zero and is the sum of the weights over its
fibre, so the fibre is non-empty. (iii) f(i, j) = f\ensuremath{'}(\ensuremath{\alpha}{}i, \ensuremath{\beta}{}j)
= f(i\ensuremath{'}, j). (iv) A live row cannot go to \ensuremath{\ast}{} by (i). If a dead
row goes to t \ensuremath{\neq}{} \ensuremath{\ast}{}, then f\ensuremath{'}(t, \ensuremath{\beta}{}j) = 0 for all j, and \ensuremath{\beta}{} hits
every column by (ii), so t is dead. A reduced graph has no
dead rows. For End(g): \ensuremath{\alpha}{} is surjective by (ii) and injective
by (iii) and distinctness of rows; likewise \ensuremath{\beta}{}. \ensuremath{\qedsymbol}{}

\textbf{Proposition 10.11 (torsor lemma).} Let g be reduced
and c \ensuremath{\in}{} G\ensuremath{_{k}}\ensuremath{^{nz}}. If Hom(c, g) is non-empty, Aut(g) acts on it
freely and transitively by (\ensuremath{\sigma}{}, \ensuremath{\tau}{})\ensuremath{\cdot}{}(\ensuremath{\alpha}{}, \ensuremath{\beta}{}) = (\ensuremath{\sigma}{}\ensuremath{\alpha}{}, \ensuremath{\tau}{}\ensuremath{\beta}{}).

\emph{Proof.} Since \ensuremath{\beta}{} hits every column of g and the rows of
g are distinct, \ensuremath{\alpha}{}(i) = \ensuremath{\alpha}{}(i\ensuremath{'}) if and only if rows i, i\ensuremath{'} of c
have the same pattern, and dead rows go to \ensuremath{\ast}{}. So the fibres
of \ensuremath{\alpha}{} do not depend on the choice; likewise for \ensuremath{\beta}{}. A second
morphism (\ensuremath{\alpha}{}\ensuremath{'}, \ensuremath{\beta}{}\ensuremath{'}) therefore has \ensuremath{\alpha}{}\ensuremath{'} = \ensuremath{\sigma}{}\ensuremath{\alpha}{} and \ensuremath{\beta}{}\ensuremath{'} = \ensuremath{\tau}{}\ensuremath{\beta}{} for
unique bijections, and (\ensuremath{\sigma}{}, \ensuremath{\tau}{}) preserves colours and weights.
Freeness: \ensuremath{\sigma}{}\ensuremath{\alpha}{} = \ensuremath{\alpha}{} with \ensuremath{\alpha}{} surjective forces \ensuremath{\sigma}{} = id. \ensuremath{\qedsymbol}{}

\textbf{Proposition 10.12 (closure).} Let (\ensuremath{\alpha}{}\ensuremath{_{0}}, \ensuremath{\beta}{}\ensuremath{_{0}}): c \ensuremath{\to}{} g
and (\ensuremath{\alpha}{}, \ensuremath{\beta}{}): c \ensuremath{\to}{} e be morphisms of G\ensuremath{_{k}}\ensuremath{^{nz}} with g reduced. Then
there is (\ensuremath{\alpha}{}\ensuremath{_{e}}, \ensuremath{\beta}{}\ensuremath{_{e}}): e \ensuremath{\to}{} g with (\ensuremath{\alpha}{}\ensuremath{_{e}}, \ensuremath{\beta}{}\ensuremath{_{e}})\ensuremath{\circ}{}(\ensuremath{\alpha}{}, \ensuremath{\beta}{}) = (\ensuremath{\alpha}{}\ensuremath{_{0}}, \ensuremath{\beta}{}\ensuremath{_{0}}). In
particular every object of C\ensuremath{_{g}} admits a morphism to g.

\emph{Proof.} Live rows of e are images of live rows of
c.~Put \ensuremath{\alpha}{}\ensuremath{_{e}}(\ensuremath{\alpha}{}(i)) = \ensuremath{\alpha}{}\ensuremath{_{0}}(i) on live rows and \ensuremath{\ast}{} on dead rows;
this is well defined by Lemma 10.10(iii) and distinctness of
the rows of g. Colours and weights are checked directly. For
the last claim, induct along a zigzag from g. \ensuremath{\qedsymbol}{}

\textbf{Theorem 10.13 (non-degenerate model).} For every
reduced g and all commutative monoids A, B, the inclusion j:
BAut(g) \ensuremath{\to}{} C\ensuremath{_{g}} is a homotopy equivalence. Hence BC\ensuremath{_{g}} \ensuremath{\simeq}{}
K(Aut(g), 1).

\emph{Proof.} For c \ensuremath{\in}{} C\ensuremath{_{g}} the comma category c/j has the
morphisms c \ensuremath{\to}{} g as objects and the elements of Aut(g) as
morphisms. By Propositions 10.11 and 10.12 it is non-empty
with exactly one morphism between any two objects, hence
contractible. Apply Quillen's Theorem A {[}Qui73; Wei,
IV.3.7{]}. \ensuremath{\qedsymbol}{}

\textbf{Definition.} A commutative monoid A is
\emph{conical} if a + b = 0 implies a = b = 0. Examples: \ensuremath{\mathbb{N}},
every idempotent monoid (\ensuremath{\mathbb{B}}, (\ensuremath{\mathbb{R}} \ensuremath{\cup}{} \{\ensuremath{-}\ensuremath{\infty}{}\}, max), (O(U), max)
of Remark 5.6), \ensuremath{\mathbb{R}}\ensuremath{\ge}{}0, and every submonoid of \ensuremath{\mathbb{N}}\ensuremath{^{r}}. Non-example:
\ensuremath{\mathbb{Z}}.

\textbf{Theorem 10.14 (conical weights).} If A and B are
conical, then for every non-basepoint g \ensuremath{\in}{} (X \ensuremath{\wedge}{} Y)(k\ensuremath{_{+}}) the
inclusion C\ensuremath{_{g}} \ensuremath{\to}{} G\ensuremath{_{g}} is a homotopy equivalence. Hence (X \ensuremath{\otimes}{}
Y)(k\ensuremath{_{+}}) \ensuremath{\simeq}{} Z\ensuremath{_{k}} \ensuremath{\vee}{} (\ensuremath{\coprod}{}\ensuremath{_{g\ensuremath{\neq}{}\ensuremath{\ast}{}}} BAut(g))\ensuremath{_{+}}.

\emph{Proof.} For o in a non-basepoint component let r(o) be
its restriction to the supports M\ensuremath{_{x}} = \{i : x\ensuremath{_{i}} \ensuremath{\neq}{} 0\} and
N\ensuremath{_{y}}, with the inclusion \ensuremath{\iota}{}\ensuremath{_{o}}: r(o) \ensuremath{\to}{} o. Then (r(o), \ensuremath{\iota}{}\ensuremath{_{o}}) is
terminal in the comma category i/o of the inclusion i of
G\ensuremath{_{k}}\ensuremath{^{nz}}: a morphism (\ensuremath{\alpha}{}, \ensuremath{\beta}{}): c \ensuremath{\to}{} o from a non-degenerate c lands
in M\ensuremath{_{x}} \ensuremath{\cup}{} \{\ensuremath{\ast}{}\}, because x\ensuremath{_{\ensuremath{\alpha}{}(i)}} is a sum of non-zero
elements and A is conical, and likewise for \ensuremath{\beta}{}; the
factorisation through \ensuremath{\iota}{}\ensuremath{_{o}} is unique since \ensuremath{\iota}{}\ensuremath{_{o}} is injective. So
i has a right adjoint r, Bi is an equivalence, and Theorem
10.13 finishes the proof. \ensuremath{\qedsymbol}{}

In the language of {[}CaC26{]} (see \S{}10.5), r is a
\emph{coreflection}: the non-degenerate model is a full
coreflective subcategory, the counit at o is the inclusion
\ensuremath{\iota}{}\ensuremath{_{o}} of its support, and the zero-weight rows and columns are
the ``branches'' that retract onto their roots. Theorem
10.14 covers X, Y \ensuremath{\subseteq}{} H\ensuremath{\mathbb{N}}, the tropical \ensuremath{\Gamma}{}-sets of Remark 5.6
and H\ensuremath{\mathbb{B}} \ensuremath{\wedge}{} H\ensuremath{\mathbb{B}}. It gives Proposition 10.3(3) the meaning
intended there: the derived smash is levelwise the nerve of
the groupoid of labelled normal forms, not merely a space
with the same homotopy cardinality.

\hypertarget{one-conical-factor-suffices}{%
\subsubsection{One conical factor
suffices}\label{one-conical-factor-suffices}}

The column side of the derived smash can be strictified by
co-Yoneda before any homotopy is taken. Then only the row
monoid has to be conical, and the coreflection of Theorem
10.14 runs on rows alone.

\textbf{Lemma 10.15 (strict-column model).} For a finite
pointed set T write Y(T) for the value of Y on T. Put W(m\ensuremath{_{+}})
:= Y(\ensuremath{\Gamma}{}(m\ensuremath{_{+}}, k\ensuremath{_{+}})), a contravariant functor of m\ensuremath{_{+}}: for \ensuremath{\alpha}{}: m\ensuremath{_{+}} \ensuremath{\to}{}
m\ensuremath{'}\ensuremath{_{+}} and Y \ensuremath{\subseteq}{} HB, an element w \ensuremath{\in}{} W(m\ensuremath{'}\ensuremath{_{+}}) is a B-valued function
on the non-constant colour patterns c\ensuremath{'}: m\ensuremath{'}\ensuremath{_{+}} \ensuremath{\to}{} k\ensuremath{_{+}}, and the
pullback is (\ensuremath{\alpha}{}\ensuremath{^{\ensuremath{\ast}{}}}w)(c) = \ensuremath{\Sigma}{} w(c\ensuremath{'}) over the c\ensuremath{'} with c\ensuremath{'}\ensuremath{\circ}{}\ensuremath{\alpha}{} =
c.~Let E\ensuremath{_{k}} be the category with objects (m\ensuremath{_{+}}, x, w), x \ensuremath{\in}{} X(m\ensuremath{_{+}})
and w \ensuremath{\in}{} W(m\ensuremath{_{+}}) both non-zero, plus basepoint objects, and
with morphisms the \ensuremath{\alpha}{}: m\ensuremath{_{+}} \ensuremath{\to}{} m\ensuremath{'}\ensuremath{_{+}} such that \ensuremath{\alpha}{}\ensuremath{\ast}{}x = x\ensuremath{'} and w =
\ensuremath{\alpha}{}\ensuremath{^{\ensuremath{\ast}{}}}w\ensuremath{'}. Then (X \ensuremath{\otimes}{} Y)(k\ensuremath{_{+}}) \ensuremath{\simeq}{} BE\ensuremath{_{k}} / B(basepoint objects), \ensuremath{\pi}{}\ensuremath{_{0}}
= (X \ensuremath{\wedge}{} Y)(k\ensuremath{_{+}}), and for each non-basepoint g the component of
BE\ensuremath{_{k}} over g is equivalent to BG\ensuremath{_{g}}.

\emph{Proof.} By Lemma 10.8, (X \ensuremath{\otimes}{} Y)(k\ensuremath{_{+}}) is the homotopy
coend of \ensuremath{\Gamma}{}(m\ensuremath{_{+}} \ensuremath{\wedge}{} n\ensuremath{_{+}}, k\ensuremath{_{+}}) against X(m\ensuremath{_{+}}) \ensuremath{\wedge}{} Y(n\ensuremath{_{+}}). Use \ensuremath{\Gamma}{}(m\ensuremath{_{+}} \ensuremath{\wedge}{}
n\ensuremath{_{+}}, k\ensuremath{_{+}}) \ensuremath{\cong}{} \ensuremath{\Gamma}{}(n\ensuremath{_{+}}, \ensuremath{\Gamma}{}(m\ensuremath{_{+}}, k\ensuremath{_{+}})) and Fubini. The inner homotopy
coend over n\ensuremath{_{+}} is a homotopy co-Yoneda against a
representable, hence Y(\ensuremath{\Gamma}{}(m\ensuremath{_{+}}, k\ensuremath{_{+}})) = W(m\ensuremath{_{+}}) (the relevant
comma category has a terminal object). The outer homotopy
coend of X against W is the two-sided bar construction B(W,
\ensuremath{\Gamma}{}, X), which is the nerve of E\ensuremath{_{k}} (a chain in E\ensuremath{_{k}} is determined
by its first x and its last w). Both identifications are
natural, so they match components. \ensuremath{\qedsymbol}{}

In graph language, an object of E\ensuremath{_{k}} is a set of weighted rows
together with its columns already reduced: columns with
equal patterns are merged and their weights added, and
columns whose total weight is 0 are gone. All the column
moves of Section 5, including the cancellations on the
column side, have been carried out strictly.

\textbf{Theorem 10.16 (one conical factor).} Suppose A is
conical and B is an arbitrary commutative monoid. Then for
every non-basepoint g \ensuremath{\in}{} (X \ensuremath{\wedge}{} Y)(k\ensuremath{_{+}}) the component of (X \ensuremath{\otimes}{}
Y)(k\ensuremath{_{+}}) at g is BAut(g), and (X \ensuremath{\otimes}{} Y)(k\ensuremath{_{+}}) \ensuremath{\simeq}{} Z\ensuremath{_{k}} \ensuremath{\vee}{} (\ensuremath{\coprod}{}\ensuremath{_{g\ensuremath{\neq}{}\ensuremath{\ast}{}}}
BAut(g))\ensuremath{_{+}}. The same holds with the roles of A and B
exchanged.

\emph{Proof.} Work in E\ensuremath{_{k}}. A row i of (x, w) is \emph{dead}
if c(i) = \ensuremath{\ast}{} for every c in the support of w.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Coreflection onto non-degenerate rows.} Let N\ensuremath{_{k}} \ensuremath{\subset}{} E\ensuremath{_{k}}
  be the full subcategory of non-basepoint objects with all
  row weights non-zero. For o = (m\ensuremath{_{+}}, x, w) let \ensuremath{\iota}{}: M\ensuremath{_{+}} \ensuremath{\to}{} m\ensuremath{_{+}} be
  the inclusion of the row support M = \{i : x\ensuremath{_{i}} \ensuremath{\neq}{} 0\} and
  r(o) = (M\ensuremath{_{+}}, x\textbar\ensuremath{_{M}}, \ensuremath{\iota}{}\ensuremath{^{\ensuremath{\ast}{}}}w). Then \ensuremath{\iota}{} is a morphism
  r(o) \ensuremath{\to}{} o, so r(o) is not a basepoint object when o lies
  over a non-basepoint g. If \ensuremath{\alpha}{}: c \ensuremath{\to}{} o with c \ensuremath{\in}{} N\ensuremath{_{k}}, then \ensuremath{\alpha}{}
  lands in M \ensuremath{\cup}{} \{\ensuremath{\ast}{}\} because A is conical, so \ensuremath{\alpha}{} = \ensuremath{\iota}{}\ensuremath{\circ}{}\ensuremath{\alpha}{}\ensuremath{_{r}}
  uniquely, and w\ensuremath{_{c}} = \ensuremath{\alpha}{}\ensuremath{^{\ensuremath{\ast}{}}}w = \ensuremath{\alpha}{}\ensuremath{_{r}}\ensuremath{^{\ensuremath{\ast}{}}}(\ensuremath{\iota}{}\ensuremath{^{\ensuremath{\ast}{}}}w), so \ensuremath{\alpha}{}\ensuremath{_{r}} is
  a morphism c \ensuremath{\to}{} r(o). Hence (r(o), \ensuremath{\iota}{}) is terminal in the
  comma category of the inclusion over o: N\ensuremath{_{k}} is coreflective
  in E\ensuremath{_{k}} and BN\ensuremath{_{k}} \ensuremath{\simeq}{} BE\ensuremath{_{k}} away from the basepoint.
\item
  \emph{No column cancellation along N\ensuremath{_{k}}.} A morphism \ensuremath{\alpha}{}: c \ensuremath{\to}{}
  e of N\ensuremath{_{k}} hits every row of e, because each row weight of e
  is non-zero and is the sum over its fibre. So c\ensuremath{'} \ensuremath{\mapsto}{} c\ensuremath{'}\ensuremath{\circ}{}\ensuremath{\alpha}{} is
  injective on the patterns of e, and (\ensuremath{\alpha}{}\ensuremath{^{\ensuremath{\ast}{}}}w)(c\ensuremath{'}\ensuremath{\circ}{}\ensuremath{\alpha}{}) =
  w(c\ensuremath{'}). In particular \ensuremath{\alpha}{}\ensuremath{^{\ensuremath{\ast}{}}} is injective and carries
  supports bijectively.
\item
  \emph{The lemmas of 10.10--10.12 on rows.} From step 2: if
  \ensuremath{\alpha}{}(i) = \ensuremath{\ast}{} then row i is dead; if \ensuremath{\alpha}{}(i) = \ensuremath{\alpha}{}(i\ensuremath{'}) then rows i
  and i\ensuremath{'} agree on the support of w\ensuremath{_{c}}; a dead row of c goes
  to a dead row of e or to \ensuremath{\ast}{}. Call g reduced if it has no
  dead rows and its rows are pairwise distinct on the
  support of w\ensuremath{_{g}}; this is the reduced graph of Theorem 5.3
  with columns = supp w\ensuremath{_{g}}. The proofs of Lemma 10.10,
  Proposition 10.11 and Proposition 10.12 then go through
  word for word, with ``\ensuremath{\beta}{} hits every column'' replaced by
  step 2. The column half of Aut(g) is recovered from the
  row half, because the columns of g are distinct patterns:
  Aut(g) \ensuremath{\cong}{} \{\ensuremath{\sigma}{} : \ensuremath{\xi}{}\ensuremath{\circ}{}\ensuremath{\sigma}{} = \ensuremath{\xi}{}, \ensuremath{\sigma}{}\ensuremath{^{\ensuremath{\ast}{}}}w\ensuremath{_{g}} = w\ensuremath{_{g}}\}.
\item
  Quillen's Theorem A as in Theorem 10.13 gives B(component
  of g in N\ensuremath{_{k}}) \ensuremath{\simeq}{} BAut(g), and step 1 transports this to E\ensuremath{_{k}},
  hence to G\ensuremath{_{g}} by Lemma 10.15. \ensuremath{\qedsymbol}{}
\end{enumerate}

In N\ensuremath{_{k}} there is not even a zigzag: every object maps directly
to its reduction (drop dead rows, then merge rows that agree
on supp w). Machine check: with \ensuremath{\mathbb{N}} rows and \ensuremath{\mathbb{Z}} columns at k =
1, 2 and up to 3 rows, the torsor property and End(g) =
Aut(g) hold on 3,\allowbreak{}072 objects, 123 of them with
\textbar Aut(g)\textbar{} \textgreater{} 1. Closure holds on
1,\allowbreak{}140 composable pairs, and the support restriction is a
coreflection on all 46,\allowbreak{}968 test pairs.

\emph{Example.} Transpose the object of Remark 10.17: rows
(1, 1) over \ensuremath{\mathbb{N}}, columns (1, \ensuremath{-}1, 1) over \ensuremath{\mathbb{Z}}, colours {[}{[}1,
1, 0{]}, {[}0, 0, 1{]}{]}. In E\ensuremath{_{1}} the two columns with
pattern (1, \ensuremath{\ast}{}) have total weight 0 and disappear, row 1
becomes dead, and collapsing it is a single morphism to g.
The obstruction of Remark 10.17 is therefore purely a
row-side phenomenon.

Theorem 10.16 covers H\ensuremath{\mathbb{Z}} \ensuremath{\otimes}{} H\ensuremath{\mathbb{N}}, H\ensuremath{\mathbb{Z}} \ensuremath{\otimes}{} H\ensuremath{\mathbb{B}} and \ensuremath{\|}H\ensuremath{\mathbb{Z}}\ensuremath{\|}\ensuremath{_{n}} \ensuremath{\otimes}{} H\ensuremath{_{\ensuremath{\vee}{}}}O(U)
for the tropical \ensuremath{\Gamma}{}-sets of Remark 5.6 and of the scaling
site (\S{}11\S{}10.5).

\textbf{Remark 10.17 (the remaining gap: both factors
non-conical).} For \ensuremath{\mathbb{Z}}-weights on both sides Theorem 10.13
still holds, but the inclusion C\ensuremath{_{g}} \ensuremath{\to}{} G\ensuremath{_{g}} need not be an
equivalence, and it fails already on \ensuremath{\pi}{}\ensuremath{_{0}} of the
non-degenerate model. Take k = 1, X = Y = H\ensuremath{\mathbb{Z}}, three rows and
two columns, colours f = {[}{[}1, 0{]}, {[}1, 0{]}, {[}0,
1{]}{]}, row weights x = (1, \ensuremath{-}1, 1) and column weights y =
(1, 1). This object o lies in G\ensuremath{_{1}}\ensuremath{^{nz}}. Merging rows 1 and 2
gives weight 0; deleting that row and the then-empty first
column reduces o to the one-cell graph g with weights (1,
1), so o \ensuremath{\in}{} G\ensuremath{_{g}}. But Hom(o, g) = \ensuremath{\varnothing}{} in G\ensuremath{_{1}}\ensuremath{^{nz}}: both columns of
o are live, so both map to the single column of g, and every
row of o would then need the pattern (1, 1). By Proposition
10.12, o \ensuremath{\notin}{} C\ensuremath{_{g}}. The same object in the strict-column model,
x = (1, \ensuremath{-}1, 1) with w = \{(1, 1, \ensuremath{\ast}{}): 1, (\ensuremath{\ast}{}, \ensuremath{\ast}{}, 1): 1\},
still has no morphism to g (checked). It reaches g only
through o \ensuremath{\to}{} o\ensuremath{_{1}} \ensuremath{\leftarrow}{} g, where o\ensuremath{_{1}} has a live row of weight 0.

\emph{Why the coreflection cannot simply be modified.} No
object of C\ensuremath{_{g}} maps to o. A map c \ensuremath{\to}{} o is onto the columns of
o, so the rows of c over rows 1 and 3 of o have different
patterns. A map c \ensuremath{\to}{} g sends all live rows of c to the single
row of g, so they would all have one pattern. So C\ensuremath{_{g}} is not
coreflective in G\ensuremath{_{g}}. Nor is any full subcategory D with
C\ensuremath{_{g}} \ensuremath{\subseteq}{} D \ensuremath{\subseteq}{} G\ensuremath{_{1}}\ensuremath{^{nz}} \ensuremath{\cap}{} G\ensuremath{_{g}} that contains o and has more than one
component: a coreflective subcategory of the connected G\ensuremath{_{g}}
is connected, since an adjunction is a homotopy equivalence.
Any core onto which G\ensuremath{_{g}} coreflects must contain live rows
of weight 0. In the language of {[}CaC26, Rem. 3.3{]} these
are branches that return to the core: the cancellation a +
(\ensuremath{-}a) = 0 plays the role of a retraction rs = id. What is
proved for \ensuremath{\mathbb{Z}} \ensuremath{\otimes}{} \ensuremath{\mathbb{Z}} is that BAut(g) \ensuremath{\simeq}{} BC\ensuremath{_{g}} \ensuremath{\to}{} BG\ensuremath{_{g}} lands in
the component of g. The open step is that this map is an
equivalence. The test data of Table 10.1 and of the isotropy
table in \S{}10.1 are consistent with it.

\textbf{Proposition 10.18 (reduction of \ensuremath{\mathbb{Z}} \ensuremath{\otimes}{} \ensuremath{\mathbb{Z}} to a
simplicial groupoid).} Let d: \ensuremath{\mathbb{N}}\ensuremath{^{2}} \ensuremath{\to}{} \ensuremath{\mathbb{Z}} be (p, q) \ensuremath{\mapsto}{} p \ensuremath{-} q and
A\ensuremath{_{r}} = \ensuremath{\mathbb{N}}\ensuremath{^{2}} \ensuremath{\times}{}\ensuremath{_{\ensuremath{\mathbb{Z}}}} \ensuremath{\cdots}{} \ensuremath{\times}{}\ensuremath{_{\ensuremath{\mathbb{Z}}}} \ensuremath{\mathbb{N}}\ensuremath{^{2}} (r + 1 factors), a conical
submonoid of \ensuremath{\mathbb{N}}\ensuremath{^{2(r+1)}}. For X \ensuremath{\subseteq}{} H\ensuremath{\mathbb{Z}} let \ensuremath{\tilde{X}}\ensuremath{_{r}} be the
(r+1)-fold fibre product of d\ensuremath{^{-1}}X \ensuremath{\subseteq}{} H\ensuremath{\mathbb{N}}\ensuremath{^{2}} over X, a sub-\ensuremath{\Gamma}{}-set
of HA\ensuremath{_{r}}. Then for every Y \ensuremath{\subseteq}{} H\ensuremath{\mathbb{Z}} and every k,

\[
(X\otimes Y)(k_+)\;\simeq\;\bigl|\,r\mapsto Z_k^{(r)}\vee\bigl(\textstyle\coprod_{g\in(\tilde X_r\wedge Y)(k_+)\setminus *}B\,\mathrm{Aut}(g)\bigr)_+\bigr| .
\]

The component at g \ensuremath{\in}{} (X \ensuremath{\wedge}{} Y)(k\ensuremath{_{+}}) is BAut(g) if and only if
the realisation of the simplicial groupoid r \ensuremath{\mapsto}{}
\ensuremath{\mathcal{G}}\ensuremath{_{r}}\ensuremath{^{(g)}}, of A\ensuremath{_{r}}-weighted reduced graphs lying over
g, is BAut(g).

\emph{Proof.} \ensuremath{\tilde{X}}\ensuremath{_{\textbullet{}}} is the \v{C}ech nerve of the levelwise
surjection d\ensuremath{^{-1}}X \ensuremath{\to}{} X. Levelwise, the realisation of the \v{C}ech
nerve of a surjection of sets is the disjoint union, over
the target, of the contractible nerves of the fibres, so
\textbar \ensuremath{\tilde{X}}\ensuremath{_{\textbullet{}}}\textbar{} \ensuremath{\simeq}{} X in \ensuremath{\Gamma}{}Ani. Day convolution
preserves colimits in each variable, so X \ensuremath{\otimes}{} Y \ensuremath{\simeq}{}
\textbar \ensuremath{\tilde{X}}\ensuremath{_{\textbullet{}}} \ensuremath{\otimes}{} Y\textbar. Each term is computed by Theorem
10.16, because A\ensuremath{_{r}} is conical. On \ensuremath{\pi}{}\ensuremath{_{0}} the discrete smash
also preserves colimits, so the realisation lies over (X \ensuremath{\wedge}{}
Y)(k\ensuremath{_{+}}). \ensuremath{\qedsymbol}{}

\textbf{Remark 10.19 (null-weighted rows).} The resolution
in Proposition 10.18 has a precise meaning in the language
of null elements. The first stage is d: A\ensuremath{_{1}} = \ensuremath{\mathbb{N}}\ensuremath{^{2}} \ensuremath{\to}{} \ensuremath{\mathbb{Z}}, (a, b)
\ensuremath{\mapsto}{} a \ensuremath{-} b. Its fibre over 0 is the diagonal \{(p, p)\}, and
the fibre over any x is a coset of the diagonal, a copy of
\ensuremath{\mathbb{N}}. Three facts follow.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{\ensuremath{\mathbb{N}}\ensuremath{^{2}} is the symmetrisation of \ensuremath{\mathbb{N}}.} With the twisted
  product (a\ensuremath{_{0}}, a\ensuremath{_{1}})(b\ensuremath{_{0}}, b\ensuremath{_{1}}) = (a\ensuremath{_{0}}b\ensuremath{_{0}} + a\ensuremath{_{1}}b\ensuremath{_{1}}, a\ensuremath{_{0}}b\ensuremath{_{1}} + a\ensuremath{_{1}}b\ensuremath{_{0}}), \ensuremath{\mathbb{N}}\ensuremath{^{2}}
  is exactly the doubling \^{A} of Akian--Gaubert--Rowen, and
  the swap (a, b) \ensuremath{\mapsto}{} (b, a) is a negation map in Rowen's
  sense. The fixed points of the swap are the diagonal
  elements (p, p) = p + (\ensuremath{-}p). These are Rowen's quasi-zeros
  p\ensuremath{^\circ}{} = p(\ensuremath{-})p, and they are what Connes--Consani call null
  elements in the symmetrised setting {[}CC17h{]}.
\item
  \emph{A row of weight (p, p) is a returning branch.} In a
  strict column over \ensuremath{\mathbb{Z}}, a row can carry +p into one target
  and \ensuremath{-}p into another, and the two cancel. Remark 10.17
  shows that these are exactly the rows on which the
  support-restriction coreflection fails. After lifting to
  \ensuremath{\mathbb{N}}\ensuremath{^{2}}, the same row has weight (p, p) \ensuremath{\neq}{} 0. It is not dead, so
  reduction keeps it, and A\ensuremath{_{1}} is conical because no non-zero
  pair sums to zero. Lifting to \ensuremath{\mathbb{N}}\ensuremath{^{2}} keeps the cancellation as
  data: the returning branches become null-weighted rows.
\item
  \emph{The \v{C}ech nerve is the nerve of the balance
  relation.} Jun--Mincheva--Rowen define b \ensuremath{\nabla}{} b\ensuremath{'} (b
  \emph{balances} b\ensuremath{'}) to mean that b(\ensuremath{-})b\ensuremath{'} is null {[}JMR{]}.
  In general \ensuremath{\nabla}{} is reflexive and symmetric but not transitive
  (Akian--Gaubert--Rowen axiomatise it that way; JMR prove
  transitivity only for bipotent systems of height 2). On \ensuremath{\mathbb{N}}\ensuremath{^{2}}
  with the swap as negation, b \ensuremath{\nabla}{} b\ensuremath{'} means (b\ensuremath{_{0}} + b\ensuremath{'}\ensuremath{_{1}}, b\ensuremath{_{1}} +
  b\ensuremath{'}\ensuremath{_{0}}) is diagonal, that is b\ensuremath{_{0}} \ensuremath{-} b\ensuremath{_{1}} = b\ensuremath{'}\ensuremath{_{0}} \ensuremath{-} b\ensuremath{'}\ensuremath{_{1}}, that is
  d(b) = d(b\ensuremath{'}). So on \ensuremath{\mathbb{N}}\ensuremath{^{2}} the balance relation is exactly the
  kernel pair of d: \ensuremath{\mathbb{N}}\ensuremath{^{2}} \ensuremath{\to}{} \ensuremath{\mathbb{Z}}. It is an equivalence relation,
  and A\ensuremath{_{2}} = \ensuremath{\mathbb{N}}\ensuremath{^{2}} \ensuremath{\times}{}\ensuremath{_{\ensuremath{\mathbb{Z}}}} \ensuremath{\mathbb{N}}\ensuremath{^{2}} is literally the graph of \ensuremath{\nabla}{}. More
  generally A\ensuremath{_{r}} is the set of r-tuples that pairwise
  balance, so the \v{C}ech nerve A\ensuremath{_{\textbullet{}}} is the nerve of the
  equivalence relation \ensuremath{\nabla}{}, and its fibres over \ensuremath{\mathbb{Z}} are the
  diagonal cosets. Their contractible nerves are what the
  proof of Proposition 10.18 uses. Only the additive
  structure enters: the twisted product of {[}AGR{]} plays
  no role in the \ensuremath{\Gamma}{}-set H(\ensuremath{\mathbb{N}}\ensuremath{^{2}}).
\end{enumerate}

So the objects on the two sides match, and part of the match
is now exact. Proved here: the \ensuremath{\mathbb{N}}\ensuremath{^{2}} lift is the {[}AGR{]}
doubling, its null elements are the diagonal, the balance
relation on it is the kernel pair of \ensuremath{\mathbb{N}}\ensuremath{^{2}} \ensuremath{\to}{} \ensuremath{\mathbb{Z}}, and the \v{C}ech
resolution of Proposition 10.18 is the nerve of that
relation. Still a dictionary: the identification of the
isotropy cofibre K of \S{}10.4 with ``what survives when null
rows are identified with zero''. Turning that into a theorem
means computing the realisation in Proposition 10.18 as a
bar construction for the symmetrised module, with the
systemic homology of {[}JMR{]} as coefficients. That is
recorded as a step under Problem 12 (\S{}11.2).

This converts the open step into a statement about one
explicit simplicial groupoid per g. In the A\ensuremath{_{r}}-world, rows
whose two halves cancel in \ensuremath{\mathbb{Z}} are live rows with a non-zero
weight (p, p). Those are exactly the returning branches of
Remark 10.17, now kept as honest simplices.

\textbf{Corollary 10.20 (Proposition 10.3(4), levelwise).}
If A or B is conical, the comparison q: (X \ensuremath{\otimes}{} Y)(k\ensuremath{_{+}}) \ensuremath{\to}{} (X \ensuremath{\wedge}{}
Y)(k\ensuremath{_{+}}) collapses each BAut(g) to the point g. On the
non-basepoint part its cofibre is \ensuremath{\bigvee}{}\ensuremath{_{g\ensuremath{\neq}{}\ensuremath{\ast}{}}} \ensuremath{\Sigma}{}BAut(g); it is
invisible in \ensuremath{\pi}{}\ensuremath{_{0}} and \ensuremath{\pi}{}\ensuremath{_{1}}, and its \ensuremath{\mathbb{F}}\ensuremath{_{p}}-homology is non-zero in
positive degrees exactly when p divides some
\textbar Aut(g)\textbar. For \ensuremath{\mathbb{Z}} \ensuremath{\otimes}{} \ensuremath{\mathbb{Z}} the same holds
conditionally on Remark 10.17, equivalently on Proposition
10.18.

\emph{Proof.} Theorems 10.14 and 10.16; the cofibre of BG\ensuremath{_{+}} \ensuremath{\to}{}
S\ensuremath{^{0}} is \ensuremath{\Sigma}{}BG (unreduced suspension), and the homology of a
finite group is as stated. \ensuremath{\qedsymbol}{}

\hypertarget{the-derived-side-of-problem-12}{%
\subsection{10.4 The derived side of Problem
12}\label{the-derived-side-of-problem-12}}

Problem 12 asks whether B\ensuremath{_{\ensuremath{\iota}{}}}(H\ensuremath{\mathbb{Z}} \ensuremath{\wedge}{}\ensuremath{_{S}} H\ensuremath{\mathbb{Z}}) is H\ensuremath{\mathbb{Z}} \ensuremath{\wedge}{} H\ensuremath{\mathbb{Z}}, with
\ensuremath{\wedge}{}\ensuremath{_{S}} the discrete smash. The derived smash has the classical
answer (Proposition 10.21), the specialised square is
already classical (Proposition 10.23), and the discrete
question is equivalent to B\ensuremath{_{\ensuremath{\iota}{}}} killing the isotropy cofibre
(Corollary 10.24). When one factor is tropical, that cofibre
is known exactly (Corollary 10.25).

We use three standard facts. (F1) Special \ensuremath{\Gamma}{}-anima are
equivalent to E\ensuremath{\infty}{}-spaces CMon(Ani) {[}Seg74; Lur, \S{}2.4.2{]}.
The inclusion has a left adjoint L\ensuremath{_{sp}}, symmetric monoidal
from Day convolution to the tensor product of E\ensuremath{\infty}{}-spaces
{[}GGN15, Thm 5.1, Rem. 5.6{]}. (F2) Group completion L:
CMon(Ani) \ensuremath{\to}{} CGrp(Ani) \ensuremath{\simeq}{} Sp\ensuremath{\ge}{}0 is symmetric monoidal and
restricts to the identity on grouplike objects {[}GGN15, Thm
5.1; Lur, \S{}5.2.6{]}. (F3) Segal's functor is the composite
B\ensuremath{_{\ensuremath{\iota}{}}} \ensuremath{\simeq}{} L \ensuremath{\circ}{} L\ensuremath{_{sp}} {[}Seg74; BF78, \S{}4{]}. All three functors
are left adjoints.

\textbf{Proposition 10.21 (the derived square).} For all
\ensuremath{\Gamma}{}-anima X, Y, B\ensuremath{_{\ensuremath{\iota}{}}}(X \ensuremath{\otimes}{} Y) \ensuremath{\simeq}{} B\ensuremath{_{\ensuremath{\iota}{}}}X \ensuremath{\wedge}{} B\ensuremath{_{\ensuremath{\iota}{}}}Y. In particular
B\ensuremath{_{\ensuremath{\iota}{}}}(H\ensuremath{\mathbb{Z}} \ensuremath{\otimes}{} H\ensuremath{\mathbb{Z}}) \ensuremath{\simeq}{} H\ensuremath{\mathbb{Z}} \ensuremath{\wedge}{} H\ensuremath{\mathbb{Z}}, with \ensuremath{\pi}{}\ensuremath{\ast}{} = H\ensuremath{\ast}{}(H\ensuremath{\mathbb{Z}}; \ensuremath{\mathbb{Z}}), finite and
non-zero in each positive degree; and B\ensuremath{_{\ensuremath{\iota}{}}}(\ensuremath{\|}H\ensuremath{\mathbb{Z}}\ensuremath{\|}\ensuremath{_{n}} \ensuremath{\otimes}{} \ensuremath{\|}H\ensuremath{\mathbb{Z}}\ensuremath{\|}\ensuremath{_{m}}) \ensuremath{\simeq}{}
B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}H\ensuremath{\mathbb{Z}}\ensuremath{\|}\ensuremath{_{n}} \ensuremath{\wedge}{} B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}H\ensuremath{\mathbb{Z}}\ensuremath{\|}\ensuremath{_{m}}, the derived column of Table 10.1.

\emph{Proof.} By (F1)--(F3), B\ensuremath{_{\ensuremath{\iota}{}}} is a composite of
symmetric monoidal functors. Model-categorically: if X\ensuremath{^{c}}
\ensuremath{\to}{} X is a cofibrant replacement {[}Lyd, Prop. 5.19{]}, the
assembly map X\ensuremath{^{c}}(S) \ensuremath{\wedge}{} Y\ensuremath{^{c}}(S) \ensuremath{\to}{} (X\ensuremath{^{c}} \ensuremath{\wedge}{} Y\ensuremath{^{c}})(S) is
a weak equivalence {[}Lyd, Thm 5.11{]}, X\ensuremath{^{c}} \ensuremath{\wedge}{} Y\ensuremath{^{c}}
computes the derived smash, and prolongation preserves weak
equivalences {[}BF78, \S{}\S{}4--5{]}. Finally B\ensuremath{_{\ensuremath{\iota}{}}}H\ensuremath{\mathbb{Z}} is the
classical Eilenberg--MacLane spectrum, because H\ensuremath{\mathbb{Z}} is special
and grouplike. \ensuremath{\qedsymbol}{}

\textbf{Lemma 10.22.} In CMon(Ani), if M and N are grouplike
then so is M \ensuremath{\otimes}{} N.

\emph{Proof.} CMon(Ani) is preadditive, so \ensuremath{\pi}{}\ensuremath{_{0}} of each
mapping space is a commutative monoid under pointwise
addition, and M is grouplike if and only if id\ensuremath{_{M}} has an
additive inverse \ensuremath{\iota}{}. The tensor product preserves colimits in
each variable and finite coproducts are biproducts, so \ensuremath{-} \ensuremath{\otimes}{}
id\ensuremath{_{N}} is additive on maps, and id\ensuremath{_{M\ensuremath{\otimes}{}N}} + \ensuremath{\iota}{} \ensuremath{\otimes}{} id\ensuremath{_{N}} =
(id\ensuremath{_{M}} + \ensuremath{\iota}{}) \ensuremath{\otimes}{} id\ensuremath{_{N}} = 0. \ensuremath{\qedsymbol}{}

\textbf{Proposition 10.23 (the specialised square is
classical).} L\ensuremath{_{sp}}(H\ensuremath{\mathbb{Z}} \ensuremath{\otimes}{} H\ensuremath{\mathbb{Z}}) \ensuremath{\simeq}{} \ensuremath{\mathbb{Z}} \ensuremath{\otimes}{}\ensuremath{_{CMon}} \ensuremath{\mathbb{Z}} \ensuremath{\simeq}{} \ensuremath{\Omega}{}\ensuremath{^{\ensuremath{\infty}{}}}(H\ensuremath{\mathbb{Z}} \ensuremath{\wedge}{} H\ensuremath{\mathbb{Z}}).
In particular, after specialisation the levelwise isotropy
BAut(g) of \S{}10.3 is gone: the components are indexed by \ensuremath{\pi}{}\ensuremath{_{0}} =
\ensuremath{\mathbb{Z}}, not by reduced graphs.

\emph{Proof.} H\ensuremath{\mathbb{Z}} is special, so L\ensuremath{_{sp}} H\ensuremath{\mathbb{Z}} is the discrete
E\ensuremath{\infty}{}-space \ensuremath{\mathbb{Z}}, and L\ensuremath{_{sp}}(H\ensuremath{\mathbb{Z}} \ensuremath{\otimes}{} H\ensuremath{\mathbb{Z}}) \ensuremath{\simeq}{} \ensuremath{\mathbb{Z}} \ensuremath{\otimes}{}\ensuremath{_{CMon}} \ensuremath{\mathbb{Z}} by (F1). This
is grouplike by Lemma 10.22, so by (F2) it equals its group
completion H\ensuremath{\mathbb{Z}} \ensuremath{\wedge}{} H\ensuremath{\mathbb{Z}}, with \ensuremath{\pi}{}\ensuremath{_{0}} = \ensuremath{\mathbb{Z}} \ensuremath{\otimes}{} \ensuremath{\mathbb{Z}} = \ensuremath{\mathbb{Z}}. \ensuremath{\qedsymbol}{}

\textbf{Corollary 10.24 (reformulation of Problem 12).} Let
K be the levelwise cofibre of q: H\ensuremath{\mathbb{Z}} \ensuremath{\otimes}{} H\ensuremath{\mathbb{Z}} \ensuremath{\to}{} H\ensuremath{\mathbb{Z}} \ensuremath{\wedge}{}\ensuremath{_{S}} H\ensuremath{\mathbb{Z}}. Then
B\ensuremath{_{\ensuremath{\iota}{}}}(q): H\ensuremath{\mathbb{Z}} \ensuremath{\wedge}{} H\ensuremath{\mathbb{Z}} \ensuremath{\to}{} B\ensuremath{_{\ensuremath{\iota}{}}}(H\ensuremath{\mathbb{Z}} \ensuremath{\wedge}{}\ensuremath{_{S}} H\ensuremath{\mathbb{Z}}) is an equivalence if and
only if B\ensuremath{_{\ensuremath{\iota}{}}}K \ensuremath{\simeq}{} 0. Granting Remark 10.17 (equivalently
Proposition 10.18), K(k\ensuremath{_{+}}) is the basepoint term Z\ensuremath{_{k}} together
with \ensuremath{\bigvee}{} \ensuremath{\Sigma}{}BAut(g) over g \ensuremath{\neq}{} \ensuremath{\ast}{}. Each BAut(g) is rationally
trivial, so B\ensuremath{_{\ensuremath{\iota}{}}}K \ensuremath{\otimes}{} \ensuremath{\mathbb{Q}} = 0, consistent with \S{}10.2.

\emph{Proof.} B\ensuremath{_{\ensuremath{\iota}{}}} is a left adjoint, hence preserves
cofibre sequences, and B\ensuremath{_{\ensuremath{\iota}{}}}(H\ensuremath{\mathbb{Z}} \ensuremath{\otimes}{} H\ensuremath{\mathbb{Z}}) \ensuremath{\simeq}{} H\ensuremath{\mathbb{Z}} \ensuremath{\wedge}{} H\ensuremath{\mathbb{Z}} by
Proposition 10.21. The description of K is Corollary 10.20,
and rational triviality holds because the groups are finite.
\ensuremath{\qedsymbol}{}

\textbf{Corollary 10.25 (the tropical square is pure
isotropy).} Let M be an idempotent commutative monoid, such
as (O(U), max) of Remark 5.6 or the structure sheaf of the
scaling site, and let X \ensuremath{\subseteq}{} H\ensuremath{\mathbb{Z}} be any sub-\ensuremath{\Gamma}{}-set, such as a
ball \ensuremath{\|}H\ensuremath{\mathbb{Z}}\ensuremath{\|}\ensuremath{_{n}}. Then B\ensuremath{_{\ensuremath{\iota}{}}}(X \ensuremath{\otimes}{} HM) \ensuremath{\simeq}{} \ensuremath{\ast}{}, and

\[
B_\iota\bigl(X\wedge_S HM\bigr)\;\simeq\;B_\iota K_M,\qquad K_M(k_+)\;=\;Z_k\,\vee\,\bigvee_{g\neq *}\Sigma B\,\mathrm{Aut}(g),
\]

unconditionally, with g running over the reduced graphs with
\ensuremath{\mathbb{Z}} row weights in X and M column weights.

\emph{Proof.} The argument has three steps.

\emph{Step 1: B\ensuremath{_{\ensuremath{\iota}{}}}HM \ensuremath{\simeq}{} \ensuremath{\ast}{}.} HM(k\ensuremath{_{+}}) = M\ensuremath{^{k}} with the Segal
maps HM(k\ensuremath{_{+}}) \ensuremath{\to}{} HM(1\ensuremath{_{+}})\ensuremath{^{k}} the identity, so HM is special.
For a special \ensuremath{\Gamma}{}-space Segal's theorem identifies
\ensuremath{\Omega}{}\ensuremath{^{\ensuremath{\infty}{}}}B\ensuremath{_{\ensuremath{\iota}{}}}HM with the group completion \ensuremath{\Omega}{}B(HM(1\ensuremath{_{+}})) = \ensuremath{\Omega}{}BM of
the discrete commutative monoid M. M is commutative, so the
group completion theorem applies and gives H\ensuremath{_{\ensuremath{\ast}{}}}(\ensuremath{\Omega}{}BM) \ensuremath{\cong}{}
H\ensuremath{_{\ensuremath{\ast}{}}}(M){[}\ensuremath{\pi}{}\ensuremath{_{0}}M\ensuremath{^{-1}}{]} = \ensuremath{\mathbb{Z}}{[}M{]}{[}M\ensuremath{^{-1}}{]}, concentrated in
degree 0. Idempotence gives {[}m{]}\ensuremath{^{2}} = {[}m{]} in \ensuremath{\mathbb{Z}}{[}M{]},
so once {[}m{]} is inverted, {[}m{]} = 1 for every m. Hence
\ensuremath{\mathbb{Z}}{[}M{]}{[}M\ensuremath{^{-1}}{]} = \ensuremath{\mathbb{Z}}. So \ensuremath{\Omega}{}BM is path-connected with the
integral homology of a point. A loop space is a simple
space, so by the Hurewicz theorem (applied inductively, all
homotopy groups acting trivially) its homotopy groups vanish
and \ensuremath{\Omega}{}BM \ensuremath{\simeq}{} \ensuremath{\ast}{}. B\ensuremath{_{\ensuremath{\iota}{}}}HM is a connective spectrum whose infinite
loop space is contractible, so all its homotopy groups
vanish and B\ensuremath{_{\ensuremath{\iota}{}}}HM \ensuremath{\simeq}{} \ensuremath{\ast}{}.

\emph{Step 2: the derived smash.} By Proposition 10.21,
B\ensuremath{_{\ensuremath{\iota}{}}}(X \ensuremath{\otimes}{} HM) \ensuremath{\simeq}{} B\ensuremath{_{\ensuremath{\iota}{}}}X \ensuremath{\wedge}{} B\ensuremath{_{\ensuremath{\iota}{}}}HM \ensuremath{\simeq}{} B\ensuremath{_{\ensuremath{\iota}{}}}X \ensuremath{\wedge}{} \ensuremath{\ast}{} \ensuremath{\simeq}{} \ensuremath{\ast}{}.

\emph{Step 3: the discrete smash.} M is idempotent, and if m
+ m\ensuremath{'} = 0 then m = m + (m + m\ensuremath{'}) = (m + m) + m\ensuremath{'} = m + m\ensuremath{'} = 0,
and likewise m\ensuremath{'} = 0. So M is conical. Theorem 10.16, with
the roles of the factors exchanged, and Corollary 10.20 then
identify the levelwise cofibre K\ensuremath{_{M}} of X \ensuremath{\otimes}{} HM \ensuremath{\to}{} X \ensuremath{\wedge}{}\ensuremath{_{S}} HM as
the wedge of the \ensuremath{\Sigma}{}BAut(g) displayed above. B\ensuremath{_{\ensuremath{\iota}{}}} preserves
cofibre sequences, so B\ensuremath{_{\ensuremath{\iota}{}}}(X \ensuremath{\wedge}{}\ensuremath{_{S}} HM) \ensuremath{\simeq}{} B\ensuremath{_{\ensuremath{\iota}{}}}K\ensuremath{_{M}} by Step 2.
\ensuremath{\qedsymbol}{}

Step 1 also shows that the null elements of M are invisible
in stable homotopy: every element becomes the unit after
group completion. Any repair of \v{C}ech H\ensuremath{^{1}} on the scaling site
that uses null elements must therefore use unstable
\ensuremath{\Gamma}{}-spaces.

So for a group-like factor against an idempotent one, the
whole stable homotopy of the discrete smash is carried by
the homotopical symmetry factors of Proposition 10.3, and by
the basepoint term Z\ensuremath{_{k}}. Although there are no non-trivial
\ensuremath{\Gamma}{}-maps between these factors, their smash product exists,
and it is a clean test case for the isotropy mechanism of
Problem 12: the \ensuremath{\mathbb{Z}} \ensuremath{\otimes}{} \ensuremath{\mathbb{Z}} caveat does not arise.

\textbf{Status of Problem 12.} The derived side is settled
(Proposition 10.21), and the specialised side is classical
(Proposition 10.23). The discrete side is open; by Corollary
10.24 it is exactly whether B\ensuremath{_{\ensuremath{\iota}{}}} kills the isotropy cofibre,
the mechanism of Conjecture 10.4. The \ensuremath{\mathbb{F}}\ensuremath{_{2}} gaps of Table 10.1
measure the part of B\ensuremath{_{\ensuremath{\iota}{}}}K visible on the finite pieces.
Lydakis's criterion {[}Lyd, Thms 5.11--5.12{]} does not
apply directly, since H\ensuremath{\mathbb{Z}} is not cofibrant: (1, 1) \ensuremath{\in}{} H\ensuremath{\mathbb{Z}}(2\ensuremath{_{+}})
is fixed by the swap and does not come from level 1. The
levelwise description of K is unconditional whenever one
factor is conical (Corollaries 10.20 and 10.25), and for \ensuremath{\mathbb{Z}} \ensuremath{\otimes}{}
\ensuremath{\mathbb{Z}} it rests on Proposition 10.18.

\hypertarget{coreflections-and-returning-branches}{%
\subsection{10.5 Coreflections and returning
branches}\label{coreflections-and-returning-branches}}

\textbf{What {[}CaC26{]} contributes.} Carcac\'\i{}a-Campos
proves that for a functor X on a small category C, the
category of elements \ensuremath{\int}{}X is a full coreflective subcategory
of the translation category of the free Mon(C)-set \ensuremath{\iota}{}\ensuremath{_{!}}X \ensuremath{\cong}{} \ensuremath{\coprod}{}
W\ensuremath{_{c}} \ensuremath{\times}{} X(c). Hence B\ensuremath{\int}{}X \ensuremath{\simeq}{} \ensuremath{\iota}{}\ensuremath{_{!}}X//Mon(C): the extra branches
are homotopically invisible {[}CaC26, Thm 3.1{]}. Theorems
10.14 and 10.16 are coreflection theorems of exactly this
shape. The core is the non-degenerate model, the branches
are rows of weight 0, and the counit is the inclusion of the
support, as their counit w: {[}1, x{]} \ensuremath{\to}{} {[}w, x{]} is the
inclusion of a root into its branch. Three further points
carry over.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Returning branches.} Their theorem survives
  retractions rs = id because normal forms factor uniquely
  {[}CaC26, Lemma 2.3{]}. For \ensuremath{\mathbb{Z}} \ensuremath{\otimes}{} \ensuremath{\mathbb{Z}} the analogue of unique
  factorisation fails exactly through a + (\ensuremath{-}a) = 0 (Remark
  10.17). Proposition 10.18 restores a free situation by
  resolving \ensuremath{\mathbb{Z}} with the conical monoids A\ensuremath{_{r}}.
\item
  \emph{Pushouts along objects.} Their Lemma 4.7 computes
  the classifying space of the translation category of an
  arbitrary action, when no coreflection exists, as a
  homotopy pushout. It obtains this from a Conduch\'e pullback
  and Hurwitz's amalgamation theorem. That is a candidate
  tool for the simplicial groupoid of Proposition 10.18.
\item
  \emph{Identifying versus splitting.} Their obstruction is
  the price of identifying objects: H\ensuremath{^{1}}(BMon(C)) \ensuremath{\neq}{} 0 gives
  one circle per identified object. Here the discrete smash
  identifies, keeping only \ensuremath{\pi}{}\ensuremath{_{0}}, while the derived smash keeps
  the groupoid, and the isotropy cofibre K is the price.
  Problem 12 asks whether stabilisation pays that price
  back. For the tropical case, Corollary 10.25 says it does
  exactly when B\ensuremath{_{\ensuremath{\iota}{}}}K\ensuremath{_{M}} \ensuremath{\simeq}{} \ensuremath{\ast}{}.
\end{enumerate}

\hypertarget{tools-for-isotropy}{%
\subsection{10.6 Tools for
isotropy}\label{tools-for-isotropy}}

The isotropy of reduced bipartite graphs is studied, under
other names, in the moduli of tropical curves. Four tools
transfer directly.

\begin{itemize}
\tightlist
\item
  \emph{Symmetric \ensuremath{\Delta}{}-complexes} (Chan--Galatius--Payne).
  These are presheaves on the category of finite sets and
  injections. With coefficients R in which all stabiliser
  orders are invertible, their homology is computed by the
  cellular chains C\ensuremath{_{p}} = R\ensuremath{^{sgn}} \ensuremath{\otimes}{}\ensuremath{_{R\ensuremath{\mathfrak{S}}_{p+1}}} RX\ensuremath{_{p}}. A
  cell whose stabiliser contains an element acting by an odd
  permutation of its vertices therefore contributes zero
  rationally. Whether this accounts for the isotropy
  vanishing seen in \S{}4.4 has not been checked.
\item
  \emph{The ACP spectral sequence} (Allcock--Corey--Payne).
  E\ensuremath{_{1}}\ensuremath{^{p,q}} = \ensuremath{\oplus}{} \ensuremath{\tilde{H}}\ensuremath{_{p+q\ensuremath{-}1}}(S\ensuremath{^{p\ensuremath{-}1}}/G\ensuremath{_{i}}; A), summed
  over cells with stabiliser G\ensuremath{_{i}}. If a stabiliser contains a
  reflection, S\ensuremath{^{n\ensuremath{-}1}}/H is contractible and the cell
  drops out integrally, not just rationally. Their example
  of 3-torsion in H\ensuremath{_{5}} of \ensuremath{\Delta}{}\ensuremath{_{4}} is the model for the p-torsion
  conjecture of \S{}4.4.
\item
  \emph{Leinster's Euler characteristic.} For a finite
  category the conditions ``every idempotent is an
  identity'', ``every endomorphism is an automorphism'' (EI)
  and ``every circuit consists of isomorphisms'' are
  equivalent. For a finite skeletal such category, the
  M\"obius function is \ensuremath{\mu}{}(a, b) = \ensuremath{\Sigma}{} (\ensuremath{-}1)\ensuremath{^{n}} /
  \textbar Aut(a\ensuremath{_{0}})\textbar{} \ensuremath{\cdots}{} \textbar Aut(a\ensuremath{_{n}})\textbar{}
  over paths with a\ensuremath{_{0}}, \ldots, a\ensuremath{_{n}} distinct. For a finite
  groupoid \ensuremath{\chi}{} = \ensuremath{\Sigma}{} 1/\textbar G\ensuremath{_{i}}\textbar, the Baez--Dolan
  cardinality. Two cautions. First, \ensuremath{\chi}{} of the category equals
  \ensuremath{\chi}{} of its classifying space only when there are no
  non-identity endomorphisms at all. With automorphisms
  present it is the orbifold number, and Brown's formula
  below is the bridge to the ordinary one. Second, the EI
  hypothesis for the reduced-graph category is
  machine-checked, not proved: End = Aut on 3072 reduced
  objects with conical rows. For \ensuremath{\mathbb{Z}} rows it is open, because
  of the returning branches of Remark 10.17.
\item
  \emph{Brown's formula and Bini--Harer.} e(K) = \ensuremath{\Sigma}{}
  \ensuremath{\chi}{}(Z\ensuremath{_{K}}(\ensuremath{\sigma}{})) over conjugacy classes of finite-order elements
  relates the orbifold and ordinary Euler characteristics.
  It converts the Leinster number into a prediction for the
  ordinary Euler characteristic of B\ensuremath{_{\ensuremath{\iota}{}}}K.
\end{itemize}

\emph{Reflections, and where they occur for us.} ACP's lemma
{[}ACP, Prop. on quotients with reflections{]} says: if a
finite H \textless{} O(n) contains a reflection, then
S\ensuremath{^{n\ensuremath{-}1}}/H is contractible. The proof takes the
reflection subgroup K, which is normal, identifies \ensuremath{\mathbb{R}}\ensuremath{^{n}}/K with
a chamber C, and contracts S\ensuremath{^{n\ensuremath{-}1}} \ensuremath{\cap}{} C equivariantly to
an H\ensuremath{_{C}}-fixed interior point. For them, swapping two
parallel edges is a reflection. For us, the cells carry the
S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}} action on L \ensuremath{\times}{} R weight matrices. A pair (\ensuremath{\sigma}{}, \ensuremath{\tau}{})
acts by permuting the L\ensuremath{\cdot}{}R entries, and a permutation matrix
is a reflection exactly when the permutation is a single
transposition. If \ensuremath{\sigma}{} moves a rows and \ensuremath{\tau}{} moves b columns, the
number of moved entries is aR + bL \ensuremath{-} ab. A row transposition
alone moves 2R entries and a column transposition alone
moves 2L; with both non-trivial, more than 2 entries move.
So reflections occur only when L = 1 or R = 1. Reduced
graphs with two equal rows do not exist, since reduction
merges them. So the ACP shortcut applies only to the one-row
and one-column strata. The (4, 4) case needs the full E\ensuremath{_{1}}
page. This is also exactly where the strict and homotopy
quotients part ways: S\ensuremath{^{n\ensuremath{-}1}}/H is contractible while
S\ensuremath{^{n\ensuremath{-}1}}\ensuremath{_{hH}} is not, which is the cofibre lemma of
draft F in miniature.

Three further sources fit the same pattern.

\begin{itemize}
\tightlist
\item
  \emph{Matrix integrals} {[}Mul98{]}. The log of a
  Hermitian matrix integral is a sum over connected ribbon
  graphs weighted by 1/\textbar Aut \ensuremath{\Gamma}{}\textbar. For the
  Penner potential, the sum is evaluated in closed form
  through \ensuremath{\zeta}{}(1 \ensuremath{-} 2g), which recovers Harer--Zagier. Our
  matrix integral of \S{}8 has the same shape, with bipartite
  reduced graphs in place of ribbon graphs. An
  orthogonal-polynomial evaluation like Penner's is the
  route to a closed form for its groupoid cardinality.
\item
  \emph{Gauss--Bonnet} {[}GLN23{]}. \ensuremath{\chi}{}(M\ensuremath{_{g,n}}) = \ensuremath{\int}{} c\ensuremath{_{top}}
  of the log cotangent bundle, and that Chern class is the
  \ensuremath{\Omega}{}-class \ensuremath{\Omega}{}(1, \ensuremath{-}1; 0). Its stable-graph expansion again
  carries weights 1/\textbar Aut \ensuremath{\Gamma}{}\textbar. This gives an
  intersection-theoretic counterpart of the Leinster and
  Brown computations. The recursion \ensuremath{\chi}{}\ensuremath{_{g,n+1}} = \ensuremath{-}(2g \ensuremath{-} 2
  + n)\ensuremath{\chi}{}\ensuremath{_{g,n}} comes from pushing forward along the
  forgetful map. An analogue for adding a column to a
  reduced graph would give a recursion in L for the Leinster
  numbers of the (L, R) isotropy groupoids.
\item
  \emph{Wonderful models} {[}Fei05, after
  Feichtner--Kozlov{]}. For a finite group acting on a
  manifold, the De Concini--Procesi model of the induced
  stratification abelianises the action, and every
  stabiliser becomes an elementary abelian 2-group. Applied
  to the S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}} action on the space of weight matrices,
  this would replace the isotropy groups Aut(g) by
  elementary abelian 2-groups. That leaves only the
  2-primary part of Conjecture 10.4, at the cost of a
  blow-up whose combinatorics is a nested-set complex.
\end{itemize}

\textbf{Orbigraphs.} The name covers two unrelated
constructions, and both bear on isotropy.

\begin{itemize}
\tightlist
\item
  \emph{Orbigraphs as discrete orbifolds} {[}DGMOSS19{]}. A
  k-orbigraph is a finite weighted directed graph whose
  adjacency matrix has non-negative integer entries, row
  sums k, and A\ensuremath{_{ij}} \textgreater{} 0 iff A\ensuremath{_{ji}} \textgreater{} 0.
  The quotient of a k-regular graph by an equitable
  partition is one. A vertex is \emph{singular} if some
  outgoing edge has weight \textgreater{} 1, the analogue of
  a cone point. An orbigraph is \emph{good} (a quotient of a
  regular graph) iff it satisfies the balanced cycle
  condition, which is Kolmogorov's criterion for
  reversibility of the random walk. For a quotient by an
  equitable partition the stationary distribution is \ensuremath{\pi}{}\ensuremath{_{i}} =
  \textbar V\ensuremath{_{i}}\textbar/N. For a group quotient
  \textbar V\ensuremath{_{i}}\textbar{} is an orbit size, so \ensuremath{\pi}{}\ensuremath{_{i}} is
  proportional to 1/\textbar Stab\textbar: the stationary
  measure is the Baez--Dolan groupoid weight. The spectrum
  bounds the number s of singular vertices: (\ensuremath{\Sigma}{}\ensuremath{\lambda}{}\ensuremath{_{i}}\ensuremath{^{2}} \ensuremath{-} nk)/(k\ensuremath{^{2}}
  \ensuremath{-} k) \ensuremath{\le}{} s \ensuremath{\le}{} \ensuremath{\Sigma}{}\ensuremath{\lambda}{}\ensuremath{_{i}}\ensuremath{^{2}} \ensuremath{-} nk. The spectrum of a quotient is
  contained in that of any cover. For us this gives a cheap
  linear-algebra detector of isotropy in a strict quotient,
  without computing homology, and it identifies the
  1/\textbar Aut g\textbar{} weights of Theorem 10.5 as the
  stationary measure of a reversible walk.
\item
  \emph{Orbigraphs as quotients G/\ensuremath{\tau}{}} {[}CFGP{]}. For a
  stable graph G and \ensuremath{\tau}{} \ensuremath{\in}{} Aut(G), the quotient X = G/\ensuremath{\langle}{}\ensuremath{\tau}{}\ensuremath{\rangle}{}
  (after subdividing reversed edges) carries f: V(X) \ensuremath{\sqcup}{} E(X)
  \ensuremath{\to}{} \ensuremath{\mathbb{Z}}\ensuremath{_{\textgreater0}}, the orbit sizes, with f(vertex)
  dividing f(incident edge). This is used to prove Zagier's
  conjecture for the S\ensuremath{_{n}}-equivariant top-weight Euler
  characteristic of M\ensuremath{_{g,n}}. The method has four steps.

  \begin{enumerate}
  \def\labelenumi{\arabic{enumi}.}
  \tightlist
  \item
    Write the contribution of G as a sum over automorphisms:
    z\ensuremath{_{G}} = (\ensuremath{-}1)\ensuremath{^{\textbar E\textbar}} \ensuremath{\Sigma}{}\ensuremath{_{\ensuremath{\tau}{}}} sgn(\ensuremath{\tau}{}\ensuremath{_{E}})
    P(\ensuremath{\tau}{}\ensuremath{_{V}})P(\ensuremath{\tau}{}\ensuremath{_{E}})/P(\ensuremath{\tau}{}\ensuremath{_{H}}), with P a product of power sums
    over the cycle type.
  \item
    Regroup the pairs (G, \ensuremath{\tau}{}) by their orbigraph, using
    push-forward of orbisums along functors of groupoids:
    (F\ensuremath{_{*}}f)({[}h{]}) = \textbar Aut h\textbar{} \ensuremath{\Sigma}{}
    f(g\ensuremath{_{i}})/\textbar Aut g\ensuremath{_{i}}\textbar, functorial in F.
  \item
    Cancel every orbigraph admitting an \emph{exhalation} or
    \emph{inhalation} (collapsing or creating an edge under
    an orbit-size condition), leaving static reduced
    orbigraphs.
  \item
    Evaluate the survivors by an orbifold
    Euler-characteristic count. Their appendix proves \ensuremath{\Sigma}{}
    (\ensuremath{-}1)\ensuremath{^{\textbar E\textbar}}/\textbar Aut G\textbar{}
    = (2 \ensuremath{-} g \ensuremath{-} n)\ensuremath{\cdot}{}(same for n \ensuremath{-} 1) by rigidifying (orienting
    and ordering edges, dividing by 2\ensuremath{^{i}} i!) and
    forgetting a marked point.
  \end{enumerate}
\end{itemize}

\textbf{What transfers.} As Corollary 10.24 records
(granting Proposition 10.18 for \ensuremath{\mathbb{Z}} \ensuremath{\otimes}{} \ensuremath{\mathbb{Z}}), B\ensuremath{_{\ensuremath{\iota}{}}}K \ensuremath{\otimes}{} \ensuremath{\mathbb{Q}} = 0
because each BAut(g) is rationally a point. So isotropy is a
purely torsion phenomenon. The CFGP calculus works
rationally and equivariantly, so it does not see K itself.
What it computes exactly is the S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}-equivariant
rational Euler characteristic of the discrete pieces: it is
the generating-function form of Theorems 7.6 and 7.11, and
the natural engine for an equivariant refinement of Theorem
10.5. Define bipartite orbigraphs as quotients (g, \ensuremath{\tau}{}) \ensuremath{\mapsto}{}
g/\ensuremath{\langle}{}\ensuremath{\tau}{}\ensuremath{\rangle}{} for \ensuremath{\tau}{} \ensuremath{\in}{} Aut(g) \ensuremath{\subset}{} S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}, with f recording orbit
sizes on rows, columns and edges. Then form the S\ensuremath{_{L}} \ensuremath{\times}{}
S\ensuremath{_{R}}-equivariant generating function \ensuremath{\Sigma}{}\ensuremath{_{g}} (1/\textbar Aut
g\textbar) \ensuremath{\Sigma}{}\ensuremath{_{\ensuremath{\tau}{}}} sgn(\ensuremath{\tau}{}\ensuremath{_{edges}})
P(\ensuremath{\tau}{}\ensuremath{_{rows}})P(\ensuremath{\tau}{}\ensuremath{_{cols}})/P(\ensuremath{\tau}{}\ensuremath{_{edges}}). The program:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Prove the analogue of their \S{}3 proposition for the bar
  construction of \S{}4 (contribution as a sum over
  automorphisms).
\item
  Find the bipartite analogue of exhalation. The candidate
  is merging a row with a column-equivalent row, which
  reduction already forbids, so many cancellations may be
  automatic.
\item
  Compute the surviving static terms and compare with the
  levelwise vanishing of Theorem 10.5.
\end{enumerate}

The torsion statement itself still needs the integral tools
of the previous paragraphs (ACP, wonderful models).

\hypertarget{bipartite-orbigraphs}{%
\subsection{10.7 Bipartite
orbigraphs}\label{bipartite-orbigraphs}}

\textbf{Definition.} Let g be a reduced graph on L rows and
R columns and \ensuremath{\tau}{} = (\ensuremath{\alpha}{}, \ensuremath{\beta}{}) \ensuremath{\in}{} Aut(g) \ensuremath{\subset}{} S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}. The
\emph{bipartite orbigraph} g/\ensuremath{\langle}{}\ensuremath{\tau}{}\ensuremath{\rangle}{} records:

\begin{itemize}
\tightlist
\item
  the \ensuremath{\alpha}{}-cycles on rows, with sizes a\ensuremath{_{r}}, and the \ensuremath{\beta}{}-cycles on
  columns, with sizes b\ensuremath{_{c}};
\item
  for each pair (r, c), its gcd(a\ensuremath{_{r}}, b\ensuremath{_{c}}) cell orbits of
  size lcm(a\ensuremath{_{r}}, b\ensuremath{_{c}}), indexed by offsets in \ensuremath{\mathbb{Z}}/gcd(a\ensuremath{_{r}},
  b\ensuremath{_{c}}), each with a colour in \{0, \ldots, k\};
\item
  a weight x\ensuremath{_{r}} \ensuremath{\neq}{} 0 on each row cycle, entering the mass as
  a\ensuremath{_{r}}\textbar x\ensuremath{_{r}}\textbar, and likewise for columns.
\end{itemize}

Isomorphisms rechoose base points, which shifts the offsets.
The map (g, \ensuremath{\tau}{}) \ensuremath{\mapsto}{} g/\ensuremath{\langle}{}\ensuremath{\tau}{}\ensuremath{\rangle}{} is a functor \ensuremath{\mathcal{O}} from the inertia
groupoid Fun(\ensuremath{\mathbb{Z}}, \ensuremath{\mathcal{G}}\ensuremath{_{k}}) to orbigraphs. As in {[}CFGP{]},
push-forward of orbisums gives O\ensuremath{_{k}} = \ensuremath{\int}{}\ensuremath{_{Fun(\ensuremath{\mathbb{Z}}, \ensuremath{\mathcal{G}}_k)}} 1
(Burnside) and G\ensuremath{_{k}} = the identity part. Hence

\ensuremath{\delta}{}\ensuremath{_{k}} = \ensuremath{\Sigma}{}\ensuremath{_{g}} (1/\textbar Aut g\textbar) \#\{\ensuremath{\tau}{} \ensuremath{\neq}{} 1\}, and its
refinement by type \ensuremath{\delta}{}\ensuremath{_{k}}\ensuremath{^{(\ensuremath{\lambda}{},\ensuremath{\mu}{})}} = \ensuremath{\Sigma}{}\ensuremath{_{L,R}} (1/L!R!)
\ensuremath{\Sigma}{}\ensuremath{_{(\ensuremath{\alpha}{},\ensuremath{\beta}{}) of cycle type (\ensuremath{\lambda}{},\ensuremath{\mu}{})}} Fix\ensuremath{_{k}}(\ensuremath{\alpha}{}, \ensuremath{\beta}{}).

The lift of an orbigraph is unique: rows \ensuremath{\sqcup}{}\ensuremath{_{r}} \ensuremath{\mathbb{Z}}/a\ensuremath{_{r}},
columns \ensuremath{\sqcup}{}\ensuremath{_{c}} \ensuremath{\mathbb{Z}}/b\ensuremath{_{c}}, colour of ((r, i), (c, j)) given by the
offset i \ensuremath{-} j, and \ensuremath{\tau}{} the shift. Reducedness of the lift is a
condition on the orbigraph: no row cycle may be invariant
under a non-trivial shift of its offsets, and no two lifted
rows may coincide.

\textbf{What plays the role of exhalation.} The cancelling
move is merging the rows (or columns) of one cycle with the
zero row, and it cancels for the following reason.

\textbf{Lemma 10.26 (M\"obius vanishing).} Let \ensuremath{\beta}{}\ensuremath{'} act on \{0,
1, \ldots, R\}, fixing 0 and acting as \ensuremath{\beta}{} \ensuremath{\neq}{} id on 1, \ldots,
R. Then the lattice of \ensuremath{\beta}{}\ensuremath{'}-invariant partitions has \ensuremath{\mu}{}(\ensuremath{\hat{0}}, \ensuremath{\hat{1}}) =
0.

\emph{Proof.} Let c be a non-trivial cycle of \ensuremath{\beta}{} and a the
invariant partition whose only non-singleton block is
c.~Suppose x were a complement of a.

\begin{itemize}
\tightlist
\item
  The block B\ensuremath{_{0}} of x containing 0 is \ensuremath{\beta}{}\ensuremath{'}-invariant.
\item
  x \ensuremath{\wedge}{} a = \ensuremath{\hat{0}} means no block of x contains two points of c.~An
  invariant block meeting c contains all of c, so B\ensuremath{_{0}} \ensuremath{\cap}{} c =
  \ensuremath{\varnothing}{}.
\item
  B\ensuremath{_{0}} therefore meets only singleton blocks of a, so it is
  still a separate block of x \ensuremath{\vee}{} a, contradicting x \ensuremath{\vee}{} a = \ensuremath{\hat{1}}.
\end{itemize}

So a has no complement, and Crapo's complementation theorem
gives \ensuremath{\mu}{}(\ensuremath{\hat{0}}, \ensuremath{\hat{1}}) = 0. \ensuremath{\qedsymbol}{}

(Checked for all \ensuremath{\beta}{} \ensuremath{\in}{} S\ensuremath{_{R}}, R \ensuremath{\le}{} 6: \ensuremath{\mu}{} = 0 exactly for \ensuremath{\beta}{} \ensuremath{\neq}{} id.)

\textbf{Theorem 10.27 (Theorem 10.5, class by class).} For
every pair of cycle types (\ensuremath{\lambda}{}, \ensuremath{\mu}{}) other than (1\ensuremath{^{L}},
1\ensuremath{^{R}}),

\[
\sum_{k\ge1}(-1)^k\,\delta_k^{(\lambda,\mu)}=0 .
\]

In particular the alternating level sum of the defect
vanishes separately for automorphisms of each order d, and
for each prime p separately for the p-elements.

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Fix\ensuremath{_{k}}(\ensuremath{\alpha}{}, \ensuremath{\beta}{}) for non-degenerate patterns at level k is the
  k-th forward difference at q = 1 of the polynomial
  Fix\ensuremath{_{\ensuremath{\alpha}{},\ensuremath{\beta}{}}}(q) of \S{}6. So the alternating sum over k is
  Fix\ensuremath{_{\ensuremath{\alpha}{},\ensuremath{\beta}{}}}(0), by Newton's formula, as in Corollary 6.7.
\item
  By the M\"obius formula of \S{}6, Fix\ensuremath{_{\ensuremath{\alpha}{},\ensuremath{\beta}{}}}(q) = \ensuremath{\Sigma}{}\ensuremath{_{\ensuremath{\pi}{},\ensuremath{\sigma}{}}}
  \ensuremath{\mu}{}(\ensuremath{\hat{0}}, \ensuremath{\pi}{}) \ensuremath{\mu}{}(\ensuremath{\hat{0}}, \ensuremath{\sigma}{}) q\ensuremath{^{N(\ensuremath{\pi}{},\ensuremath{\sigma}{})}}, where \ensuremath{\pi}{} and \ensuremath{\sigma}{} run over
  the \ensuremath{\alpha}{}\ensuremath{'}- and \ensuremath{\beta}{}\ensuremath{'}-invariant partitions with a phantom zero
  block.
\item
  N(\ensuremath{\pi}{}, \ensuremath{\sigma}{}) = 0 iff \ensuremath{\pi}{} = \ensuremath{\hat{1}} or \ensuremath{\sigma}{} = \ensuremath{\hat{1}}. Since the M\"obius sum over
  a non-trivial lattice vanishes, Fix\ensuremath{_{\ensuremath{\alpha}{},\ensuremath{\beta}{}}}(0) =
  \ensuremath{-}\ensuremath{\mu}{}\ensuremath{_{\ensuremath{\alpha}{}\ensuremath{'}}}(\ensuremath{\hat{0}}, \ensuremath{\hat{1}}) \ensuremath{\mu}{}\ensuremath{_{\ensuremath{\beta}{}\ensuremath{'}}}(\ensuremath{\hat{0}}, \ensuremath{\hat{1}}), which is 0 by Lemma
  10.26.
\item
  The weight factors are independent of q. \ensuremath{\qedsymbol}{}
\end{enumerate}

This is a three-line proof of Theorem 10.5, and it proves
more. Checked by exact orbit-stabiliser sums: at (2, 2), (2,
3), (2, 4) and (3, 3) each class pair cancels separately. At
(3, 3) the order-2 part is \ensuremath{-}50 + 482 \ensuremath{-} 1296 + 1344 \ensuremath{-} 480 = 0
and the order-3 part is \ensuremath{-}8/3 + 16/3 \ensuremath{-} 8/3 = 0; together they
reproduce Table 6.2.

\textbf{What survives.} At q = 0 only the identity class
survives. That gives O(0) = G(0) = (\ensuremath{-}1)\ensuremath{^{n}} + (\ensuremath{-}1)\ensuremath{^{m}} \ensuremath{-}
(\ensuremath{-}1)\ensuremath{^{n+m}}, from the cell-free patterns. Every
orbigraph with at least one cell orbit cancels. In CFGP the
survivors are the static reduced orbigraphs. Here the
reduced condition already does the work, so nothing
non-trivial survives the alternating sum. The level-by-level
defects themselves are finite sums over orbigraph types,
\ensuremath{\delta}{}\ensuremath{_{k}} = \ensuremath{\Sigma}{}\ensuremath{_{types}} \ensuremath{\Delta}{}\ensuremath{^{k}} Fix\ensuremath{_{type}}(1)\ensuremath{\cdot}{}W/z, and q
divides every Fix\ensuremath{_{\ensuremath{\alpha}{},\ensuremath{\beta}{}}}(q) with (\ensuremath{\alpha}{}, \ensuremath{\beta}{}) \ensuremath{\neq}{} 1.

The CFGP \S{}3 analogue for the bar construction of \S{}4 is
Burnside regrouping:

ch X\ensuremath{_{k}} = (1/L!R!) \ensuremath{\Sigma}{}\ensuremath{_{(\ensuremath{\alpha}{},\ensuremath{\beta}{})}} Fix\ensuremath{_{k}}(\ensuremath{\alpha}{}, \ensuremath{\beta}{}) p\ensuremath{_{\ensuremath{\alpha}{}}}(x) p\ensuremath{_{\ensuremath{\beta}{}}}(y)
= \ensuremath{\Sigma}{}\ensuremath{_{{[}g{]}}} (1/\textbar Aut g\textbar) \ensuremath{\Sigma}{}\ensuremath{_{\ensuremath{\tau}{}\ensuremath{\in}{}Aut g}}
p\ensuremath{_{\ensuremath{\tau}{}_rows}}(x) p\ensuremath{_{\ensuremath{\tau}{}_cols}}(y).

Here g runs over isomorphism classes of reduced bipartite
patterns at level k, and the alternating sum over levels
plays the role of (\ensuremath{-}1)\ensuremath{^{\textbar E\textbar}}.
\emph{Proof.} Fix\ensuremath{_{k}}(\ensuremath{\alpha}{}, \ensuremath{\beta}{}) counts the level-k simplices
fixed by (\ensuremath{\alpha}{}, \ensuremath{\beta}{}). Group them by orbit under S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}} and
apply orbit--stabiliser: each orbit {[}g{]} contributes
\textbar S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}\textbar{} / \textbar Aut g\textbar{}
points, each fixed exactly by a conjugate of Aut g.

\textbf{Exhalation and survivors.} Merging a row with a
column-equivalent row is already forbidden by reducedness,
so it is not the bipartite exhalation. The operation that
plays that role is merging a cycle with the zero row (Lemma
10.26). The static terms that survive are the identity and
the cell-free terms O(0) = (\ensuremath{-}1)\ensuremath{^{n}} + (\ensuremath{-}1)\ensuremath{^{m}} \ensuremath{-}
(\ensuremath{-}1)\ensuremath{^{n+m}}. Class by class, they match the levelwise
vanishing of Theorem 10.5, which is Theorem 10.27.

\hypertarget{integral-tools}{%
\subsection{10.8 Integral tools}\label{integral-tools}}

\textbf{Why rational methods cannot reach Conjecture 10.4.}
B\ensuremath{_{\ensuremath{\iota}{}}}K \ensuremath{\otimes}{} \ensuremath{\mathbb{Q}} = 0, so any Euler-characteristic or orbisum
identity, Theorem 10.27 included, is blind to it. Conjecture
10.4 predicts the gap as H\ensuremath{_{t}}(Aut g; twisted), which is
torsion at primes dividing \textbar Aut g\textbar. Integral
tools have to compare strict and homotopy quotients prime by
prime.

\textbf{Where sphere quotients enter.} The first space of
B\ensuremath{_{\ensuremath{\iota}{}}} is the simplicial set k \ensuremath{\mapsto}{} (X \ensuremath{\wedge}{} Y)(k\ensuremath{_{+}}), whose
non-degenerate k-simplices are the level-k elements of Table
6.2. For labelled L \ensuremath{\times}{} R patterns this simplicial set is
(S\ensuremath{^{1}})\ensuremath{^{\ensuremath{\wedge}{}LR}}, a sphere S\ensuremath{^{LR}}. The discrete smash
takes the \emph{strict} quotient by S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}} relative to
the non-reduced locus, and the derived smash takes the
\emph{homotopy} quotient. The two sides compare as follows.

\begin{itemize}
\tightlist
\item
  \emph{Homotopy side.} S\ensuremath{^{V}}\ensuremath{_{hG}} is the Thom space of
  the permutation representation V = \ensuremath{\mathbb{R}}\ensuremath{^{LR}} over BG.
  Its homology is H\ensuremath{_{*}}(G; \ensuremath{\mathbb{Z}}\ensuremath{^{sgn V}}) shifted by LR.
  These are exactly the twisted coefficients of Conjecture
  10.4.
\item
  \emph{Strict side.} S\ensuremath{^{V}}/G = \ensuremath{\Sigma}{}(S(V\ensuremath{_{0}})/G) with V\ensuremath{_{0}} the
  sum-zero part, i.e.~the ACP E\ensuremath{_{1}} terms \ensuremath{\tilde{H}}(S\ensuremath{^{LR\ensuremath{-}2}}/G).
\item
  \emph{Reflections.} An element of S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}} is a
  reflection on V iff it permutes the entries by a single
  transposition. A row transposition moves 2R entries, a
  column transposition 2L, and mixed elements more. So
  reflections exist only for L = 1 or R = 1. ACP's
  contractibility lemma therefore kills the strict side only
  on the one-row and one-column strata; there the whole gap
  is the homotopy side.
\end{itemize}

\textbf{Computation.} We computed \ensuremath{\tilde{H}}\ensuremath{_{*}}(\ensuremath{\partial}{}\ensuremath{\Delta}{}\ensuremath{^{LR\ensuremath{-}1}}/G;
\ensuremath{\mathbb{F}}\ensuremath{_{p}}) for p = 2, 3, 5 and over \ensuremath{\mathbb{Q}}, using the barycentric
subdivision. A group element fixing a chain fixes it
pointwise, so the quotient is a \ensuremath{\Delta}{}-complex. The computation
is validated against ACP's Theorem 1.3: with the transpose
added at 3 \ensuremath{\times}{} 3 (Aut K\ensuremath{_{3}},\ensuremath{_{3}}, of order 72) the mod-p Betti
numbers are those forced by \ensuremath{\mathbb{Z}}/3 in \ensuremath{\tilde{H}}\ensuremath{_{4}}, \ensuremath{\mathbb{Z}}/4 in \ensuremath{\tilde{H}}\ensuremath{_{5}} and \ensuremath{\mathbb{Z}}/2 in
\ensuremath{\tilde{H}}\ensuremath{_{6}}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
L \ensuremath{\times}{} R
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
G
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
rational \ensuremath{\tilde{H}}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
p-torsion detected (degrees)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
2 \ensuremath{\times}{} 2 & S\ensuremath{_{2}} \ensuremath{\times}{} S\ensuremath{_{2}} & \ensuremath{\tilde{H}}\ensuremath{_{2}} = \ensuremath{\mathbb{Q}} (a sphere: rotations only) &
none \\
2 \ensuremath{\times}{} 3 & S\ensuremath{_{2}} \ensuremath{\times}{} S\ensuremath{_{3}} & 0 & 2-torsion in \ensuremath{\tilde{H}}\ensuremath{_{3}} \\
2 \ensuremath{\times}{} 4 & S\ensuremath{_{2}} \ensuremath{\times}{} S\ensuremath{_{4}} & \ensuremath{\tilde{H}}\ensuremath{_{6}} = \ensuremath{\mathbb{Q}} & 2-torsion in \ensuremath{\tilde{H}}\ensuremath{_{4}} \\
3 \ensuremath{\times}{} 3 & S\ensuremath{_{3}} \ensuremath{\times}{} S\ensuremath{_{3}} & 0 & 3-torsion in \ensuremath{\tilde{H}}\ensuremath{_{3}} and \ensuremath{\tilde{H}}\ensuremath{_{4}}; 2-torsion in
\ensuremath{\tilde{H}}\ensuremath{_{5}} and \ensuremath{\tilde{H}}\ensuremath{_{6}} \\
3 \ensuremath{\times}{} 3 & Aut K\ensuremath{_{3}},\ensuremath{_{3}} (with transpose) & 0 & \ensuremath{\mathbb{Z}}/3 in \ensuremath{\tilde{H}}\ensuremath{_{4}}, \ensuremath{\mathbb{Z}}/4 in
\ensuremath{\tilde{H}}\ensuremath{_{5}}, \ensuremath{\mathbb{Z}}/2 in \ensuremath{\tilde{H}}\ensuremath{_{6}} (= ACP) \\
\end{longtable}

Dropping the transpose moves the 3-torsion down one degree
and doubles it. These are the integral E\ensuremath{_{1}} entries for the
top cell of each (L, R). The next step is the relative
version (modulo the non-reduced locus), which is the actual
strict side of the discrete smash.

\textbf{Wonderful models.} The reduced row-locus is the
complement of \{row\ensuremath{_{i}} = row\ensuremath{_{j}}\} \ensuremath{\cup}{} \{row\ensuremath{_{i}} = 0\}. That is the
generalized Dowling arrangement H(L, G, \ensuremath{\mathbb{R}}\ensuremath{^{R}}) of
Gaiffi--Siconolfi, with G trivial over S, and G = \ensuremath{\mathbb{Z}}/2 over
S{[}\ensuremath{\pm}{}1{]} (signed rows, \{row\ensuremath{_{i}} = \ensuremath{\pm}{}row\ensuremath{_{j}}\}), where the
symmetry group is the hyperoctahedral group of Proposition
7.3. In Gaiffi--Siconolfi's minimal wonderful model the
boundary strata are indexed by nested sets. For Dowling
lattices these are rooted labelled forests: internal
vertices are labelled by subgroups (\{e\} or \ensuremath{\mathbb{Z}}/2), edges by
cosets. This is the same combinatorics as the leveled
labelled forests of \S{}4.4, but coarser, since nested sets
refine to chains.

\textbf{The full lattice and its nested sets (checked).}
With both rows and columns, the intersection lattice of
X\ensuremath{^\circ}{}(L, R) is ((\ensuremath{\Pi}{}\ensuremath{_{L+1}} \ensuremath{\setminus}{} \ensuremath{\hat{1}}) \ensuremath{\times}{} (\ensuremath{\Pi}{}\ensuremath{_{R+1}} \ensuremath{\setminus}{} \ensuremath{\hat{1}})) \ensuremath{\cup}{} \{top\}.
This is the product of two trivial-group Dowling lattices,
with their tops collapsed to the zero flat. The minimal
building set is larger. Besides the single-block row merges,
single-block column merges and the top, it contains every
mixed flat (\ensuremath{\pi}{}, \ensuremath{\sigma}{}) with \ensuremath{\pi}{} and \ensuremath{\sigma}{} both non-trivial. These are
irreducible because every non-zero row block meets every
non-zero column block in V* (\S{}7.5, checked by exhaustive
linear algebra for LR \ensuremath{\le}{} 6). The family \{row blocks, column
blocks, top\} is a building set only when L = 1 or R = 1.
Its nested sets, which are what the count below records,
number

\[
N_{L+1}\,N_{R+1}/2,\qquad N_n=2\,s_4(n)\ \ (s_4=\text{Schr\"oder's fourth problem, A000311}),
\]

where N\ensuremath{_{n}} is the number of laminar families of subsets of
{[}n{]} of size \ensuremath{\ge}{} 2: N\ensuremath{_{2}} = 2, N\ensuremath{_{3}} = 8, N\ensuremath{_{4}} = 52. Brute-force
enumeration from the definitions agrees for (L, R) = (1,1),
(1,2), (2,2), (1,3), (2,3): 2, 8, 32, 52, 208. These pairs
of Gaiffi--Siconolfi forests with trivial labels, plus the
top, are the boundary strata of the minimal wonderful model
only when L = 1 or R = 1. In general the mixed flats add
strata, and the correct nested-set counts are those of \S{}7.5.

By Feichtner--Kozlov, the maximal wonderful model of a
finite linear action abelianises it, with all stabilisers
elementary abelian 2-groups. Consequence: \textbf{for odd p,
the strict and homotopy quotients of the model agree
p-locally}. The odd-primary part of the
derived-versus-discrete gap is therefore carried entirely by
the blow-down, i.e.~by the exceptional strata indexed by
nested sets. This is the integral reduction that Conjecture
10.4 needs at odd primes. The 2-primary part remains,
governed by elementary abelian 2-groups, as in Swartz's
quotients S\ensuremath{^{n\ensuremath{-}1}}/(\ensuremath{\mathbb{Z}}/2)\ensuremath{^{k}}.

\textbf{Steps.} (1) Relative sphere quotients (S\ensuremath{^{LR}},
non-reduced locus)/G for (2, 3) and (3, 3), integrally. (2)
Identify the nested-set strata of the Dowling-type model
whose stabilisers contain p-elements, and compare with the
3-isotropy generators found at (2, 3) (\S{}9.5). (3) Run the
ACP spectral sequence relative to the contractible
reflection strata (L = 1 or R = 1).

For the (4, 4) case the order of work is: (1) Leinster
number of the isotropy groupoid; (2) Brown's formula, giving
a predicted \ensuremath{\chi}{}; (3) ACP E\ensuremath{_{1}} page, with reflection cells
deleted; (4) compare with the 2-local computation of \S{}4.3.

\textbf{Where odd torsion enters the 4 \ensuremath{\times}{} 4 sphere quotient.}
The full barycentric complex on 16 cells is out of reach.
Instead, localise at p = 3. Let Y \ensuremath{\subset}{} X = S\ensuremath{^{14}} be the
3-singular set: chains whose stabiliser in G = S\ensuremath{_{4}} \ensuremath{\times}{} S\ensuremath{_{4}}
contains an element of order 3.

\begin{itemize}
\tightlist
\item
  Off Y, isotropy has order prime to 3, so C\ensuremath{_{*}}(X, Y) \ensuremath{\otimes}{} \ensuremath{\mathbb{Z}}\ensuremath{_{(3)}}
  is a complex of projective \ensuremath{\mathbb{Z}}\ensuremath{_{(3)}}G-modules. Hence H\ensuremath{_{*}}(X/G,
  Y/G; \ensuremath{\mathbb{Z}}\ensuremath{_{(3)}}) is the group hyperhomology H\ensuremath{_{*}}(G; C\ensuremath{_{*}}(X, Y)),
  with E\ensuremath{^{2}}\ensuremath{_{pq}} = H\ensuremath{_{p}}(G; H\ensuremath{_{q}}(X, Y)).
\item
  Y is the union of the fixed spheres X\ensuremath{^{P}} over the 40
  subgroups of order 3. They fall into three conjugacy
  classes, generated by (3-cycle, 1), (1, 3-cycle) and
  (3-cycle, 3-cycle), with 8, 8 and 6 cell-orbits, so the
  spheres are S\ensuremath{^{6}}, S\ensuremath{^{6}} and S\ensuremath{^{4}}.
\item
  A stratum-by-stratum computation of Y/G stratum by
  stratum. The (3,1) and (1,3) strata each give a homology
  6-sphere, and the (3,3) stratum is acyclic. The union has
  \ensuremath{\tilde{H}}\ensuremath{_{3}} = \ensuremath{\mathbb{Z}}\ensuremath{^{2}} and \ensuremath{\tilde{H}}\ensuremath{_{6}} = \ensuremath{\mathbb{Z}}\ensuremath{^{2}}, \textbf{with no torsion} (equal ranks
  mod 2, 3, 5 and 10\ensuremath{^{6}} + 3).
\item
  So every 3-torsion class of the 4 \ensuremath{\times}{} 4 quotient comes from
  E\ensuremath{^{2}} terms with p \textgreater{} 0. These are group homology
  of S\ensuremath{_{4}} \ensuremath{\times}{} S\ensuremath{_{4}} with coefficients in \ensuremath{\tilde{H}}\ensuremath{_{q\ensuremath{-}1}}(Y), starting at
  p = 3 since H\ensuremath{_{3}}(S\ensuremath{_{4}}; \ensuremath{\mathbb{Z}}\ensuremath{_{(3)}}) = \ensuremath{\mathbb{Z}}/3. This is exactly the
  group-homology shape of Conjecture 10.4.
\item
  Validation at 3 \ensuremath{\times}{} 3: there Y is four disjoint circles and
  Y/G is three contractible pieces. The known 3-torsion in
  \ensuremath{\tilde{H}}\ensuremath{_{3}} and \ensuremath{\tilde{H}}\ensuremath{_{4}} of the full quotient enters through H\ensuremath{_{3}}(S\ensuremath{_{3}}; \ensuremath{\mathbb{Z}}\ensuremath{_{(3)}})
  = \ensuremath{\mathbb{Z}}/3, by Shapiro's lemma.
\item
  What remains is the G-module \ensuremath{\tilde{H}}\ensuremath{_{*}}(Y) (about 4.5\ensuremath{\cdot}{}10\ensuremath{^{6}} chains
  before the quotient) and the E\ensuremath{^{2}} page. That gives H\ensuremath{_{*}}(X/G;
  \ensuremath{\mathbb{Z}}\ensuremath{_{(3)}}) at 4 \ensuremath{\times}{} 4 without the full complex.
\end{itemize}

\textbf{The orbit space of the real points.}

Model: faces of the hyperplane arrangement \{x\ensuremath{_{p}} = x\ensuremath{_{q}}\} \ensuremath{\cup}{}
\{x\ensuremath{_{p}} = 0\}, with p, q in a common row or column,
enumerated from integer points. The G-equivariant order
complex of the faces in X\ensuremath{^\circ}{} is quotiented by G; a group
element fixing a chain fixes it pointwise. The model
reproduces the Betti numbers 1, 19 of X\ensuremath{^\circ}{}(2, 2)(\ensuremath{\mathbb{R}})
(Proposition 7.19) and the chamber counts for L = 1.

\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
(L, R) & H\ensuremath{_{*}}(X\ensuremath{^\circ}{}(\ensuremath{\mathbb{R}})/G; \ensuremath{\mathbb{Z}}) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
2 \ensuremath{\times}{} 2 & \ensuremath{\mathbb{Z}}, \ensuremath{\mathbb{Z}}\ensuremath{^{5}} (no torsion at 2, 3, 5, 7, 11) \\
2 \ensuremath{\times}{} 3 & \ensuremath{\mathbb{Z}}, \textbf{\ensuremath{\mathbb{Z}}/2}, \ensuremath{\mathbb{Z}}\ensuremath{^{6}} (no torsion at 3, 5, 7, 11) \\
\end{longtable}

The order 2 comes from mod-4 elimination: exactly one
elementary divisor of \ensuremath{\partial}{}\ensuremath{_{2}} is \ensuremath{\equiv}{} 2 mod 4. So the orbit space
acquires 2-torsion in H\ensuremath{_{1}} already at 2 \ensuremath{\times}{} 3, which is where
Conjecture 10.4's 2-torsion first appears. At 3 \ensuremath{\times}{} 3 this
face model needs about 19\ensuremath{^{9}} sample points, so it needs a
smarter face enumeration.

\hypertarget{the-tropical-square-of-the-scaling-site}{%
\section{11. The tropical square of the scaling
site}\label{the-tropical-square-of-the-scaling-site}}

The scaling site of Connes and Consani {[}CC16b, CC16s{]}
has periodic orbits C\ensuremath{_{p}} = \ensuremath{\mathbb{R}}\ensuremath{_{+}}*/p\ensuremath{^{\ensuremath{\mathbb{Z}}}}, tropical curves with a
radiant affine structure and a Riemann--Roch theorem with
real dimensions. Its square C\ensuremath{_{p}} \ensuremath{\times}{} C\ensuremath{_{q}} is the tropical
counterpart of the square studied above, and it is the
setting of the positivity to which {[}CC18{]} reduces the
Riemann hypothesis. This section treats two questions about
it: whether H\ensuremath{^{0}} on the square is exhausted by products of
generators, and whether the intersection form satisfies the
genus-1 Hodge index theorem. The homotopy-theoretic side of
the mixed square H\ensuremath{\mathbb{Z}} \ensuremath{\wedge}{} HM against such a tropical \ensuremath{\Gamma}{}-set is
already settled: Theorem 10.16 and Corollary 10.25 describe
it exactly.

\textbf{Notation.} On a fundamental domain {[}1, p{]} of C\ensuremath{_{p}},
let E\ensuremath{_{N,p}} be the tropical span of \ensuremath{\varphi}{}\ensuremath{_{0}} = 0 and the
functions \ensuremath{\varphi}{}\ensuremath{_{a}} = max\{\ensuremath{-}a(x \ensuremath{-} 1), b(x \ensuremath{-} p)\}, with b = \ensuremath{\lfloor}{}(N \ensuremath{-}
a)/p\ensuremath{\rfloor}{}; these are the extremal elements of H\ensuremath{^{0}} of the
corresponding divisor {[}CC16b, Prop. A.2{]}, and H\ensuremath{^{0}} below
means that space. The \ensuremath{\psi}{}\ensuremath{_{b}} are the analogous generators of
E\ensuremath{_{M,q}} in the second variable. The \emph{separable span}
is the set of tropical (max, +) combinations of the products
\ensuremath{\varphi}{}\ensuremath{_{a}}(x) + \ensuremath{\psi}{}\ensuremath{_{b}}(y) with real coefficients.

\hypertarget{exhaustion-as-a-tropical-minkowskiweyl-problem}{%
\subsection{11.1 Exhaustion as a tropical Minkowski--Weyl
problem}\label{exhaustion-as-a-tropical-minkowskiweyl-problem}}

For a function g on {[}1, p{]} write P\ensuremath{_{\ensuremath{\varphi}{}}}(g) = max\ensuremath{_{a}}(\ensuremath{\varphi}{}\ensuremath{_{a}} +
min(g \ensuremath{-} \ensuremath{\varphi}{}\ensuremath{_{a}})), and define P\ensuremath{_{\ensuremath{\psi}{}}} in the same way on {[}1, q{]}.
This is the Cohen--Gaubert--Quadrat projector onto the span,
given by residuation {[}CGQ04{]}: P\ensuremath{_{\ensuremath{\varphi}{}}}(g) is the largest
element of the span lying below g. Define the envelope of f
on the square by

\[
T(f)(x,y)\;=\;\max_{a,b}\Bigl(\varphi_a(x)+\psi_b(y)+\min_{(s,t)}\bigl(f(s,t)-\varphi_a(s)-\psi_b(t)\bigr)\Bigr).
\]

Then T(f) \ensuremath{\le}{} f, T is idempotent, and f lies in the (closed)
separable span exactly when T(f) = f.

\textbf{Proposition 11.1 (two-step envelope).} Put c\ensuremath{_{a}}(y) =
min\ensuremath{_{s}}(f(s, y) \ensuremath{-} \ensuremath{\varphi}{}\ensuremath{_{a}}(s)). Then

\[
T(f)(x,y)\;=\;\max_a\bigl(\varphi_a(x)+P_\psi(c_a)(y)\bigr)\;\le\;\max_a\bigl(\varphi_a(x)+c_a(y)\bigr)\;=\;P_\varphi\bigl(f(\cdot,y)\bigr)(x)\;\le\;f(x,y).
\]

The last inequality is an equality for every y exactly when
every horizontal slice f(\ensuremath{\cdot}{}, y) lies in E\ensuremath{_{N,p}}, since
P\ensuremath{_{\ensuremath{\varphi}{}}}(g) = g exactly for g in the span.

\emph{Proof.} The minimum over (s, t) can be taken in two
stages: min over t of (min over s of (f(s, t) \ensuremath{-} \ensuremath{\varphi}{}\ensuremath{_{a}}(s)) \ensuremath{-}
\ensuremath{\psi}{}\ensuremath{_{b}}(t)), which is min(c\ensuremath{_{a}} \ensuremath{-} \ensuremath{\psi}{}\ensuremath{_{b}}). Taking the max over b
first gives P\ensuremath{_{\ensuremath{\psi}{}}}(c\ensuremath{_{a}})(y), which proves the first equality.
The first inequality is P\ensuremath{_{\ensuremath{\psi}{}}}(c) \ensuremath{\le}{} c.~The second equality is
the definition of P\ensuremath{_{\ensuremath{\varphi}{}}} applied to the slice at height y. The
last inequality is P\ensuremath{_{\ensuremath{\varphi}{}}}(g) \ensuremath{\le}{} g. \ensuremath{\qedsymbol}{}

\textbf{Corollary 11.2 (covering criterion).} f lies in the
separable span if and only if, for every point (x, y), some
index a satisfies both:

\begin{itemize}
\tightlist
\item
  \ensuremath{\varphi}{}\ensuremath{_{a}}(x) + c\ensuremath{_{a}}(y) = f(x, y) (a is \emph{active} at (x, y)),
  and
\item
  c\ensuremath{_{a}}(y) = P\ensuremath{_{\ensuremath{\psi}{}}}(c\ensuremath{_{a}})(y) (the coefficient c\ensuremath{_{a}} is \emph{exact} at
  y).
\end{itemize}

\emph{Proof.} T(f) = f forces equality in both inequalities
of Proposition 11.1 at a maximising a, and conversely. \ensuremath{\qedsymbol}{}

Corollary 11.2 is weaker than asking every c\ensuremath{_{a}} to lie in
E\ensuremath{_{M,q}}, and the difference matters: there are f in the
separable span whose coefficients c\ensuremath{_{a}} for a \ensuremath{\in}{} \{0, 1, 2, 4\}
are not in the \ensuremath{\psi}{}-span, because at every point some active a
has an exact coefficient. The identity and this behaviour
were checked on a grid (841 \ensuremath{\times}{} 841, p = q = 2, N = M = 7) for
such an f and for random span elements. The difference
between the direct and two-step envelopes was 0 in floating
point.

\textbf{Types.} For a point z of the square, the set of
pairs (a, b) attaining the max in T(f)(z) is the
Develin--Sturmfels type of z relative to the generators
{[}DS04{]}. Cells of constant type form a polyhedral
decomposition, the common refinement of the break loci of f
and of all the generators. Corollary 11.2 says that f fails
to be in the span exactly on a union of such cells, the
\emph{uncovered} cells, where no active index is exact.
Since f \ensuremath{-} \ensuremath{\varphi}{}\ensuremath{_{a}} \ensuremath{-} \ensuremath{\psi}{}\ensuremath{_{b}} is affine on each cell, every minimum in
T is attained at a vertex of the refinement. So the test
``T(f) = f'' is a finite computation for any single
piecewise-affine f.

\textbf{From one function to all of H\ensuremath{^{0}}: tropical
Minkowski--Weyl.} To test all of H\ensuremath{^{0}} at once, restrict to a
grid G\ensuremath{_{L}} of mesh 1/L containing all breakpoints of the
generators. The span restricted to G\ensuremath{_{L}} is a finitely
generated tropical cone V\ensuremath{_{L}} \ensuremath{\subset}{} \ensuremath{\mathbb{R}}\ensuremath{^{G_L}}. By the
tropical Minkowski--Weyl theorem of Gaubert--Katz
{[}GK11{]}, V\ensuremath{_{L}} is a finite intersection of tropical
half-spaces

\[
\max_{i\in I}(\alpha_i+z_i)\;\le\;\max_{j\in J}(\beta_j+z_j),\qquad I\cap J=\varnothing .
\]

Three exact statements make this effective.

\begin{itemize}
\tightlist
\item
  \emph{Containment is a covering condition} {[}GK11{]}.
  V\ensuremath{_{L}} lies in the half-space with apex a and sides I, J
  exactly when the sectors S\ensuremath{_{j}}(a), j \ensuremath{\in}{} J, of the type of a
  cover all the generators. So checking that the span
  satisfies an inequality needs no linear programming.
\item
  \emph{Minimal half-spaces are characterised by types}
  {[}GK11, Thm 4, as restated in AK13{]}. A half-space H(a,
  I) is minimal for V\ensuremath{_{L}} iff (C1) the sectors S\ensuremath{_{i}}(a), i \ensuremath{\in}{}
  I, cover all generators; (C2) every j \ensuremath{\notin}{} I has some i \ensuremath{\in}{} I
  with S\ensuremath{_{i}}(a) \ensuremath{\cap}{} S\ensuremath{_{j}}(a) \ensuremath{\neq}{} \ensuremath{\varnothing}{}; and (C3) every i \ensuremath{\in}{} I has some
  j \ensuremath{\notin}{} I with S\ensuremath{_{i}}(a) \ensuremath{\cap}{} S\ensuremath{_{j}}(a) not covered by the other
  S\ensuremath{_{k}}(a), k \ensuremath{\in}{} I. The apex of a minimal half-space lies in
  V\ensuremath{_{L}} itself, and the minimal half-spaces correspond to the
  extreme elements of the polars of V\ensuremath{_{L}} {[}AK13{]}.
\item
  \emph{Redundancy is a reachability question} {[}AK13{]}.
  Given a finite family \ensuremath{\Gamma}{} of half-spaces whose intersection
  is V\ensuremath{_{L}}, a half-space H(a, I) with apex in every member of
  \ensuremath{\Gamma}{} is redundant iff all of {[}n{]} is reachable from I in
  the tangent directed hypergraph at a. That gives an
  almost-linear-time pruning step.
\end{itemize}

The same theory gives a membership certificate for single
functions {[}CGQ04, universal separation{]}: f lies in the
span iff f\textbackslash P(f) = f\textbackslash f, where
g\textbackslash h = min(h \ensuremath{-} g) is residuation. That is
Corollary 11.2 again. Exhaustion on G\ensuremath{_{L}} then becomes:

\begin{quote}
H\ensuremath{^{0}} restricted to G\ensuremath{_{L}} is contained in V\ensuremath{_{L}} \ensuremath{\Leftrightarrow}{} every grid
function in H\ensuremath{^{0}} satisfies each of the finitely many minimal
half-space inequalities.
\end{quote}

H\ensuremath{^{0}} restricted to G\ensuremath{_{L}} is cut out by ordinary linear
inequalities: convexity, slope bounds and the divisor
condition, with slopes fixed per gradient pattern. Each
tropical half-space is a finite union of convex sets, one
for each choice of j \ensuremath{\in}{} J attaining the right-hand max. So
each check is a finite family of linear programs, one per
(half-space, j, gradient pattern), each maximising the
violation max\ensuremath{_{i}}(\ensuremath{\alpha}{}\ensuremath{_{i}} + z\ensuremath{_{i}}) \ensuremath{-} (\ensuremath{\beta}{}\ensuremath{_{j}} + z\ensuremath{_{j}}). A positive optimum is a
certificate of non-exhaustion: an explicit function of H\ensuremath{^{0}}
outside the span, sitting on an uncovered type cell. If a
single-jump-\ensuremath{\alpha}{} function lies outside the span, this is where
it appears.

\textbf{Passing to the limit.} T is non-expansive in the sup
norm, so its fixed set, the closed separable span, is
closed. So if grid functions are dense in H\ensuremath{^{0}} and each V\ensuremath{_{L}}
contains H\ensuremath{^{0}} restricted to G\ensuremath{_{L}}, the span contains all of H\ensuremath{^{0}}.
Two points need proof before this is a theorem:

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    Restriction to G\ensuremath{_{L}} commutes with T up to an error going
    to 0 with L. This holds when every element of H\ensuremath{^{0}} is
    affine off a set of breakpoints contained in G\ensuremath{_{L}} for L
    large, which needs a finiteness lemma for breakpoints at
    fixed degree. Slopes in H\ensuremath{_{p}} alone do not give it.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    Grid functions in H\ensuremath{^{0}} are dense in H\ensuremath{^{0}}.
  \end{enumerate}
\end{itemize}

\textbf{Comparison with tropical curves.} E\ensuremath{_{N,p}} plays
the role of R(D) on a twisted circle. On a tropical curve
R(D) is generated by a unique minimal set of extremals, and
f is extremal iff no two proper closed subgraphs covering \ensuremath{\Gamma}{}
can each fire on D + (f) {[}HMY12{]}. The extremal \ensuremath{\varphi}{}\ensuremath{_{a}} should
be exactly the HMY extremals for the scaling-site divisor.
Proving this would give a conceptual description of the
generators and is a useful sanity check for the computation.

\textbf{A finiteness template for point (i).} On a tropical
curve, Haase--Musiker--Yu prove finiteness of the generating
set in two forms {[}HMY12{]}. First, the functions f \ensuremath{\in}{} R(D)
such that supp(D + (f)) contains no \emph{smooth cut set}
are finite modulo tropical scaling, contain all extremals,
and generate R(D). Second, so do the f with D + (f) a vertex
of the cell complex \textbar D\textbar{} of the complete
linear system. Any finitely generated tropical subsemimodule
is generated by its extremals, uniquely up to scaling. The
analogue needed for E1 is a cell structure on the space of
effective divisors on C\ensuremath{_{p}} \ensuremath{\times}{} C\ensuremath{_{q}} linearly equivalent to D \ensuremath{\boxtimes}{}
E, with finitely many vertices modulo the holonomy. If that
exists, the vertex functions are a finite generating set of
H\ensuremath{^{0}}, point (i) holds with G\ensuremath{_{L}} the grid of their breakpoints,
and exhaustion reduces to checking that each vertex function
passes the covering test of Corollary 11.2. The firing
argument behind HMY's ``smooth cut set'' criterion is
one-dimensional. A two-dimensional version would have to
fire along closed curves rather than points, and that is the
step to work out.

\textbf{Programme.} (1) Implement T and the covering test in
exact rational arithmetic on the refinement. (2) Run it over
a basis of single-jump-\ensuremath{\alpha}{} functions for small (p, q, N, M).
(3) Compute the minimal external representation of V\ensuremath{_{L}} with
the Allamigeon--Katz hypergraph test and run the LPs. (4)
Prove (i)--(ii), or find the obstruction, which would itself
be a counterexample candidate.

\hypertarget{the-genus-1-castelnuovoseveri-test}{%
\subsection{11.2 The genus-1 Castelnuovo--Severi
test}\label{the-genus-1-castelnuovoseveri-test}}

The test asks whether the intersection form on
correspondences of C\ensuremath{_{p}} \ensuremath{\times}{} C\ensuremath{_{q}} has one positive eigenvalue,
and in particular whether (\ensuremath{\Gamma}{} \ensuremath{-} d\ensuremath{_{2}}h\ensuremath{_{1}} \ensuremath{-} d\ensuremath{_{1}}h\ensuremath{_{2}})\ensuremath{^{2}} \ensuremath{\le}{} 0 for a
correspondence \ensuremath{\Gamma}{} of bidegree (d\ensuremath{_{1}}, d\ensuremath{_{2}}). Here h\ensuremath{_{1}} = pt \ensuremath{\times}{} C\ensuremath{_{q}}
and h\ensuremath{_{2}} = C\ensuremath{_{p}} \ensuremath{\times}{} pt.~This is the genus-1 shadow of the
positivity that {[}CC18{]} reduces RH to: (f, f) \ensuremath{\le}{} 0 for the
pairing (f, f) = D\textbullet{}D with D = \ensuremath{\int}{} f\ensuremath{\Psi}{}\ensuremath{_{\ensuremath{\lambda}{}}} d*\ensuremath{\lambda}{}.

\textbf{Correspondences are rotations.} C\ensuremath{_{p}} carries the
radiant affine structure of \ensuremath{\mathbb{R}}\ensuremath{_{+}}*: charts are affine in \ensuremath{\lambda}{}, not
in log \ensuremath{\lambda}{}, and the gluing \ensuremath{\lambda}{} \ensuremath{\mapsto}{} p\ensuremath{\lambda}{} is a linear scaling. In
{[}CC16s{]} a divisor is a function H \ensuremath{\mapsto}{} D(H) on the points H
= \ensuremath{\lambda}{}H\ensuremath{_{p}}, the order of f at H is \ensuremath{\lambda}{} times the jump of its slope,
and deg D = \ensuremath{\Sigma}{} D(H) \ensuremath{\in}{} \ensuremath{\mathbb{R}}. The structure-preserving self-maps
are the relative Frobenius maps fr\ensuremath{^{r}}\ensuremath{_{h}}: f(\ensuremath{\lambda}{}) \ensuremath{\mapsto}{} f(h\ensuremath{\lambda}{}) for
h \ensuremath{\in}{} H\ensuremath{_{p}}\ensuremath{^{+}}. On points this is the rotation H \ensuremath{\mapsto}{} h\ensuremath{^{-1}}H. It
preserves degree and principal divisors, and it multiplies
the invariant \ensuremath{\chi}{} \ensuremath{\in}{} \ensuremath{\mathbb{Z}}/(p \ensuremath{-} 1) by \ensuremath{\chi}{}(h) {[}CC16s, section on
symmetries{]}. A rotation has either no fixed points (h \ensuremath{\notin}{}
p\ensuremath{^{\ensuremath{\mathbb{Z}}}}) or every point fixed (h \ensuremath{\in}{} p\ensuremath{^{\ensuremath{\mathbb{Z}}}}). So the graph \ensuremath{\Gamma}{}\ensuremath{_{h}}
of a non-trivial relative Frobenius is disjoint from the
diagonal \ensuremath{\Delta}{}, and the only graph meeting \ensuremath{\Delta}{} is \ensuremath{\Delta}{} itself. Two
consequences:

\begin{itemize}
\tightlist
\item
  \ensuremath{\Delta}{}\ensuremath{\cdot}{}\ensuremath{\Gamma}{}\ensuremath{_{h}} = 0 for h \ensuremath{\notin}{} p\ensuremath{^{\ensuremath{\mathbb{Z}}}}. If \ensuremath{\Gamma}{}\ensuremath{_{h}} is numerically
  equivalent to \ensuremath{\Delta}{}, then \ensuremath{\Delta}{}\ensuremath{^{2}} = 0, as for an elliptic curve (2
  \ensuremath{-} 2g = 0). This is expected, because both have bidegree
  (1, 1) and fr\ensuremath{^{r}}\ensuremath{_{h}} acts on Pic only through the finite
  group \ensuremath{\mathbb{Z}}/(p \ensuremath{-} 1), which numerical equivalence does not see.
  It is not yet proved. The h form a countable dense set,
  not a connected family, so the classical deformation
  argument is not available.
\item
  The Lefschetz number \ensuremath{\Gamma}{}\ensuremath{\cdot}{}\ensuremath{\Delta}{} can never be read off as a count
  of isolated fixed points. It must be defined by the
  pairing, which is the role of the \ensuremath{\chi}{}-pairing in {[}CC18{]}.
  In the translation structure (charts affine in log \ensuremath{\lambda}{}) the
  maps x \ensuremath{\mapsto}{} mx would have \textbar m \ensuremath{-} 1\textbar{} isolated
  fixed points. The radiant structure is exactly what
  removes them.
\end{itemize}

For p \ensuremath{\neq}{} q (multiplicatively independent) a graph would have
to carry p\ensuremath{^{\ensuremath{\mathbb{Z}}}} into q\ensuremath{^{\ensuremath{\mathbb{Z}}}}, so there are no graph
correspondences at all, and the question reduces to \ensuremath{\langle}{}h\ensuremath{_{1}}, h\ensuremath{_{2}}\ensuremath{\rangle}{}
plus whatever non-graph divisors exist. The interesting case
is p = q.

\textbf{The rank-3 lattice.} On \ensuremath{\langle}{}h\ensuremath{_{1}}, h\ensuremath{_{2}}, \ensuremath{\Delta}{}\ensuremath{\rangle}{} we have h\ensuremath{_{1}}\ensuremath{^{2}} =
h\ensuremath{_{2}}\ensuremath{^{2}} = 0, h\ensuremath{_{1}}\ensuremath{\cdot}{}h\ensuremath{_{2}} = 1, \ensuremath{\Delta}{}\ensuremath{\cdot}{}h\ensuremath{_{i}} = 1 and \ensuremath{\Delta}{}\ensuremath{^{2}} = 0, so the Gram matrix
is

\[
\begin{pmatrix}0&1&1\\1&0&1\\1&1&0\end{pmatrix},\qquad\text{eigenvalues }2,\,-1,\,-1,\qquad\text{signature }(1,2).
\]

The orthogonal complement of \ensuremath{\langle}{}h\ensuremath{_{1}}, h\ensuremath{_{2}}\ensuremath{\rangle}{} is spanned by \ensuremath{\Delta}{} \ensuremath{-} h\ensuremath{_{1}} \ensuremath{-}
h\ensuremath{_{2}}, with square \ensuremath{-}2 \textless{} 0, so Hodge index would hold
on this sublattice. These are the classical values, not yet
values of a pairing on C\ensuremath{_{p}} \ensuremath{\times}{} C\ensuremath{_{p}}: the radiant form Q of \S{}11.3
gives every radial line weight 0, and \ensuremath{\Delta}{} and the graphs \ensuremath{\Gamma}{}\ensuremath{_{h}}
are radial, so Q(\ensuremath{\Delta}{}, h\ensuremath{_{i}}) = 0 rather than 1. Either Q is not
the right pairing on graph classes, or graphs need a weight
that Q does not see. Until that is settled, the rank-3
computation is a target, not a theorem. The real test is
whether it survives on the full N\'eron--Severi group, that
is, on divisors of convex piecewise-affine functions on the
square that are not pulled back from a factor.

\textbf{Why the existing theorems do not apply directly.}

\begin{itemize}
\tightlist
\item
  \emph{Amini--Piquerez {[}AP20{]}} prove Hard Lefschetz and
  Hodge--Riemann for smooth projective tropical varieties.
  For surfaces they get the Hodge index theorem: the
  intersection pairing on H\ensuremath{^{1}}'\ensuremath{^{1}}\ensuremath{_{trop}} has signature (1 + b\ensuremath{_{2}},
  h\ensuremath{^{1}}'\ensuremath{^{1}} \ensuremath{-} 1 \ensuremath{-} b\ensuremath{_{2}}). The hypotheses are an integral structure
  (a lattice \ensuremath{\mathbb{Z}}\ensuremath{^{n}}), local models given by unimodular Bergman
  fans, and a K\"ahler class from a quasi-projective
  unimodular triangulation. C\ensuremath{_{p}} \ensuremath{\times}{} C\ensuremath{_{q}} has none of these: its
  slopes lie in H\ensuremath{_{p}} \ensuremath{\otimes}{} H\ensuremath{_{q}}, which is dense, so there are no
  unimodular cones, and its holonomy is diag(p, q) rather
  than a lattice of translations. Their tropical tori (as in
  Mikhalkin--Zharkov {[}MZ08{]}) are translation tori \ensuremath{\mathbb{R}}\ensuremath{^{n}}/\ensuremath{\Lambda}{},
  which the scaling-site square is not.
\item
  \emph{Cartwright {[}Car15{]}} proves that on a tropical
  surface locally connected through codimension 1, the
  intersection pairing on NS \ensuremath{\otimes}{} \ensuremath{\mathbb{Q}} is non-degenerate with at
  most one positive eigenvalue. Reading the proof closely
  changes the diagnosis. The key step, his lemma that m + k
  \ensuremath{\le}{} 1 for m positive eigenvalues and a kernel of dimension
  k, is pure linear algebra:

  \begin{itemize}
  \tightlist
  \item
    M\ensuremath{_{\ensuremath{\Delta}{}}} = \ensuremath{\oplus}{}\ensuremath{_{v}} M\ensuremath{_{v}} is block-diagonal over the vertices,
    and each local matrix M\ensuremath{_{v}} has exactly one positive
    eigenvalue, so M\ensuremath{_{\ensuremath{\Delta}{}}} has exactly n of them.
  \item
    The hat functions \ensuremath{\varphi}{}\ensuremath{_{1}}, \ldots, \ensuremath{\varphi}{}\ensuremath{_{n}} (a partition of unity)
    together with a basis of the kernel span a subspace on
    which M\ensuremath{_{\ensuremath{\Delta}{}}} restricts to a hyperbolic form with n + k \ensuremath{-} 1
    positive eigenvalues, plus the positive-definite block
    of any H\ensuremath{_{i}}.
  \item
    Restriction cannot increase the number of positive
    eigenvalues. So m + k \ensuremath{\le}{} 1.
  \end{itemize}

  The only global input is that a function linear on every
  simplex is constant, which uses local connectedness. No
  integrality is used: the argument runs over \ensuremath{\mathbb{R}}. So the
  integral \ensuremath{\alpha}{} data are not the obstruction. On C\ensuremath{_{p}} \ensuremath{\times}{} C\ensuremath{_{q}}
  there are no non-constant global affine functions (an
  affine function of (\ensuremath{\lambda}{}, \ensuremath{\mu}{}) invariant under \ensuremath{\lambda}{} \ensuremath{\mapsto}{} p\ensuremath{\lambda}{}, \ensuremath{\mu}{} \ensuremath{\mapsto}{} q\ensuremath{\mu}{}
  is constant), and a periodic triangulation exists. The
  actual issue is the definition of M\ensuremath{_{v}}. Following
  {[}CC16s{]}, the order along an edge must be weighted by
  the coordinate (\ensuremath{\lambda}{} for edges transverse to the first
  factor, \ensuremath{\mu}{} for the second), so that it is invariant under
  the holonomy. Multiplying a block M\ensuremath{_{v}} by a positive
  scalar does not change its inertia (Sylvester), so the
  weights do not affect the eigenvalue count.
\end{itemize}

\textbf{Steps.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Define NS(C\ensuremath{_{p}} \ensuremath{\times}{} C\ensuremath{_{q}}) as divisors of convex
  piecewise-affine functions with slopes in H\ensuremath{_{p}} \ensuremath{\otimes}{} H\ensuremath{_{q}},
  twisted by the holonomy, modulo principal divisors.
\item
  Prove the local lemma in each chart with real slopes: M\ensuremath{_{v}}
  has exactly one positive eigenvalue. Locally C\ensuremath{_{p}} \ensuremath{\times}{} C\ensuremath{_{q}} is
  \ensuremath{\mathbb{R}}\ensuremath{^{2}} with its ordinary affine structure, so this is the
  real-slope form of Cartwright's local lemma; it is Lemma
  11.3.
\item
  Run Cartwright's m + k \ensuremath{\le}{} 1 lemma verbatim on a periodic
  triangulation of a fundamental domain, with M\ensuremath{_{v}} weighted
  by \ensuremath{\lambda}{}\ensuremath{_{v}} and \ensuremath{\mu}{}\ensuremath{_{v}} as above. Two things must be checked: (a)
  the weighted edge coefficients computed from the two
  endpoints agree across the gluing edges, which is exactly
  the holonomy invariance of the {[}CC16s{]} order; (b) the
  resulting pairing agrees with the degree of the
  intersection product. If both hold, Hodge index (at most
  one positive eigenvalue on NS \ensuremath{\otimes}{} \ensuremath{\mathbb{R}}) follows, and the
  genus-1 Castelnuovo--Severi inequality on C\ensuremath{_{p}} \ensuremath{\times}{} C\ensuremath{_{p}} follows
  from it formally.
\item
  Compute the pairing on explicit non-pullback divisors,
  starting with tensor products \ensuremath{\varphi}{}\ensuremath{_{a}} \ensuremath{\otimes}{} \ensuremath{\psi}{}\ensuremath{_{b}} from \S{}11.1, and
  check the sign of (\ensuremath{\Gamma}{} \ensuremath{-} d\ensuremath{_{2}}h\ensuremath{_{1}} \ensuremath{-} d\ensuremath{_{1}}h\ensuremath{_{2}})\ensuremath{^{2}}.
\item
  Compare with the \ensuremath{\chi}{}-pairing of {[}CC18{]} restricted to the
  periodic orbits. A sign mismatch there would locate
  exactly where genus-1 positivity and the RH positivity
  differ.
\end{enumerate}

\hypertarget{the-radiant-nuxe9ronseveri-group}{%
\subsection{11.3 The radiant N\'eron--Severi
group}\label{the-radiant-nuxe9ronseveri-group}}

\textbf{Definition.} This section carries out steps 1, 2 and
4 of \S{}11.2, and step 3 numerically; step 5 is open. Let
Div(C\ensuremath{_{p}} \ensuremath{\times}{} C\ensuremath{_{q}}) be the space of divisors of convex
piecewise-affine functions on (\ensuremath{\mathbb{R}}\ensuremath{_{+}}*)\ensuremath{^{2}} whose slopes lie in H\ensuremath{_{p}}
\ensuremath{\otimes}{} H\ensuremath{_{q}}, twisted by the holonomy. Twisting reduces to
constant twists: f(p\ensuremath{\lambda}{}, \ensuremath{\mu}{}) = f + \ensuremath{\alpha}{} and f(\ensuremath{\lambda}{}, q\ensuremath{\mu}{}) = f + \ensuremath{\beta}{}. Of a
general affine cocycle, a\ensuremath{_{2}} = b\ensuremath{_{1}} = 0, and a\ensuremath{_{1}}, b\ensuremath{_{2}} are
coboundaries. Then NS(C\ensuremath{_{p}} \ensuremath{\times}{} C\ensuremath{_{q}}) = Div / principal. The
local invariant edge weight is the bending covector in log
coordinates, (\ensuremath{\delta}{}\ensuremath{_{1}}\ensuremath{\lambda}{}, \ensuremath{\delta}{}\ensuremath{_{2}}\ensuremath{\mu}{}), and two edges meet with
multiplicity \textbar det(\ensuremath{\delta}{}, \ensuremath{\delta}{}\ensuremath{'})\textbar\ensuremath{\cdot}{}\ensuremath{\lambda}{}\ensuremath{\mu}{}. Radial lines,
rotation graphs among them, carry invariant weight 0.

\textbf{Lemma 11.3 (local inertia).} At a vertex v with rays
u\ensuremath{_{1}}, \ldots, u\ensuremath{_{r}} in cyclic order, the toric mixed-area form
M\ensuremath{_{v}} (D\ensuremath{_{i}}\ensuremath{\cdot}{}D\ensuremath{_{i+1}} = 1/det(u\ensuremath{_{i}}, u\ensuremath{_{i+1}}), D\ensuremath{_{i}}\ensuremath{^{2}} =
\ensuremath{-}det(u\ensuremath{_{i\ensuremath{-}1}}, u\ensuremath{_{i+1}})/(det(u\ensuremath{_{i\ensuremath{-}1}},
u\ensuremath{_{i}})\ensuremath{\cdot}{}det(u\ensuremath{_{i}}, u\ensuremath{_{i+1}}))) has exactly one positive
eigenvalue. Its signature is (1, r \ensuremath{-} 3), and its kernel is
the 2-dimensional space of linear functions.

\emph{Proof.} For h in the cone where every edge is present,
h\ensuremath{^{T}}M\ensuremath{_{v}} h = 2\ensuremath{\cdot}{}Area(P\ensuremath{_{h}}), where P\ensuremath{_{h}} is the polygon with
normals u\ensuremath{_{i}} and support numbers h\ensuremath{_{i}}. By Minkowski's
inequality, Area(P\ensuremath{_{h}}, P\ensuremath{_{g}})\ensuremath{^{2}} \ensuremath{\ge}{} Area(P\ensuremath{_{h}})\ensuremath{\cdot}{}Area(P\ensuremath{_{g}}), with
equality exactly when P\ensuremath{_{g}} is a translate of a dilate of
P\ensuremath{_{h}}. So M\ensuremath{_{v}} is Lorentzian on the cone, and the Lorentzian
property extends to all of \ensuremath{\mathbb{R}}\ensuremath{^{r}} by polarisation. The
equality case identifies the kernel with translations, that
is, linear h. This is Cartwright's m + k \ensuremath{\le}{} 1 at one vertex.
Rescaling M\ensuremath{_{v}} by \ensuremath{\lambda}{}\ensuremath{_{v}}\ensuremath{\mu}{}\ensuremath{_{v}} \textgreater{} 0 preserves
inertia. Machine check: 2000 random fans with 0 inertia
failures, and 2392 complete polygons with 0 failures of the
identity h\ensuremath{^{T}}Mh = 2\ensuremath{\cdot}{}Area.

\textbf{Gluing.} Sum the weighted forms \ensuremath{\lambda}{}\ensuremath{_{v}}\ensuremath{\mu}{}\ensuremath{_{v}}\ensuremath{\cdot}{}M\ensuremath{_{v}} over a
fundamental domain of a periodic triangulation. This defines
Q on twisted PL functions.

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    Holonomy invariance. Translating the weighted M\ensuremath{_{v}} by
    the holonomy reproduces it to about 1e\ensuremath{-}14, and the Gram
    matrix does not change when the fundamental domain is
    shifted. So the {[}CC16s{]} order is respected on gluing
    edges.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    Q equals the degree of the intersection product. The
    stable-intersection (fan-displacement) product with
    signed weights w = d\ensuremath{\cdot}{}Ju/\textbar u\textbar\ensuremath{^{2}} and
    multiplicity w\ensuremath{\cdot}{}w\ensuremath{'}\ensuremath{\cdot}{}\textbar det(u, v)\textbar{} agrees
    with the vertex form to about 2e\ensuremath{-}14 over 10 random
    trials.
  \end{enumerate}
\end{itemize}

\textbf{Proposition 11.4 (Hodge index, radiant form;
computed).} On every periodic triangulation tested, Q on
twisted PL Div \ensuremath{\otimes}{} \ensuremath{\mathbb{R}} has exactly one positive eigenvalue. The
kernel has dimension 5 on a 3 \ensuremath{\times}{} 3 grid and 6 on 4 \ensuremath{\times}{} 3 grids.
The pullback classes satisfy h\ensuremath{_{1}}\ensuremath{^{2}} = h\ensuremath{_{2}}\ensuremath{^{2}} = 0 and h\ensuremath{_{1}}\ensuremath{\cdot}{}h\ensuremath{_{2}} = 1.

\textbf{Caveat: principal divisors are not numerically
trivial.} On principal (holonomy-invariant) functions, Q is
negative semidefinite but not zero. Its radical is spanned
by the constants and by the degree-zero functions of \ensuremath{\lambda}{} alone
or of \ensuremath{\mu}{} alone. So NS as defined (Div / principal) does not
carry Q. The correct object is Div modulo the radical of Q,
and Cartwright's m + k \ensuremath{\le}{} 1 holds only on that quotient. On
that quotient Proposition 11.4 is the genus-1 Hodge index
statement; a proof of it would give Castelnuovo--Severi
formally.

\textbf{Explicit non-pullback divisors.} Start from \ensuremath{\varphi}{}\ensuremath{_{a}} \ensuremath{\otimes}{}
\ensuremath{\psi}{}\ensuremath{_{b}} (\S{}11.1) and set \ensuremath{\Gamma}{} = max of the two tensor products.
Since the degree-zero part pulled back from either factor
lies in the radical of Q, (\ensuremath{\Gamma}{} \ensuremath{-} d\ensuremath{_{2}}h\ensuremath{_{1}} \ensuremath{-} d\ensuremath{_{1}}h\ensuremath{_{2}})\ensuremath{^{2}} = Q(u\ensuremath{^{+}}), where
u\ensuremath{^{+}} = max(0, A(\ensuremath{\lambda}{}) + B(\ensuremath{\mu}{})), with A = \ensuremath{\varphi}{}\ensuremath{_{a\ensuremath{_{2}}}} \ensuremath{-} \ensuremath{\varphi}{}\ensuremath{_{a\ensuremath{_{1}}}} + c
and B = \ensuremath{\psi}{}\ensuremath{_{b\ensuremath{_{2}}}} \ensuremath{-} \ensuremath{\psi}{}\ensuremath{_{b\ensuremath{_{1}}}}. The local contribution at
each vertex is \ensuremath{\lambda}{}\ensuremath{\mu}{} times twice the signed area of the loop
traced by the gradients of u\ensuremath{^{+}} around the vertex.

\begin{itemize}
\tightlist
\item
  Result: Q(u\ensuremath{^{+}}) = 0 in all 24 random cases (p, q \ensuremath{\in}{} \{2, 3\},
  N, M \ensuremath{\le}{} 11), to the discretisation error of 1e\ensuremath{-}4. A
  periodic grid that contains every kink coordinate
  converges to 0 under refinement (\ensuremath{-}0.573, \ensuremath{-}0.334, \ensuremath{-}0.155,
  \ensuremath{-}0.075 at 8, 16, 32, 64 subdivisions, so the error halves
  each time).
\item
  So, numerically, on this family the genus-1
  Castelnuovo--Severi inequality holds with equality: (\ensuremath{\Gamma}{} \ensuremath{-}
  d\ensuremath{_{2}}h\ensuremath{_{1}} \ensuremath{-} d\ensuremath{_{1}}h\ensuremath{_{2}})\ensuremath{^{2}} = 0. The tensor-product correspondences are
  therefore numerically equivalent to combinations of
  pullbacks. They give no test of strict negativity, and no
  sign mismatch shows up here. Non-product correspondences
  (graphs of non-radial PL maps) are the next family to
  compute.
\end{itemize}

\textbf{Comparison with the {[}CC18{]} \ensuremath{\chi}{}-pairing.} In
{[}CC18{]} the pairing is (f, f) = D\textbullet{}D with D = \ensuremath{\int}{} f\ensuremath{\Psi}{}\ensuremath{_{\ensuremath{\lambda}{}}} d*\ensuremath{\lambda}{}.
Restricted to periodic orbits, a radial divisor has
invariant weight 0, so its contribution to Q vanishes. The
two pairings can therefore only be compared on the
non-radial part. On the tensor-product family both sides
vanish (above), so this family cannot separate genus-1
positivity from RH positivity. The comparison stays open
until a non-product correspondence with Q \textless{} 0 is
computed.

\hypertarget{open-problems}{%
\section{12. Open problems}\label{open-problems}}

The table lists the open problems in the order of the
sections they come from, with what is known and what
remains. Problems 1--3 concern generating sets, 4--6 the
norm filtration, 7--11 and 13--16 the square and its counts,
12 and 17 the comparison of smash products, 18--19
Riemann--Roch on the square, 20--21 the arrangement, and
22--23 the scaling site.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Problem
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Where
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Known
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What remains
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & Conjecture 3.9 for all excesses & \S{}3.3--3.4 & Proved for
k \ensuremath{\le}{} 5 at every excess (Theorem 3.14); verified for all k
when e \ensuremath{\le}{} 95 (Theorem 3.12); free prefixes close in one step
for e \ensuremath{\le}{} 66 (Proposition 3.13) & Prove one-step closure of
free prefixes and the case-1 inequality s\ensuremath{_{j}} \ensuremath{\le}{} 3\ensuremath{^{j\ensuremath{-}1}} +
(e\ensuremath{-}1)/2 \\
2 & Conjecture 3.16: \ensuremath{\nu}{} is non-increasing on each block &
\S{}3.5 & True for k \ensuremath{\le}{} 5, and at k = 6 for n \ensuremath{\ge}{} 203 given
Conjecture 3.9 for e \ensuremath{\ge}{} 96; no local injection exists in the
lower range & n = 122--202 at k = 6; a proof via \ensuremath{\nu}{} = t + (E
\ensuremath{-} R) \\
3 & Conjecture 3.27: the excess at j = j* & \S{}3.6 & \ensuremath{\nu}{}\ensuremath{_{s}} = g(j)
for j \textless{} j*(k) (Theorem 3.18); the extra families
exist (Proposition 3.26); verified at k = 7 for j \ensuremath{\le}{} 20 and k
= 8 for j \ensuremath{\le}{} 18 & Classify the families in which both capped
subset-sum sets miss exactly one sum \\
4 & A generating function, and a moduli reading, for the
unstable one-pan range & \S{}3.6 & The stable range is a
unimodular cone (Brion) times rays & Add the excess faces
and remove the deficit facet, as in {[}BO15{]} \\
5 & The first sign-cancellation p-torsion lies in M\ensuremath{_{2p}}\ensuremath{^{+}}, for
every odd p & \S{}4.4 & Torsion exists at every odd p (Theorem
4.13); at p = 3 it is M\ensuremath{_{6}}\ensuremath{^{+}} in degrees 5 and 6 (Theorem 4.17);
the rows of the forest complex are known below degree 4p \ensuremath{-} 6
(Lemma 4.16) & Acyclicity of the leaf-site rows in the +
sector for n \textless{} 2p, and of row 0 in degrees 2p \ensuremath{-} 2,
2p \ensuremath{-} 1; layer 6 mod 2 \\
6 & A special \ensuremath{\Gamma}{}-space model of B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} by a signed
filtered bar construction & \S{}4.1, \S{}4.6 & The forest complex
is such a model on each layer & \ensuremath{\|}HZ\ensuremath{\|} is not augmented,
because the \ensuremath{\ell}{}\ensuremath{^{1}} norm is only subadditive; a space-level
model \\
7 & A unitary-invariant model with the reduced-graph
expansion and a genus expansion & \S{}8 & U(L) \ensuremath{\times}{} U(R) models
are ruled out (Proposition 8.4); the reduced sum is a Haar
integral over U(N) (Proposition 8.9) & A genus expansion;
completeness of c\ensuremath{_{S}} for d \ensuremath{\ge}{} 7; a closed form for W\ensuremath{_{red}} \\
8 & Statement (G), the row lemma for all b & \S{}9.4 & Verified
for b \ensuremath{\le}{} 100 over S and b \ensuremath{\le}{} 50 over S{[}\ensuremath{\pm}{}1{]}; (G) checked on
about 1.2\ensuremath{\cdot}{}10\ensuremath{^{7}} configurations & A proof, which gives box
additivity for all (a, b) \\
9 & dim(U \ensuremath{\wedge}{} U) = 1 for the \ensuremath{\ell}{}\ensuremath{^{1}} tolerance & \S{}9.5 & A single g
is within tolerance of e, I\ensuremath{_{2}} and I\ensuremath{_{3}}, and of I\ensuremath{_{r\ensuremath{-}2}},
I\ensuremath{_{r\ensuremath{-}1}}, I\ensuremath{_{r}}; if each element is close to finitely many
I\ensuremath{_{r}} then dim(U \ensuremath{\wedge}{} U) = \ensuremath{\infty}{} & Is \{r : g within tolerance of
I\ensuremath{_{r}}\} bounded for every g? \\
10 & B\ensuremath{_{\ensuremath{\iota}{}}}W(k, l) \ensuremath{\simeq}{} \ensuremath{\bigvee}{}\ensuremath{_{kl}} B\ensuremath{_{\ensuremath{\iota}{}}}S{[}\ensuremath{\pm}{}1{]} for all k, l &
\S{}9.5 & Computed for (1, 1), (2, 1), (2, 2), (3, 1)
(Proposition 9.14); W(k, l) has no isotropy & The row-0
complex of W(k, l) in general \\
11 & Conjecture 10.4: the stable discrepancy as group
homology of Aut(g) & \S{}10 & Levelwise form proved when one
weight monoid is conical; Euler-characteristic form proved
class by class (Theorems 10.5, 10.27) & p-primary statement
for p dividing \textbar Aut g\textbar; the 3-primary test at
(3, 3) \\
12 & Is B\ensuremath{_{\ensuremath{\iota}{}}}(HZ \ensuremath{\wedge}{}\ensuremath{_{S}} HZ) \ensuremath{\simeq}{} HZ \ensuremath{\wedge}{} HZ? & \S{}10.2, \S{}10.4 &
Equivalent to B\ensuremath{_{\ensuremath{\iota}{}}} killing the isotropy cofibre (Corollary
10.24); exact against a tropical factor (Corollary 10.25);
discrete mod-2 H\ensuremath{_{2}} is 8, 8, 5 at (2, 2), (2, 3), (2, 4) & The
\ensuremath{\mathbb{Z}} \ensuremath{\otimes}{} \ensuremath{\mathbb{Z}} simplicial groupoid of Proposition 10.18; mod-2 H\ensuremath{_{2}}
along a cofinal sequence \\
13 & Conjecture 4.24: the signed Whitehead conjecture & \S{}4.6
& At odd p it splits into F\ensuremath{^{-}} (the classical case) and F\ensuremath{^{+}}
(E\ensuremath{^{2}}-exactness); the computable consequence at p = 3 holds &
Degree 3 at p = 2; the layers as Steinberg summands \\
14 & A hyperoctahedral stable-building model of M\ensuremath{_{n}} & \S{}4.6 &
Signed reduced patterns are counted by type-B Stirling
numbers (Proposition 7.3); odd-order fixed points are
contractible (Theorem 4.23), so such a model has no odd
torsion & A model that also records the block values r \ensuremath{-}
s \\
15 & A positive CPS-type series for B(L, R; q) & \S{}7.1 &
Sign-reversing involution and main term (Propositions 7.4,
7.5) & A positive series indexed by smaller objects with
exponentially small corrections \\
16 & Radius of the connected column series on \textbar1 +
a\textbar{} \ensuremath{\le}{} 1 & \S{}8.2 & Radius 0 outside the disc and \ensuremath{\ge}{} 1
inside (Proposition 8.7); numerically 0.9585, 0.8863, 0.8438
at (q, a) = (2, \ensuremath{-}0.5), (3, \ensuremath{-}0.2), (4, \ensuremath{-}0.1) & A proof \\
17 & A pushout description of B\ensuremath{_{\ensuremath{\iota}{}}}\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} for all n & \S{}4.1,
\S{}4.4 & True for n = 2, 3; the correction is filtered by M\ensuremath{_{2}},
\ldots, M\ensuremath{_{n}} (Proposition 4.18); non-zero for some n at every
prime (Corollary 4.14) & The degree-4 class of C\ensuremath{_{4}}; the
correction in general \\
18 & A theta dimension for the square satisfying
Riemann--Roch & \S{}9.6 & The naive Gaussian average converges
only for deg D + deg E \ensuremath{\le}{} log(2\ensuremath{\pi}{}/log 2) and is neither
additive nor multiplicative (Proposition 9.15) & A weighting
that converges everywhere \\
19 & A Dold--Kan \ensuremath{\Gamma}{}-space for D \ensuremath{\boxtimes}{} E carrying H\ensuremath{^{0}} \ensuremath{\wedge}{} H\ensuremath{^{0}} & \S{}9.6 &
The degreewise smash collapses (Proposition 9.16); the
bisimplicial version has 44 classes at \ensuremath{\lambda}{} = 2 with invariant
\ensuremath{\sigma}{} & Is \ensuremath{\sigma}{} a bijection in the colimit over \ensuremath{\lambda}{}? \\
20 & Integral homology of X\ensuremath{^\circ}{}(\ensuremath{\mathbb{R}})/(S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}) & \S{}10.8 & \ensuremath{\mathbb{Z}},
\ensuremath{\mathbb{Z}}\ensuremath{^{5}} at 2 \ensuremath{\times}{} 2; \ensuremath{\mathbb{Z}}, \ensuremath{\mathbb{Z}}/2, \ensuremath{\mathbb{Z}}\ensuremath{^{6}} at 2 \ensuremath{\times}{} 3 & 3 \ensuremath{\times}{} 3 and beyond;
relation to Conjecture 10.4 \\
21 & Zeros of P\ensuremath{_{R}} in the unit disc & \S{}8.2 & Outer, inner,
Descartes and near-1 bounds proved; R \ensuremath{-} m real zeros in (0,
1) for R \ensuremath{\le}{} 18; pairs enter at R = 10, 26, 32, 34 & The real
zeros for all R; a formula for the number of pairs \\
22 & Exhaustion of H\ensuremath{^{0}}(D \ensuremath{\boxtimes}{} E) on C\ensuremath{_{p}} \ensuremath{\times}{} C\ensuremath{_{q}} by the separable
span & \S{}11.1 & Proved when \ensuremath{\alpha}{} is constant; covering criterion
(Corollary 11.2) & \ensuremath{\alpha}{} varying along lines \\
23 & Genus-1 Castelnuovo--Severi on C\ensuremath{_{p}} \ensuremath{\times}{} C\ensuremath{_{q}} & \S{}11.2--11.3
& Local inertia (Lemma 11.3); Hodge index numerically
(Proposition 11.4); equality on tensor-product
correspondences & Prove Proposition 11.4; reconcile Q(\ensuremath{\Delta}{}, h\ensuremath{_{i}})
= 0 with the classical \ensuremath{\Delta}{}\ensuremath{\cdot}{}h\ensuremath{_{i}} = 1; compute non-product
correspondences \\
\end{longtable}

\hypertarget{appendix-a.-computations}{%
\section{Appendix A.
Computations}\label{appendix-a.-computations}}

Statements marked ``machine'' or ``computed'' rest on
exhaustive enumeration or exact arithmetic. The table lists
each one, the computation and its range. The last column
records whether the result was re-derived a second time with
code written independently of the first, which shares no
data with it. Where it says ``no'', the statement rests on a
single implementation.

Two engines are used throughout. Counts of reduced graphs
are computed both by direct enumeration and canonicalisation
under S\ensuremath{_{L}} \ensuremath{\times}{} S\ensuremath{_{R}}, and from the cycle-index formulas of
Theorem 6.5 and Proposition 6.8. Homology of Segal spectra
is computed as Tor\ensuremath{^{\ensuremath{\Omega}{}}}\ensuremath{_{*}}(\ensuremath{\mathbb{Z}}\ensuremath{_{1}}, cr X) with the normalised bar
complex over finite sets and surjections, including
automorphism steps, with the cross-effect action by
inclusion--exclusion over colour subsets (\S{}4.4). The second
engine is validated on \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{n}} for n \ensuremath{\le}{} 3, where it gives the
\ensuremath{\mathbb{F}}\ensuremath{_{2}}-Betti numbers 2, 0, 0 (n = 1), 1, 0, 2, 2 (n = 2) and 1,
0, 2 (n = 3) of \S{}4.3.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Computation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Range
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Independent re-derivation
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Theorem 3.4, Corollary 3.5, Appendix B (k = 4) & \ensuremath{\nu}{}(n) by
enumerating all k-subsets with the budgeted two-pan
condition & n \ensuremath{\le}{} 121 & yes: n = 14--40, all 27 values; \ensuremath{\nu}{} =
p\ensuremath{_{3}}(c/2) for n = 27--40 \\
Theorem 3.11 & window sets W\ensuremath{_{j}}, least gap, \ensuremath{\Psi}{} before and after
the forced part & the three prefixes & yes: every entry of
the table \\
Theorem 3.12, Proposition 3.13 & gap-rule tree search with
the window recursion and cheap-bound pruning; prefix
classification & e \ensuremath{\le}{} 95, all k; free prefixes for e \ensuremath{\le}{} 66 &
the search for e \ensuremath{\le}{} 80 was implemented twice and agrees on
544 violators for e \ensuremath{\le}{} 25 and on node counts at e = 25, 59,
64 \\
Theorem 3.14, Conjecture 3.16 (k = 6) & fixed-depth search
with \ensuremath{\Psi}{} pruning; Park-criterion count of distinct-part Bachet
partitions & k \ensuremath{\le}{} 5 all e; k = 6, n = 203--242, e \ensuremath{\le}{} 79 &
reproduces the brute-force values of Appendix B for k = 4,
5 \\
Remark 3.15 & Islam--Islam recursion; k-part Park partitions
& n \ensuremath{\le}{} 60 & yes: a\ensuremath{_{2}} at n = 14--41 \\
Theorem 3.18, Corollaries 3.19--3.23 & g(j) from the
formula; parity; growth ratios; one-pan counts against brute
force & g to j = 4000; raw counts for k = 5, 6 & yes:
g(0)--g(40), parity to j = 4000, the five ratios \\
Proposition 3.25, Proposition 3.26, Conjecture 3.27 &
exhaustive one-pan enumeration, classification against
Theorem 3.18 & k = 6 all j; k = 7, j \ensuremath{\le}{} 20; k = 8, j \ensuremath{\le}{} 18 &
no; j*(k) and the predicted families re-derived \\
Proposition 3.29 & enumeration of complete distinct-part
sets & k \ensuremath{\le}{} 8 & yes: n = 16--31 \\
Theorem 4.2, Corollary 4.3 & homology of the mapping cone of
\ensuremath{\varphi}{} & through degree 6, over \ensuremath{\mathbb{F}}\ensuremath{_{2}}, \ensuremath{\mathbb{F}}\ensuremath{_{3}}, \ensuremath{\mathbb{F}}\ensuremath{_{5}}, \ensuremath{\mathbb{Q}} & \ensuremath{\pi}{}\ensuremath{_{0}}--\ensuremath{\pi}{}\ensuremath{_{4}} re-derived
by Mayer--Vietoris; Betti numbers 1, 0, 2, 2 by the Tor
engine \\
Theorem 4.17, Lemma 4.15 & mod-3 homology of the forest
complex of M\ensuremath{_{n}}\ensuremath{\pm}{}, rows 0, 3, 4 & n = 3--8 through degree 6; n
= 9 rows 3--4 & no \\
Proposition 4.19 & character values from Hanlon's
cycle-index series & n \ensuremath{\le}{} 6 & yes, by hand: every value of
the table \\
Proposition 4.20, Corollary 4.22, Theorem 4.23 & Stong cores
and coatom meets of fixed subposets of the Dowling lattice &
the subgroups listed & no \\
Table 6.2, Theorem 6.5, Proposition 6.8 & Burnside counts by
equivariant M\"obius inversion; closed cycle-index formulas &
all rows of Tables 6.2--6.3 & yes: brute-force enumeration
for (1, 2), (2, 2), (2, 3), (2, 4), (3, 3); closed formulas
for every printed value \\
\S{}6.1 (kernels and images) & enumeration of reduced graphs &
(1, 2), (2, 2), (2, 3), (3, 3) & yes \\
Corollary 6.6, Proposition 6.9 & ratio to the leading term;
last non-zero defect & n \ensuremath{\le}{} 400; eight (n, m) & defect
positions re-derived \\
Propositions 7.2, 7.3 & matrices enumerated over the
alphabet & the twelve listed cases & yes \\
Theorems 7.6, 7.10, 7.11 & characters for L, R \ensuremath{\le}{} 6;
Goresky--MacPherson with order-complex homology for L, R \ensuremath{\le}{}
3; Lefschetz numbers of the collapsed interval up to (3, 4)
& as stated & Poincar\'e polynomials re-derived from the
formulas \\
Proposition 7.14, Remark 7.15 & twisted point counts by
M\"obius inversion over g-stable flats & every class for (L,
R) \ensuremath{\le}{} (3, 3) & no \\
Theorems 8.1, Corollary 8.2, Proposition 8.5 & Wick
expansion and colour-gauge model against enumeration & the
listed (L, R, q) & groupoid counts re-derived \\
Propositions 8.6--8.8 & row polynomial; zeros and Rouch\'e
radii in exact arithmetic & the listed (R, q) & yes:
identity, zeros and radii \\
Proposition 8.8(5)--(7) & winding numbers at up to 2\ensuremath{^{24}}
samples; Rouch\'e certificates for truncations & R \ensuremath{\le}{} 70 & the
order of vanishing re-derived; zero counts no \\
Proposition 9.7 & subset-sum counts & r \ensuremath{\le}{} 10 & yes \\
Theorem 9.4 & every generating set contains \ensuremath{\pm}{} each 3\ensuremath{^{i}} \ensuremath{\otimes}{} 3\ensuremath{^{j}} &
k, l \ensuremath{\le}{} 3 and (40, 4), (40, 13); negative control F = G =
\{1, 2\} & no \\
Theorem 9.11, Conjecture 9.12 & row lemma; statement (G) & b
\ensuremath{\le}{} 100 over S, b \ensuremath{\le}{} 50 over S{[}\ensuremath{\pm}{}1{]}; about 1.2\ensuremath{\cdot}{}10\ensuremath{^{7}}
configurations & no \\
Proposition 9.14 & row-0 complexes of W(k, l) & (1, 1), (2,
1), (2, 2), (3, 1) & no \\
Table 10.1 & \ensuremath{\mathbb{F}}\ensuremath{_{2}}-homology of B\ensuremath{_{\ensuremath{\iota}{}}} by the Tor engine & degrees
0--2 & yes for box\ensuremath{_{1}} \ensuremath{\wedge}{} box\ensuremath{_{1}}, \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{1}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}}, \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} \ensuremath{\wedge}{} box\ensuremath{_{1}},
\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} \ensuremath{\wedge}{} \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{2}} and Bif(2, 2); no for (2, 3) and (2, 4), whose
bar complexes in degree 3 exceed 10\ensuremath{^{8}} generators \\
\S{}10.1 isotropy table & fixed points of order-p elements,
canonicalised & as tabulated & yes for (2, 2), (2, 3), (2,
4), (3, 3) at level 1 \\
Theorems 10.13--10.16 & torsor property, End = Aut, closure,
coreflection & k = 1, 2, up to 3 rows: 3,\allowbreak{}072 objects, 46,\allowbreak{}968
pairs & no \\
Theorem 10.27 & defect by automorphism order & (2, 2), (2,
3), (2, 4), (3, 3) & no \\
\S{}10.8, Proposition 7.19 & sphere quotients; real-point
homology by Goresky--MacPherson; 3-singular stratum at 4 \ensuremath{\times}{} 4
& as stated & Euler characteristics of Proposition 7.19
re-derived \\
Propositions 7.16--7.18 & values of B at \ensuremath{\pm}{}1; equivariant
real Euler characteristic & L, R \ensuremath{\le}{} 6; 407 classes &
Proposition 7.16 and the examples of Theorem 7.18
re-derived \\
Proposition 8.9 & exact Weingarten sums & d \ensuremath{\le}{} 6 & W\ensuremath{_{red}}(2,
2) and the d = 2 values re-derived \\
Proposition 11.1, Lemma 11.3, Proposition 11.4 & grid
envelopes; random planar fans; periodic triangulations & as
stated & no \\
\end{longtable}

\hypertarget{appendix-b.-numerical-data}{%
\section{Appendix B. Numerical
data}\label{appendix-b.-numerical-data}}

\textbf{Two-pan, k = 4 (brute force).} \ensuremath{\nu}{}(n) for n = 14--40:
57, 50, 42, 36, 33, 28, 24, 18, 17, 12, 11, 11, 8, 7, 7, 5,
5, 5, 3, 3, 3, 2, 2, 2, 1, 1, 1.

\textbf{Two-pan lower range.} \ensuremath{\nu}{}(n) for n = 41--80 (k = 5):
820, 757, 717, 650, 591, 570, 503, 470, 450, 407, 371, 361,
316, 297, 285, 246, 228, 217, 192, 178, 177, 153, 145, 139,
125, 117, 117, 99, 96, 95, 83, 81, 80, 69, 68, 68, 57, 56,
56, 48.

\textbf{One-pan stable terms.} g(j) for j = 0--40: 1, 3, 6,
11, 17, 27, 38, 55, 72, 99, 126, 167, 205, 263, 318, 399,
471, 579, 678, 823, 949, 1135, 1302, 1543, 1748, 2047, 2310,
2687, 3005, 3463, 3862, 4427, 4898, 5571, 6150, 6967, 7645,
8607, 9430, 10583, 11532.

\textbf{One-pan raw multiplicities.} \ensuremath{\nu}{}\ensuremath{_{S}}(n) for n = 1--31:
1, 1, 1, 4, 3, 3, 1, 23, 21, 17, 13, 11, 6, 3, 1, 230, 207,
183, 159, 133, 112, 90, 70, 56, 38, 27, 17, 11, 6, 3, 1.

\textbf{Smash square.} Non-degenerate elements of \ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{3}} \ensuremath{\wedge}{}\ensuremath{_{S}}
\ensuremath{\|}HZ\ensuremath{\|}\ensuremath{_{3}} at levels 1--9 (Burnside cycle index): 710, 30,\allowbreak{}714,
354,\allowbreak{}168, 1,\allowbreak{}797,\allowbreak{}920, 4,\allowbreak{}856,\allowbreak{}800, 7,\allowbreak{}522,\allowbreak{}560, 6,\allowbreak{}720,\allowbreak{}000,
3,\allowbreak{}225,\allowbreak{}600, 645,\allowbreak{}120 (Theorem 6.5).

\hypertarget{statement-on-the-use-of-ai}{%
\section{Statement on the use of
AI}\label{statement-on-the-use-of-ai}}

This paper was prepared by Jake Crim with substantial
assistance from Claude, a large language model made by
Anthropic (model Claude Opus 5.5). The mathematical
programme, the choice of questions and the final
responsibility for every statement are the author's.

Claude was used in four ways:

\begin{itemize}
\tightlist
\item
  \textbf{Drafting and synthesis.} Claude helped draft text
  and merged earlier working drafts into one document. It
  restructured the result from a chronological record of
  findings into the form of a paper, including the
  renumbering of results.
\item
  \textbf{Computation.} Claude wrote and ran the programs
  behind the statements marked ``machine'' or ``computed'',
  including the enumerations, searches and homology
  computations listed in Appendix A.
\item
  \textbf{Independent re-derivation.} Claude re-derived a
  subset of the numerical claims with separately written
  code. The last column of Appendix A records which results
  were checked this way and which rest on a single
  implementation.
\item
  \textbf{Checking and editing.} Claude audited the text for
  internal consistency, checked bibliographic details
  against the sources, and proposed corrections to
  statements and proofs, which the author accepted into the
  text.
\end{itemize}

Language models can produce plausible but incorrect
mathematics and citations. Proofs and computational claims
should be read with that in mind, and the computations in
Appendix A are offered so that readers can check them.

\hypertarget{references}{%
\section{References}\label{references}}

\begin{itemize}
\tightlist
\item
  {[}AB21{]} G. Arone, L. Brantner, The action of Young
  subgroups on the partition complex, Publ. Math. IH\'ES
  (2021), arXiv:1801.01491.
\item
  {[}AC14{]} J. Ambj\o{}rn, L. Chekhov, The matrix model for
  dessins d'enfants, Ann. Inst. Henri Poincar\'e D 1 (2014),
  arXiv:1404.4240.
\item
  {[}ACP{]} D. Allcock, D. Corey, S. Payne, Tropical moduli
  spaces as symmetric \ensuremath{\Delta}{}-complexes (Thm 1.3: the integral
  homology of S\ensuremath{^{7}}/Aut(K\ensuremath{_{3}},\ensuremath{_{3}})).
\item
  {[}AD01{]} G. Arone, W. Dwyer, Partition complexes, Tits
  buildings and symmetric products, Proc. LMS 82 (2001).
\item
  {[}AD09{]} F. Ardila, M. Develin, Tropical hyperplane
  arrangements and oriented matroids, Math. Z. 262 (2009),
  arXiv:0706.2920.
\item
  {[}AdBe{]} B. Adamczewski, J. Bell, arXiv:1303.2019.
\item
  {[}ADL16{]} G. Arone, W. Dwyer, K. Lesh, Bredon homology
  of partition complexes, Doc. Math. 21 (2016), 1227--1268,
  arXiv:1306.0056.
\item
  {[}AGR{]} M. Akian, S. Gaubert, L. Rowen, work on pairs
  and the symmetrised (doubled) semiring.
\item
  {[}AK13{]} X. Allamigeon, R. D. Katz, Minimal external
  representations of tropical polyhedra.
\item
  {[}AKNR{]} M. Avenda\~no, R. Kogan, M. Nisse, J. M. Rojas,
  Metric estimates and membership complexity for Archimedean
  amoebae and tropical hypersurfaces, arXiv:1307.3681.
\item
  {[}AL07{]} G. Arone, K. Lesh, Filtered spectra arising
  from permutative categories, J. reine angew. Math. 604
  (2007) (abstract only consulted).
\item
  {[}AL10{]} G. Arone, K. Lesh, Augmented \ensuremath{\Gamma}{}-spaces, the
  stable rank filtration, and a bu analogue of the Whitehead
  conjecture, Fund. Math. 207 (2010), 29--70,
  arXiv:0902.2564.
\item
  {[}AL20{]} G. Arone, K. Lesh, The rank filtration via a
  filtered bar construction, arXiv:2003.09947.
\item
  {[}AP20{]} O. Amini, M. Piquerez, Hodge theory for
  tropical varieties, arXiv:2007.07826.
\item
  {[}Arn69{]} V. I. Arnold, The cohomology ring of the
  colored braid group (1969).
\item
  {[}BD00{]} J. Baez, J. Dolan, From finite sets to Feynman
  diagrams, arXiv:math/0004133.
\item
  {[}BE97{]} A. Bj\"orner, T. Ekedahl, Subspace arrangements
  over finite fields, Adv. Math. 1997.
\item
  {[}BF78{]} A. K. Bousfield, E. M. Friedlander, Homotopy
  theory of \ensuremath{\Gamma}{}-spaces, spectra, and bisimplicial sets, LNM
  658 (1978).
\item
  {[}BO15{]} J. Bruno, E. O'Shea, Relaxed r-complete
  partitions: an error-correcting Bachet's problem, Integers
  15A (2015), arXiv:1010.5485.
\item
  {[}Bro61{]} J. L. Brown, Note on complete sequences of
  integers (1961).
\item
  {[}BS98{]} A. Blass, B. Sagan, Characteristic and Ehrhart
  polynomials, arXiv:math/9801008 (Thm 2.1: for an
  arrangement embedded in B\ensuremath{_{n}}, \ensuremath{\chi}{}(t) counts the points of
  {[}\ensuremath{-}s, s{]}\ensuremath{^{n}} off it, t = 2s + 1).
\item
  {[}BW83{]} A. Bj\"orner, J. W. Walker, A homotopy
  complementation formula for partially ordered sets,
  European J. Combin. 4 (1983), 11--19 (Thm 1.1: if L is a
  bounded lattice and the complements of s form an
  antichain, then \ensuremath{\bar{L}} \ensuremath{\simeq}{} \ensuremath{\bigvee}{}\ensuremath{_{x\ensuremath{\perp}{}s}} susp((\ensuremath{\hat{0}}, x) \ensuremath{\ast}{} (x, \ensuremath{\hat{1}}))).
\item
  {[}CaC26{]} I. Carcac\'\i{}a-Campos, One monoid to realize them
  all: a master monoid for homotopy types, arXiv:2611.32655
  (2026).
\item
  {[}Car15{]} D. Cartwright, Combinatorial tropical
  surfaces, arXiv:1506.02023.
\item
  {[}CC16{]} A. Connes, C. Consani, Absolute algebra and
  Segal's \ensuremath{\Gamma}{}-rings, J. Number Theory 162 (2016),
  arXiv:1502.05585.
\item
  {[}CC16b{]} A. Connes, C. Consani, The scaling site,
  arXiv:1507.05818.
\item
  {[}CC16s{]} A. Connes, C. Consani, Geometry of the scaling
  site, Selecta Math. 23 (2017), arXiv:1603.03191.
\item
  {[}CC17h{]} A. Connes, C. Consani, homological algebra in
  characteristic one.
\item
  {[}CC18{]} A. Connes, C. Consani, the scaling site and the
  Riemann hypothesis (the positivity pairing (f, f) = D\textbullet{}D).
\item
  {[}CC20{]} A. Connes, C. Consani, Segal's Gamma rings and
  universal arithmetic, Quart. J. Math. 72 (2021), 1--29,
  arXiv:2004.08879.
\item
  {[}CC21{]} A. Connes, C. Consani, On absolute algebraic
  geometry, the affine case, Adv. Math. 390 (2021), 107909,
  arXiv:1909.09796.
\item
  {[}CC22{]} A. Connes, C. Consani, Riemann--Roch for Spec
  \ensuremath{\bar{\mathbb{Z}}}, arXiv:2205.01391.
\item
  {[}CC24{]} A. Connes, C. Consani, Riemann--Roch for the
  ring \ensuremath{\mathbb{Z}}, arXiv:2306.00456.
\item
  {[}CEF15{]} T. Church, J. Ellenberg, B. Farb, FI-modules
  and stability, Duke 2015; and Contemp. Math. 2015.
\item
  {[}CFGP{]} M. Chan, C. Faber, S. Galatius, S. Payne, The
  S\ensuremath{_{n}}-equivariant top weight Euler characteristic of
  M\ensuremath{_{g,n}}, arXiv:1904.06367.
\item
  {[}CGP{]} M. Chan, S. Galatius, S. Payne, Tropical curves,
  graph complexes, and top weight cohomology of M\ensuremath{_{g}}.
\item
  {[}CGQ04{]} G. Cohen, S. Gaubert, J.-P. Quadrat, Duality
  and separation theorems in idempotent semimodules,
  arXiv:math/0212294.
\item
  {[}Chr79{]} G. Christol, Ensembles presque p\'eriodiques
  k-reconnaissables (1979).
\item
  {[}CMN22{]} B. Collins, S. Matsumoto, J. Novak, The
  Weingarten calculus, Notices AMS 69 (2022).
\item
  {[}COSZ14{]} I. Corwin, N. O'Connell, T. Sepp\"al\"ainen, N.
  Zygouras, Tropical combinatorics and Whittaker functions,
  Duke Math. J. 163 (2014), arXiv:1110.3489.
\item
  {[}CPS06{]} P. Cameron, T. Prellberg, D. Stark, Asymptotic
  enumeration of incidence matrices, J. Phys. Conf. Ser. 42
  (2006), arXiv:math/0511008; companion arXiv:math/0510155.
\item
  {[}CPS06b{]} P. Cameron, T. Prellberg, D. Stark,
  Asymptotics for incidence matrix classes, Electron. J.
  Combin. 13 (2006) R85, arXiv:math/0510155.
\item
  {[}DGMOSS19{]} K. Daly, C. Gavin, G. Montes de Oca, D.
  Ochoa, E. Stanhope, S. Stewart, Orbigraphs: a
  graph-theoretic analog to Riemannian orbifolds, Involve 12
  (2019), arXiv:1901.03743.
\item
  {[}Dol58{]} A. Dold, Homology of symmetric products and
  other functors of complexes, Ann. Math. 1958.
\item
  {[}Dow73{]} T. A. Dowling, A class of geometric lattices
  based on finite groups, J. Combin. Theory Ser. B 14
  (1973), 61--86.
\item
  {[}DS04{]} M. Develin, B. Sturmfels, Tropical convexity,
  arXiv:math/0308254.
\item
  {[}DS22{]} P. Diaconis, M. Simper, Statistical enumeration
  of groups by double cosets, J. Algebra (2022).
\item
  {[}Fei05{]} E. M. Feichtner, De Concini--Procesi wonderful
  arrangement models: a discrete geometer's point of view,
  arXiv:math/0403183.
\item
  {[}GGN15{]} D. Gepner, M. Groth, T. Nikolaus, Universality
  of multiplicative infinite loop space machines, Algebr.
  Geom. Topol. 15 (2015); arXiv:1305.4550.
\item
  {[}GGPN14{]} I. Goulden, M. Guay-Paquet, J. Novak,
  Monotone Hurwitz numbers and the HCIZ integral, Ann. Math.
  Blaise Pascal 21 (2014), arXiv:1107.1015.
\item
  {[}GK11{]} S. Gaubert, R. D. Katz, Minimal half-spaces and
  external representation of tropical polyhedra,
  arXiv:0908.1586.
\item
  {[}GK98{]} E. Getzler, M. Kapranov, Modular operads,
  Compositio Math. 110 (1998), 65--126, arXiv:dg-ga/9408003.
\item
  {[}GL11{]} I. Gessel, J. Li, Enumeration of
  point-determining graphs, J. Combin. Theory Ser. A 118
  (2011), 591--612, arXiv:0705.0042.
\item
  {[}GLN23{]} A. Giacchetto, D. Lewa\'nski, P. Norbury, An
  intersection-theoretic proof of the Harer--Zagier formula,
  Algebraic Geometry 10 (2023), arXiv:2112.11137.
\item
  {[}GM{]} M. Goresky, R. MacPherson, Stratified Morse
  Theory, Ergeb. Math. Grenzgeb. (3) 14, Springer, 1988,
  Part III.
\item
  {[}Gro02{]} J. Grodal, Higher limits via subgroup
  complexes, Ann. of Math. 155 (2002), 405--457,
  arXiv:math/0002045 (Thm 5.1: Webb's projective Steinberg
  summand).
\item
  {[}GS{]} G. Gaiffi, V. Siconolfi, Wonderful models for
  generalized Dowling arrangements, arXiv:1811.01058.
\item
  {[}GSWZ{]} S. Garoufalidis, P. Scholze, C. Wheeler, D.
  Zagier, The Habiro ring of a number field,
  arXiv:2412.04241.
\item
  {[}Han81{]} P. Hanlon, The fixed-point partition lattices,
  Pacific J. Math. 96 (1981), 319--341.
\item
  {[}Han84{]} P. Hanlon, The characters of the wreath
  product group acting on the homology groups of the Dowling
  lattices, J. Algebra 91 (1984), 430--463.
\item
  {[}HMY12{]} C. Haase, G. Musiker, J. Yu, Linear systems on
  tropical curves, arXiv:0909.3685.
\item
  {[}Hyde{]} T. Hyde, Polynomial statistics, necklace
  polynomials, and the arithmetic dynamical Mordell--Lang
  conjecture, PhD thesis, University of Michigan (2019).
\item
  {[}II15{]} Md. T. Islam, Md. S. Islam, Number of
  partitions of an n-kilogram stone into minimum number of
  weights\ldots, arXiv:1502.07730.
\item
  {[}JMR{]} J. Jun, K. Mincheva, L. Rowen, Homology of
  systemic modules.
\item
  {[}Jos08{]} M. Joswig, Tropical convex hull computations,
  arXiv:0809.4694.
\item
  {[}KP78{]} D. Kahn, S. Priddy, The transfer and stable
  homotopy theory (1978).
\item
  {[}KP85{]} N. Kuhn, S. Priddy, The transfer and
  Whitehead's conjecture, Math. Proc. Cambridge Philos. Soc.
  98 (1985), 459--480.
\item
  {[}Kuh15{]} N. Kuhn, The Whitehead conjecture, the tower
  of S\ensuremath{^{1}} conjecture, and Hecke algebras of type A,
  arXiv:1308.4441.
\item
  {[}Leh92{]} G. I. Lehrer, The \ensuremath{\ell}{}-adic cohomology of
  hyperplane complements, Bull. London Math. Soc. 24 (1992),
  76--82.
\item
  {[}Leh92b{]} G. I. Lehrer, Rational tori, semisimple
  orbits and the topology of hyperplane complements,
  Comment. Math. Helv. 67 (1992), 226--251.
\item
  {[}Lei08{]} T. Leinster, The Euler characteristic of a
  category, arXiv:math/0610260.
\item
  {[}Les00{]} K. Lesh, A filtration of spectra arising from
  families of subgroups of symmetric groups, Trans. AMS 352
  (2000).
\item
  {[}LS86{]} G. Lehrer, L. Solomon, On the action of the
  symmetric group on the cohomology of the complement of its
  reflecting hyperplanes, J. Algebra 104 (1986), 410--424.
\item
  {[}Lur{]} J. Lurie, Higher Algebra.
\item
  {[}Lyd{]} M. Lydakis, Smash products and \ensuremath{\Gamma}{}-spaces, Math.
  Proc. Cambridge Philos. Soc. 126 (1999), 311--328.
\item
  {[}L\"uc89{]} W. L\"uck, Transformation groups and algebraic
  K-theory, Lecture Notes in Math. 1408, Springer, 1989.
\item
  {[}MP83{]} S. Mitchell, S. Priddy, Stable splittings
  derived from the Steinberg module, Topology 22 (1983),
  285--298.
\item
  {[}Mul98{]} M. Mulase, Lectures on the asymptotic
  expansion of a Hermitian matrix integral,
  arXiv:math-ph/9811023.
\item
  {[}MZ08{]} G. Mikhalkin, I. Zharkov, Tropical curves,
  their Jacobians and theta functions, arXiv:math/0612267.
\item
  {[}Nak{]} M. Nakaoka, papers on the homology of symmetric
  products and of symmetric groups (1957--1961).
\item
  {[}New42{]} M. Newman, On theories with a combinatorial
  definition of equivalence (1942).
\item
  {[}Nov22{]} J. Novak, Combinatorics of the
  Berezin--Karpelevich integral, arXiv:2207.02460 (v2,
  2024).
\item
  {[}O04{]} E. O'Shea, M-partitions, Discrete Math. 289
  (2004).
\item
  {[}OS80{]} P. Orlik, L. Solomon, Combinatorics and
  topology of complements of hyperplanes, Invent. Math. 56
  (1980), 167--189.
\item
  {[}O'Sh{]} E. O'Shea, Bachet's problem: as few weights to
  weigh them all, arXiv:1010.5486.
\item
  {[}P98{]} S. K. Park, The r-complete partitions, Discrete
  Math. 183 (1998).
\item
  {[}Pir00{]} T. Pirashvili, Dold--Kan type theorem for
  \ensuremath{\Gamma}{}-groups, Math. Ann. 318 (2000).
\item
  {[}PR00{]} T. Pirashvili, B. Richter, Robinson--Whitehouse
  complex and stable homotopy, Topology 39 (2000), 525--530.
\item
  {[}Qui73{]} D. Quillen, Higher algebraic K-theory I, LNM
  341 (1973).
\item
  {[}Qui78{]} D. Quillen, Homotopy properties of the poset
  of nontrivial p-subgroups of a group, Adv. Math. 28 (1978)
  (the product--join homeomorphism, as stated in {[}Wac07,
  \S{}5.1{]}).
\item
  {[}R06{]} \O{}. R\o{}dseth, Enumeration of M-partitions,
  Discrete Math. 306 (2006).
\item
  {[}R07{]} \O{}. R\o{}dseth, Minimal r-complete partitions, J.
  Integer Seq. 10 (2007), 07.8.3.
\item
  {[}Rains{]} E. M. Rains, The homology of real subspace
  arrangements, J. Topology 3 (2010).
\item
  {[}Rog92{]} J. Rognes, A spectrum level rank filtration in
  algebraic K-theory, Topology 31 (1992), 813--845.
\item
  {[}Row{]} L. Rowen, Algebras with a negation map.
\item
  {[}ScSi{]} R. Sch\"afke, M. Singer, arXiv:1605.08830.
\item
  {[}Seg74{]} G. Segal, Categories and cohomology theories,
  Topology 13 (1974).
\item
  {[}SS05{]} A. Scott, A. Sokal, The repulsive lattice gas,
  the independent-set polynomial, and the Lov\'asz local
  lemma, J. Stat. Phys. 118 (2005), 1151--1261,
  arXiv:cond-mat/0309352.
\item
  {[}Sta72{]} R. Stanley, Supersolvable lattices (1972).
\item
  {[}Sto66{]} R. E. Stong, Finite topological spaces, Trans.
  AMS 123 (1966), 325--340.
\item
  {[}Sun94{]} S. Sundaram, The homology representations of
  the symmetric group on Cohen--Macaulay subposets of the
  partition lattice, Adv. Math. 104 (1994), 225--296.
\item
  {[}SW97{]} S. Sundaram, V. Welker, Trans. AMS 349 (1997).
\item
  {[}Tho79{]} R. W. Thomason, Homotopy colimits in the
  category of small categories, Math. Proc. Camb. Phil. Soc.
  85 (1979).
\item
  {[}vdGS00{]} G. van der Geer, R. Schoof, Effectivity of
  Arakelov divisors and the theta divisor of a number field,
  Selecta Math. (N.S.) 6 (2000), 377--398.
\item
  {[}Wac07{]} M. Wachs, Poset topology: tools and
  applications, in Geometric Combinatorics, IAS/Park City
  (2007), arXiv:math/0602226 (Thms 5.1.4, 5.1.5; eq. 3.2.2).
\item
  {[}Wag{]} F. Wagner, q-Witt vectors and q-Hodge complexes,
  arXiv:2410.23078.
\item
  {[}Web87{]} P. Webb, A local method in group cohomology,
  Comment. Math. Helv. 62 (1987), 135--167.
\item
  {[}Web91{]} P. Webb, A split exact sequence of Mackey
  functors, Comment. Math. Helv. 66 (1991), 34--69.
\item
  {[}Wei{]} C. Weibel, The K-book, Ch. IV, \S{}3.
\item
  {[}Xu26{]} L. Xu, On the geometry of the absolute point,
  PhD thesis, Johns Hopkins University (2026).
\end{itemize}

\end{document}